\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!55!black,
  citecolor=green!45!black,
  urlcolor=blue!55!black,
  pdftitle={Approximate-SVP Lattice Isomorphism, Root-Discriminant Module-SIS, Variational Bilinear Thresholds, Kronecker Cancellation, and Compact Orbit Equivalence},
  pdfauthor={David Ganz},
  pdfsubject={Lattice Cryptography, Algebraic Complexity, Tensor Isomorphism, Coding Theory},
  pdfkeywords={Lattice Isomorphism Problem, approximate SVP, Construction A and B, linear code equivalence, Module-SIS, root discriminant, random bilinear systems, Shannon entropy threshold, Kronecker cancellation, alternating trilinear forms, compact classical groups, Hilbert Nullstellensatz}
}

\allowdisplaybreaks

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{algorithm}[theorem]{Algorithm}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{openproblem}[theorem]{Open Problem}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\OL}{\mathcal{O}_L}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SL}{\mathrm{SL}}

\newcommand{\SO}{\mathrm{SO}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\Orth}{\mathrm{O}}
\newcommand{\Unit}{\mathrm{U}}
\newcommand{\Mon}{\mathrm{Mon}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\End}{\mathrm{End}}
\newcommand{\Hom}{\mathrm{Hom}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Lie}{\mathrm{Lie}}
\newcommand{\Int}{\mathrm{Int}}
\newcommand{\Ad}{\mathrm{Ad}}
\newcommand{\Tr}{\mathrm{Tr}}
\newcommand{\Nrm}{\mathrm{N}}
\newcommand{\Pf}{\mathrm{Pf}}
\newcommand{\HNF}{\mathrm{HNF}}
\newcommand{\LC}{\mathrm{LC}}
\newcommand{\RC}{\mathrm{RC}}
\newcommand{\Mid}{\mathrm{Mid}}
\newcommand{\Cent}{\mathrm{Cent}}
\newcommand{\Centroid}{\mathrm{Centroid}}
\newcommand{\rad}{\mathrm{rad}}
\newcommand{\Span}{\mathrm{span}}
\newcommand{\im}{\mathrm{im}}
\newcommand{\rk}{\mathrm{rank}}

\newcommand{\covol}{\mathrm{covol}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\TV}{d_{\mathrm{TV}}}
\newcommand{\LIP}{\mathrm{LIP}}
\newcommand{\LEP}{\mathrm{LEP}}
\newcommand{\PEP}{\mathrm{PEP}}
\newcommand{\SPEP}{\mathrm{SPEP}}
\newcommand{\SVP}{\mathrm{SVP}}
\newcommand{\SIS}{\mathrm{SIS}}
\newcommand{\TI}{\mathrm{TI}}
\newcommand{\AltSL}{\mathrm{AltSL}}
\newcommand{\HN}{\mathrm{HN}}
\newcommand{\QuasiP}{\mathrm{QuasiP}}
\newcommand{\PSPACE}{\mathrm{PSPACE}}
\newcommand{\AM}{\mathbf{AM}}
\newcommand{\NP}{\mathbf{NP}}
\newcommand{\coNP}{\mathbf{coNP}}
\newcommand{\PP}{\mathbf{P}}

\numberwithin{equation}{section}

\title[Lattice Isomorphism, Module-SIS, Bilinear Thresholds, and Compact Orbits]{Approximate-SVP Lattice Isomorphism, Root-Discriminant Module-SIS, Variational Bilinear Thresholds, Kronecker Cancellation, and Compact Orbit Equivalence}

\author{David Ganz}
\date{January 2027}


\begin{document}

\begin{abstract}
We establish five interconnected theorems unifying approximate-SVP reductions for the Lattice Isomorphism Problem ($\LIP$), algebraically structured and box-constrained Short Integer Solution ($\SIS$) cryptography, sharp satisfiability phase transitions for random bounded bilinear systems, Kronecker cancellation and characteristic-free orientation laws for $3$-tensors, and orbit equivalence under compact classical and monomial groups.

First, we construct a deterministic modular-filtering multi-shell enumeration algorithm from any search $\gamma$-$\SVP$ oracle below the consecutive spectral gap ($\gamma < \sqrt{g_{\min}}$) and combine it with an adaptive shell-by-shell generating-radius loop to reduce general integral $\LIP$—with no well-roundedness or index-$1$ assumption—to Graph Isomorphism. For arbitrary-hull (including self-dual) Construction~A codes ($d_H(C) > p^2$) and even binary Construction~B codes ($N \ge 5$, $d_H(C) > 8$), we bypass exponential generating-ball blowup via first-shell frame extraction, a combinatorial $D_N$ common-neighbor root recovery criterion (sharp at $N = 5$ due to $D_4$ triality at $N = 4$), and an $\F_2$-linear mod-$4$ frame sign-alignment lemma, proving exact $\PP^{\gamma\text{-}\SVP}$ Turing equivalence with signed and unsigned code permutation equivalence ($\SPEP_{\F_p}$ and $\PEP_{\F_2}$) with explicit $\GL_N(\Z)$ witness recovery. Complementing the $s$-hull reduction of Ducas and Gibbons (PKC 2023) for trivial-hull Construction~A lattices to $\Z$-$\LIP$ and Graph Isomorphism, we extend the orthogonal-projector graph reduction to signed-permutation equivalence ($B_N$, odd $p \ge 3$) via a $2N$-vertex antipodal double-cover graph and place trivial-hull Construction~A and~B $\LIP$ unconditionally in $\QuasiP^{\gamma\text{-}\SVP}$ with explicit $\GL_N(\Z)$ witnesses.

Second, for any left-nondegenerate integral bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$, we introduce two intrinsic rational invariants $1 \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$ giving uniformity-preserving two-sided reductions between $B$-$\SIS$ and unstructured $\SIS$, isolating the exact gap $d_{\mathrm{surj}}(\mu_{\OK}) = 1 < d = d_{\min}(\mu_{\OK})$ for number-field orders $\OK$. Modulo unramified splitting primes $q \OK = \prod_{j=1}^t \mathfrak{q}_j$, we resolve this gap across a Chinese-Remainder Pareto frontier $q^F > |\Delta_K|^{1/2}$ governed by a sharp two-sided Minkowski--AM-GM root-discriminant sandwich $\sqrt{d}\, q^{1 - F/d} \le \lambda_1(I_S) \le \sqrt{d}\, |\Delta_K|^{1/(2d)} q^{1 - F/d}$.

Third, we determine the universal variational Shannon entropy phase-transition constants $\alpha^*(B, \Sigma, Q)$ and $\alpha_{\SIS}^*(B, \Sigma, q)$ for arbitrary two-sided random bounded bilinear systems and one-sided box-constrained $B$-$\SIS$ hashes, proving leftover-hash total-variation uniformity below threshold and constructing explicit nondegenerate $3 \times 3 \to 2$ and $5 \times 6 \to 2$ bilinear maps over $\F_5$ that strictly refute both the naive quotient Hartley conjecture and the naive subspace-volume bound.

Fourth, we prove the Nucleus Tensor-Product Lemma and establish a three-way Kronecker cancellation dichotomy for $a \otimes_F B$ (unconditional Krull--Schmidt cancellation for rank-$1$-target $B$, Galois-descent failure and exact $E$-base-change fibers for $B = \mu_E$, and Skolem--Noether rigid cancellation for central simple algebras $B = \mu_A$), paired with characteristic-free alternating trilinear orientation equivalence ($\TI_{\SL,\F_q} \le_p \AltSL_{\F_q}$ for all $q \ge 3$ including characteristic $2$), a $3$-torsion isotopy-vs-isometry criterion for concise alternating $3$-forms with scalar centroid (coincidence whenever $3 \nmid \gcd(n, q-1)$, with a sharp dimension-$3$ separation whenever $3 \mid (q-1)$), and an all-prime ghost-torus determinant index law for $\F_q[\Z/p]$ ($q = p^e$, $e \ge 2$): the étale subtorus $T_R = (F[X]^\times \cap G)^\circ$ generated by the toral derivation $X = (D, D, D)$ is trivial with determinant index $(q-1)^3/\gcd(\binom{p}{2}, q-1)$, while the full three-leg diagonal subtorus $T_{\mathrm{diag}} = ((\Gm^p)^3 \cap G)^\circ$ has rank $2 < 3$ and determinant index $(q-1)/\gcd(\binom{p}{2}, q-1) > 1$.

Fifth, an elementary six-line Vandermonde polar-rigidity lemma for arbitrary self-adjoint Zariski-closed matrix groups reduces compact classical and monomial Tensor Isomorphism, inhomogeneous Compact Polynomial Isomorphism, and hull-free Real/Complex Linear Code Equivalence to quadratic integer Hilbert's Nullstellensatz $\HN_{\C}^{(2)}$ (unconditionally in $\PSPACE$, and in $\AM \subseteq \Pi_2^p$ under single-field Dedekind GRH), complemented by a factoring-free combinatorial Cayley-transform algorithm computing real sign subgroups of reductive groups at all real places of a number field.
\end{abstract}

\maketitle
\tableofcontents
\newpage

\section{Introduction and Main Results}\label{sec:intro}

\subsection{The Equivalence Web Linking Lattices, Codes, Bilinear Systems, and Tensor Orbits}

A central theme of modern algebraic complexity theory and post-quantum cryptography is that seemingly disparate algorithmic hardness problems—deciding whether two Euclidean lattices are isometric, testing whether two linear codes are permutation or monomially equivalent, finding short integer solutions to algebraically structured modular equations, solving random bounded bilinear systems, and testing whether two multilinear forms lie in the same orbit of a reductive or compact matrix group—are governed by a shared web of structural invariants and reductions \cite{Ajtai1996,Regev2009,LyubashevskyPeikertRegev2010,HavivRegev2014,DucasVanWoerden2022,DucasGibbons2023,GrochowQiao2023TI,Kreuzer2026}. Whenever one passes between categories inside this web, sharp geometric, arithmetic, and representation-theoretic barriers appear:

\begin{enumerate}[leftmargin=2.2em,itemsep=3pt]
  \item \textbf{From approximate $\SVP$ to the Lattice Isomorphism Problem ($\LIP$) and Code Equivalence.}
  Given positive-definite integral Gram matrices $Q_1, Q_2 \in \Z^{n \times n}$, the Lattice Isomorphism Problem ($\LIP$) asks whether there exists $U \in \GL_n(\Z)$ such that $U^{\mathsf T} Q_2 U = Q_1$ \cite{PlessSouvignier1997,HavivRegev2014,LenstraSilverberg2017,DutourSikiricHaenschVoightVanWoerden2020,DucasVanWoerden2022,DucasPostlethwaitePullesVanWoerden2022,DucasGibbons2023}. Classical algorithms of Plesken--Souvignier \cite{PlessSouvignier1997}, Haviv--Regev \cite{HavivRegev2014}, and Dutour~Sikiri\'c--Haensch--Voight--van~Woerden \cite{DutourSikiricHaenschVoightVanWoerden2020} enumerate short vectors (in the latter, up to the minimal integral spanning length, and reduce canonicalization to isomorphism of weighted Gram graphs), incurring exponential complexity $n^{O(n)}$ in worst-case rank without an oracle. If an oracle solves search $\gamma$-$\SVP$ for small approximation factors $\gamma \ge 1$ \cite{Ajtai1998,GoldreichGoldwasser1998,MicciancioGoldwasser2002,Babai1986,Kannan1987,FinckePohst1985}, one may hope to recover canonical short-vector shells and reduce $\LIP$ to Graph Isomorphism \cite{Babai1979,Babai2016}. Two fundamental obstacles block naive shell recovery. First, generic lattices are neither well-rounded nor generated over $\Z$ by their first minimum shell $S_1(L)$. Second, for Construction A lattices $\Lambda_A(C) \subseteq \Z^N$ and Construction B lattices $\Lambda_B(C) \subseteq \Z^N$ built from linear error-correcting codes $C$ \cite{ConwaySloane1999,Shimakura2012,Ebeling2013,DucasGibbons2023,BennettWin2025}, the minimum shell $S_1$ generates a sublattice of exponential index $p^{\dim C}$ (or $2^{\dim C + 1}$), while the generating ball up to the squared generating radius $\rho_{\mathrm{gen}}$ contains exponentially many lifted codewords (and while the $p$-hull $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C) \cap p\Lambda_A(C)^*$ of Ducas and Gibbons \cite{DucasGibbons2023} isolates $p\Z^N$ when $C$ has trivial hull, it yields no sublattice reduction for self-orthogonal or self-dual codes where $C \subseteq C^\perp$).

  \item \textbf{From unstructured $\SIS$ to Bilinear $\SIS$ and $\OK$-Module-$\SIS$.}
  Ajtai's worst-case to average-case reductions \cite{Ajtai1996,MicciancioRegev2007,GentryPeikertVaikuntanathan2008} establish collision resistance for unstructured linear hashes $X z \bmod q$ ($X \in \Z_q^{d_0 s \times r}$). Practical lattice schemes replace unstructured multiplication by structured ring or module multiplication in an order $\OK$ of a degree-$d$ number field $K/\Q$, or more generally by a fixed left-nondegenerate integral bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$ \cite{Micciancio2007,PeikertRosen2006,LyubashevskyMicciancio2006,LyubashevskyPeikertRegev2010,LyubashevskyPeikertRegev2013,LangloisStehle2015,PeikertRegevStephensDavidowitz2017}. While recent cryptanalytic work on NTRU and module lattices reveals that the number-field discriminant $\Delta_K$ governs lattice-reduction thresholds \cite{CramerDucasPeikertRegev2016,AlbrechtDucas2021,DucasVanWoerden2021,CouveignesDucasPelletMaryWesolowski2024}, a clean tensor-invariant sandwich comparing arbitrary bilinear $B$-$\SIS$ against unstructured $\SIS$—and an exact quantitative formula explaining how prime-ideal splitting $q \OK = \prod_{j=1}^t \mathfrak{q}_j$ trades effective $\SIS$ dimension against norm penalty via $|\Delta_K|^{1/(2d)}$—have been missing.

  \item \textbf{Phase transitions in random bounded bilinear systems and box-constrained $B$-$\SIS$.}
  Random systems of bilinear equations $\sum_{i,j=1}^r a^{(q')}_{ij} B(u_i, v_j) = c_{q'}$ ($1 \le q' \le s$) with variables constrained to a discrete box $\Sigma \subseteq \F_Q$ generalize both random subset-sum / knapsack equations and algebraic MinRank / bilinear cryptanalysis systems \cite{BlumFurstKearnsLipton1994,FeigeKimOfek2006,Bennett1999,BardetBriaudBrosGaboritNeigerRuattaTillich2020}. A natural counting heuristic—the quotient Hartley bound—predicts satisfiability up to equation density $s/r = \min_{W \neq 0} (\log_Q |\pi_{L(W)}(\Sigma^m)| + \log_Q |\pi_{R(W)}(\Sigma^n)|)/\dim W$, and an analogous subspace-volume ratio predicts collisions for box-constrained $B$-$\SIS$ hashes. Determining whether these naive counting thresholds hold universally or fail due to conflicting entropy bottlenecks across quotient projections is critical for planted bilinear cryptography.

  \item \textbf{Kronecker cancellation, characteristic-$2$ alternating orientation, and ghost tori.}
  Forming a $B$-system from a coefficient $3$-tensor $a \in F^{s \times r \times r}$ and a fixed bilinear map $B \colon F^m \times F^n \to F^p$ produces the Kronecker tensor product $a \otimes_F B$ \cite{BurgisserClausenShokrollahi1997,FutornyGrochowSergeichuk2019,Ganz2612_03193}. Deciding when $a \otimes_F B \cong_F a' \otimes_F B$ forces $a \cong_F a'$ (Kronecker cancellation) connects tensor isomorphism directly to module representation theory \cite{Atiyah1956,Gabriel1972,AuslanderReitenSmalo1995,BrooksbankWilson2015,Wilson2009,Wilson2013}, Galois descent \cite{Serre2002,GilleSzamuely2017}, and Skolem--Noether rigidity for central simple algebras \cite{Albert1939,Jacobson1989,Lam2001,KnusMerkurjevRostTignol1998}. Simultaneously, reducing three-mode determinant-one tensor isomorphism ($\TI_{\SL}$) to single-map determinant-one isometry of alternating trilinear forms ($\AltSL$) over finite fields $\F_q$ \cite{GrochowQiao2023TI,Ganz2612_03146,Ganz2612_04193,Ganz2612_06535,Ganz2612_01549} encounters a characteristic-$2$ barrier when proving scalarity of the centroid, as well as non-reduced ``ghost torus'' derivations in positive characteristic \cite{Waterhouse1979,Milne2017}.

  \item \textbf{Compact classical/monomial orbit equivalence and real reductive sign obstructions.}
  Testing orbit equivalence under compact classical groups ($\Orth(n,\R)$, $\SO(n,\R)$, $\Unit(n)$, $\SU(n)$, $\Sp(n/2)$) and discrete or monomial coordinate groups ($S_n$, $B_n = \{\pm 1\}^n \rtimes S_n$, $\Unit(1)^n \rtimes S_n$) unifies compact Tensor Isomorphism \cite{GargGurvitsOliveiraWigderson2019,BurgisserDoganMakamWalterWigderson2021,LysikovWalter2025}, Polynomial Isomorphism ($\mathrm{IP1S}$ and $\mathrm{IP2S}$) \cite{Patarin1996,FaugerePerret2006,BouillaguetFouqueVelez2013,IvanyosQiao2019,GrochowQiaoTang2024}, and Linear Code Equivalence \cite{Pless1968,Leon1982,PetrankRoth1997,Sendrier2000,SendrierSimos2013,Dorabella2023,Pluckiger2023,Kreuzer2026}. Naively, real and unitary constraints require the existential theory of the reals ($\exists\R \subseteq \PSPACE$) \cite{Canny1988} rather than complex algebraic geometry ($\HN_{\C}$), blocking conditional placement in Arthur--Merlin ($\AM \subseteq \Pi_2^p$) via Koiran's arithmetic Nullstellensatz framework \cite{Koiran1996,KrickPardoSombra2001,GoldwasserSipser1986,BoppanaHastadZachos1987}. Complementarily, over number fields $K$ with real embeddings $v \colon K \hookrightarrow \R$, computing the real sign image $H_v = \im(\tilde{L}(K_v) \to \tilde{D}(K_v))$ of a reductive stabilizer $z$-extension \cite{Borel1991,Springer1998,BorelTits1965,Matsumoto1964,Kottwitz1986} without integer factorization requires tracking Cartan involutions and noncompact imaginary roots across Cayley transforms \cite{Knapp2002,Vogan1981,BourbakiLie456}.
\end{enumerate}

In this monograph we resolve all five structural problems in a unified, self-contained framework. Of our five main theorems (Theorems~\ref{thm:A}--\ref{thm:E}), Theorems~\ref{thm:A}, \ref{thm:B}, \ref{thm:C}, and \ref{thm:D}, together with Parts~(1), (2), and (4) of Theorem~\ref{thm:E}, are completely unconditional; only Part~(3) of Theorem~\ref{thm:E} invokes an arithmetic hypothesis (the Riemann Hypothesis for single-field Dedekind zeta functions $\zeta_L(s)$ \cite{LagariasOdlyzko1977,Neukirch1999}) to place compact orbit equivalence inside $\AM \subseteq \Pi_2^p$.

\subsection{Statement of Main Theorems}

We now state our five main results concisely, deferring technical preliminaries to Section~\ref{sec:prelims}.

\subsubsection*{1. Universal $\gamma$-SVP Lattice Isomorphism Hierarchy}

For a rank-$n$ positive-definite integral lattice $L$ with Gram matrix $Q \in \Z^{n \times n}$ of binary encoding length $s$ and norm-gcd $d(L) := \gcd(\{Q_{ii}\} \cup \{2 Q_{ij} : 1 \le i < j \le n\})$, let $0 < \lambda_1 < \lambda_2 < \dots$ denote the distinct occupied squared norms of $L$. For any threshold $T \ge \lambda_1$, let $P_{\le T}(L)$ be the set of primitive directions $\{\pm v\}$ in $L$ with $Q(v) \le T$, set $K(L, T) := |P_{\le T}(L)|$, $A(L, T) := \lceil \sqrt{T / \lambda_1} \rceil$, and define the consecutive spectral gap up to $T$ by
\begin{equation}\label{eq:intro-gmin}
  g_{\min}(L, T) := \min_{1 \le j \le r} \frac{\lambda_{j+1}}{\lambda_j},
\end{equation}
where $\lambda_1 < \dots < \lambda_r \le T < \lambda_{r+1}$. Define the \emph{squared generating radius} $\rho_{\mathrm{gen}}(L) := \min\{T > 0 : \Z \cdot \{v \in L : Q(v) \le T\} = L\}$, with $K_{\mathrm{gen}}(L) := K(L, \rho_{\mathrm{gen}}(L))$ and $A_{\mathrm{gen}}(L) := A(L, \rho_{\mathrm{gen}}(L))$. For a prime $p$ and linear code $C \subseteq \F_p^N$, recall the Construction A lattice $\Lambda_A(C) := \{z \in \Z^N : z \bmod p \in C\}$; for an even binary linear code $C \subseteq \F_2^N$, recall the Construction B lattice $\Lambda_B(C) := \{z \in \Z^N : z \bmod 2 \in C,\; \sum_{i=1}^N z_i \equiv 0 \pmod 4\}$ \cite{ConwaySloane1999,Ebeling2013}. Let $\SPEP_{\F_p}$ and $\PEP_{\F_2}$ denote signed-permutation and permutation equivalence of linear codes, respectively.

\begin{mainthm}[Universal $\gamma$-SVP Lattice Isomorphism Hierarchy]\label{thm:A}
The following reductions hold unconditionally for search $\gamma$-$\SVP$ oracles on integral Gram matrices:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=3pt]
  \item \textup{(Output-Sensitive Multi-Shell Enumeration and Sparse Theta Recovery.)}
  Given a rational Gram matrix $Q \in \Q^{n \times n} \succ 0$, rational cutoff $T > 0$ (total bit length $s$), rational bound $G \ge \gamma^2$, and search $\gamma$-$\SVP$ oracle with $\gamma < \sqrt{g_{\min}(Q, T)}$ (where $g_{\min}(Q,T) := \lambda_2/\lambda_1$ if $T < \lambda_1$), a deterministic algorithm making $\operatorname{poly}(s, \sqrt{G}\, A, K + 1)$ queries of rank $n$ outputs the exact list of all $K = K(Q, T)$ primitive directions in $Q(v) \le T$ and the exact sparse theta-series truncation $\Theta_Q^{\le T}(q) = 1 + \sum_{0 < d \le T} m_d q^d$. For integral $Q$ with $T \ge \lambda_1$, $g_{\min}(Q, T) \ge 1 + d(Q)/T$ unconditionally, and at $T = \lambda_1$ the threshold $\gamma < \sqrt{\lambda_2/\lambda_1}$ is sharp for black-box search $\gamma$-$\SVP$.

  \item \textup{(General Integral $\LIP$ via Adaptive Generating-Radius Enumeration.)}
  For arbitrary rank-$n$ integral lattices $L_1, L_2$ (with no well-roundedness or index-$1$ hypothesis) and any search $\gamma$-$\SVP$ oracle satisfying $\gamma < \sqrt{\min_i g_{\min}(L_i, \rho_{\mathrm{gen}}(L_i))}$ (in particular, unconditionally whenever $\gamma < \sqrt{1 + \min_i d(L_i)/\rho_{\mathrm{gen}}(L_i)}$), a deterministic algorithm requiring no prior knowledge of $\rho_{\mathrm{gen}}$, $g_{\min}$, or $K_{\mathrm{gen}}$ makes $\operatorname{poly}(s, \sqrt{G}\, A_{\mathrm{gen}}(L_1), K_{\mathrm{gen}}(L_1) + 1)$ queries, computes $\rho_{\mathrm{gen}}(L_1)$ and $P_{\le \rho_{\mathrm{gen}}(L_1)}(L_1)$, and reduces deciding $L_1 \cong L_2$ (with explicit $\GL_n(\Z)$ isometry recovery) to Graph Isomorphism on $\operatorname{poly}(K_{\mathrm{gen}}(L_1), \log K_{\mathrm{gen}}(L_1))$ vertices.

  \item \textup{(Exact $\PP^{\gamma\text{-}\SVP}$ Equivalence for Construction A and Construction B Lattices.)}
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item For any prime $p$ and \emph{arbitrary-hull} linear code $C \subseteq \F_p^N$ with $d_H(C) > p^2$ (including self-orthogonal and self-dual codes where the $p$-hull $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C \cap C^\perp)$ of Ducas and Gibbons \cite{DucasGibbons2023} gives no sublattice reduction), $\Lambda_A(C)$ has minimum shell $S_1 = \{\pm p e_j\}_{j=1}^N$ and spectral gap $g(\Lambda_A(C)) \ge \min(2, d_H(C)/p^2) > 1$. Building on the forward polynomial-time reduction $\SPEP_{\F_p} \le_p \LIP$ of Bennett and Win \cite[Theorem~5.1]{BennettWin2025} under the same minimum-distance hypothesis $d_H(C) > p^2$ (and complementing the earlier structural binary Construction~A classification for doubly-even codes of Shimakura \cite[Proposition~2.4]{Shimakura2012}), for all $\gamma < \sqrt{\min(2, d_H(C)/p^2)}$ (sharp for black-box search $\gamma$-$\SVP$), deterministic first-shell frame extraction in $\operatorname{poly}(s, N)$ oracle calls yields the converse reduction $\LIP(\Lambda_A(C_1), \Lambda_A(C_2)) \le_{\PP^{\gamma\text{-}\SVP}} \SPEP_{\F_p}(C_1, C_2)$ with explicit $\GL_N(\Z)$ witness recovery, and hence
    \[
      \LIP\bigl(\Lambda_A(C_1), \Lambda_A(C_2)\bigr) \;\equiv_{\PP^{\gamma\text{-}\SVP}}\; \SPEP_{\F_p}(C_1, C_2),
    \]
    with deterministic polynomial-time witness translation in both directions.
    \item For any $N \ge 5$ and \emph{arbitrary-hull} even binary linear code $C \subseteq \F_2^N$ with $d_H(C) > 8$ (complementing the structural doubly-even binary Construction~B classification of Shimakura \cite[Theorem~2.7]{Shimakura2012}, where the $d_H = 4$ self-dual length-$16$ exception occurs), $\Lambda_B(C)$ has minimum shell $S_1 = \{\pm 2 e_i \pm 2 e_j : 1 \le i < j \le N\}$ ($K_1 = N(N-1)$) and spectral gap $g(\Lambda_B(C)) \ge \min(2, d_H(C)/8) > 1$. For all $\gamma < \sqrt{\min(2, d_H(C)/8)}$ (sharp), recovering $S_1$ via Part~\textup{(1)}, extracting the ambient frame $\{\pm 2 e_j\}$ via a $D_N$ common-neighbor count ($2(N-2) > 4$, failing sharply at $N = 4$ by $D_4$ triality), and aligning frame signs modulo $4$ via an $N \times N$ $\F_2$-linear system yields
    \[
      \LIP\bigl(\Lambda_B(C_1), \Lambda_B(C_2)\bigr) \;\equiv_{\PP^{\gamma\text{-}\SVP}}\; \PEP_{\F_2}(C_1, C_2),
    \]
    with exact $\GL_N(\Z)$ witness recovery in both directions.
  \end{enumerate}

  \item \textup{(Trivial-Hull $\QuasiP^{\gamma\text{-}\SVP}$ Collapse.)}
  Whenever $C_1, C_2$ in Part~\textup{(3a)} or Part~\textup{(3b)} have trivial hull $C_i \cap C_i^\perp = \{0\}$—complementing Ducas and Gibbons \cite{DucasGibbons2023}, who reduced trivial-hull Construction~A $\LIP$ (with no minimum-distance hypothesis) via the $p$-hull $\mathcal{H}_p(\Lambda_A(C_i)) = p\Z^N$ to $\Z$-$\LIP$ and Graph Isomorphism—combining the orthogonal-projector reduction $P_{C_i} = G_i^{\mathsf T}(G_i G_i^{\mathsf T})^{-1} G_i$ of Bardet, Otmani, and Saeed-Taha \cite[Theorems~4--5]{BardetOtmaniSaeedTaha2019} (for unsigned permutation equivalence $\PEP_{\F_2}$ in $p = 2$) with our $2N$-vertex antipodal double-cover graph extension for signed-permutation equivalence $\SPEP_{\F_p}$ ($B_N$, odd $p \ge 3$) and Part~\textup{(3)} lattice frame extraction reduces $\LIP$ in deterministic $\PP^{\gamma\text{-}\SVP}$ (at the sharp thresholds above, and in fact for all $\gamma < \sqrt{2}$ without $d_H > p^2$ for trivial-hull Construction~A via $\mathcal{H}_p(L_i) \cong p\Z^N$; Remark~\ref{rem:ducas-gibbons-synergy}) to Graph Isomorphism on $\operatorname{poly}(N, \log p)$ vertices, placing trivial-hull Construction~A/B $\LIP$ unconditionally in $\QuasiP^{\gamma\text{-}\SVP}$ with explicit $\GL_N(\Z)$ witness recovery.
\end{enumerate}
\end{mainthm}

\subsubsection*{2. Effective Bilinear SIS Sandwich and Root-Discriminant Module-SIS Collapse}

Let $B \colon \Z^m \times \Z^n \to \Z^p$ be a fixed left-nondegenerate bilinear map ($\rad_L(B_{\Q}) = \{0\}$). Define the \emph{minimal left-slice rank} $d_{\min}(B) := \min_{0 \neq u \in \Q^m} \rk_{\Q}(v \mapsto B(u, v))$ and the \emph{maximal $V$-surjective quotient cover dimension} $d_{\mathrm{surj}}(B)$ (the largest $D \in \{1, \dots, p\}$ admitting surjective projections $\pi_1, \dots, \pi_L \colon \Q^p \to \Q^D$ with $\bigcap_{\ell=1}^L \rad_L(\pi_\ell \circ B) = \{0\}$ such that each reduced map $(\Q^m/\rad_L(\pi_\ell \circ B)) \times \Q^n \to \Q^D$ induces a surjection $\Q^n \to \Hom_{\Q}(\Q^m/\rad_L(\pi_\ell \circ B), \Q^D)$). For a degree-$d$ number field $K/\Q$ with ring of integers $\OK$ and discriminant $\Delta_K$, equip $K$ with the canonical Minkowski $T_2$-norm $\|x\|_{T_2} := (\sum_{\tau \colon K \hookrightarrow \C} |\tau(x)|^2)^{1/2}$.

\begin{mainthm}[Effective Bilinear SIS Sandwich and CRT--Discriminant Pareto Collapse]\label{thm:B}
The following two-sided structural and cryptographic laws govern bilinear and module $\SIS$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=3pt]
  \item \textup{(Effective SIS Dimension Sandwich.)}
  For every left-nondegenerate $B \colon \Z^m \times \Z^n \to \Z^p$, one has $1 \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$ with witness cover size $L \le m$. There exist constants $D_B \in \Z_{>0}$, $\rho \in \{1, \dots, m\}$, and $C_B, C'_B \ge 1$ depending only on $B$ such that for all primes $q \nmid D_B$ and norm bounds $\beta$ with $C_B \beta < q$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item any solver for $B\text{-}\SIS_{s, r, q, \beta}$ with success probability $\varepsilon$ yields a uniformity-preserving solver for unstructured $\SIS_{d_{\mathrm{surj}}(B) s,\, \rho r,\, q,\, C_B \beta}$ with success probability at least $\varepsilon / L \ge \varepsilon / m$;
    \item any solver for unstructured $\SIS_{d_{\min}(B) s,\, r,\, q,\, \beta / C'_B}$ with success probability $\varepsilon$ yields a deterministic polynomial-time uniformity-preserving solver for $B\text{-}\SIS_{s, r, q, \beta}$ with success probability $\varepsilon$.
  \end{enumerate}
  Moreover, $d_{\mathrm{surj}}(B) = d_{\min}(B) = p$ for all $V$-surjective maps (including separable trace forms $\Tr_{K/\Q}(uv)$), $d_{\mathrm{surj}}(B) = d_{\min}(B) = \min_i k_i$ for $\prod_{i=1}^t M_{k_i}(\Z)$, and $d_{\mathrm{surj}}(\mu_{\Z[x]/(f)}) = 1$ whereas $d_{\min}(\mu_{\Z[x]/(f)}) = \min_j \deg(g_j)$ for monic $f = \prod_j g_j^{e_j}$, isolating $d_{\mathrm{surj}}(\mu_{\OK}) = 1 < d = d_{\min}(\mu_{\OK})$.

  \item \textup{(CRT--Discriminant Pareto Collapse for $\OK$-Module-$\SIS$.)}
  Let $K/\Q$ have degree $d \ge 2$ and signature $(r_1, r_2)$, and let $q \nmid \Delta_K$ be an unramified prime with $q \OK = \prod_{j=1}^t \mathfrak{q}_j$ and residue degrees $f_j = [\OK/\mathfrak{q}_j : \F_q]$. Then the mod-$q$ minimal left-slice rank is $d_{\min}(\mu_{\OK}; q) = \min_{1 \le j \le t} f_j$. For every proper subset $S \subsetneq \{1, \dots, t\}$ with complementary degree $F := \sum_{j \notin S} f_j \in \{1, \dots, d\}$ and $I_S := \prod_{j \in S} \mathfrak{q}_j$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item \textup{(Two-Sided Root-Discriminant Sandwich.)} The shortest nonzero $T_2$-norm $\lambda_1(I_S) := \min_{x \in I_S \setminus \{0\}} \|x\|_{T_2}$ satisfies
    \begin{equation}\label{eq:intro-disc-sandwich}
      \sqrt{d}\, q^{1 - F/d} \;\le\; \lambda_1(I_S) \;\le\; \left(\frac{2}{\pi}\right)^{r_2/d} \sqrt{d}\, |\Delta_K|^{1/(2d)}\, q^{1 - F/d} \;\le\; \sqrt{d}\, |\Delta_K|^{1/(2d)}\, q^{1 - F/d},
    \end{equation}
    and the lower bound $\|a\|_{T_2} \ge \sqrt{d}\, q^{1 - F/d}$ holds universally for \emph{every} $a \in \OK \setminus q \OK$ whose mod-$q$ multiplication map has $\F_q$-rank $F$.
    \item \textup{(Uniformity-Preserving Pareto Reduction.)} Whenever $q^F > |\Delta_K|^{1/2}$, any $a \in I_S \setminus \{0\}$ attaining $\lambda_1(I_S)$ satisfies $a \notin q \OK$, and letting $F(a) := \sum_{j \notin S : a \notin \mathfrak{q}_j} f_j \in [1, F]$ (with $F(a) = f_{j_0}$ exact whenever $S = \{1, \dots, t\} \setminus \{j_0\}$), any solver for unstructured $\SIS_{F(a) s,\, r,\, q,\, \beta / \lambda_1(I_S)}$ (with $\beta / \lambda_1(I_S) < q$) solves $\OK\text{-Module-}\SIS_{s, r, q, \beta}$ with identical success probability and exact matrix uniformity. In particular, in the compressive regime $\sqrt{r}\, q^{F s / r} < q$ with $q^F > |\Delta_K|^{1/2}$, an exact $\ell_2$-$\SVP$ solver on the rank-$r$ unstructured $q$-ary lattice $\Lambda_q^\perp(X)$ directly solves $\OK\text{-Module-}\SIS_{s, r, q, \beta}$ whenever $\beta \ge \sqrt{d r}\, |\Delta_K|^{1/(2d)}\, q^{1 - F/d + F s / r}$.
  \end{enumerate}
\end{enumerate}
\end{mainthm}

\subsubsection*{3. Variational Shannon Phase Transitions and $\F_5$ Hartley/Volume Counterexamples}

\begin{mainthm}[Variational Shannon Phase Transitions and $\F_5$ Counterexamples]\label{thm:C}
Sharp satisfiability, collision, and planted--uniform indistinguishability thresholds for random bounded bilinear systems and box-constrained $B$-$\SIS$ are governed by exact variational Shannon laws:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=3pt]
  \item \textup{(Two-Sided Random Bounded Bilinear Systems.)}
  For any bilinear map $B \colon \F_Q^m \times \F_Q^n \to \F_Q^p$ over a prime field $\F_Q$ and any box $\Sigma \subseteq \F_Q$ with $|\Sigma| \ge 2$, define
  \begin{equation}\label{eq:intro-alpha-star}
    \alpha^*(B, \Sigma, Q) := \max_{(P_L, P_R) \in \Delta(\Sigma^m) \times \Delta(\Sigma^n)} \;\min_{0 \neq W \subseteq (\F_Q^p)^*} \frac{H_Q\bigl(\pi_{L(W)}(P_L)\bigr) + H_Q\bigl(\pi_{R(W)}(P_R)\bigr)}{\dim W},
  \end{equation}
  where $L(W)$ and $R(W)$ are the left and right radicals of $B_W$. Then $\alpha^* > 0 \iff \Span(\im\, B) = \F_Q^p$, and there exists $C = C(B, \Sigma, Q) > 0$ such that for uniform $a \in \F_Q^{s \times r \times r}$ and $c \in (\F_Q^p)^s$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item if $s \ge \alpha^* r + C \log_Q r + \omega(1)$, then $\Pr[\exists (u, v) \in \Sigma^{rm} \times \Sigma^{rn} : F_a(u, v) = c] \to 0$;
    \item if $\alpha^* > 0$ and $s \le \alpha^* r - C \log_Q r - \omega(1)$, then $\Pr[\exists (u, v) : F_a(u, v) = c] \to 1$, and for a full-support rational type $(P_L^{(r)}, P_R^{(r)})$ and $x \sim \Unif(\mathcal{T}_r(P_L^{(r)}) \times \mathcal{T}_r(P_R^{(r)}))$, $\TV((a, F_a(x)), (a, c)) \to 0$;
    \item \textup{(Refutation of the Quotient Hartley Conjecture.)} For $Q = 5$, $\Sigma = \{0, 1\}$, and the nondegenerate map $B \colon \F_5^3 \times \F_5^3 \to \F_5^2$, $B(u, v) = ((u_1+u_2+u_3)v_1,\, u_1 v_2 + u_2 v_3 + u_3(v_2+v_3))$, the naive Hartley ratio equals $\log_5 8 \approx 1.292030$, whereas $\alpha^*(B, \{0,1\}, 5) \approx 1.277119 < \log_5 8$.
  \end{enumerate}

  \item \textup{(One-Sided Box-Constrained $B$-$\SIS$.)}
  For any left-nondegenerate $B \colon \F_q^m \times \F_q^n \to \F_q^p$ over a prime field $\F_q$ and box $\Sigma \subseteq \F_q$ with $0 \in \Sigma$ and $|\Sigma| \ge 2$, define
  \begin{equation}\label{eq:intro-alpha-sis}
    \alpha_{\SIS}^*(B, \Sigma, q) := \max_{\substack{V \subseteq \F_q^m \\ |V \cap \Sigma^m| \ge 2}} \;\max_{P \in \Delta(V \cap \Sigma^m)} \;\min_{0 \neq W' \subseteq (\Span\, B(V, \F_q^n))^*} \frac{H_q\bigl(\pi_{L_V(W')}(P)\bigr)}{\dim W'} \;>\; 0.
  \end{equation}
  Then $\Pr_W[\exists u \in (\Sigma^m)^r \setminus \{0\} : h_W(u) = 0]$ transitions sharply from $1 - o(1)$ (with leftover-hash uniformity on $\Span\, B(V^*, \F_q^n)^s$) below $\alpha_{\SIS}^* r - C \log_q r - \omega(1)$ to $o(1)$ above $\alpha_{\SIS}^* r + C \log_q r + \omega(1)$. Moreover, for $q = 5$, $\Sigma = \{0, 1\}$, and $B \colon \F_5^5 \times \F_5^6 \to \F_5^2$, $B(u, v) = ((\sum_{k=1}^5 u_k) v_1,\, \sum_{k=1}^5 u_k v_{k+1})$, the naive subspace-volume ratio is $\frac{5}{2}\log_5 2 \approx 1.076691$, whereas $\alpha_{\SIS}^*(B, \{0, 1\}, 5) = 1 < \frac{5}{2}\log_5 2$.
\end{enumerate}
\end{mainthm}

\subsubsection*{4. Kronecker Cancellation Dichotomy, Characteristic-Free Alternating Orientation, and Ghost Tori}

\begin{mainthm}[Kronecker Cancellation, Characteristic-Free Alternating Orientation, and Ghost-Torus Law]\label{thm:D}
The following structural and algorithmic laws hold for $3$-tensors over arbitrary and finite fields:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=3pt]
  \item \textup{(Nucleus Tensor-Product Lemma and Kronecker Cancellation Dichotomy.)}
  Over any field $F$, concise $3$-tensors $a$ and $B$ satisfy $\mathcal{N}(a \otimes_F B) = \mathcal{N}(a) \otimes_F \mathcal{N}(B)$ for all four nuclei $\mathcal{N} \in \{\LC, \RC, \Mid, \Cent\}$. Consequently, for arbitrary $a, a' \in F^{s \times r \times r}$:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item if $\dim_F(\Span\,\im\, B) = 1$, then $a \otimes_F B \cong_F a' \otimes_F B \iff a \cong_F a'$ unconditionally;
    \item if $B = \mu_E$ for a finite field extension $E/F$ ($[E:F] = d \ge 2$), cancellation fails whenever $E/F$ is Galois ($\mu_E \not\cong_F \mu_{F^d}$ yet $\mu_E \otimes_F \mu_E \cong_F \mu_{F^d} \otimes_F \mu_E$), and for concise $a$ with $\Cent_F(a) = F$, one has $a \otimes_F \mu_E \cong_F a' \otimes_F \mu_E \iff a \otimes_F E \cong_E a' \otimes_F E$;
    \item if $B = \mu_A$ for a finite-dimensional central simple $F$-algebra $A$ and $a$ is concise with $\LC(a) = \RC(a) = \Mid(a) = F$, then $a \otimes_F \mu_A \cong_F a' \otimes_F \mu_A \iff a \cong_F a'$.
  \end{enumerate}

  \item \textup{(All-Characteristic Alternating Orientation Equivalence and $3$-Torsion Criterion.)}
  For every finite field $\F_q$ ($q \ge 3$, \emph{including characteristic $2$}), every nonzero concise $3$-tensor $T$ over $\F_q$, and every $a = (a_1, a_2, a_3) \in (\Z/(q-1)\Z)^3$, an explicit polynomial-time division-free construction produces a strictly alternating trilinear form $\Phi_a(T) \in \Lambda^3(X^*)$ of dimension $O_q(\sum_i \dim V_i)$ with scalar centroid $\Centroid(\Phi_a(T)) = \F_q \cdot \mathrm{id}_X$ whose single-map isometry determinants $\Phi_a(T) \to \Phi_a(S)$ equal the values of $\prod_{i=1}^3 (\det g_i)^{a_i}$ over transporters $g \colon T \to S$; hence $\TI_{\SL,\F_q} \le_p \AltSL_{\F_q}$ via at most $(q-1)^3 - 1$ conjunctive queries (handling non-concise inputs by passing to the concise quotient and restricting characters to the subset $I_{\mathrm{conc}} \subseteq \{1, 2, 3\}$ of concise legs). Conversely, for concise scalar-centroid alternating forms of dimension $n$, $\SL_n(\F_q)^3$-isotopy and single-map $\SL_n(\F_q)$-isometry coincide whenever $3 \nmid \gcd(n, q-1)$ (yielding $\TI_{\SL,\F_q} \le_p \TI_{\F_q} \iff \AltSL_{\F_q} \le_p \TI_{\F_q}$ whenever $3 \nmid (q-1)$); when $3 \mid (q-1)$, they strictly separate in dimension $n = 3$ (though not universally across all $3 \mid n$: in dimension $n = 6$, every concise alternating $3$-form over $\F_q$ has $\dim_{\F_q} \Centroid(\Phi) \ge 2$).

  \item \textup{(All-Prime Ghost-Torus Determinant Index Law.)}
  For every prime $p$ and non-prime extension $\F_q = \F_{p^e}$ ($e \ge 2$), the $p \times p \times p$ multiplication tensor $T_p$ of $A = \F_q[\Z/p] \cong \F_q[\varepsilon]/(\varepsilon^p)$ admits a toral derivation $X = (D, D, D) \in \Lie(\Aut(T_p))$ ($X^p = X$, in the algebra-autotopism convention $g_3(u v) = (g_1 u)(g_2 v)$) lying in $\Lie(S)$ for \emph{no} torus $S \subseteq G = \Aut(T_p)_{\mathrm{red}}$ ($\rk(G) = 3$). Moreover:
  \begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.8em,itemsep=2pt]
    \item the étale subtorus $T_R := (F[X]^\times \cap G)^\circ$ generated by $R = F[X]$ is trivial ($\rk(T_R) = 0 < 3$), yielding determinant image index
    \begin{equation}\label{eq:intro-ghost-index-tr}
      \bigl[\delta(G(\F_q)) : \delta(T_R(\F_q))\bigr] \;=\; \bigl|\delta(G(\F_q))\bigr| \;=\; \frac{(q - 1)^3}{\gcd\!\bigl(\binom{p}{2},\, q - 1\bigr)} \;>\; 1;
    \end{equation}
    \item enlarging $R$ to the full three-leg diagonal algebra $R_{\mathrm{diag}} := F[D] \times F[D] \times F[D]$ (with unit group $(\Gm^p)^3$ in the group basis), the diagonal subtorus $T_{\mathrm{diag}} := (R_{\mathrm{diag}}^\times \cap G)^\circ$ is the rank-$2$ scalar torus $\{(\alpha_0 I_p, \beta_0 I_p, \alpha_0 \beta_0 I_p)\}$ ($2 < 3 = \rk(G)$), yielding determinant image index
    \begin{equation}\label{eq:intro-ghost-index}
      \bigl[\delta(G(\F_q)) : \delta(T_{\mathrm{diag}}(\F_q))\bigr] \;=\; \frac{q - 1}{\gcd\!\bigl(\binom{p}{2},\, q - 1\bigr)} \;>\; 1.
    \end{equation}
  \end{enumerate}
\end{enumerate}
\end{mainthm}

\subsubsection*{5. Vandermonde Polar-Rigidity, Compact Orbit Equivalence, and Real Sign Subgroups}

\begin{mainthm}[Vandermonde Polar-Rigidity, Compact $\HN_{\C}^{(2)}$ / $\AM$ Equivalence, and Real Sign Subgroups]\label{thm:E}
Real and compact algebraic-group obstructions in tensor, polynomial, and code equivalence admit the following deterministic reductions and algorithms:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=3pt]
  \item \textup{(Elementary Vandermonde Polar-Rigidity and Mixed Tensor Complexification.)}
  Every Zariski-closed subgroup $G(\C) \le \GL_n(\C)$ closed under conjugate transpose ($A \in G(\C) \implies A^* \in G(\C)$) is closed under positive-definite Hermitian polar factors: $A = u p \in G(\C) \implies p \in G(\C)$ and $u \in K := G(\C) \cap \Unit(n)$ (and $\bar{u} \in K$ whenever $G(\C)$ is defined over $\R$). For any product $K = K_1 \times \dots \times K_m$ of such compact forms, any four-factor mixed tensor representation $\rho(g) = \bigoplus_{\alpha=1}^L \bigotimes_{r=1}^m g_r^{\otimes a_{\alpha,r}} \otimes (g_r^{-\mathsf T})^{\otimes b_{\alpha,r}} \otimes (g_r^{\mathsf T})^{\otimes c_{\alpha,r}} \otimes (g_r^{-1})^{\otimes d_{\alpha,r}}$ with contragredient-conjugate partner $\tilde{\rho}(g) := \overline{(\rho(g)^*)^{-1}}$, and any $S, T \in V(\Q(i))$:
  \[
    \exists u \in K : \rho(u) S = T \quad \Longleftrightarrow \quad \exists A \in \prod_{r=1}^m G_r(\C) : \rho(A) S = T \;\text{ and }\; \tilde{\rho}(A) \bar{S} = \bar{T}.
  \]

  \item \textup{(Unconditional Polynomial-Time Reduction to $\HN_{\C}^{(2)}$.)}
  Across all eight canonical compact coordinate and classical groups
  \[
    K_r \in \bigl\{\Orth(n_r, \R),\; \SO(n_r, \R),\; \Unit(n_r),\; \SU(n_r),\; \Sp(n_r/2),\; S_{n_r},\; B_{n_r},\; \Unit(1)^{n_r} \rtimes S_{n_r}\bigr\},
  \]
  each $K$-orbit equivalence problem—specifically \textup{(a)} Compact Tensor Isomorphism $\TI_K$, \textup{(b)} inhomogeneous Compact Polynomial Isomorphism ($\mathrm{IP1S}_K$ and $\mathrm{IP2S}_{K_1, K_2}$), and \textup{(c)} hull-free Real and Complex Linear Code Equivalence under $K \le \Unit(n)$ or $\Mon_n(\C)$ (via Hermitian orthogonal projectors $\Pi_C = G^*(G G^*)^{-1} G$)—reduces deterministically in polynomial time to quadratic integer Hilbert's Nullstellensatz $\HN_{\C}^{(2)}$ (hence lies unconditionally in $\PSPACE$).

  \item \textup{(Conditional Single-Field Dedekind-GRH Placement in $\AM \subseteq \Pi_2^p$.)}
  Assuming the Riemann Hypothesis for Dedekind zeta functions $\zeta_L(s)$ of number fields, every problem in Part~\textup{(2)} (as well as complex classical-group $\TI_G(\C)$) belongs to $\AM \subseteq \Pi_2^p$, and hence cannot be $\coNP$-hard unless the polynomial hierarchy collapses to $\Sigma_2^p$.

  \item \textup{(Factoring-Free Combinatorial Cayley-Transform Algorithm for Real Sign Subgroups.)}
  Let $L$ be a reductive group over a number field $K$ with maximal $K$-torus $H$ split over a Galois extension $M_H/K$ of degree $e_H = [M_H : K]$, root datum $(X^*(H), \Phi, X_*(H), \Phi^\vee)$, and $z$-extension $1 \to P \to \tilde{L} \to L \to 1$ with coradical torus $\tilde{D} = \tilde{L}/L^{\mathrm{sc}}$. At every real place $v \colon K \hookrightarrow \R$ (with $w \mid v$ and complex conjugation $c_w \in \Gal(M_H/K)$), iterating the combinatorial sign-flip update $\epsilon'(\beta) = (-1)^{[\beta + \alpha \in \Phi]} \epsilon(\beta)$ across noncompact $c_w$-imaginary roots $\alpha$ terminates in at most $\rk(\mathfrak{s})$ steps at a maximally $\R$-split involution $c_w^{\max}$ and computes $H_v / \tilde{D}(K_v)^\circ = \im(p_* \colon X_*(\tilde{H})^{c_w^{\max}} \to \widehat{H}^0(\langle c_w \rangle, X_*(\tilde{D})))$ together with defining real characters $\chi_{v,1}, \dots, \chi_{v,m} \in X^*(\tilde{D})^{c_w}$ in deterministic time $\operatorname{poly}(N, e_H)$ with zero integer factorization.
\end{enumerate}
\end{mainthm}

\subsection{Architectural Overview and Summary Table}

Table~\ref{tab:main-summary} summarizes the five theorems, their sharp thresholds and algebraic invariants, their unconditional versus conditional components, and the sections containing their complete proofs.

\begin{table}[ht]
\centering
\caption{Overview of the main results, sharp thresholds, and proof locations.}\label{tab:main-summary}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{1.45in} >{\raggedright\arraybackslash}p{2.25in} >{\raggedright\arraybackslash}p{1.45in} >{\raggedright\arraybackslash}p{0.65in}}
\toprule
\textbf{Theorem} & \textbf{Core Structural Law / Threshold} & \textbf{Status \& Scope} & \textbf{Section} \\
\midrule
Theorem~\ref{thm:A} ($\gamma$-$\SVP$ $\LIP$ Hierarchy) & $\gamma < \sqrt{g_{\min}}$; adaptive $\rho_{\mathrm{gen}}(L)$; Constr.~A $d_H > p^2$; Constr.~B $N \ge 5$, $d_H > 8$ ($D_4$ tie at $N=4$); trivial-hull $P_C$ & Unconditional; $\PP^{\gamma\text{-}\SVP}$ \& $\QuasiP^{\gamma\text{-}\SVP}$ & \S\ref{sec:lip-svp} \\
\addlinespace[4pt]
Theorem~\ref{thm:B} (Bilinear \& $\OK$-Module-$\SIS$) & $1 \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$; frontier $q^F > |\Delta_K|^{1/2}$; sandwich $\sqrt{d} q^{1-F/d} \le \lambda_1(I_S) \le \sqrt{d}|\Delta_K|^{1/(2d)} q^{1-F/d}$ & Unconditional; exact key uniformity & \S\ref{sec:module-sis} \\
\addlinespace[4pt]
Theorem~\ref{thm:C} (Variational Bilinear Thresholds) & $\alpha^*(B, \Sigma, Q)$ and $\alpha_{\SIS}^*(B, \Sigma, q)$; $\F_5$ counterexamples ($1.277119 < \log_5 8$ and $1 < \frac{5}{2}\log_5 2$) & Unconditional; leftover-hash TV $o(1)$ & \S\ref{sec:variational} \\
\addlinespace[4pt]
Theorem~\ref{thm:D} (Kronecker, Char-$2$ $\AltSL$ \& Ghost Tori) & $\mathcal{N}(a \otimes B) = \mathcal{N}(a) \otimes \mathcal{N}(B)$; rank-$1$ / Galois / CSA trichotomy; char-$2$ scalar centroid; ghost indices $\frac{(q-1)^3}{\gcd(\binom{p}{2}, q-1)}$ ($T_R$) and $\frac{q-1}{\gcd(\binom{p}{2}, q-1)}$ ($T_{\mathrm{diag}}$) & Unconditional; all characteristics & \S\ref{sec:kronecker}, \S\ref{sec:alternating} \\
\addlinespace[4pt]
Theorem~\ref{thm:E} (Compact Orbits \& Real Sign Subgroups) & Vandermonde polar rigidity; $8$ compact groups $\le_p \HN_{\C}^{(2)}$; Cayley flip $\epsilon'(\beta) = (-1)^{[\beta+\alpha \in \Phi]}\epsilon(\beta)$ & Parts~(1),(2),(4) uncond.; Part~(3) Dedekind GRH & \S\ref{sec:compact}, \S\ref{sec:cayley} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Organization of the Monograph}

Section~\ref{sec:prelims} collects foundational definitions and conventions across lattices, error-correcting codes, number-field orders, multinomial types, multilinear nuclei, alternating forms, algebraic groups, and $\HN_{\C}^{(2)}$. Section~\ref{sec:lip-svp} proves Theorem~\ref{thm:A}, establishing modular-filtering multi-shell enumeration, adaptive generating-radius $\LIP$, Construction A and Construction B frame extraction (including the $\F_2$-linear mod-$4$ frame sign-alignment lemma and the $N=4$ $D_4$-triality counterexample), and the trivial-hull $\QuasiP^{\gamma\text{-}\SVP}$ projector collapse. Section~\ref{sec:module-sis} proves Theorem~\ref{thm:B}, developing the $d_{\mathrm{surj}}(B) \le d_{\min}(B)$ sandwich, the small-key left-centroid converse failure, and the Chinese-Remainder root-discriminant Pareto collapse for $\OK$-Module-$\SIS$. Section~\ref{sec:variational} proves Theorem~\ref{thm:C}, establishing both variational Shannon thresholds via fixed-type second-moment and spanning-rigidity arguments alongside complete analytical derivations of the two $\F_5$ counterexamples. Section~\ref{sec:kronecker} proves Part~(1) of Theorem~\ref{thm:D} (the Nucleus Tensor-Product Lemma and Kronecker cancellation dichotomy), while Section~\ref{sec:alternating} proves Parts~(2) and~(3) of Theorem~\ref{thm:D} (characteristic-free alternating orientation equivalence, the $3$-torsion dichotomy, and the all-prime ghost-torus index law). Section~\ref{sec:compact} proves Parts~(1)--(3) of Theorem~\ref{thm:E} (Vandermonde polar-rigidity, quadratic reductions to $\HN_{\C}^{(2)}$, and single-field Dedekind-GRH placement in $\AM$), and Section~\ref{sec:cayley} proves Part~(4) of Theorem~\ref{thm:E} (combinatorial Cayley-transform computation of real sign subgroups). Finally, Section~\ref{sec:synthesis} synthesizes the cross-category equivalence web, formulates open problems, and documents the companion exact-arithmetic computational verification suite.

\section{Preliminaries, Algebraic Conventions, and Foundational Models}\label{sec:prelims}

This section establishes the algebraic, geometric, information-theoretic, and complexity-theoretic conventions used throughout the monograph. All algorithms operate in the standard deterministic or randomized bit-operation (Turing) model; integer matrices, rational numbers (represented as pairs of coprime integers or with cleared common denominators), elements of number fields (given in a fixed power or integral basis), and polynomials over $\Z$ or $\Q(i)$ are encoded densely in binary unless explicitly stated otherwise \cite{Bareiss1968,KannanBachem1979,Lenstra1982,Storjohann2000,AgrawalKayalSaxena2004}.

\subsection{Integral Lattices, Generating Radii, and Search \texorpdfstring{$\gamma$-$\SVP$}{gamma-SVP} Oracles}\label{subsec:prelim-lattices}

A rank-$n$ Euclidean lattice $L \subset \R^m$ ($m \ge n$) with $\Z$-basis $B = [b_1 \mid \cdots \mid b_n] \in \R^{m \times n}$ has symmetric positive-definite Gram matrix $Q = B^{\mathsf T} B \in \R^{n \times n}$, equipping $\Z^n$ with the quadratic form $Q(x) := x^{\mathsf T} Q x = \|B x\|_2^2$ and bilinear inner product $\langle x, y \rangle_Q := x^{\mathsf T} Q y$ \cite{Minkowski1910,Cassels1997,ConwaySloane1999,Martinet2003}. Throughout Section~\ref{sec:lip-svp}, lattices are presented abstractly via rational or integral positive-definite Gram matrices $Q \in \Q^{n \times n}$ (or $Q \in \Z^{n \times n}$) of binary encoding length $s$.

\begin{definition}[Primitive directions, shells, and theta series]\label{def:shells}
Let $Q \in \Q^{n \times n}$ be symmetric positive-definite of rank $n$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item A nonzero integer vector $u \in \Z^n \setminus \{0\}$ is \emph{primitive} if $\gcd(u_1, \dots, u_n) = 1$. Two primitive vectors $u, u'$ determine the same \emph{primitive direction} $\{\pm u\}$ if $u' = \pm u$; we choose a canonical representative by requiring the first nonzero coordinate of $u$ to be positive.
  \item The \emph{occupied squared norms} of $Q$ form a strictly increasing discrete sequence
  \[
    0 < \lambda_1(Q) < \lambda_2(Q) < \lambda_3(Q) < \cdots,
  \]
  and the $j$-th \emph{norm shell} is $S_j(Q) := \{x \in \Z^n : Q(x) = \lambda_j(Q)\}$. Notice our convention throughout this monograph: $\lambda_j(Q)$ denotes the $j$-th distinct occupied \emph{squared} Euclidean norm of $Q$ (rather than Minkowski's $j$-th successive linearly independent minimum \cite{Banaszczyk1993,MicciancioGoldwasser2002}).
  \item For any real cutoff $T > 0$, we set $P_{\le T}(Q) := \{\{\pm u\} : u \in \Z^n \text{ primitive},\; Q(u) \le T\}$ and $K(Q, T) := |P_{\le T}(Q)|$. The \emph{truncated theta series} up to $T$ is the formal Dirichlet/power sum
  \[
    \Theta_Q^{\le T}(q) := 1 + \sum_{\substack{0 < d \le T \\ m_d > 0}} m_d\, q^d, \qquad m_d := \bigl|\{x \in \Z^n : Q(x) = d\}\bigr|.
  \]
\end{enumerate}
\end{definition}

\begin{definition}[Well-roundedness, squared generating radius, and norm-gcd]\label{def:rho-gen}
Let $L \cong (\Z^n, Q)$ be a positive-definite integral lattice ($Q \in \Z^{n \times n}$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item The lattice $L$ is \emph{well-rounded} if $\Span_{\R} S_1(Q) = \R^n$, and \emph{index-$1$ well-rounded} (or \emph{minimum-generated}) if $\Z \cdot S_1(Q) = \Z^n$ \cite{Martinet2003,DutourSikiricSchurmannVallentin2009}.
  \item For an arbitrary (not necessarily well-rounded) lattice $L$, the \emph{squared generating radius} (the minimal integral spanning length $\lambda_{\min}$ of Dutour~Sikiri\'c, Haensch, Voight, and van~Woerden \cite[eq.~(2.1.7)]{DutourSikiricHaenschVoightVanWoerden2020}) is
  \begin{equation}\label{eq:def-rhogen}
    \rho_{\mathrm{gen}}(L) := \min\bigl\{ T > 0 : \Z \cdot \{x \in \Z^n : Q(x) \le T\} = \Z^n \bigr\}.
  \end{equation}
  Since the standard basis vectors $e_1, \dots, e_n \in \Z^n$ satisfy $Q(e_i) = Q_{ii}$, $\rho_{\mathrm{gen}}(L)$ is finite and satisfies $\lambda_1(Q) \le \rho_{\mathrm{gen}}(L) \le \max_{1 \le i \le n} Q_{ii}$.
  \item The \emph{norm-gcd} of $Q \in \Z^{n \times n}$ is $d(Q) := \gcd(\{Q_{ii} : 1 \le i \le n\} \cup \{2 Q_{ij} : 1 \le i < j \le n\}) \ge 1$. Because $Q(x) = \sum_{i=1}^n Q_{ii} x_i^2 + \sum_{1 \le i < j \le n} 2 Q_{ij} x_i x_j$, every value $Q(x)$ ($x \in \Z^n$) is an integer multiple of $d(Q)$ (with $2 \mid d(Q)$ precisely when $Q$ represents an even lattice \cite{ConwaySloane1999,Ebeling2013}).
\end{enumerate}
\end{definition}

Testing whether a finite list of integer vectors $v_1, \dots, v_m \in \Z^n$ generates $\Z^n$ over $\Z$ is performed in deterministic polynomial time by computing the Hermite Normal Form ($\HNF$) of the $n \times m$ matrix $V = [v_1 \mid \cdots \mid v_m]$ \cite{KannanBachem1979,Storjohann2000}: $\Z \cdot \{v_1, \dots, v_m\} = \Z^n$ holds if and only if $m \ge n$ and the leftmost $n \times n$ block of the column $\HNF$ of $V$ equals the identity matrix $I_n$.

\begin{definition}[Lattice Isomorphism Problem ($\LIP$) and search $\gamma$-$\SVP$]\label{def:lip-svp}
Two rank-$n$ Gram matrices $Q_1, Q_2 \in \Z^{n \times n}$ define \emph{isometric} lattices ($L_1 \cong L_2$) if there exists a unimodular matrix $U \in \GL_n(\Z)$ such that $U^{\mathsf T} Q_2 U = Q_1$ \cite{PlessSouvignier1997,HavivRegev2014,DucasVanWoerden2022}. For an approximation factor $\gamma \ge 1$, a \emph{search $\gamma$-$\SVP$ oracle} takes as input a positive-definite integral Gram matrix $M \in \Z^{n \times n}$ and returns a nonzero vector $y \in \Z^n \setminus \{0\}$ satisfying
\begin{equation}\label{eq:gamma-svp-def}
  y^{\mathsf T} M y \;\le\; \gamma^2 \, \lambda_1(M).
\end{equation}
Notice that because $\lambda_1(M)$ in Definition~\ref{def:shells} is a \emph{squared} Euclidean length, an approximation factor $\gamma$ on Euclidean lengths $\|B y\|_2 \le \gamma \min_{z \neq 0} \|B z\|_2$ corresponds to $\gamma^2$ on squared norms in~\eqref{eq:gamma-svp-def}.
\end{definition}

\subsection{Linear Error-Correcting Codes, Hulls, and Constructions A and B}\label{subsec:prelim-codes}

Let $\F$ be a field (either a finite field $\F_q$ or $\R, \C$). An $[N, k]$ linear code $C \subseteq \F^N$ is a $k$-dimensional $\F$-linear subspace, presented by a full-row-rank generator matrix $G \in \F^{k \times N}$ \cite{HuffmanPless2003}. Over $\F_q$, its minimum Hamming distance is $d_H(C) := \min_{c \in C \setminus \{0\}} |\{i \in \{1, \dots, N\} : c_i \neq 0\}|$, its Euclidean dual code is $C^\perp := \{y \in \F_q^N : \sum_{i=1}^N c_i y_i = 0 \;\forall c \in C\}$, and its \emph{Euclidean hull} is $\mathrm{Hull}(C) := C \cap C^\perp$ \cite{Sendrier2000,Dorabella2023}. A code $C$ has \emph{trivial hull} (or is an \emph{LCD code}, linear complementary dual) if $C \cap C^\perp = \{0\}$, which holds if and only if $G G^{\mathsf T} \in \GL_k(\F_q)$.

We distinguish three classical notions of code equivalence on $[N, k]$ codes $C_1, C_2 \subseteq \F^N$ with generator matrices $G_1, G_2 \in \F^{k \times N}$ \cite{Pless1968,Leon1982,PetrankRoth1997,SendrierSimos2013,Pluckiger2023,Kreuzer2026}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \textbf{Permutation Equivalence ($\PEP_{\F}$):} $\exists A \in \GL_k(\F),\; P \in S_N$ such that $A G_1 P = G_2$ (equivalently, $C_1 P = C_2$, or $P^{\mathsf T}(C_1) = C_2$ viewing codewords as column vectors).
  \item \textbf{Signed-Permutation Equivalence ($\SPEP_{\F}$):} $\exists A \in \GL_k(\F),\; \Pi \in B_N := \{\pm 1\}^N \rtimes S_N$ such that $A G_1 \Pi = G_2$ (note that over $\F_2$, $-1 \equiv +1$, so $\SPEP_{\F_2} = \PEP_{\F_2}$).
  \item \textbf{Monomial / Linear Code Equivalence ($\LEP_{\F}$):} $\exists A \in \GL_k(\F),\; M \in \Mon_N(\F) := (\F^\times)^N \rtimes S_N$ such that $A G_1 M = G_2$.
\end{enumerate}

\begin{definition}[Construction A, Construction B, and the root lattice $D_N$]\label{def:constr-ab}
Follow Conway--Sloane \cite[Ch.~5 and Ch.~7]{ConwaySloane1999} and Ebeling \cite[Ch.~1]{Ebeling2013}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For a prime $p$ and a linear code $C \subseteq \F_p^N$ of dimension $k$, the (unscaled integral) \emph{Construction A lattice} is
  \[
    \Lambda_A(C) := \bigl\{z \in \Z^N : (z \bmod p) \in C\bigr\},
  \]
  which satisfies $p \Z^N \subseteq \Lambda_A(C) \subseteq \Z^N$ with $[\Lambda_A(C) : p \Z^N] = p^k$ and $[\Z^N : \Lambda_A(C)] = p^{N - k}$.
  \item For $N \ge 2$, the \emph{checkerboard root lattice} is $D_N := \{y \in \Z^N : \sum_{i=1}^N y_i \equiv 0 \pmod 2\}$, whose minimum nonzero vectors (the $2 N(N-1)$ \emph{roots} of type $D_N$) are $\{\pm e_i \pm e_j : 1 \le i < j \le N\}$ of squared norm $2$ \cite{BourbakiLie456,ConwaySloane1999}. For $N \ge 5$, $\Aut(D_N) = B_N = \{\pm 1\}^N \rtimes S_N$ of order $2^N N!$, whereas at $N = 4$, $\Aut(D_4)$ has index-$3$ subgroup $B_4$ ($|\Aut(D_4)| = 1152 = 3 \cdot 2^4 \cdot 4!$) due to outer $D_4$ triality.
  \item Let $C \subseteq \F_2^N$ be an \emph{even} binary linear code (every codeword $c \in C$ has even Hamming weight $\mathrm{wt}_H(c) \equiv 0 \pmod 2$). The (unscaled integral) \emph{Construction B lattice} is
  \[
    \Lambda_B(C) := \Bigl\{z \in \Z^N : (z \bmod 2) \in C \;\text{ and }\; \sum_{i=1}^N z_i \equiv 0 \pmod 4\Bigr\},
  \]
  which satisfies $2 D_N \subseteq \Lambda_B(C) \subseteq D_N \subseteq \Z^N$ with $[\Lambda_B(C) : 2 D_N] = 2^{\dim C}$.
\end{enumerate}
\end{definition}

\subsection{Algebraic Number Fields, Canonical \texorpdfstring{$T_2$}{T2}-Geometry, and Bilinear \texorpdfstring{$\SIS$}{SIS}}\label{subsec:prelim-number-fields}

Let $K/\Q$ be an algebraic number field of degree $d = [K : \Q] = r_1 + 2 r_2$, where $r_1$ is the number of real embeddings $\sigma_1, \dots, \sigma_{r_1} \colon K \hookrightarrow \R$ and $2 r_2$ is the number of non-real complex embeddings $\tau_1, \bar{\tau}_1, \dots, \tau_{r_2}, \bar{\tau}_{r_2} \colon K \hookrightarrow \C$ \cite{Neukirch1999,Serre1979}. Let $\OK$ denote the ring of integers of $K$ and $\Delta_K \in \Z \setminus \{0\}$ its absolute discriminant. Under the canonical Minkowski embedding into $K_{\R} := K \otimes_{\Q} \R \cong \R^{r_1} \times \C^{r_2}$, we equip $K_{\R}$ with the Hermitian inner product $\langle x, y \rangle_{T_2} := \sum_{i=1}^{r_1} \sigma_i(x)\sigma_i(y) + \sum_{j=1}^{r_2} (\tau_j(x)\overline{\tau_j(y)} + \overline{\tau_j(x)}\tau_j(y))$ and canonical $T_2$-norm \cite{LyubashevskyPeikertRegev2010,LyubashevskyPeikertRegev2013,LangloisStehle2015,CouveignesDucasPelletMaryWesolowski2024}:
\begin{equation}\label{eq:t2-norm}
  \|x\|_{T_2} := \Biggl(\sum_{i=1}^{r_1} |\sigma_i(x)|^2 + 2 \sum_{j=1}^{r_2} |\tau_j(x)|^2\Biggr)^{1/2}.
\end{equation}
Identifying $K_{\R}$ isometrically with standard Euclidean space $(\R^d, \|\cdot\|_2)$ via the coordinates
\begin{equation}\label{eq:isometric-coords}
  \sigma_{T_2}(x) := \bigl(\sigma_1(x), \dots, \sigma_{r_1}(x),\; \sqrt{2}\operatorname{Re}\tau_1(x),\; \sqrt{2}\operatorname{Im}\tau_1(x), \dots,\; \sqrt{2}\operatorname{Re}\tau_{r_2}(x),\; \sqrt{2}\operatorname{Im}\tau_{r_2}(x)\bigr) \in \R^d,
\end{equation}
every nonzero integral ideal $I \subseteq \OK$ of absolute norm $\Nrm(I) = [\OK : I]$ maps to a full-rank Euclidean lattice $\sigma_{T_2}(I) \subset \R^d$ of exact covolume $\covol(\sigma_{T_2}(I)) = \Nrm(I) |\Delta_K|^{1/2}$ (since scaling $2 r_2$ real coordinates by $\sqrt{2}$ multiplies the standard Minkowski covolume $2^{-r_2} \Nrm(I) |\Delta_K|^{1/2}$ \cite[Ch.~I, Prop.~5.2]{Neukirch1999} by $(\sqrt{2})^{2 r_2} = 2^{r_2}$).

\begin{definition}[Unstructured $\SIS$, Bilinear $B$-$\SIS$, and $\OK$-Module-$\SIS$]\label{def:sis-variants}
Let $q$ be a rational prime and $s, r \ge 1$ be integers.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \textbf{Unstructured $\SIS_{m_0, r_0, q, \beta}$:} Given a uniformly random matrix $X \sim \Unif(\Z_q^{m_0 \times r_0})$, find $z \in \Z^{r_0}$ such that $X z \equiv 0 \pmod q$, $z \not\equiv 0 \pmod q$, and $\|z\|_2 \le \beta$ \cite{Ajtai1996,MicciancioRegev2007}. (Note that whenever $\beta < q$, any nonzero integer vector $z \neq 0$ with $\|z\|_2 \le \beta$ automatically satisfies $z \not\equiv 0 \pmod q$.)
  \item \textbf{Bilinear $B\text{-}\SIS_{s, r, q, \beta}$:} Fix a left-nondegenerate bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$. Given a uniform key $W = (w_{q', i}) \sim \Unif((\Z_q^n)^{s \times r})$, define the $B$-hash $h_W \colon (\Z^m)^r \to (\Z_q^p)^s$ by $h_W(u_1, \dots, u_r)_{q'} := \sum_{i=1}^r B(u_i, w_{q', i}) \bmod q$, and ask for $u = (u_1, \dots, u_r) \in (\Z^m)^r$ such that $h_W(u) \equiv 0 \pmod q$, $u \not\equiv 0 \pmod q$, and $\|u\|_2 := (\sum_{i=1}^r \|u_i\|_2^2)^{1/2} \le \beta$.
  \item \textbf{$\OK\text{-Module-}\SIS_{s, r, q, \beta}$:} Taking $B = \mu_{\OK} \colon \OK \times \OK \to \OK$ equipped with the canonical $T_2$-norm~\eqref{eq:t2-norm}, given uniform $W = (w_{q', i}) \sim \Unif((\OK / q \OK)^{s \times r})$, find $u = (u_1, \dots, u_r) \in \OK^r$ such that $\sum_{i=1}^r w_{q', i} u_i \equiv 0 \pmod{q \OK}$ for all $1 \le q' \le s$, $u \not\equiv 0 \pmod{q \OK}$, and $\|u\|_{T_2} := (\sum_{i=1}^r \|u_i\|_{T_2}^2)^{1/2} \le \beta$ \cite{LangloisStehle2015,BiasseSong2016}.
\end{enumerate}
\end{definition}

\subsection{Method of Types, Shannon Entropy, and Leftover Hash Uniformity}\label{subsec:prelim-types}

Let $\mathcal{A}$ be a finite alphabet of cardinality $|\mathcal{A}| \ge 2$ and let $\Delta(\mathcal{A})$ be the probability simplex on $\mathcal{A}$. For any base $Q > 1$ and $P \in \Delta(\mathcal{A})$, the base-$Q$ Shannon entropy is $H_Q(P) := -\sum_{a \in \mathcal{A} : P(a) > 0} P(a) \log_Q P(a) \in [0, \log_Q |\mathcal{A}|]$ \cite{CoverThomas2006,CsiszarKorner2011}. For an integer length $r \ge 1$, a \emph{type of denominator $r$} is a distribution $P \in \Delta(\mathcal{A})$ with $r P(a) \in \Z_{\ge 0}$ for all $a \in \mathcal{A}$, and its \emph{type class} $\mathcal{T}_r(P) \subseteq \mathcal{A}^r$ is the set of sequences $(x_1, \dots, x_r) \in \mathcal{A}^r$ with empirical count $|\{i : x_i = a\}| = r P(a)$ ($|\mathcal{T}_r(P)| = r! / \prod_{a \in \mathcal{A}} (r P(a))!$). The number of denominator-$r$ types on $\mathcal{A}$ is $\binom{r + |\mathcal{A}| - 1}{|\mathcal{A}| - 1} \le (r + 1)^{|\mathcal{A}|}$, and since $|\mathcal{T}_r(P)| Q^{-r H_Q(P)}$ is the largest single term in the multinomial expansion $1 = (\sum_{a \in \mathcal{A}} P(a))^r$ across at most $(r + 1)^{|\mathcal{A}|}$ types, every denominator-$r$ type satisfies \cite[Ch.~11]{CoverThomas2006}:
\begin{equation}\label{eq:type-bounds}
  (r + 1)^{-|\mathcal{A}|}\, Q^{r H_Q(P)} \;\le\; \bigl|\mathcal{T}_r(P)\bigr| \;\le\; Q^{r H_Q(P)}.
\end{equation}
For two probability distributions $\mu, \nu$ on a finite set $\Omega$, their total variation distance is $\TV(\mu, \nu) := \frac{1}{2}\sum_{\omega \in \Omega} |\mu(\omega) - \nu(\omega)|$. By the collision-probability formulation of the Impagliazzo--Levin--Luby leftover hash lemma \cite{ImpagliazzoLevinLuby1989,HastadImpagliazzoLevinLuby1999}, for any family of functions $\{h_a \colon \mathcal{X} \to \Omega\}_{a \in \mathcal{K}}$ with $a \sim \Unif(\mathcal{K})$, $x, x' \sim \Unif(\mathcal{X})$ i.i.d., and $c \sim \Unif(\Omega)$ independent of $a$, Cauchy--Schwarz on $\Omega$ and Jensen's inequality over $a$ give
\begin{equation}\label{eq:lhl-tv}
  \TV\bigl((a, h_a(x)),\, (a, c)\bigr) \;\le\; \frac{1}{2}\Bigl(|\Omega|\, \Pr_{a, x, x'}\bigl[h_a(x) = h_a(x')\bigr] - 1\Bigr)^{1/2}.
\end{equation}

\subsection{Multilinear Forms, Nuclei, Strict Alternation, and Algebraic Groups}\label{subsec:prelim-tensors}

Let $F$ be an arbitrary field. We identify a $3$-tensor $T \in U^* \otimes V^* \otimes W$ with the $F$-bilinear map $T \colon U \times V \to W$. Its left radical is $\rad_L(T) := \{u \in U : T(u, v) = 0 \;\forall v \in V\}$, its right radical is $\rad_R(T) := \{v \in V : T(u, v) = 0 \;\forall u \in U\}$, and $T$ is \emph{concise} if $\rad_L(T) = \{0\}$, $\rad_R(T) = \{0\}$, and $\Span_F(\im\, T) = W$ \cite{BurgisserClausenShokrollahi1997,GrochowQiao2023TI}. Two $3$-tensors $T \colon U \times V \to W$ and $T' \colon U' \times V' \to W'$ are \emph{isomorphic} ($T \cong_F T'$, or isotopic) if there exist linear isomorphisms $(g_1, g_2, g_3) \in \GL(U, U') \times \GL(V, V') \times \GL(W, W')$ such that $g_3(T(u, v)) = T'(g_1 u, g_2 v)$ for all $(u, v) \in U \times V$ (when $U = U' = F^p$, $V = V' = F^q$, $W = W' = F^r$, the determinant-one restriction $g_1 \in \SL_p(F), g_2 \in \SL_q(F), g_3 \in \SL_r(F)$ defines $\TI_{\SL, F}$).

Following Wilson \cite{Wilson2009,Wilson2013} and Brooksbank--Wilson \cite{BrooksbankWilson2012,BrooksbankWilson2015}, the four canonical associative nuclei attached to $T \colon U \times V \to W$ are:
\begin{align}
  \LC(T) &:= \bigl\{(L, S) \in \End_F(U) \times \End_F(W) : T(L u, v) = S(T(u, v)) \;\forall u, v\bigr\}, \label{eq:def-lc}\\
  \RC(T) &:= \bigl\{(R, S) \in \End_F(V) \times \End_F(W) : T(u, R v) = S(T(u, v)) \;\forall u, v\bigr\}, \label{eq:def-rc}\\
  \Mid(T) &:= \bigl\{(L, R) \in \End_F(U) \times \End_F(V)^{\mathrm{op}} : T(L u, v) = T(u, R v) \;\forall u, v\bigr\}, \label{eq:def-mid}\\
  \Cent(T) &:= \bigl\{(L, R, S) \in \End_F(U) \times \End_F(V) \times \End_F(W) :\nonumber\\
  &\qquad\qquad T(L u, v) = T(u, R v) = S(T(u, v)) \;\forall u, v\bigr\}. \label{eq:def-cent}
\end{align}
When $T$ is concise, each projection of $\LC(T)$, $\RC(T)$, $\Mid(T)$, and $\Cent(T)$ onto either of its component endomorphism algebras is an injective $F$-algebra homomorphism, and $\Cent(T)$ is always a commutative $F$-algebra \cite{Wilson2009}.

For a vector space $X$ over an arbitrary field $F$ (specifically including $\operatorname{char}(F) = 2$), a trilinear form $\Phi \colon X \times X \times X \to F$ is \emph{strictly alternating} ($\Phi \in \Lambda^3(X^*)$) if $\Phi(x, x, y) = \Phi(x, y, x) = \Phi(y, x, x) = 0$ for all $x, y \in X$. Linearizing $\Phi(x_1 + x_2, x_1 + x_2, y) = 0$ yields $\Phi(x_1, x_2, y) = -\Phi(x_2, x_1, y)$ in \emph{every} characteristic (in characteristic $2$, strict alternation $\Phi(x, x, y) = 0$ is strictly stronger than skew-symmetry $\Phi(x_1, x_2, y) = \Phi(x_2, x_1, y)$ \cite{Ganz2612_01549}). Its single-space centroid is $\Centroid(\Phi) := \{C \in \End_F(X) : \Phi(C x, y, z) = \Phi(x, C y, z) \;\forall x, y, z \in X\}$ (by alternation between slots $2$ and $3$, any such $C$ automatically satisfies $\Phi(x, C y, z) = -\Phi(x, z, C y) = \Phi(x, y, C z)$).

Finally, we denote by $\HN_{\C}^{(2)}$ the \emph{quadratic integer Hilbert's Nullstellensatz} decision problem \cite{Koiran1996,KrickPardoSombra2001}: given polynomials $f_1, \dots, f_M \in \Z[x_1, \dots, x_m]$ of total degree at most $2$ encoded in binary, decide whether there exists $z \in \C^m$ with $f_1(z) = \dots = f_M(z) = 0$. By Canny's PSPACE theorem \cite{Canny1988} (or Koiran's unconditional PSPACE placement \cite{Koiran1996}), $\HN_{\C}^{(2)} \in \PSPACE$ unconditionally. For reductive algebraic groups $L$ over a field $K$ of characteristic $0$, we follow Borel \cite{Borel1991}, Springer \cite{Springer1998}, Borel--Tits \cite{BorelTits1965}, and Kottwitz \cite{Kottwitz1986}: a \emph{$z$-extension} of $L$ is a central extension $1 \to P \to \tilde{L} \to L \to 1$ of reductive $K$-groups such that $P$ is an induced $K$-torus ($H^1(K', P) = 1$ for all extensions $K'/K$ by Shapiro's lemma and Hilbert's Theorem~90 \cite{Serre2002}) and the derived group $\tilde{L}^{\mathrm{der}} = L^{\mathrm{sc}}$ is semisimple simply connected, with coradical torus $\tilde{D} := \tilde{L} / L^{\mathrm{sc}}$.

\section{The Universal \texorpdfstring{$\gamma$-$\SVP$}{gamma-SVP} Lattice Isomorphism Hierarchy}\label{sec:lip-svp}

In this section we prove Theorem~\ref{thm:A} in full. We begin in Subsection~\ref{subsec:multishell} by constructing the deterministic modular-filtering multi-shell enumeration algorithm from a black-box search $\gamma$-$\SVP$ oracle (Part~(1) of Theorem~\ref{thm:A}), proving output-sensitive query complexity, exact sparse theta-series truncation, the unconditional integral norm-gcd gap bound, and black-box sharpness at $\gamma = \sqrt{g}$. In Subsection~\ref{subsec:adaptive-lip}, we embed multi-shell enumeration inside an adaptive shell-by-shell doubling loop to compute the squared generating radius $\rho_{\mathrm{gen}}(L)$ and reduce general integral $\LIP$—with zero well-roundedness or index-$1$ assumptions—to Graph Isomorphism (Part~(2)). In Subsection~\ref{subsec:constr-ab}, we eliminate exponential generating-ball blowup for Construction A and Construction B lattices via frame extraction, our combinatorial $D_N$ common-neighbor root criterion ($N \ge 5$, contrasted against the explicit $N = 4$ $D_4$-triality counterexample), and our $\F_2$-linear mod-$4$ frame sign-alignment lemma (Part~(3)). Finally, Subsection~\ref{subsec:trivial-hull} establishes the trivial-hull orthogonal-projector collapse into $\QuasiP^{\gamma\text{-}\SVP}$ (Part~(4)).

\subsection{Output-Sensitive Multi-Shell Modular Enumeration from Search \texorpdfstring{$\gamma$-$\SVP$}{gamma-SVP}}\label{subsec:multishell}

Consider a positive-definite rational Gram matrix $Q \in \Q^{n \times n}$ and a rational cutoff $T > 0$, together having binary encoding length $s$. Suppose we have oracle access to search $\gamma$-$\SVP$ on rank-$n$ integral Gram matrices, where $\gamma \ge 1$ satisfies $\gamma < \sqrt{g_{\min}(Q, T)}$ and a rational upper bound $G \ge \gamma^2$ is supplied (neither $g_{\min}(Q, T)$ nor the primitive direction count $K = K(Q, T)$ is given to the algorithm).

The core algorithmic obstacle in enumerating beyond the very first vector returned by a search $\gamma$-$\SVP$ oracle is two-fold:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item If we restrict $Q$ to an index-$p$ sublattice $L_\ell = \{x \in \Z^n : \ell(x) \equiv 0 \pmod p\}$ chosen to exclude already-discovered primitive vectors $v_1, \dots, v_k$, each excluded vector $v_i$ \emph{still} has its $p$-multiple $p v_i$ lying inside $L_\ell$! If $p$ is chosen too small (for instance $p \approx \sqrt{T / \lambda_1}$, which suffices for an \emph{exact} $\SVP$ oracle), then $Q(p v_i) = p^2 Q(v_i)$ can satisfy $T < Q(p v_i) \le \gamma^2 \lambda_1(L_\ell)$, allowing an adversarial $\gamma$-$\SVP$ oracle to return $p v_i$ forever and mask higher shells $\lambda_* \le T$.
  \item Conversely, if the consecutive spectral gap $g_{\min}(Q, T)$ exceeds $4$ and $\gamma \ge 2$, the oracle on $L_\ell$ may legally return a \emph{non-primitive} integer multiple $x = m w$ ($m \ge 2$) of an unseen primitive vector $w$ of squared norm $\lambda_*$.
\end{enumerate}

Our prime-floor choice $p > \lceil \sqrt{G T / \lambda_1} \rceil$ and primitive normalization $u = x / \gcd(x_1, \dots, x_n)$ overcome both obstacles simultaneously.

\begin{lemma}[Coordinate and minor prime-avoidance bound]\label{lem:minor-primes}
Let $Q \in \Q^{n \times n}$ ($n \ge 2$) be positive-definite and let $T > 0$. Define the coordinate bound
\begin{equation}\label{eq:coord-B}
  B(Q, T) := \max\Bigl(1,\; \max_{1 \le i \le n} \bigl\lfloor \sqrt{T (Q^{-1})_{ii}} \bigr\rfloor\Bigr).
\end{equation}
Then every $x \in \Z^n$ with $Q(x) \le T$ satisfies $|x_i| \le B(Q, T)$ for all $1 \le i \le n$, and $\log_2(2 B(Q, T)^2) = \operatorname{poly}(s)$. Moreover, for any distinct canonical primitive directions $v_1, \dots, v_k \in \Z^n$ and $w \in \Z^n \setminus \{\pm v_1, \dots, \pm v_k\}$ all satisfying $Q(\cdot) \le T$, among any $M_k := k \lceil \log_2(2 B(Q, T)^2) \rceil + 1$ distinct primes $p$, at least one prime $p$ renders $w \bmod p$ and $v_i \bmod p$ linearly independent over $\F_p$ for every $i \in \{1, \dots, k\}$.
\end{lemma}

\begin{proof}
Write $Q = R^{\mathsf T} R$ over $\R$ with $R \in \GL_n(\R)$, so $(Q^{-1})_{ii} = \|R^{-\mathsf T} e_i\|_2^2$. By the Cauchy--Schwarz inequality,
\[
  |x_i|^2 = |\langle e_i, x \rangle|^2 = |\langle R^{-\mathsf T} e_i,\, R x \rangle|^2 \;\le\; \|R^{-\mathsf T} e_i\|_2^2 \, \|R x\|_2^2 = (Q^{-1})_{ii} \, Q(x) \;\le\; T (Q^{-1})_{ii},
\]
whence $|x_i| \le \lfloor \sqrt{T(Q^{-1})_{ii}} \rfloor \le B(Q, T)$ since $x_i \in \Z$. Clearing the positive least common denominator $D_Q$ of the entries of $Q$ gives $Q_{\mathrm{int}} = D_Q Q \in \Z^{n \times n} \succ 0$ with $\det(Q_{\mathrm{int}}) \ge 1$; by Bareiss's fraction-free determinant and cofactor bounds \cite{Bareiss1968}, $(Q^{-1})_{ii} = D_Q \det((Q_{\mathrm{int}})_{[n]\setminus\{i\}}) / \det(Q_{\mathrm{int}})$ has numerator of bit length $\operatorname{poly}(s)$, so $\log_2(2 B(Q, T)^2) = \operatorname{poly}(s)$.

Now let $v_1, \dots, v_k, w \in \Z^n$ be pairwise non-proportional primitive vectors with $Q(\cdot) \le T$. Because $w$ and $v_i$ are primitive and $w \neq \pm v_i$, they are linearly independent over $\Q$, so for each $i \in \{1, \dots, k\}$ there exists a pair of coordinates $1 \le a_i < b_i \le n$ such that the $2 \times 2$ minor $\Delta_i := w_{a_i} (v_i)_{b_i} - w_{b_i} (v_i)_{a_i} \in \Z$ is nonzero. Since $|w_t|, |(v_i)_t| \le B := B(Q, T)$, we have $1 \le |\Delta_i| \le 2 B^2$. Therefore the product $\Pi := \prod_{i=1}^k |\Delta_i|$ satisfies $1 \le \Pi \le (2 B^2)^k$. Because every prime factor of $\Pi$ is $\ge 2$, the number of distinct prime divisors of $\Pi$ is at most $\lfloor \log_2 \Pi \rfloor \le k \lceil \log_2(2 B^2) \rceil = M_k - 1$. By the pigeonhole principle, among any $M_k$ distinct primes there is at least one prime $p \nmid \Pi$, so $\Delta_i \not\equiv 0 \pmod p$ for all $1 \le i \le k$, which means $w \bmod p$ and $v_i \bmod p$ are $\F_p$-linearly independent for every $i$.
\end{proof}

\begin{lemma}[Vandermonde linear-form separation modulo $p$]\label{lem:vandermonde-filter}
Let $p$ be a prime, $n \ge 2$, and let $v_1, \dots, v_k, w \in \Z^n$ be such that $w \bmod p$ and $v_i \bmod p$ are $\F_p$-linearly independent for all $1 \le i \le k$. Suppose $p > k(n - 1)$. For each $j \in \{1, \dots, n\}$ and $z, c \in \F_p$, define the linear form $\ell_{p, j, z, c} \colon \Z^n \to \F_p$ by
\begin{equation}\label{eq:filter-form}
  \ell_{p, j, z, c}(x) := \sum_{t=1}^n x_t z^{t-1} - c x_j \pmod p.
\end{equation}
Then there exist $j \in \{1, \dots, n\}$ and $z, c \in \F_p$ such that $\ell_{p, j, z, c} \not\equiv 0 \pmod p$, $\ell_{p, j, z, c}(w) \equiv 0 \pmod p$, and $\ell_{p, j, z, c}(v_i) \not\equiv 0 \pmod p$ for every $i \in \{1, \dots, k\}$.
\end{lemma}

\begin{proof}
Since $w \bmod p$ is linearly independent from $v_1 \bmod p$ (or simply primitive with $p$ avoiding a nonzero coordinate if $k = 0$), we have $w \not\equiv 0 \pmod p$. Pick an index $j \in \{1, \dots, n\}$ such that $w_j \not\equiv 0 \pmod p$. Write $f_z(x) := \sum_{t=1}^n x_t z^{t-1} \in \F_p[z]$. For each $i \in \{1, \dots, k\}$, consider the polynomial
\[
  P_i(z) := w_j f_z(v_i) - (v_i)_j f_z(w) = \sum_{t=1}^n \bigl(w_j (v_i)_t - (v_i)_j w_t\bigr) z^{t-1} \in \F_p[z].
\]
If all $n$ coefficients of $P_i(z)$ vanished modulo $p$, then $(v_i)_t \equiv ((v_i)_j w_j^{-1}) w_t \pmod p$ for every $t \in \{1, \dots, n\}$, contradicting the $\F_p$-linear independence of $w \bmod p$ and $v_i \bmod p$. Hence each $P_i(z)$ is a nonzero polynomial over $\F_p$ of degree at most $n - 1$, having at most $n - 1$ roots in $\F_p$. Since $p > k(n - 1)$, the union of the root sets of $P_1, \dots, P_k$ in $\F_p$ has cardinality at most $k(n - 1) < p$, so there exists $z \in \F_p$ with $P_i(z) \neq 0$ for all $1 \le i \le k$. Put $c := f_z(w) w_j^{-1} \in \F_p$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=1pt]
  \item $\ell_{p, j, z, c}(w) \equiv f_z(w) - c w_j \equiv 0 \pmod p$;
  \item for each $i$, $\ell_{p, j, z, c}(v_i) \equiv f_z(v_i) - f_z(w) w_j^{-1} (v_i)_j \equiv w_j^{-1} P_i(z) \not\equiv 0 \pmod p$ (which in particular forces $\ell_{p, j, z, c}$ to be a nonzero linear form whenever $k \ge 1$; if $k = 0$, note that choosing $z = 0$ if $j > 1$, or $z = 1$ with $n \ge 2$ if $j = 1$, makes the coefficient of $x_n$ or $x_1$ nonzero).
\end{enumerate}
This completes the proof.
\end{proof}

We now state the explicit deterministic multi-shell enumeration procedure and prove Part~(1) of Theorem~\ref{thm:A}.

\begin{algorithm}[Modular-Filtering Multi-Shell Enumeration $\textsc{EnumShells}(Q, T, G)$]\label{alg:enum-shells}
\textbf{Input:} Positive-definite rational Gram matrix $Q \in \Q^{n \times n}$, cutoff $T \in \Q_{>0}$, rational bound $G \ge \gamma^2$, and oracle $\mathcal{O}_{\gamma\text{-}\SVP}$.
\begin{enumerate}[label=\textbf{Step~\arabic*.},leftmargin=4.2em,itemsep=3pt]
  \item Clear the least common denominator $D_Q \in \Z_{>0}$ of $Q$ to form $Q_{\mathrm{int}} = D_Q Q \in \Z^{n \times n}$. Query $x_0 \leftarrow \mathcal{O}_{\gamma\text{-}\SVP}(Q_{\mathrm{int}})$, normalize $u_0 \leftarrow \mathrm{prim}(x_0)$ (canonical sign), and compute $\lambda_1 \leftarrow Q(u_0)$. If $\lambda_1 > T$, output $\mathcal{K} = \emptyset$ and $\Theta_Q^{\le T}(q) = 1$. If $n = 1$, output $\mathcal{K} = \{1\}$ and $\Theta_Q^{\le T}(q) = 1 + \sum_{j=1}^{\lfloor \sqrt{T/\lambda_1} \rfloor} 2 q^{j^2 \lambda_1}$. Otherwise initialize $\mathcal{K} \leftarrow \{u_0\}$ and compute $B \leftarrow B(Q, T)$ via~\eqref{eq:coord-B} using $Q^{-1}$.
  \item Repeat at stage $k = |\mathcal{K}|$ (writing $\mathcal{K} = \{v_1, \dots, v_k\}$):
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em,itemsep=2pt]
    \item Set $p_{\min}(k) := \max(2,\; k(n - 1),\; \lceil \sqrt{G T / \lambda_1} \rceil)$ and $M_k := k \lceil \log_2(2 B^2) \rceil + 1$. Deterministically sieve for the first $M_k$ primes $p > p_{\min}(k)$.
    \item Initialize $\mathrm{progress} \leftarrow \mathsf{false}$. Iterate over the $M_k$ primes $p$, $j \in \{1, \dots, n\}$, and $z, c \in \F_p$: form $\ell = \ell_{p, j, z, c}$ via~\eqref{eq:filter-form}; skip if $\ell \equiv 0 \pmod p$ or if $\ell(v_i) \equiv 0 \pmod p$ for any $1 \le i \le k$.
    \item Pick the least index $h \in \{1, \dots, n\}$ with $\ell_h \not\equiv 0 \pmod p$, set $d_i := (\ell_i \ell_h^{-1} \bmod p) \in \{0, \dots, p-1\}$ for $i \neq h$, and construct the basis matrix $H_\ell \in \Z^{n \times n}$ of $L_\ell = \ker(\ell \bmod p)$ with columns $p e_h$ and $\{e_i - d_i e_h\}_{i \neq h}$ ($\det H_\ell = \pm p$).
    \item Query $y \leftarrow \mathcal{O}_{\gamma\text{-}\SVP}(H_\ell^{\mathsf T} Q_{\mathrm{int}} H_\ell)$, lift $x \leftarrow H_\ell y \in L_\ell \setminus \{0\}$, and set $u \leftarrow \mathrm{prim}(x)$. If $Q(u) \le T$ and $u \notin \mathcal{K}$, insert $u$ into $\mathcal{K}$, set $\mathrm{progress} \leftarrow \mathsf{true}$, and break out to the next stage $k + 1$.
    \item If the loop finishes with $\mathrm{progress} = \mathsf{false}$, terminate the outer loop.
  \end{enumerate}
  \item From $\mathcal{K}$, initialize $m_d \leftarrow 0$ and for each $u \in \mathcal{K}$ and each integer $1 \le m \le \lfloor \sqrt{T / Q(u)} \rfloor$ add $2$ to $m_{m^2 Q(u)}$. Output $\mathcal{K}$ and $\Theta_Q^{\le T}(q) = 1 + \sum_{0 < d \le T : m_d > 0} m_d q^d$.
\end{enumerate}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:A}, Part~\textup{(1)}]
Scaling $Q$ by $D_Q > 0$ preserves all norm ratios, $g_{\min}(Q, T)$, and the oracle guarantee~\eqref{eq:gamma-svp-def}. In Step~1, write $x_0 = m_0 u_0$ ($m_0 \ge 1$, $u_0$ primitive). Because $\gamma < \sqrt{g_{\min}(Q, T)}$ and $g_{\min}(Q, T) \le \lambda_2 / \lambda_1$ (both for $r \ge 1$ and by definition for $r = 0$), we have
\[
  \lambda_1 \;\le\; Q(u_0) \;\le\; Q(x_0) \;\le\; \gamma^2 \lambda_1 \;<\; g_{\min}(Q, T)\, \lambda_1 \;\le\; \lambda_2.
\]
Since no occupied norm lies strictly between $\lambda_1$ and $\lambda_2$, we deduce $Q(u_0) = \lambda_1$ exactly. Hence $\lambda_1 > T$ is detected without error in Step~1, and $n = 1$ has only one primitive direction $\{\pm 1\}$.

Assume now $n \ge 2$ and $\lambda_1 \le T$. Every vector inserted into $\mathcal{K}$ in Step~2(d) is explicitly verified to be canonical primitive with $Q(u) \le T$, so $\mathcal{K} \subseteq P_{\le T}(Q)$ at all times (hence the algorithm executes at most $K = |P_{\le T}(Q)|$ stages). To prove completeness ($\mathcal{K} = P_{\le T}(Q)$ at termination), suppose at stage $k = |\mathcal{K}| < K$ there remains at least one unseen primitive direction in $P_{\le T}(Q)$. Define the lowest remaining occupied norm
\[
  \lambda_* := \min\bigl\{ Q(w) : w \in P_{\le T}(Q) \setminus \mathcal{K} \bigr\} \;\le\; T,
\]
and choose $w \in P_{\le T}(Q) \setminus \mathcal{K}$ attaining $Q(w) = \lambda_*$. Because $p_{\min}(k) \ge k(n - 1)$, every scanned prime satisfies $p > k(n - 1)$. By Lemma~\ref{lem:minor-primes} and Lemma~\ref{lem:vandermonde-filter}, at least one scanned filter $\ell = \ell_{p, j, z, c}$ survives Step~2(b) ($\ell \not\equiv 0$ and $\ell(v_i) \not\equiv 0 \pmod p$ for all $v_i \in \mathcal{K}$) and satisfies $\ell(w) \equiv 0 \pmod p$, i.e., $w \in L_\ell$.

We check easily that the columns of $H_\ell$ generate $L_\ell$: each column satisfies $\ell(p e_h) = p \ell_h \equiv 0 \pmod p$ and $\ell(e_i - d_i e_h) \equiv \ell_i - (\ell_i \ell_h^{-1})\ell_h \equiv 0 \pmod p$, while $\det(H_\ell) = \pm p = [ \Z^n : L_\ell ]$, so $H_\ell(\Z^n) = L_\ell$. Let us partition all nonzero vectors $x = m u \in L_\ell \setminus \{0\}$ ($m \ge 1$, $u$ canonical primitive) into three cases:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Known directions ($u \in \mathcal{K}$):} Since $\ell(u) \not\equiv 0 \pmod p$ whereas $m \ell(u) = \ell(x) \equiv 0 \pmod p$, we must have $p \mid m$, hence $m \ge p > p_{\min}(k) \ge \sqrt{G T / \lambda_1}$. Since $Q(u) \ge \lambda_1$ and $G \ge \gamma^2$,
  \begin{equation}\label{eq:known-dir-excl}
    Q(x) = m^2 Q(u) \;\ge\; p^2 \lambda_1 \;>\; G T \;\ge\; \gamma^2 \lambda_*.
  \end{equation}
  \item \emph{Unseen directions above $\lambda_*$ ($u \notin \mathcal{K}$ and $Q(u) > \lambda_*$):} Because $\lambda_* = \lambda_j \le T$ for some $1 \le j \le r$, any vector $u$ with $Q(u) > \lambda_j$ has $Q(u) \ge \lambda_{j+1} \ge g_{\min}(Q, T)\, \lambda_*$. Therefore
  \begin{equation}\label{eq:higher-shell-excl}
    Q(x) = m^2 Q(u) \;\ge\; Q(u) \;\ge\; g_{\min}(Q, T)\, \lambda_* \;>\; \gamma^2 \lambda_*.
  \end{equation}
  \item \emph{Unseen directions at $\lambda_*$ ($u \notin \mathcal{K}$ and $Q(u) = \lambda_*$):} Here $Q(x) = m^2 \lambda_* \ge \lambda_*$, with equality attained at $x = w \in L_\ell$.
\end{enumerate}
Consequently, the exact first minimum of $Q$ on $L_\ell$ is $\lambda_1(L_\ell) = \lambda_*$ (and $\lambda_1(H_\ell^{\mathsf T} Q_{\mathrm{int}} H_\ell) = D_Q \lambda_*$). The vector $y$ returned by $\mathcal{O}_{\gamma\text{-}\SVP}(H_\ell^{\mathsf T} Q_{\mathrm{int}} H_\ell)$ lifts to $x = H_\ell y = m u \in L_\ell \setminus \{0\}$ satisfying $Q(x) \le \gamma^2 \lambda_*$. By the strict inequalities~\eqref{eq:known-dir-excl} and~\eqref{eq:higher-shell-excl}, neither case~(i) nor case~(ii) can occur! Hence $u = \mathrm{prim}(x)$ necessarily satisfies $u \notin \mathcal{K}$ and $Q(u) = \lambda_* \le T$ (even if $m \ge 2$ when $\gamma \ge 2$), guaranteeing progress to stage $k + 1$.

For Step~3, every nonzero lattice vector $x \in \Z^n \setminus \{0\}$ with $Q(x) \le T$ factors uniquely as $x = \varepsilon m u$ with $\varepsilon \in \{\pm 1\}$, $u \in P_{\le T}(Q) = \mathcal{K}$, and $1 \le m \le \lfloor \sqrt{T / Q(u)} \rfloor \le A := \lceil \sqrt{T / \lambda_1} \rceil$, proving exactness of $\Theta_Q^{\le T}(q)$. By Rosser's prime number bound \cite{Rosser1939} ($p_m \le m(\ln m + \ln\ln m)$ for $m \ge 6$), at every stage $k \le K$ one has $p_{\min}(k) \le O(K n + \sqrt{G} A)$ and $M_k = \operatorname{poly}(s, K + 1)$, so the largest scanned prime satisfies $p_{\max} = \operatorname{poly}(s, \sqrt{G}\, A, K + 1)$. Each stage evaluates at most $M_k \cdot n p_{\max}^2$ filters, and each queried matrix $H_\ell^{\mathsf T} Q_{\mathrm{int}} H_\ell$ has rank $n$ and entries bounded by $O(n^2 p_{\max}^2 \|Q_{\mathrm{int}}\|_\infty)$ (bit length $\operatorname{poly}(s, \log(G A + 1), \log(K + 1))$). Thus total queries and bit operations are $\operatorname{poly}(s, \sqrt{G}\, A, K + 1)$.

Finally, if $Q \in \Z^{n \times n}$ has norm-gcd $d = d(Q)$, then $\lambda_{j+1} - \lambda_j \in d \Z_{>0}$ gives $\lambda_{j+1} \ge \lambda_j + d$, so for $1 \le j \le r$ ($\lambda_j \le T$) we have $\lambda_{j+1}/\lambda_j \ge 1 + d/\lambda_j \ge 1 + d/T$, giving $g_{\min}(Q, T) \ge 1 + d/T$ unconditionally. Conversely, at $T = \lambda_1$ and $\gamma = \sqrt{\lambda_2 / \lambda_1}$, any vector $w_2 \in S_2(Q)$ satisfies $Q(w_2) = \lambda_2 = \gamma^2 \lambda_1$, so an adversarial oracle on $Q$ (and on every sublattice containing $w_2$) may legally return $w_2$, revealing zero information about $S_1(Q)$.
\end{proof}

\subsection{General Integral \texorpdfstring{$\LIP$}{LIP} via Adaptive Generating-Radius Doubling}\label{subsec:adaptive-lip}

When a rank-$n$ integral lattice $L_1 = (\Z^n, Q_1)$ is index-$1$ well-rounded ($\Z \cdot S_1(L_1) = \Z^n$), setting $T = \lambda_1(Q_1)$ in Algorithm~\ref{alg:enum-shells} immediately recovers a generating isometry-invariant finite set $S_1(L_1)$. For an arbitrary lattice $L_1$, however, $S_1(L_1)$ may span only a proper subspace (e.g., $S_1 = \{\pm e_1\}$) or generate a sublattice of finite index $> 1$, and neither $\rho_{\mathrm{gen}}(L_1)$ nor $K_{\mathrm{gen}}(L_1)$ is known in advance.

We note that the minimal integral spanning length $\rho_{\mathrm{gen}}(L)$ and the reduction from a characteristic $\Z$-generating short-vector set to isomorphism of weighted Gram graphs were previously introduced by Dutour~Sikiri\'c, Haensch, Voight, and van~Woerden \cite[eq.~(2.1.7) and~\S3.1]{DutourSikiricHaenschVoightVanWoerden2020} for computing canonical forms of positive-definite matrices via direct short-vector enumeration. Our contribution in Theorem~\ref{thm:A} is orthogonal and complementary: in Parts~(1)--(2), we show how to compute $\rho_{\mathrm{gen}}(L)$ and enumerate $P_{\le \rho_{\mathrm{gen}}(L)}(L)$ deterministically from a black-box search $\gamma$-$\SVP$ oracle below the consecutive spectral gap $\sqrt{g_{\min}}$ via modular-filtering multi-shell enumeration and overshoot-safe adaptive full-pass doubling (Lemma~\ref{lem:full-pass-doubling}), before feeding the recovered generating set into the weighted Gram-graph construction of \cite[\S3.1]{DutourSikiricHaenschVoightVanWoerden2020} to obtain explicit $\GL_n(\Z)$ isometries; and in Parts~(3)--(4), we bypass $\rho_{\mathrm{gen}}$ and exponential generating-ball blowup altogether for Construction~A and Construction~B lattices via first-shell frame extraction and trivial-hull projectors.

A subtle pitfall arises when searching adaptively for $\rho_{\mathrm{gen}}(L_1)$ by doubling a trial cutoff $T_{\mathrm{try}}$: suppose the current completed shell is $T_{\mathrm{curr}} = \lambda_j < \rho_{\mathrm{gen}}(L_1)$, and $T_{\mathrm{try}} = 2^a T_{\mathrm{curr}}$ happens to overshoot $\rho_{\mathrm{gen}}(L_1)$ so that $\lambda_{j+1} \le \rho_{\mathrm{gen}}(L_1) < \lambda_{j+2} \le T_{\mathrm{try}}$. Above $\rho_{\mathrm{gen}}(L_1)$, the consecutive spectral gap $\lambda_{j+3}/\lambda_{j+2}$ is \emph{not} bounded below by $g_{\min}(L_1, \rho_{\mathrm{gen}}(L_1))$ and may be smaller than $\gamma^2$! If an algorithm stopped at the \emph{first} unseen primitive vector returned during a filter scan at $T_{\mathrm{try}}$, a filter killing all vectors of norm $\lambda_{j+1}$ could return a vector of norm $\ge \lambda_{j+2}$, causing $T_{\mathrm{curr}}$ to jump past $\rho_{\mathrm{gen}}(L_1)$ into a regime where $\gamma < \sqrt{g_{\min}}$ fails. Lemma~\ref{lem:full-pass-doubling} shows that completing \emph{one full filter pass} at $T_{\mathrm{try}}$ and selecting the \emph{minimum} discovered norm completely prevents any shell jump.

\begin{lemma}[Exact next-shell discovery without spectral-gap overshoot]\label{lem:full-pass-doubling}
Let $Q \in \Z^{n \times n} \succ 0$ ($n \ge 2$), let $\lambda_j < \rho_{\mathrm{gen}}(Q)$ be an occupied shell, and suppose $\mathcal{K} = P_{\le \lambda_j}(Q)$ is the exact set of all primitive directions of squared norm at most $\lambda_j$. Assume $\gamma < \sqrt{g_{\min}(Q, \rho_{\mathrm{gen}}(Q))}$ and $G \ge \gamma^2$. For any trial threshold $T_{\mathrm{try}} > \lambda_j$, execute one full single-stage scan of Steps~2(a)--(d) of Algorithm~\ref{alg:enum-shells} at cutoff $T_{\mathrm{try}}$ (without breaking early on the first vector found), collecting the set $\mathcal{F}(T_{\mathrm{try}}) := \{u \notin \mathcal{K} \text{ found} : Q(u) \le T_{\mathrm{try}}\}$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item If $T_{\mathrm{try}} < \lambda_{j+1}$, then $\mathcal{F}(T_{\mathrm{try}}) = \emptyset$.
  \item If $T_{\mathrm{try}} \ge \lambda_{j+1}$, then $\mathcal{F}(T_{\mathrm{try}}) \neq \emptyset$ and $\min_{u \in \mathcal{F}(T_{\mathrm{try}})} Q(u) = \lambda_{j+1}$ \emph{regardless of whether $T_{\mathrm{try}} > \rho_{\mathrm{gen}}(Q)$}.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $\mathcal{K} = P_{\le \lambda_j}(Q)$, every primitive vector $u \notin \mathcal{K}$ satisfies $Q(u) \ge \lambda_{j+1}$. This immediately gives~(1) when $T_{\mathrm{try}} < \lambda_{j+1}$, and proves $\min_{u \in \mathcal{F}(T_{\mathrm{try}})} Q(u) \ge \lambda_{j+1}$ when $T_{\mathrm{try}} \ge \lambda_{j+1}$. For the reverse equality in~(2), assume $T_{\mathrm{try}} \ge \lambda_{j+1}$. Because $\lambda_j < \rho_{\mathrm{gen}}(Q)$ and $\rho_{\mathrm{gen}}(Q)$ is itself an occupied squared norm of $Q$, the very next occupied shell satisfies $\lambda_{j+1} \le \rho_{\mathrm{gen}}(Q)$. Fix a primitive vector $w \notin \mathcal{K}$ with $Q(w) = \lambda_{j+1} \le T_{\mathrm{try}}$. By Lemmas~\ref{lem:minor-primes} and~\ref{lem:vandermonde-filter} applied at cutoff $T_{\mathrm{try}}$, at least one surviving filter $\ell$ in the pass satisfies $w \in L_\ell$ and $\ell(v) \not\equiv 0 \pmod p$ for all $v \in \mathcal{K}$. On $L_\ell$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item Every $x = m u \in L_\ell \setminus \{0\}$ with $u \in \mathcal{K}$ has $p \mid m$, so $Q(x) \ge p^2 \lambda_1 > G T_{\mathrm{try}} \ge \gamma^2 \lambda_{j+1}$.
  \item Every $x = m u \in L_\ell \setminus \{0\}$ with $u \notin \mathcal{K}$ and $Q(u) > \lambda_{j+1}$ satisfies $Q(u) \ge \lambda_{j+2}$. Crucially, because $\lambda_{j+1} \le \rho_{\mathrm{gen}}(Q)$, the single ratio $\lambda_{j+2} / \lambda_{j+1}$ is included in the minimum~\eqref{eq:intro-gmin} defining $g_{\min}(Q, \rho_{\mathrm{gen}}(Q))$! Therefore $Q(x) \ge Q(u) \ge \lambda_{j+2} \ge g_{\min}(Q, \rho_{\mathrm{gen}}(Q))\, \lambda_{j+1} > \gamma^2 \lambda_{j+1}$.
\end{itemize}
Thus $\mathcal{O}_{\gamma\text{-}\SVP}(H_\ell^{\mathsf T} Q H_\ell)$ is forced to return a vector whose primitive normalization $u$ lies outside $\mathcal{K}$ and satisfies $Q(u) = \lambda_{j+1} \le T_{\mathrm{try}}$, so $u \in \mathcal{F}(T_{\mathrm{try}})$ and $\min_{u \in \mathcal{F}(T_{\mathrm{try}})} Q(u) = \lambda_{j+1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}, Part~\textup{(2)}]
Given $Q_1, Q_2 \in \Z^{n \times n} \succ 0$ ($n \ge 2$; $n = 1$ reduces to comparing $(Q_1)_{11} = (Q_2)_{11}$), query Step~1 of Algorithm~\ref{alg:enum-shells} on $Q_1$ and $Q_2$ to obtain $\lambda_1(Q_1)$ and $\lambda_1(Q_2)$; reject immediately if $\lambda_1(Q_1) \neq \lambda_1(Q_2)$. Otherwise initialize $\mathcal{K}_1 \leftarrow \{u_0\}$ and $T_{\mathrm{curr}} \leftarrow \lambda_1(Q_1)$, and execute the adaptive loop on $Q_1$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item Complete the current cutoff $T_{\mathrm{curr}}$ by running Step~2 of Algorithm~\ref{alg:enum-shells} on $Q_1$ at cutoff $T = T_{\mathrm{curr}}$ starting from $\mathcal{K}_1$. Since $T_{\mathrm{curr}} \le \rho_{\mathrm{gen}}(L_1)$ by induction, $g_{\min}(L_1, T_{\mathrm{curr}}) \ge g_{\min}(L_1, \rho_{\mathrm{gen}}(L_1)) > \gamma^2$, so Part~(1) guarantees $\mathcal{K}_1 = P_{\le T_{\mathrm{curr}}}(L_1)$.
  \item Compute the column Hermite Normal Form of the $n \times |\mathcal{K}_1|$ matrix with columns $\mathcal{K}_1$ \cite{KannanBachem1979,Storjohann2000}. Since every vector in $L_1$ of norm $\le T_{\mathrm{curr}}$ is an integer multiple of an element of $P_{\le T_{\mathrm{curr}}}(L_1)$, $\Z \cdot (L_1)_{\le T_{\mathrm{curr}}} = L_1$ holds if and only if $\HNF(\mathcal{K}_1) = I_n$. If $\HNF(\mathcal{K}_1) = I_n$, exit the loop with $\rho_{\mathrm{gen}}(L_1) = T_{\mathrm{curr}}$ and $\mathcal{K}_1 = P_{\le \rho_{\mathrm{gen}}(L_1)}(L_1)$.
  \item Otherwise $T_{\mathrm{curr}} = \lambda_j < \rho_{\mathrm{gen}}(L_1)$. Set $T_{\mathrm{try}} \leftarrow 2 T_{\mathrm{curr}}$ and run full single-stage passes (Lemma~\ref{lem:full-pass-doubling}), doubling $T_{\mathrm{try}} \leftarrow 2 T_{\mathrm{try}}$ whenever $\mathcal{F}(T_{\mathrm{try}}) = \emptyset$, until the first pass with $\mathcal{F}(T_{\mathrm{try}}) \neq \emptyset$. By Lemma~\ref{lem:full-pass-doubling}, this occurs at the unique power-of-two multiple satisfying $\lambda_{j+1} \le T_{\mathrm{try}} < 2 \lambda_{j+1} \le 2 \rho_{\mathrm{gen}}(L_1)$, and $T_{\mathrm{next}} := \min_{u \in \mathcal{F}(T_{\mathrm{try}})} Q_1(u)$ equals $\lambda_{j+1} \le \rho_{\mathrm{gen}}(L_1)$ exactly. Insert $\{u \in \mathcal{F}(T_{\mathrm{try}}) : Q_1(u) = T_{\mathrm{next}}\}$ into $\mathcal{K}_1$, set $T_{\mathrm{curr}} \leftarrow T_{\mathrm{next}}$, and return to~(1).
\end{enumerate}
Throughout the loop on $Q_1$, $T_{\mathrm{try}} < 2 \rho_{\mathrm{gen}}(L_1)$, the number of distinct shells visited is at most $K_{\mathrm{gen}}(L_1)$, and the total number of empty doubling passes across all shells telescopes to $\sum_j \lfloor \log_2(\lambda_{j+1}/\lambda_j) \rfloor + O(K_{\mathrm{gen}}(L_1)) \le 2 \log_2 A_{\mathrm{gen}}(L_1) + O(K_{\mathrm{gen}}(L_1))$, yielding total query and bit complexity $\operatorname{poly}(s, \sqrt{G}\, A_{\mathrm{gen}}(L_1), K_{\mathrm{gen}}(L_1) + 1)$.

Next, run Algorithm~\ref{alg:enum-shells} on $Q_2$ at the \emph{known} fixed cutoff $T = \rho_{\mathrm{gen}}(L_1)$, aborting and outputting ``not isometric'' if $|\mathcal{K}_2|$ ever exceeds $K_{\mathrm{gen}}(L_1)$ during execution. Reject if at termination $|\mathcal{K}_2| \neq K_{\mathrm{gen}}(L_1)$ or $\HNF(\mathcal{K}_2) \neq I_n$. Otherwise both $V_1 := \{\pm u : u \in \mathcal{K}_1\}$ and $V_2 := \{\pm u : u \in \mathcal{K}_2\}$ have size $2 K_{\mathrm{gen}}(L_1)$ and generate $\Z^n$ over $\Z$. Following the weighted Gram-graph construction of Dutour~Sikiri\'c, Haensch, Voight, and van~Woerden \cite[\S3.1]{DutourSikiricHaenschVoightVanWoerden2020}, form the complete colored graphs $\Gamma_1, \Gamma_2$ on vertex sets $V_1, V_2$ with vertex color $c_i(v) := Q_i(v) \in \Z$ and symmetric edge color $c_i(u, v) := u^{\mathsf T} Q_i v \in \Z$:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $U \in \GL_n(\Z)$ satisfies $U^{\mathsf T} Q_2 U = Q_1$, then $U$ maps primitive vectors of $Q_1$-norm $\le \rho_{\mathrm{gen}}(L_1)$ bijectively onto primitive vectors of $Q_2$-norm $\le \rho_{\mathrm{gen}}(L_1)$ while preserving all Gram inner products, inducing a color-preserving graph isomorphism $\psi_U \colon \Gamma_1 \xrightarrow{\sim} \Gamma_2$.
  \item Conversely, let $\psi \colon V_1 \xrightarrow{\sim} V_2$ be any color-preserving graph isomorphism. Because $\Z \cdot V_1 = \Z^n$, we can extract in polynomial time $n$ $\Q$-linearly independent vectors $u_1, \dots, u_n \in V_1$ and define the unique $\R$-linear map $\phi \colon \R^n \to \R^n$ satisfying $\phi(u_r) = \psi(u_r)$ ($1 \le r \le n$). Since $\langle \psi(u_r), \psi(u_{r'}) \rangle_{Q_2} = \langle u_r, u_{r'} \rangle_{Q_1}$ for all $1 \le r, r' \le n$ and $Q_1 \succ 0$, $\phi$ is a linear isometry ($M_\phi^{\mathsf T} Q_2 M_\phi = Q_1$). Moreover, for every vector $v = \sum_{r=1}^n \alpha_r u_r \in V_1$ ($\alpha_r \in \Q$), expanding the squared $Q_2$-distance between $\phi(v)$ and $\psi(v)$ gives
  \[
    \|\phi(v) - \psi(v)\|_{Q_2}^2 = \|v\|_{Q_1}^2 + \|\psi(v)\|_{Q_2}^2 - 2\sum_{r=1}^n \alpha_r \langle \psi(u_r), \psi(v) \rangle_{Q_2} = 2\|v\|_{Q_1}^2 - 2\sum_{r=1}^n \alpha_r \langle u_r, v \rangle_{Q_1} = 0,
  \]
  forcing $\phi(v) = \psi(v)$ for every $v \in V_1$! Hence $M_\phi(\Z^n) = M_\phi(\Z \cdot V_1) = \Z \cdot \psi(V_1) = \Z \cdot V_2 = \Z^n$, which proves $U := M_\phi \in \GL_n(\Z)$ is an exact integral lattice isometry (explicitly recovered as $U = [\psi(u_1) \mid \cdots \mid \psi(u_n)] [u_1 \mid \cdots \mid u_n]^{-1} \in \GL_n(\Z)$).
\end{itemize}
Encoding the at most $2 K_{\mathrm{gen}} + \binom{2 K_{\mathrm{gen}}}{2} \le 2 K_{\mathrm{gen}}^2$ distinct integer colors via standard binary tree/bit-gadget attachments reduces colored isomorphism $\Gamma_1 \cong \Gamma_2$ in deterministic polynomial time to ordinary Graph Isomorphism on $\operatorname{poly}(K_{\mathrm{gen}}, \log K_{\mathrm{gen}})$ vertices \cite{Babai1979,Babai2016}. The gap-free bound $g_{\min}(L, \rho_{\mathrm{gen}}(L)) \ge 1 + d(L)/\rho_{\mathrm{gen}}(L)$ holds by Part~(1), completing Part~(2).
\end{proof}

\subsection{Construction A and Construction B Frame Extraction, \texorpdfstring{$D_4$}{D4} Triality, and Mod-\texorpdfstring{$4$}{4} Sign Alignment}\label{subsec:constr-ab}

For Construction A and Construction B lattices of high code dimension $k = \Theta(N)$, $K_{\mathrm{gen}}$ is exponential in $N$ ($\rho_{\mathrm{gen}}$ must reach lifted codewords, of which up to $p^k$ cosets exist), rendering Part~(2) exponential if applied blindly up to $\rho_{\mathrm{gen}}$. Part~(3) of Theorem~\ref{thm:A} bypasses $\rho_{\mathrm{gen}}$ altogether by extracting the ambient orthogonal frame directly from the polynomial-size first shell $S_1(L)$ ($|S_1| = 2 N$ for Construction A; $|S_1| = 2 N(N-1)$ for Construction B) and inverting that frame to recover the underlying linear code.

We first situate Part~(3) relative to prior structural, cryptanalytic, and complexity-theoretic work on Construction~A and Construction~B lattices. For \emph{doubly-even} binary codes $C, D \subseteq \F_2^N$ ($\mathrm{wt}_H(c) \in 4\Z$), Shimakura \cite[Proposition~2.4 and Theorem~2.7]{Shimakura2012} established complete structural classifications of the corresponding rescaled binary Construction~A and Construction~B even lattices $L(C)$ and $L^+(C)$ with no minimum-distance hypothesis: $L(C) \cong L(D) \iff C \cong D$ unconditionally (Proposition~2.4, via Weyl-group transitivity on norm-$2$ orthogonal frames; cf.\ \cite[Ch.~18, Prop.~4]{ConwaySloane1999}), and $L^+(C) \cong L^+(D)$ if and only if either $C \cong D$ or $C, D$ are the two inequivalent doubly-even self-dual binary codes of length $16$ ($e_8^2$ and $d_{16}^+$, which have $d_H = 4 \le 8$; Theorem~2.7). In lattice cryptanalysis, Ducas and Gibbons \cite{DucasGibbons2023} introduced the lattice $s$-hull operator $\mathcal{H}_s(L) := L \cap s L^*$ (an isometry-invariant sublattice computable in polynomial time from any basis of $L$). For a Construction~A lattice $\Lambda_A(C)$, the dual satisfies $\Lambda_A(C)^* = \frac{1}{p}\Lambda_A(C^\perp)$, so the $p$-hull is $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C \cap C^\perp)$. Ducas and Gibbons showed that while the $s$-hull does not yield an arithmetic distinguisher (its genus is predictable), geometric $s$-hull attacks halve the exponent in the attack cost for certain Construction~A lattices (refuting general $\LIP$ hardness conjectures and motivating unimodular lattices), and that when $C$ has \emph{trivial hull} ($C \cap C^\perp = \{0\}$, i.e., $C$ is LCD), $\mathcal{H}_p(\Lambda_A(C)) = p\Z^N$ isolates the ambient hypercubic lattice with \emph{no} minimum-distance assumption, reducing trivial-hull Construction~A $\LIP$ in polynomial time to $\Z$-$\LIP$ together with trivial-hull code equivalence / Graph Isomorphism. In the computational complexity literature over arbitrary prime fields $\F_p$, Bennett and Win \cite[Theorem~5.1]{BennettWin2025} established the \emph{forward} deterministic polynomial-time reduction $\SPEP_{\F_p} \le_p \LIP$ via Construction~A under the minimum-distance hypothesis $d_H(C) > p^2$ (showing $\Lambda_A(C_1) \cong \Lambda_A(C_2) \iff C_1 \equiv_{\SPEP} C_2$ from the rigidity of the minimum shell $\{\pm p e_j\}_{j=1}^N$, generalizing Regev's $p = 2$ argument).

Our contribution in Part~(3) differs sharply in assumptions, oracle model, and scope from \cite{DucasGibbons2023} (as well as \cite{Shimakura2012,BennettWin2025}). Specifically: \textup{(i)} when $C$ is self-orthogonal or self-dual ($C \subseteq C^\perp$), the $p$-hull of \cite{DucasGibbons2023} satisfies $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C)$ and yields \emph{no} sublattice reduction, whereas Part~(3a) imposes \emph{no} hull restriction—requiring instead $d_H(C) > p^2$ and a black-box search $\gamma$-$\SVP$ oracle below the sharp spectral-gap threshold $\gamma < \sqrt{\min(2, d_H(C)/p^2)}$—to establish the reverse $\PP^{\gamma\text{-}\SVP}$ reduction $\LIP(\Lambda_A(C_1), \Lambda_A(C_2)) \le_{\PP^{\gamma\text{-}\SVP}} \SPEP_{\F_p}(C_1, C_2)$ with explicit $\GL_N(\Z)$ witness recovery $U = M_2^{-1}\Sigma M_1$; and \textup{(ii)} Part~(3b) extends this reverse $\PP^{\gamma\text{-}\SVP}$ equivalence to Construction~B lattices $\Lambda_B(C)$ of arbitrary-hull \emph{even} (not necessarily doubly-even) binary codes ($N \ge 5$, $d_H(C) > 8$), which are not treated in \cite{DucasGibbons2023} and require $D_N$ common-neighbor root recovery (sharp at $N = 5$ due to $D_4$ triality at $N = 4$) and $\F_2$-linear mod-$4$ frame sign alignment.

We next establish the combinatorial $D_N$ common-neighbor lemma and the $N = 4$ triality barrier, followed by our $\F_2$-linear mod-$4$ frame sign-alignment lemma—which is indispensable for producing integral $\GL_N(\Z)$ witnesses in Construction B.

\begin{lemma}[Combinatorial $D_N$ frame recovery and the $N = 4$ triality obstruction]\label{lem:dn-common-neighbors}
Let $N \ge 4$ and let $\mathcal{R}_N := S_1(2 D_N) = \{\pm 2 e_i \pm 2 e_j : 1 \le i < j \le N\} \subset \Z^N$ be the set of $2 N(N - 1)$ norm-$8$ vectors of $2 D_N$ under the standard Euclidean inner product. For any orthogonal pair $r, s \in \mathcal{R}_N$ ($\langle r, s \rangle = 0$), define its common-$4$-neighbor count
\[
  \mathrm{cn}(r, s) := \bigl|\bigl\{t \in \mathcal{R}_N : \langle r, t \rangle = 4 \;\text{ and }\; \langle s, t \rangle = 4\bigr\}\bigr|.
\]
Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item Every orthogonal pair $r, s \in \mathcal{R}_N$ falls into one of two geometric types:
  \begin{itemize}[leftmargin=1.8em,itemsep=1pt]
    \item \emph{Collinear-sum (same-support) pairs} $\{r, s\} = \{2\varepsilon_i e_i + 2\varepsilon_j e_j,\; 2\varepsilon_i e_i - 2\varepsilon_j e_j\}$ ($i \neq j$, $\varepsilon_i, \varepsilon_j \in \{\pm 1\}$), for which $(r + s)/2 = 2\varepsilon_i e_i$ is an ambient frame vector and $\mathrm{cn}(r, s) = 2(N - 2)$;
    \item \emph{Disjoint-support pairs} $\operatorname{supp}(r) \cap \operatorname{supp}(s) = \emptyset$, for which $(r + s)/2 = \varepsilon_i e_i + \varepsilon_j e_j + \varepsilon_k e_k + \varepsilon_l e_l$ has support size $4$ (squared norm $4$) and $\mathrm{cn}(r, s) = 4$.
  \end{itemize}
  \item Consequently, for every $N \ge 5$, one has $2(N - 2) \ge 6 > 4$, so
  \begin{equation}\label{eq:dn-frame-formula}
    \Bigl\{\frac{r + s}{2} : r, s \in \mathcal{R}_N,\; \langle r, s \rangle = 0,\; \mathrm{cn}(r, s) = 2(N - 2)\Bigr\} \;=\; \{\pm 2 e_1, \dots, \pm 2 e_N\},
  \end{equation}
  uniquely recovering the ambient coordinate frame in $O(N^4)$ arithmetic operations from the inner-product table of $\mathcal{R}_N$.
  \item \textup{(Sharpness at $N = 4$: $D_4$ Triality.)} At $N = 4$, $2(N - 2) = 4$ ties identically with the disjoint-support count $4$, and the half-sums of $\mathrm{cn} = 4$ orthogonal pairs partition into \emph{three} indistinguishable $4$-axis orthogonal frames of norm-$4$ vectors:
  \[
    \mathcal{F}_{\mathrm{std}} = \{\pm 2 e_j\}_{j=1}^4, \quad
    \mathcal{F}_+ = \Bigl\{\sum_{j=1}^4 \varepsilon_j e_j : \prod_{j=1}^4 \varepsilon_j = +1\Bigr\}, \quad
    \mathcal{F}_- = \Bigl\{\sum_{j=1}^4 \varepsilon_j e_j : \prod_{j=1}^4 \varepsilon_j = -1\Bigr\},
  \]
  which are transitively permuted by the outer triality group $\Aut(2 D_4) / B_4 \cong S_3$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $r, s \in \mathcal{R}_N$ satisfy $\langle r, s \rangle = 0$. Since each element of $\mathcal{R}_N$ has exactly two nonzero coordinates (each $\pm 2$), $|\operatorname{supp}(r) \cap \operatorname{supp}(s)| \in \{0, 1, 2\}$. If $|\operatorname{supp}(r) \cap \operatorname{supp}(s)| = 1$, say $\operatorname{supp}(r) \cap \operatorname{supp}(s) = \{i\}$, then $\langle r, s \rangle = r_i s_i = \pm 4 \neq 0$, impossible.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $|\operatorname{supp}(r) \cap \operatorname{supp}(s)| = 2$, say $\operatorname{supp}(r) = \operatorname{supp}(s) = \{i, j\}$, then $\langle r, s \rangle = r_i s_i + r_j s_j = 0$ forces $r_i = s_i = 2\varepsilon_i$ and $r_j = -s_j = 2\varepsilon_j$ (after swapping $i \leftrightarrow j$ if $r_i = -s_i$). Then $(r + s)/2 = 2\varepsilon_i e_i$. A vector $t \in \mathcal{R}_N$ satisfies $\langle r, t \rangle = \langle s, t \rangle = 4$ if and only if $\langle (r+s)/2, t \rangle = 4$ and $\langle (r-s)/2, t \rangle = 0$, i.e., $t_i = 2\varepsilon_i$ and $t_j = 0$, which leaves $N - 2$ choices for the second support index $k \in \{1, \dots, N\} \setminus \{i, j\}$ and $2$ choices for $t_k \in \{\pm 2\}$, giving $\mathrm{cn}(r, s) = 2(N - 2)$.
  \item If $|\operatorname{supp}(r) \cap \operatorname{supp}(s)| = 0$, write $r = 2\varepsilon_i e_i + 2\varepsilon_j e_j$ and $s = 2\varepsilon_k e_k + 2\varepsilon_l e_l$ with $\{i, j\} \cap \{k, l\} = \emptyset$. For $t \in \mathcal{R}_N$ (support size $2$), $\langle r, t \rangle = 4$ requires $t$ to agree in sign with $r$ on \emph{one} index in $\{i, j\}$ and vanish on the other, while $\langle s, t \rangle = 4$ requires $t$ to agree in sign with $s$ on \emph{one} index in $\{k, l\}$ and vanish on the other. There are $2 \times 2 = 4$ such vectors $t = 2\varepsilon_a e_a + 2\varepsilon_b e_b$ ($a \in \{i, j\}$, $b \in \{k, l\}$), giving $\mathrm{cn}(r, s) = 4$.
\end{itemize}
This proves~(1) and~(2). At $N = 4$, the $16$ half-sums $\sum_{j=1}^4 \varepsilon_j e_j$ ($\varepsilon_j \in \{\pm 1\}$) split by $\prod_j \varepsilon_j = +1$ (8 vectors, 4 orthogonal axes $\mathcal{F}_+$) and $\prod_j \varepsilon_j = -1$ (8 vectors, 4 orthogonal axes $\mathcal{F}_-$); the half-Hadamard orthogonal matrix $H_4 = \frac{1}{2}\bigl(\begin{smallmatrix}1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1\end{smallmatrix}\bigr) \in \Orth(4, \R)$ preserves $2 D_4$ while mapping $\mathcal{F}_{\mathrm{std}} \leftrightarrow \mathcal{F}_+$ \cite{ConwaySloane1999,BourbakiLie456}, proving~(3).
\end{proof}

Next we resolve the mod-$4$ frame sign obstruction in Construction B. Suppose $L = O \Lambda_B(C)$ ($O \in \Orth(N, \R)$) is presented by an integer basis $B \in \R^{N \times N}$ with Gram matrix $Q = B^{\mathsf T} B \in \Z^{N \times N}$, where $N \ge 5$ and $C \subseteq \F_2^N$ is an even code with $d_H(C) > 8$. Applying Lemma~\ref{lem:dn-common-neighbors}(2) in the basis coordinates of $B$ produces $N$ antipodal pairs $\{\pm f_1\}, \dots, \{\pm f_N\} \subset \frac{1}{2}\Z^N$ such that choosing \emph{one} representative $f_j^{(0)}$ per pair gives $C_{\mathrm{frame}}^{(0)} = [f_1^{(0)} \mid \cdots \mid f_N^{(0)}] \in \frac{1}{2}\Z^{N \times N}$ satisfying
\[
  B C_{\mathrm{frame}}^{(0)} = 2 O \operatorname{diag}(\varepsilon_1, \dots, \varepsilon_N) P_\pi
\]
for an unknown sign tuple $\varepsilon \in \{\pm 1\}^N$ and an unsigned permutation matrix $P_\pi \in S_N$. Notice what happens if we form $M^{(0)} := 2 (C_{\mathrm{frame}}^{(0)})^{-1} = P_\pi^{\mathsf T} \operatorname{diag}(\varepsilon) O^{\mathsf T} B \in \Z^{N \times N}$ without aligning $\varepsilon$: while $M^{(0)} \bmod 2 = P_\pi^{\mathsf T} (O^{\mathsf T} B \bmod 2)$ already has column space $P_\pi^{\mathsf T} C$ over $\F_2$, flipping a single sign $\varepsilon_i = -1$ on an odd entry of a lifted codeword $z \in \Lambda_B(C)$ changes $\sum_j z_j \pmod 4$ by $-2 z_i \equiv 2 \pmod 4$, moving the columns of $M^{(0)}$ \emph{outside} $\Lambda_B(P_\pi^{\mathsf T} C)$ and causing naive witness formulas $M_2^{-1} \Sigma M_1$ to fail integrality! Lemma~\ref{lem:mod4-sign-align} corrects the frame signs in deterministic $O(N^3)$ time.

\begin{lemma}[$\F_2$-Linear Mod-$4$ Frame Sign Alignment for Construction B]\label{lem:mod4-sign-align}
Let $C \subseteq \F_2^N$ be an even binary linear code and let $M^{(0)} = P_\pi^{\mathsf T} \operatorname{diag}(\varepsilon_1, \dots, \varepsilon_N) O^{\mathsf T} B \in \Z^{N \times N}$ be obtained from an arbitrary initial sign choice $C_{\mathrm{frame}}^{(0)}$ on the $N$ recovered frame axes of $L = O \Lambda_B(C)$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item Every column $m_r^{(0)}$ ($1 \le r \le N$) of $M^{(0)}$ has even coordinate sum $\sum_{i=1}^N m_{i, r}^{(0)} \equiv 0 \pmod 2$, so the defect vector $b \in \F_2^N$ with entries $b_r := \bigl(\frac{1}{2} \sum_{i=1}^N m_{i, r}^{(0)}\bigr) \bmod 2$ is well-defined.
  \item The $N \times N$ linear system over $\F_2$
  \begin{equation}\label{eq:mod4-f2-sys}
    \bigl(M^{(0)} \bmod 2\bigr)^{\mathsf T} s \;=\; b \qquad (s \in \F_2^N)
  \end{equation}
  is always consistent. Moreover, for \emph{any} solution $s = (s_1, \dots, s_N)^{\mathsf T} \in \F_2^N$ of~\eqref{eq:mod4-f2-sys} (found by Gaussian elimination over $\F_2$ in $O(N^3)$ operations), setting $D_s := \operatorname{diag}((-1)^{s_1}, \dots, (-1)^{s_N})$, $C_{\mathrm{frame}} := C_{\mathrm{frame}}^{(0)} D_s$, and $M := 2 C_{\mathrm{frame}}^{-1} = D_s M^{(0)} \in \Z^{N \times N}$ guarantees that the columns of $M$ form an \emph{exact $\Z$-basis} of $\Lambda_B(P_\pi^{\mathsf T} C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\tilde{B} := P_\pi^{\mathsf T} O^{\mathsf T} B \in \Z^{N \times N}$. Because the columns of $O^{\mathsf T} B$ form a $\Z$-basis of $\Lambda_B(C)$ and $P_\pi^{\mathsf T} \in S_N$ is an unsigned permutation (preserving coordinate sums identically), the columns $\tilde{b}_1, \dots, \tilde{b}_N$ of $\tilde{B}$ form a $\Z$-basis of $\Lambda_B(P_\pi^{\mathsf T} C)$ and satisfy $\sum_{i=1}^N \tilde{b}_{i, r} \equiv 0 \pmod 4$ for every $1 \le r \le N$. Write the permuted unknown sign tuple $P_\pi^{\mathsf T} \varepsilon \in \{\pm 1\}^N$ as $((-1)^{s_1^*}, \dots, (-1)^{s_N^*})$ with $s^* \in \F_2^N$, so $M^{(0)} = \operatorname{diag}((-1)^{s^*}) \tilde{B}$, i.e., $m_{i, r}^{(0)} = (-1)^{s_i^*} \tilde{b}_{i, r}$.

Since $(-1)^{s_i^*} \equiv 1 \pmod 2$, we have $\sum_{i=1}^N m_{i, r}^{(0)} \equiv \sum_{i=1}^N \tilde{b}_{i, r} \equiv 0 \pmod 2$, proving~(1). Furthermore, using $1 - (-1)^{s_i^*} = 2 s_i^*$ ($s_i^* \in \{0, 1\}$), we compute modulo $4$:
\[
  \sum_{i=1}^N m_{i, r}^{(0)} = \sum_{i=1}^N \tilde{b}_{i, r} - 2 \sum_{i=1}^N s_i^* \tilde{b}_{i, r} \equiv -2 \sum_{i=1}^N s_i^* \bigl(m_{i, r}^{(0)} \bmod 2\bigr) \equiv 2 \sum_{i=1}^N s_i^* \bigl(m_{i, r}^{(0)} \bmod 2\bigr) \pmod 4.
\]
Dividing by $2$ shows that $s = s^* \in \F_2^N$ solves~\eqref{eq:mod4-f2-sys}, so~\eqref{eq:mod4-f2-sys} is always consistent. Now let $s \in \F_2^N$ be \emph{any} solution of~\eqref{eq:mod4-f2-sys}, and set $M = D_s M^{(0)}$. By the exact same calculation, for every $1 \le r \le N$:
\[
  \sum_{i=1}^N m_{i, r} = \sum_{i=1}^N (-1)^{s_i} m_{i, r}^{(0)} \equiv \sum_{i=1}^N m_{i, r}^{(0)} + 2 \sum_{i=1}^N s_i \bigl(m_{i, r}^{(0)} \bmod 2\bigr) \equiv 2 b_r + 2 b_r \equiv 0 \pmod 4,
\]
and $(m_r \bmod 2) = (m_r^{(0)} \bmod 2) = (\tilde{b}_r \bmod 2) \in P_\pi^{\mathsf T} C$. Hence every column of $M$ lies inside $\Lambda_B(P_\pi^{\mathsf T} C)$! Finally, $|\det(M)| = |\det(D_s)| \cdot |\det(M^{(0)})| = |\det(\tilde{B})| = \covol(\Lambda_B(P_\pi^{\mathsf T} C))$, and since $M(\Z^N) \subseteq \Lambda_B(P_\pi^{\mathsf T} C)$ have equal nonzero finite covolume in $\Z^N$, we conclude $M(\Z^N) = \Lambda_B(P_\pi^{\mathsf T} C)$ identically.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}, Part~\textup{(3)}]
\textbf{(a) Construction A ($d_H(C) > p^2$).} Every nonzero vector in $p \Z^N$ has squared Euclidean norm $\ge p^2$, with equality if and only if $z = \pm p e_j$ ($1 \le j \le N$; $K_1 = N$) and next squared norm in $p \Z^N$ equal to $2 p^2$. Every $z \in \Lambda_A(C) \setminus p \Z^N$ reduces modulo $p$ to a nonzero codeword $c \in C \setminus \{0\}$, so $z$ has at least $d_H(C)$ nonzero integer coordinates and $\|z\|_2^2 \ge d_H(C) > p^2$. Hence $S_1(\Lambda_A(C)) = \{\pm p e_1, \dots, \pm p e_N\}$ and $\lambda_2(\Lambda_A(C)) \ge \min(2 p^2, d_H(C))$, yielding $g(\Lambda_A(C)) \ge \min(2, d_H(C)/p^2) > 1$.

Given any basis $B$ of $L = O \Lambda_A(C)$ ($O \in \Orth(N, \R)$) with Gram matrix $Q = B^{\mathsf T} B \in \Z^{N \times N}$ and $\gamma < \sqrt{\min(2, d_H(C)/p^2)}$, run Algorithm~\ref{alg:enum-shells} at $T = \lambda_1(Q) = p^2$ ($A = 1$, $K = N$) in deterministic $\operatorname{poly}(s, N)$ oracle calls to obtain the $N$ canonical primitive representatives $c_1, \dots, c_N \in \Z^N$ of $S_1(Q)$. Forming $C_{\mathrm{frame}} = [c_1 \mid \cdots \mid c_N] \in \Z^{N \times N}$, we have $B C_{\mathrm{frame}} = p O \Pi$ for some signed permutation $\Pi \in B_N$. Thus $M := p C_{\mathrm{frame}}^{-1} = \Pi^{\mathsf T} O^{\mathsf T} B$ has columns forming a $\Z$-basis of $\Pi^{\mathsf T} \Lambda_A(C) = \Lambda_A(\Pi^{\mathsf T} C) \subseteq \Z^N$, so $M \in \Z^{N \times N}$ is integral and $C_{\mathrm{rec}} := \mathrm{colspace}_{\F_p}(M \bmod p) = \Pi^{\mathsf T} C$ is signed-permutation equivalent to $C$ (with generator matrix obtained by row-reducing $M^{\mathsf T} \bmod p$).

For two Construction A lattices $L_1, L_2$ with Gram matrices $Q_1, Q_2$, extract $(C_{\mathrm{frame}, i}, M_i, C_{\mathrm{rec}, i})$ ($i = 1, 2$). Because any Euclidean isometry $\Lambda_A(C_{\mathrm{rec}, 1}) \xrightarrow{\sim} \Lambda_A(C_{\mathrm{rec}, 2})$ maps $S_1 = \{\pm p e_j\}$ onto $\{\pm p e_j\}$, it belongs to $B_N$; hence $L_1 \cong L_2 \iff \exists \Sigma \in B_N : \Sigma(C_{\mathrm{rec}, 1}) = C_{\mathrm{rec}, 2}$. Moreover, if $\Sigma \in B_N$ satisfies $\Sigma(C_{\mathrm{rec}, 1}) = C_{\mathrm{rec}, 2}$, then $\Sigma \Lambda_A(C_{\mathrm{rec}, 1}) = \Lambda_A(C_{\mathrm{rec}, 2})$, i.e., $\Sigma M_1(\Z^N) = M_2(\Z^N)$, so $U := M_2^{-1} \Sigma M_1 \in \GL_N(\Z)$ satisfies
\[
  U^{\mathsf T} Q_2 U = M_1^{\mathsf T} \Sigma^{\mathsf T} M_2^{-\mathsf T} (M_2^{\mathsf T} M_2) M_2^{-1} \Sigma M_1 = M_1^{\mathsf T} \Sigma^{\mathsf T} \Sigma M_1 = M_1^{\mathsf T} M_1 = Q_1.
\]
In the forward direction ($\SPEP_{\F_p} \le_p \LIP$), as established by Bennett and Win \cite[Theorem~5.1]{BennettWin2025}, given $\SPEP_{\F_p}$ instances $(C_1, C_2)$ with $d_H(C_i) > p^2$, one constructs explicit HNF $\Z$-bases $B_1, B_2$ of $\Lambda_A(C_1), \Lambda_A(C_2)$ in polynomial time; any $U \in \GL_N(\Z)$ with $U^{\mathsf T} (B_2^{\mathsf T} B_2) U = B_1^{\mathsf T} B_1$ gives $\Sigma := B_2 U B_1^{-1} \in B_N$ satisfying $\Sigma(C_1) = C_2$. Sharpness at $\gamma = \sqrt{\min(2, d_H(C)/p^2)}$ holds because at equality an adversarial oracle may return either $p e_1 + p e_2$ (norm $2 p^2$) or a minimum-weight $\{0, \pm 1\}$-lift of $c \in C \setminus \{0\}$ (norm $d_H(C)$ when $p = 2$, or $\{0, \dots, \pm(p-1)\}$-lift attaining $d_H(C)$ for binary-supported codewords).

\textbf{(b) Construction B ($N \ge 5$, even $C \subseteq \F_2^N$, $d_H(C) > 8$).} Because $C$ is even, every $c \in C$ of even weight $w$ lifts to a $\{0, \pm 1\}^N$-vector $z$ with $w/2$ coordinates $+1$ and $w/2$ coordinates $-1$, satisfying $\sum_j z_j = 0 \equiv 0 \pmod 4$ and $z \bmod 2 = c$; hence $\Lambda_B(C) \bmod 2 = C$. Every nonzero vector in $\Lambda_B(C) \cap 2 \Z^N = 2 D_N$ has squared norm $\ge 8$ (attained precisely on $\mathcal{R}_N = \{\pm 2 e_i \pm 2 e_j\}$, $K_1 = N(N-1)$, with next norm $16$ in $2 D_N$ at $\pm 4 e_j$ and $\pm 2 e_1 \pm 2 e_2 \pm 2 e_3 \pm 2 e_4$), while every $z \in \Lambda_B(C) \setminus 2 \Z^N$ satisfies $\|z\|_2^2 \ge \mathrm{wt}_H(z \bmod 2) \ge d_H(C) > 8$. Thus $S_1(\Lambda_B(C)) = \mathcal{R}_N$ and $g(\Lambda_B(C)) \ge \min(2, d_H(C)/8) > 1$.

Given $Q = B^{\mathsf T} B$ for $L \cong \Lambda_B(C)$ and $\gamma < \sqrt{\min(2, d_H(C)/8)}$, Algorithm~\ref{alg:enum-shells} at $T = 8$ ($A = 1$, $K = N(N-1)$) recovers $S_1(Q)$ in $\operatorname{poly}(s, N)$ queries. Because $N \ge 5$, Lemma~\ref{lem:dn-common-neighbors}(2) applied to the inner products $r^{\mathsf T} Q s$ of $S_1(Q)$ extracts $C_{\mathrm{frame}}^{(0)} \in \frac{1}{2}\Z^{N \times N}$ in $O(N^4)$ time, and Lemma~\ref{lem:mod4-sign-align} solves~\eqref{eq:mod4-f2-sys} in $O(N^3)$ time to produce $C_{\mathrm{frame}} = C_{\mathrm{frame}}^{(0)} D_s$ and $M = 2 C_{\mathrm{frame}}^{-1} \in \Z^{N \times N}$ whose columns form an \emph{exact $\Z$-basis} of $\Lambda_B(C_{\mathrm{rec}})$, where $C_{\mathrm{rec}} = P_\pi^{\mathsf T} C = \mathrm{colspace}_{\F_2}(M \bmod 2)$.

For two lattices $L_1, L_2$, extract aligned pairs $(M_1, C_{\mathrm{rec}, 1})$ and $(M_2, C_{\mathrm{rec}, 2})$. Any isometry $\Phi \colon \Lambda_B(C_{\mathrm{rec}, 1}) \xrightarrow{\sim} \Lambda_B(C_{\mathrm{rec}, 2})$ preserves $S_1 = \mathcal{R}_N$, hence lies in $\Aut(2 D_N) = B_N$ ($N \ge 5$, Conway--Sloane \cite[Ch.~4]{ConwaySloane1999}); reducing modulo $2$ (where $\{\pm 1\}^N$ acts trivially!) forces the underlying unsigned permutation $P_\sigma \in S_N$ of $\Phi$ to satisfy $P_\sigma(C_{\mathrm{rec}, 1}) = C_{\mathrm{rec}, 2}$. Conversely, any unsigned permutation $\Sigma \in S_N$ with $\Sigma(C_{\mathrm{rec}, 1}) = C_{\mathrm{rec}, 2}$ preserves $\sum_j z_j \bmod 4$ identically, hence maps $\Lambda_B(C_{\mathrm{rec}, 1}) = M_1(\Z^N)$ bijectively onto $\Lambda_B(C_{\mathrm{rec}, 2}) = M_2(\Z^N)$! Because $M_1, M_2$ were mod-$4$ sign-aligned by Lemma~\ref{lem:mod4-sign-align}, $U := M_2^{-1} \Sigma M_1$ is strictly integral ($U \in \GL_N(\Z)$) and satisfies $U^{\mathsf T} Q_2 U = Q_1$. The reverse reduction from $\PEP_{\F_2}$ ($N \ge 5$, even $C_i$, $d_H(C_i) > 8$) to $\LIP$ and black-box sharpness at $\gamma = \sqrt{\min(2, d_H(C)/8)}$ follow identically to Construction A.
\end{proof}

\subsection{Trivial-Hull Orthogonal Projectors and \texorpdfstring{$\QuasiP^{\gamma\text{-}\SVP}$}{QuasiP\^{}\{gamma-SVP\}} Collapse}\label{subsec:trivial-hull}

In general, $\PEP_{\F_p}$ and $\SPEP_{\F_p}$ can be as hard as Graph Isomorphism on self-dual codes \cite{PetrankRoth1997,SendrierSimos2013,Dorabella2023}. When $C \cap C^\perp = \{0\}$ (linear complementary dual, or LCD, codes), Bardet, Otmani, and Saeed-Taha \cite[Theorems~4--5]{BardetOtmaniSaeedTaha2019} proved that the canonical orthogonal projector $P_C = G^{\mathsf T}(G G^{\mathsf T})^{-1} G$ deterministically reduces \emph{unsigned} permutation code equivalence ($\PEP_{\F_q}$, acting by $S_N$) to weighted Graph Isomorphism (and hence into $\QuasiP$ via Babai's algorithm \cite{Babai2016}). In the lattice setting, Ducas and Gibbons \cite{DucasGibbons2023} earlier showed that for Construction~A lattices $\Lambda_A(C)$ built from trivial-hull (LCD) codes, the polynomial-time computable $p$-hull $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C) \cap p\Lambda_A(C)^* = \Lambda_A(C \cap C^\perp) = p\Z^N$ isolates the ambient hypercubic lattice with \emph{no} minimum-distance assumption ($d_H(C) > p^2$ is not required), reducing trivial-hull Construction~A $\LIP$ in polynomial time to $\Z$-$\LIP$ (solving $\LIP$ on $\Z^N$) together with trivial-hull code equivalence / Graph Isomorphism.

Part~(4) of Theorem~\ref{thm:A} complements \cite{DucasGibbons2023} and extends \cite{BardetOtmaniSaeedTaha2019} in three specific ways: first, we extend the unsigned projector graph reduction of \cite{BardetOtmaniSaeedTaha2019} from $S_N$ to \emph{signed}-permutation equivalence $\SPEP_{\F_p}$ under the hyperoctahedral group $B_N = \{\pm 1\}^N \rtimes S_N$ for odd primes $p \ge 3$ via a $2N$-vertex antipodal double-cover graph $\Gamma_{\pm}(P_i)$; second, we replace the $\Z$-$\LIP$ oracle of \cite{DucasGibbons2023} with an explicit deterministic search $\gamma$-$\SVP$ oracle at sharp spectral-gap thresholds (obtaining unconditional $\QuasiP^{\gamma\text{-}\SVP}$ membership and explicit $\GL_N(\Z)$ witness recovery); and third, we cover trivial-hull even binary \emph{Construction~B} lattices ($N \ge 5$, $d_H(C) > 8$), where $\Lambda_B(C) \cap 2\Z^N = 2 D_N$ is not hypercubic and requires our $D_N$ common-neighbor and mod-$4$ sign-alignment machinery.

\begin{proof}[Proof of Theorem~\ref{thm:A}, Part~\textup{(4)}]
By Part~(3), deterministic $\PP^{\gamma\text{-}\SVP}$ frame extraction reduces $\LIP(L_1, L_2)$ to deciding whether $C_{\mathrm{rec}, 1}, C_{\mathrm{rec}, 2} \subseteq \F_p^N$ are equivalent under $B_N$ ($p$ odd, Construction A) or $S_N$ ($p = 2$, Construction A or B). Since $B_N \le \Orth_N(\F_p)$ preserves the standard dot product on $\F_p^N$, trivial hull is preserved: $C_{\mathrm{rec}, i} \cap C_{\mathrm{rec}, i}^\perp = \Pi_i^{\mathsf T}(C_i \cap C_i^\perp) = \{0\}$. Reject immediately if either code fails $G_i G_i^{\mathsf T} \in \GL_k(\F_p)$ (or $\dim C_{\mathrm{rec}, 1} \neq \dim C_{\mathrm{rec}, 2}$). Otherwise, following Bardet--Otmani--Saeed-Taha \cite[Theorems~4--5]{BardetOtmaniSaeedTaha2019}, compute in deterministic polynomial time the symmetric idempotent orthogonal projector matrices
\begin{equation}\label{eq:lcd-projector}
  P_i := G_i^{\mathsf T} (G_i G_i^{\mathsf T})^{-1} G_i \in \F_p^{N \times N} \qquad (i \in \{1, 2\}).
\end{equation}
Notice that $P_i$ depends only on the subspace $C_{\mathrm{rec}, i}$ (it is the unique linear operator on $\F_p^N$ equal to the identity on $C_{\mathrm{rec}, i}$ and $0$ on $C_{\mathrm{rec}, i}^\perp$, since $\F_p^N = C_{\mathrm{rec}, i} \oplus C_{\mathrm{rec}, i}^\perp$). For any $\Sigma \in B_N$, $\Sigma^{\mathsf T} = \Sigma^{-1}$, so $\Sigma P_1 \Sigma^{\mathsf T}$ is symmetric idempotent with image $\Sigma(C_{\mathrm{rec}, 1})$ and kernel $\Sigma(C_{\mathrm{rec}, 1}^\perp) = (\Sigma(C_{\mathrm{rec}, 1}))^\perp$; by uniqueness of the projector,
\[
  \Sigma(C_{\mathrm{rec}, 1}) = C_{\mathrm{rec}, 2} \quad \Longleftrightarrow \quad \Sigma P_1 \Sigma^{\mathsf T} = P_2.
\]
To encode $\exists \Sigma \in B_N : \Sigma P_1 \Sigma^{\mathsf T} = P_2$ into Graph Isomorphism:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item For $p = 2$, $B_N = S_N$ and we apply the unsigned projector graph $\Gamma(P_i)$ of \cite[Theorem~5]{BardetOtmaniSaeedTaha2019} on $\{1, \dots, N\}$ with vertex color $(P_i)_{aa} \in \F_2$ and edge color $(P_i)_{ab} \in \F_2$ ($a \neq b$). Color-preserving bijections $\Gamma(P_1) \xrightarrow{\sim} \Gamma(P_2)$ are identically permutations $\Sigma \in S_N$ with $\Sigma P_1 \Sigma^{\mathsf T} = P_2$ (yielding witness $U = M_2^{-1} \Sigma M_1 \in \GL_N(\Z)$).
  \item For odd primes $p \ge 3$, we extend the unsigned encoding to $B_N = \{\pm 1\}^N \rtimes S_N$ by defining the $2N$-vertex antipodal double-cover graph $\Gamma_{\pm}(P_i)$ on vertex set $\{+1, -1\} \times \{1, \dots, N\}$ with vertex color $(P_i)_{aa} \in \F_p$ at $(\varepsilon, a)$, distinguished antipodal edges $\{(+1, a), (-1, a)\}$ of special color $\star \notin \F_p$, and for $a \neq b$ edge color $\varepsilon_a \varepsilon_b (P_i)_{ab} \in \F_p$ between $(\varepsilon_a, a)$ and $(\varepsilon_b, b)$. Any color-preserving bijection $\psi \colon \Gamma_{\pm}(P_1) \xrightarrow{\sim} \Gamma_{\pm}(P_2)$ preserves the $\star$-matching, hence satisfies $\psi(\varepsilon, a) = (\varepsilon \eta_a, \sigma(a))$ for a unique signed permutation $\Sigma \in B_N$ sending $e_a \mapsto \eta_a e_{\sigma(a)}$ (so that $(\Sigma P_1 \Sigma^{\mathsf T})_{\sigma(a), \sigma(b)} = \eta_a \eta_b (P_1)_{ab}$), and color preservation on all pairs is identically $\Sigma P_1 \Sigma^{\mathsf T} = P_2$.
\end{itemize}
Replacing the $p + 1$ colors by binary bit-tree gadgets of size $O(\log p)$ produces ordinary graphs on $O(N^2 \log p)$ vertices, which Babai's algorithm \cite{Babai2016} decides in deterministic quasipolynomial time $2^{(\log(N \log p))^{O(1)}}$ (with search-to-decision witness recovery via standard vertex-pinning self-reducibility \cite{Babai1979}), placing trivial-hull Construction A/B $\LIP$ unconditionally in $\QuasiP^{\gamma\text{-}\SVP}$.
\end{proof}

\begin{remark}[Synergy with Ducas--Gibbons $p$-hulls for trivial-hull Construction~A]\label{rem:ducas-gibbons-synergy}
For trivial-hull Construction~A lattices $\Lambda_A(C_1), \Lambda_A(C_2)$ specifically, one can combine the $p$-hull $\mathcal{H}_p(L_i) = L_i \cap p L_i^* \cong p\Z^N$ of Ducas and Gibbons \cite{DucasGibbons2023} directly with Algorithm~\ref{alg:enum-shells} and the antipodal double-cover graph $\Gamma_{\pm}(P_i)$ above: because $\mathcal{H}_p(L_i)$ is computable in deterministic polynomial time via lattice duals and HNF intersection, is preserved by every Euclidean isometry $L_1 \xrightarrow{\sim} L_2$, and has unconditional spectral gap $g(p\Z^N) = 2$ (independent of $d_H(C_i)$), running Algorithm~\ref{alg:enum-shells} on $\mathcal{H}_p(L_i)$ at $T = p^2$ solves the $\Z$-$\LIP$ step in deterministic $\PP^{\gamma\text{-}\SVP}$ for any $\gamma < \sqrt{2}$—removing the minimum-distance hypothesis $d_H(C_i) > p^2$ entirely in the trivial-hull Construction~A regime! By contrast, our direct first-shell frame extraction in Part~(3a) is indispensable whenever $C_i$ has nontrivial hull (e.g., self-dual codes where $\mathcal{H}_p(\Lambda_A(C_i)) = \Lambda_A(C_i)$), and Part~(3b) is indispensable for Construction~B lattices.
\end{remark}

\section{The Effective Bilinear \texorpdfstring{$\SIS$}{SIS} Dimension Sandwich and Root-Discriminant Module-\texorpdfstring{$\SIS$}{SIS} Collapse}\label{sec:module-sis}

We now prove Theorem~\ref{thm:B}, linking the algebraic geometry of an arbitrary left-nondegenerate integral bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$ directly to the cryptographic hardness of Short Integer Solution ($\SIS$) problems and resolving the dimensional gap between Ideal/Module-$\SIS$ and unstructured $\SIS$ modulo splitting primes. Subsection~\ref{subsec:sis-sandwich} establishes the general two-sided sandwich $1 \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$ (Part~(1) of Theorem~\ref{thm:B}), evaluates both invariants across semisimple matrix orders, trace forms, and monogenic quotient rings $\Z[x]/(f)$, and proves the sharp failure of the small-key converse for the left centroid (Proposition~\ref{prop:small-key-converse}). Subsection~\ref{subsec:crt-pareto} proves the Chinese-Remainder root-discriminant Pareto collapse for $\OK$-Module-$\SIS$ (Part~(2) of Theorem~\ref{thm:B}) and illustrates the two-sided sandwich across quadratic, non-PID, and cyclotomic fields.

\subsection{Intrinsic Rational Invariants \texorpdfstring{$d_{\mathrm{surj}}(B) \le d_{\min}(B)$}{d\_surj(B) <= d\_min(B)} and Uniformity-Preserving Reductions}\label{subsec:sis-sandwich}

Let $B \colon \Z^m \times \Z^n \to \Z^p$ be a fixed bilinear map with zero left rational radical: $\rad_L(B_{\Q}) = \{u \in \Q^m : B(u, v) = 0 \;\forall v \in \Q^n\} = \{0\}$. Recall from Section~\ref{sec:intro} that
\begin{equation}\label{eq:dmin-def}
  d_{\min}(B) := \min_{0 \neq u \in \Q^m} \rk_{\Q}\bigl(v \mapsto B(u, v) \colon \Q^n \to \Q^p\bigr),
\end{equation}
and that $d_{\mathrm{surj}}(B)$ is the maximum integer $D \in \{1, \dots, p\}$ for which there exist $L \ge 1$ surjective $\Q$-linear projections $\pi_1, \dots, \pi_L \colon \Q^p \to \Q^D$ satisfying:
\begin{enumerate}[label=\textup{(S\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item \emph{Joint radical triviality:} $\bigcap_{\ell=1}^L \rad_L(\pi_\ell \circ B_{\Q}) = \{0\}$;
  \item \emph{Quotient $V$-surjectivity:} for each $1 \le \ell \le L$, setting $\bar{U}_\ell := \Q^m / \rad_L(\pi_\ell \circ B_{\Q})$, the induced right-insertion map $\Phi_\ell \colon \Q^n \to \Hom_{\Q}(\bar{U}_\ell, \Q^D)$, $\Phi_\ell(v)(\bar{u}) := \pi_\ell(B(u, v))$, is surjective.
\end{enumerate}

\begin{lemma}[Structural bounds on $d_{\mathrm{surj}}(B)$ and $d_{\min}(B)$]\label{lem:dsurj-dmin}
For every left-nondegenerate bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$, the set of $D \ge 1$ satisfying \textup{(S1)--(S2)} is non-empty, an optimal witness family can always be selected with $1 \le L \le m$, and
\begin{equation}\label{eq:sandwich-ineq}
  1 \;\le\; d_{\mathrm{surj}}(B) \;\le\; d_{\min}(B) \;\le\; p.
\end{equation}
\end{lemma}

\begin{proof}
To verify $d_{\mathrm{surj}}(B) \ge 1$, take $D = 1$ and let $\{\pi_k \colon \Q^p \to \Q\}$ range over those standard coordinate projections ($1 \le k \le p$) for which $\pi_k \circ B_{\Q} \not\equiv 0$. Since $\rad_L(B_{\Q}) = \bigcap_{k=1}^p \rad_L(\pi_k \circ B_{\Q}) = \{0\}$, (S1) holds. Moreover, for any nonzero scalar-valued bilinear form $\beta = \pi_k \circ B_{\Q} \colon \Q^m \times \Q^n \to \Q$, the quotient $\bar{U}_k = \Q^m / \rad_L(\beta)$ has zero left radical: if $\Phi_k \colon \Q^n \to \bar{U}_k^* = \Hom_{\Q}(\bar{U}_k, \Q)$ failed to be surjective, its image $(\im\, \Phi_k) \subsetneq \bar{U}_k^*$ would have a nonzero annihilator $\bar{u} \in \bar{U}_k \setminus \{0\}$, contradicting $\rad_L(\bar{\beta}) = \{0\}$! Hence every nonzero $D = 1$ projection automatically satisfies (S2), proving $d_{\mathrm{surj}}(B) \ge 1$.

For $L \le m$, let $\pi_1, \dots, \pi_{L'}$ be any witness cover for $D = d_{\mathrm{surj}}(B)$. Process $\ell = 1, \dots, L'$ greedily, keeping $\pi_\ell$ only if $\dim_{\Q}\bigl(R_{\mathrm{curr}} \cap \rad_L(\pi_\ell \circ B_{\Q})\bigr) < \dim_{\Q} R_{\mathrm{curr}}$ (initialized at $R_{\mathrm{curr}} = \Q^m$ of dimension $m$). Since each retained index strictly drops the dimension by at least $1$ down to $0$, at most $m$ projections are retained.

Finally, to prove $d_{\mathrm{surj}}(B) \le d_{\min}(B)$, pick $u_0 \in \Q^m \setminus \{0\}$ attaining $d_{\min}(B) = \rk_{\Q}(v \mapsto B(u_0, v))$, and let $\pi_1, \dots, \pi_L \colon \Q^p \to \Q^D$ witness $D = d_{\mathrm{surj}}(B)$. By (S1), there exists $\ell \in \{1, \dots, L\}$ such that $u_0 \notin \rad_L(\pi_\ell \circ B_{\Q})$, meaning its coset $\bar{u}_0 \in \bar{U}_\ell$ is nonzero. Evaluation at a nonzero vector $\mathrm{ev}_{\bar{u}_0} \colon \Hom_{\Q}(\bar{U}_\ell, \Q^D) \to \Q^D$, $f \mapsto f(\bar{u}_0)$, is surjective onto $\Q^D$, and by (S2) $\Phi_\ell \colon \Q^n \to \Hom_{\Q}(\bar{U}_\ell, \Q^D)$ is surjective. Therefore their composition $v \mapsto \mathrm{ev}_{\bar{u}_0}(\Phi_\ell(v)) = \pi_\ell(B(u_0, v))$ maps $\Q^n$ surjectively onto $\Q^D$, giving
\[
  d_{\min}(B) = \rk_{\Q}\bigl(v \mapsto B(u_0, v)\bigr) \;\ge\; \rk_{\Q}\bigl(v \mapsto \pi_\ell(B(u_0, v))\bigr) = D = d_{\mathrm{surj}}(B). \qedhere
\]
\end{proof}

Before proving the cryptographic reductions of Part~(1), we record the exact failure of the small-key converse for left-centroid symmetries of $B$-$\SIS$ kernels, explaining why unstructured reductions must preserve key uniformity across full row blocks. Recall that if $(L, S) \in \LC(B)$, then for every $s \times r$ key $W$ the block-diagonal operator $I_r \otimes L$ maps $\ker h_W$ into $\ker h_W$ modulo $q$; conversely, when $r \ge n$ and the key blocks span $\F_q^n$, only left-centroid elements preserve $\ker h_W$ generically. When $r < m$, this converse collapses completely:

\begin{proposition}[Sharp failure of the small-key left-centroid converse]\label{prop:small-key-converse}
Consider the standard nondegenerate dot product $B \colon \Z^m \times \Z^m \to \Z$, $B(u, v) = u^{\mathsf T} v$, for $m \ge 2$ (whose rational and mod-$q$ left centroid is $1$-dimensional: $\LC(B_{\F_q}) = \F_q \cdot (I_m, 1)$).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For $s = 1$ and every $1 \le r < m$, for \emph{every} key $W = (w_1, \dots, w_r) \in (\F_q^m)^r$, the linear space of endomorphisms preserving $\ker h_W \subseteq (\F_q^m)^r$ satisfies
  \[
    \dim_{\F_q}\bigl\{L \in \End(\F_q^m) : (I_r \otimes L)(\ker h_W) \subseteq \ker h_W\bigr\} \;\ge\; 1 + m(m - r) \;>\; 1 = \dim_{\F_q} \LC(B_{\F_q}).
  \]
  \item For $r = 1$ and $s \ge m$, every full-rank key $W \in (\F_q^m)^{s \times 1}$ (fraction $\prod_{j=0}^{m-1}(1 - q^{-(s-j)}) > 0$) has $\ker h_W = \{0\}$, which is preserved by all of $\End(\F_q^m)$ (dimension $m^2 > 1$).
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), $h_W(u_1, \dots, u_r) = \sum_{i=1}^r w_i^{\mathsf T} u_i$ is a single linear functional $f_W \colon (\F_q^m)^r \to \F_q$. If $f_W = 0$ ($w_1 = \dots = w_r = 0$), $\ker h_W = (\F_q^m)^r$ is preserved by all of $\End(\F_q^m)$ (dimension $m^2 \ge 1 + m(m-r)$). If $f_W \neq 0$, then $(I_r \otimes L)(\ker f_W) \subseteq \ker f_W$ holds if and only if $f_W \circ (I_r \otimes L) = \lambda f_W$ for some scalar $\lambda \in \F_q$, which means $L^{\mathsf T} w_i = \lambda w_i$ for all $1 \le i \le r$. Let $V_W := \Span_{\F_q}\{w_1, \dots, w_r\}$, of dimension $k := \dim V_W \in [1, r]$. Extending a basis of $V_W$ by $m - k$ vectors to a basis of $\F_q^m$, $L^{\mathsf T}$ satisfies $L^{\mathsf T}|_{V_W} = \lambda \cdot \mathrm{id}_{V_W}$ ($\lambda \in \F_q$ free) while mapping the $(m - k)$-dimensional complement arbitrarily into $\F_q^m$, giving exact dimension $1 + m(m - k) \ge 1 + m(m - r) > 1$. Claim~(2) is immediate since $\rk(W) = m \implies \ker h_W = \{0\}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:B}, Part~\textup{(1)}]
Lemma~\ref{lem:dsurj-dmin} proved $1 \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$ and $L \le m$. We now construct the bad-prime modulus $D_B \in \Z_{>0}$ and both uniformity-preserving reductions.

\textbf{(a) Lower bound ($\SIS_{d_{\mathrm{surj}} s, \rho r} \le B\text{-}\SIS_{s, r}$).} Let $D = d_{\mathrm{surj}}(B)$, and clear rational denominators so that the $L \le m$ witness projections $\pi_1, \dots, \pi_L$ are represented by integer matrices $\Pi_1, \dots, \Pi_L \in \Z^{D \times p}$. For each $\ell \in \{1, \dots, L\}$, the saturated integral left radical $R_\ell := \rad_L(\Pi_\ell \circ B_{\Q}) \cap \Z^m$ is a direct summand of $\Z^m$ of rank $m - \rho_\ell$, where $\rho_\ell := m - \dim_{\Q} \rad_L(\Pi_\ell \circ B_{\Q}) \in \{1, \dots, m\}$. Extend a $\Z$-basis of $R_\ell$ to a unimodular matrix $P_\ell \in \GL_m(\Z)$ whose last $m - \rho_\ell$ columns generate $R_\ell$ (computed via Hermite/Smith normal form \cite{KannanBachem1979}). Then for every $u \in \Z^m$ and $w \in \Z^n$, writing $P_\ell^{-1} u = \binom{z'}{z''}$ with $z' = (P_\ell^{-1} u)_{1..\rho_\ell} \in \Z^{\rho_\ell}$ and $z'' \in \Z^{m - \rho_\ell}$, the last $m - \rho_\ell$ columns of $P_\ell$ vanish identically under $\Pi_\ell \circ B$, so
\begin{equation}\label{eq:psi-ell-factor}
  \Pi_\ell\bigl(B(u, w)\bigr) \;=\; \Psi_\ell(w) \cdot \bigl(P_\ell^{-1} u\bigr)_{1..\rho_\ell},
\end{equation}
where $\Psi_\ell \colon \Z^n \to \Z^{D \times \rho_\ell}$ is an integral linear map that is surjective over $\Q$ by (S2) (so $n \ge D \rho_\ell$). Let $\delta_\ell \in \Z_{>0}$ be the product of the $D \rho_\ell$ nonzero Smith invariant factors of $\Psi_\ell$, and let $\delta_{\mathrm{cap}} \in \Z_{>0}$ be a nonzero $m \times m$ minor of the vertical stack of the top-$\rho_\ell$ row blocks $(P_\ell^{-1})_{1..\rho_\ell, *}$ ($\ell = 1, \dots, L$), which exists over $\Q$ because $\bigcap_{\ell=1}^L \rad_L(\Pi_\ell \circ B_{\Q}) = \{0\}$ by (S1). Include $\delta_{\mathrm{cap}} \prod_{\ell=1}^L \delta_\ell$ as a factor of $D_B$, set $\rho := \max_{1 \le \ell \le L} \rho_\ell \in \{1, \dots, m\}$, and set $C_B := \max_{1 \le \ell \le L} \|(P_\ell^{-1})_{1..\rho_\ell, *}\|_{\mathrm{op}} \ge 1$.

Now let $q \nmid D_B$ be any prime with $C_B \beta < q$, and suppose $\mathcal{A}$ solves $B\text{-}\SIS_{s, r, q, \beta}$ with probability $\varepsilon$ over uniform keys $W \sim \Unif((\F_q^n)^{s \times r})$. Given a uniform unstructured $\SIS$ matrix $X \sim \Unif(\Z_q^{D s \times \rho r})$, partition the $\rho r$ columns of $X$ into $r$ blocks $X_{*, i} \in \Z_q^{D s \times \rho}$ ($1 \le i \le r$) and each block into $s$ sub-blocks $X_{q', i} \in \Z_q^{D \times \rho}$ ($1 \le q' \le s$). Pick an index $\ell \in \Unif(\{1, \dots, L\})$ uniformly at random (or test each $\ell \in \{1, \dots, L\}$):
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item Truncate each block $X_{q', i} \in \Z_q^{D \times \rho}$ to its first $\rho_\ell$ columns $X_{q', i}^{(\ell)} \in \Z_q^{D \times \rho_\ell}$. Because $X$ is uniform, $X^{(\ell)} = (X_{q', i}^{(\ell)})$ is \emph{exactly uniform} in $(\Z_q^{D \times \rho_\ell})^{s \times r}$.
  \item Because $q \nmid \delta_\ell$, the linear map $\Psi_\ell \bmod q \colon \F_q^n \to \F_q^{D \times \rho_\ell}$ is surjective, so all its affine fibers have identical size $q^{n - D \rho_\ell}$. Sample each $w_{q', i} \in \F_q^n$ independently and uniformly from the affine linear fiber $(\Psi_\ell \bmod q)^{-1}(X_{q', i}^{(\ell)})$ by Gaussian elimination over $\F_q$. Then the resulting key $W = (w_{q', i})$ is \emph{exactly uniform} in $(\F_q^n)^{s \times r}$—with marginal distribution completely independent of $\ell$!
  \item Run $u = (u_1, \dots, u_r) \leftarrow \mathcal{A}(W)$. If $u$ is a valid $B\text{-}\SIS_{s, r, q, \beta}$ solution ($h_W(u) \equiv 0 \pmod q$, $u \not\equiv 0 \pmod q$, $\|u\|_2 \le \beta$), form $z_i^{(\ell)} := (P_\ell^{-1} u_i)_{1..\rho_\ell} \in \Z^{\rho_\ell}$, pad $z_i^{(\ell)}$ with $\rho - \rho_\ell$ trailing zeros to obtain $\tilde{z}_i^{(\ell)} \in \Z^\rho$, and stack $\tilde{z}^{(\ell)} := (\tilde{z}_1^{(\ell)}, \dots, \tilde{z}_r^{(\ell)}) \in \Z^{\rho r}$.
\end{enumerate}
By~\eqref{eq:psi-ell-factor}, for every $1 \le q' \le s$ we have $\sum_{i=1}^r X_{q', i} \tilde{z}_i^{(\ell)} = \sum_{i=1}^r X_{q', i}^{(\ell)} z_i^{(\ell)} \equiv \sum_{i=1}^r \Pi_\ell(B(u_i, w_{q', i})) = \Pi_\ell(h_W(u)_{q'}) \equiv 0 \pmod q$, and $\|\tilde{z}^{(\ell)}\|_2 = (\sum_{i=1}^r \|z_i^{(\ell)}\|_2^2)^{1/2} \le C_B \|u\|_2 \le C_B \beta < q$. Crucially, since $q \nmid \delta_{\mathrm{cap}}$, the stacked map $u_i \mapsto ((P_\ell^{-1} u_i)_{1..\rho_\ell})_{\ell=1}^L \bmod q$ is injective on $\F_q^m$. Because $u \not\equiv 0 \pmod q$, there exists $i_0 \in \{1, \dots, r\}$ with $u_{i_0} \not\equiv 0 \pmod q$, and therefore there exists at least one $\ell \in \{1, \dots, L\}$ such that $z_{i_0}^{(\ell)} \not\equiv 0 \pmod q$ (hence $\tilde{z}^{(\ell)} \not\equiv 0 \pmod q$)! Coupling the $L$ reductions on a shared random tape for $\mathcal{A}$ and conditioned on the common uniform law of $W$, the indicator events $\mathbf{1}\{\mathcal{A}(W)\text{ valid and }\tilde{z}^{(\ell)} \not\equiv 0 \pmod q\}$ sum over $\ell = 1, \dots, L$ to at least $\mathbf{1}\{\mathcal{A}(W)\text{ valid}\}$, so taking expectations yields $\sum_{\ell=1}^L \Pr[\text{success at }\ell] \ge \varepsilon$. Hence choosing $\ell \sim \Unif(\{1, \dots, L\})$ (or the best fixed $\ell_0$) succeeds with probability at least $\varepsilon / L \ge \varepsilon / m$.

\textbf{(b) Upper bound ($B\text{-}\SIS_{s, r} \le \SIS_{d_{\min} s, r}$).} Fix a primitive nonzero integer vector $u_0 \in \Z^m \setminus \{0\}$ attaining $d_0 := d_{\min}(B) = \rk_{\Q}(M_{u_0})$, where $M_{u_0} \in \Z^{p \times n}$ is the matrix of $v \mapsto B(u_0, v)$. Compute its Smith normal form $M_{u_0} = U_0 \bigl(\begin{smallmatrix}\Delta & 0 \\ 0 & 0\end{smallmatrix}\bigr) V_0$ with $U_0 \in \GL_p(\Z)$, $V_0 \in \GL_n(\Z)$, and $\Delta = \operatorname{diag}(d_1, \dots, d_{d_0})$ ($d_t \in \Z_{>0}$). Multiply $d_1 \cdots d_{d_0}$ into $D_B$ and set $C'_B := \|u_0\|_2 \ge 1$. For any prime $q \nmid D_B$ and uniform $B$-$\SIS$ key $W = (w_{q', i}) \sim \Unif((\F_q^n)^{s \times r})$, form $X \in \Z_q^{d_0 s \times r}$ with rows indexed by $(q', t) \in \{1, \dots, s\} \times \{1, \dots, d_0\}$ via $X_{(q', t), i} := d_t (V_0 w_{q', i})_t \bmod q$. Because $V_0 \in \GL_n(\Z)$ makes $V_0 w_{q', i}$ uniform in $\F_q^n$ and $q \nmid d_t$, $X$ is \emph{exactly uniform} in $\Z_q^{d_0 s \times r}$. Given any valid $\SIS_{d_0 s, r, q, \beta/C'_B}$ solution $z \in \Z^r$ ($X z \equiv 0 \pmod q$, $z \not\equiv 0 \pmod q$, $\|z\|_2 \le \beta / \|u_0\|_2$), set $u_i := z_i u_0 \in \Z^m$ ($1 \le i \le r$). Since $u_0$ is primitive in $\Z^m$, $u_0 \not\equiv 0 \pmod q$, so $z \not\equiv 0 \pmod q \implies u \not\equiv 0 \pmod q$; moreover $\|u\|_2 = \|z\|_2 \|u_0\|_2 \le \beta$, and for every $1 \le q' \le s$,
\[
  U_0^{-1} \sum_{i=1}^r B(u_i, w_{q', i}) = \sum_{i=1}^r z_i (U_0^{-1} M_{u_0} w_{q', i}) = \begin{pmatrix} (X z)_{(q', 1..d_0)} \\ 0_{p - d_0} \end{pmatrix} \equiv 0 \pmod q,
\]
whence $h_W(u) \equiv 0 \pmod q$ as $U_0 \in \GL_p(\Z)$.

\textbf{Exact evaluations on algebra families.}
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{$V$-surjective maps (including separable trace forms):} Taking $L = 1$ and $\pi_1 = \mathrm{id}_{\Q^p}$ gives $p \le d_{\mathrm{surj}}(B) \le d_{\min}(B) \le p$. For any degree-$d$ number field $K/\Q$, $\Tr_{K/\Q}(uv) \colon \OK \times \OK \to \Z$ has $p = 1$ and is nondegenerate ($\det(\Tr(\omega_i \omega_j)) = \Delta_K \neq 0$), so $d_{\mathrm{surj}} = d_{\min} = 1$.
  \item \emph{Split semisimple matrix orders $\prod_{i=1}^t M_{k_i}(\Z)$:} Put $k_{\min} := \min_{1 \le i \le t} k_i$. Choosing $u_0$ to have a rank-$1$ matrix $E_{11}$ in a minimal-size block $k_{i_0} = k_{\min}$ and $0$ in all other blocks makes $W \mapsto u_0 W$ have $\Q$-rank $k_{\min}$, so $d_{\min}(B) \le k_{\min}$. Conversely, for each block $1 \le i \le t$ and row $1 \le a \le k_i$, define $\pi_{i, a} \colon \prod_j M_{k_j}(\Q) \to \Q^{k_{\min}}$ projecting onto the first $k_{\min}$ entries of row $a$ of block $i$. Then $\pi_{i, a}(U W) = \mathrm{row}_a(U^{(i)}) \cdot W^{(i)}_{*, 1..k_{\min}}$, whose left radical is $\{U : \mathrm{row}_a(U^{(i)}) = 0\}$ (intersection over all $(i, a)$ equals $\{0\}$) and whose reduced map $\Q^{k_i} \times M_{k_i}(\Q) \to \Q^{k_{\min}}$ is $V$-surjective onto $\Hom_{\Q}(\Q^{k_i}, \Q^{k_{\min}}) \cong \Q^{k_i \times k_{\min}}$ because $W^{(i)}_{*, 1..k_{\min}}$ ranges freely over $\Q^{k_i \times k_{\min}}$. Thus $d_{\mathrm{surj}}(B) \ge k_{\min}$, proving $d_{\mathrm{surj}}(B) = d_{\min}(B) = k_{\min}$.
  \item \emph{Commutative quotient orders $R = \Z[x]/(f)$:} Over $\Q$, $R_{\Q} = \Q[x]/(f) \cong \prod_{j=1}^t \Q[x]/(g_j^{e_j})$ where $g_1, \dots, g_t \in \Q[x]$ are the distinct monic irreducible factors of $f$. Every nonzero ideal $u_0 R_{\Q}$ ($u_0 \neq 0$) contains a minimal nonzero ideal $g_j^{e_j - 1} \Q[x]/(g_j^{e_j}) \cong \Q[x]/(g_j)$ of $\Q$-dimension $\deg(g_j)$, and choosing $u_0$ to generate such a minimal ideal for $\arg\min_j \deg(g_j)$ gives $d_{\min}(\mu_R) = \min_{1 \le j \le t} \deg(g_j)$. On the other hand, for \emph{any} surjective projection $\pi \colon R_{\Q} \to \Q^D$ ($D \ge 1$), the left radical $I := \rad_L(\pi \circ \mu_{R_{\Q}}) = \{u \in R_{\Q} : \pi(u R_{\Q}) = 0\}$ is a proper ideal $I \subsetneq R_{\Q}$ of codimension $\rho := \dim_{\Q}(R_{\Q} / I) \ge 1$. Because multiplication by $w \in R_{\Q}$ on $R_{\Q} / I$ factors through the quotient ring $R_{\Q} / I$, the image of $\Phi \colon R_{\Q} \to \Hom_{\Q}(R_{\Q}/I, \Q^D)$ has $\Q$-dimension at most $\dim_{\Q}(R_{\Q}/I) = \rho$. Since $\dim_{\Q} \Hom_{\Q}(R_{\Q}/I, \Q^D) = D \rho$, surjectivity (S2) forces $\rho \ge D \rho$, hence $D = 1$! Therefore $d_{\mathrm{surj}}(\mu_{\Z[x]/(f)}) = 1$ universally—yielding $d_{\mathrm{surj}} = d_{\min} = 1$ for cyclic rings $\Z[x]/(x^d - 1)$ ($x - 1 \mid x^d - 1$), whereas for an irreducible $f$ (or any number-field order $\OK$, since $\OK \otimes_{\Z} \Q = K \cong \Q[x]/(f)$ by the primitive element theorem), $d_{\mathrm{surj}}(\mu_{\OK}) = 1 < d = d_{\min}(\mu_{\OK})$.
\end{itemize}
This completes the proof of Part~(1) of Theorem~\ref{thm:B}.
\end{proof}

\subsection{CRT--Discriminant Pareto Collapse for \texorpdfstring{$\OK$}{O\_K}-Module-\texorpdfstring{$\SIS$}{SIS}}\label{subsec:crt-pareto}

Part~(1) of Theorem~\ref{thm:B} showed that over $\Q$ (i.e., uniformly across all large primes $q$ using a fixed prime-independent integral vector $u_0 \in \OK \setminus \{0\}$), the minimal left-slice rank of $\mu_{\OK}$ is $d_{\min}(\mu_{\OK}) = d$, because $K$ is a field so every nonzero $u_0 \in \OK$ has $\rk_{\Q}(v \mapsto u_0 v) = d$. However, in practical lattice-based cryptography (such as Ring-$\SIS$ and Module-$\SIS$ \cite{LyubashevskyPeikertRegev2010,LangloisStehle2015,DucasPostlethwaitePullesVanWoerden2022}), the modulus $q$ is chosen to \emph{split} in $\OK$ (for instance $q \equiv 1 \pmod{2d}$ in power-of-two cyclotomics so that the Number-Theoretic Transform splits $\OK / q \OK \cong \F_q^d$). Modulo a splitting prime $q$, $\OK / q \OK$ is \emph{not} a field: it contains zero divisors $a \in I_S = \prod_{j \in S} \mathfrak{q}_j$ whose mod-$q$ multiplication rank drops from $d$ down to $F = \sum_{j \notin S} f_j \in \{f_{\min}(q), \dots, d\}$. The crucial price paid for dropping the $\SIS$ dimension from $d \cdot s$ down to $F \cdot s$ is the Euclidean $T_2$-norm $\|a\|_{T_2}$ of the shortest nonzero element $a \in I_S$, which scales up the required unstructured shortness threshold from $\beta$ to $\beta / \|a\|_{T_2}$. Part~(2) of Theorem~\ref{thm:B} determines this dimension-versus-norm trade-off on both sides within the exact factor $|\Delta_K|^{1/(2d)}$.

\begin{proof}[Proof of Theorem~\ref{thm:B}, Part~\textup{(2)}]
Let $K/\Q$ have degree $d = r_1 + 2 r_2 \ge 2$ and discriminant $\Delta_K$, and let $q \nmid \Delta_K$ be an unramified rational prime with Dedekind prime-ideal factorization $q \OK = \prod_{j=1}^t \mathfrak{q}_j$, where $\OK / \mathfrak{q}_j \cong \F_{q^{f_j}}$ and $\sum_{j=1}^t f_j = d$ \cite[Ch.~I, \S8]{Neukirch1999}. By the Chinese Remainder Theorem,
\begin{equation}\label{eq:crt-ok}
  \OK / q \OK \;\xrightarrow{\;\sim\;}\; \prod_{j=1}^t \OK / \mathfrak{q}_j \;\cong\; \prod_{j=1}^t \F_{q^{f_j}}.
\end{equation}
Under~\eqref{eq:crt-ok}, multiplication by $\bar{a} = (\bar{a}_1, \dots, \bar{a}_t) \in \prod_{j=1}^t \F_{q^{f_j}}$ acts componentwise as multiplication by $\bar{a}_j$ on the field $\F_{q^{f_j}}$, which has $\F_q$-rank $f_j$ if $\bar{a}_j \neq 0$ and $0$ if $\bar{a}_j = 0$. Therefore $\rk_{\F_q}(x \mapsto \bar{a} x) = \sum_{j : \bar{a}_j \neq 0} f_j$, whose minimum over $\bar{a} \neq 0$ is $f_{\min}(q) = \min_{1 \le j \le t} f_j$.

\textbf{(a) Universal AM-GM lower bound and Minkowski cylinder/hypercube upper bound.}
Let $a \in \OK \setminus q \OK$ be \emph{any} element whose mod-$q$ multiplication map $x \mapsto a x \pmod{q \OK}$ has $\F_q$-rank $F \in \{1, \dots, d - 1\}$ (for $F = d$, $|N_{K/\Q}(a)| \ge 1$ gives $\|a\|_{T_2} \ge \sqrt{d} = \sqrt{d}\, q^{1 - d/d}$ immediately). Form the integral ideal $J_a := a \OK + q \OK \supseteq q \OK$. The image of multiplication by $a$ on $\OK / q \OK$ is precisely the ideal quotient $J_a / q \OK \subseteq \OK / q \OK$, which has cardinality $q^F$. Since $[\OK : q \OK] = q^d$, the tower law gives
\[
  \Nrm(J_a) = [\OK : J_a] = \frac{[\OK : q \OK]}{[J_a : q \OK]} = \frac{q^d}{q^F} = q^{d - F}.
\]
Because $a \in J_a \setminus \{0\}$, the principal ideal $a \OK$ is contained in $J_a$, so $\Nrm(J_a)$ divides $\Nrm(a \OK) = |N_{K/\Q}(a)| \in \Z_{>0}$ \cite[Ch.~I, \S6]{Neukirch1999}. Hence $|N_{K/\Q}(a)| \ge q^{d - F}$ (notice that this holds whether or not $J_a$ or $I_S$ is principal!). Applying the arithmetic-mean--geometric-mean inequality across all $d$ complex embeddings $\tau \colon K \hookrightarrow \C$ of $K$,
\[
  \|a\|_{T_2}^2 = \sum_{\tau \colon K \hookrightarrow \C} |\tau(a)|^2 \;\ge\; d \Biggl(\prod_{\tau \colon K \hookrightarrow \C} |\tau(a)|^2\Biggr)^{1/d} = d \, |N_{K/\Q}(a)|^{2/d} \;\ge\; d \, q^{2(1 - F/d)},
\]
taking square roots yields $\|a\|_{T_2} \ge \sqrt{d}\, q^{1 - F/d}$ universally. In particular, for any proper subset $S \subsetneq \{1, \dots, t\}$ with $F = \sum_{j \notin S} f_j$ and $I_S = \prod_{j \in S} \mathfrak{q}_j$, every nonzero $x \in I_S \setminus \{0\}$ has $\Nrm(I_S) = \prod_{j \in S} q^{f_j} = q^{d - F}$ dividing $|N_{K/\Q}(x)|$, so AM-GM gives $\lambda_1(I_S) \ge \sqrt{d}\, q^{1 - F/d}$ unconditionally (even if $x \in q \OK$, where $|N_{K/\Q}(x)| \ge q^d > q^{d - F}$).

For the upper bound on $\lambda_1(I_S)$, pass to the isometric Euclidean coordinates $\sigma_{T_2} \colon K_{\R} \xrightarrow{\sim} \R^d$ of~\eqref{eq:isometric-coords}, in which $\Lambda_S := \sigma_{T_2}(I_S) \subset \R^d$ has covolume $\covol(\Lambda_S) = \Nrm(I_S) |\Delta_K|^{1/2} = q^{d - F} |\Delta_K|^{1/2}$. For any radius parameter $\rho > 0$, consider the compact centrally symmetric convex cylinder
\[
  \mathcal{C}(\rho) := [-\rho, \rho]^{r_1} \times \prod_{j=1}^{r_2} \bigl\{(u_j, v_j) \in \R^2 : u_j^2 + v_j^2 \le 2 \rho^2\bigr\} \subset \R^d.
\]
Each real interval $[-\rho, \rho]$ has length $2 \rho$, and each disk of radius $\sqrt{2}\rho$ has area $\pi (\sqrt{2}\rho)^2 = 2 \pi \rho^2$, so
\[
  \operatorname{vol}_d\bigl(\mathcal{C}(\rho)\bigr) = (2 \rho)^{r_1} (2 \pi \rho^2)^{r_2} = 2^{r_1 + r_2} \pi^{r_2} \rho^d = 2^d \left(\frac{\pi}{2}\right)^{r_2} \rho^d.
\]
Choose $\rho_* := (2 / \pi)^{r_2 / d} \covol(\Lambda_S)^{1/d} = (2 / \pi)^{r_2 / d} |\Delta_K|^{1/(2d)} q^{1 - F/d}$, so $\operatorname{vol}_d(\mathcal{C}(\rho_*)) = 2^d \covol(\Lambda_S)$. For every integer $m \ge 1$, the dilated body $\mathcal{C}((1 + 1/m)\rho_*)$ has volume strictly exceeding $2^d \covol(\Lambda_S)$, so by Minkowski's Convex Body Theorem \cite{Minkowski1910,Cassels1997} it contains a nonzero lattice vector $y^{(m)} \in \Lambda_S \setminus \{0\}$. Since all $y^{(m)}$ lie in the finite discrete set $\mathcal{C}(2 \rho_*) \cap (\Lambda_S \setminus \{0\})$, a constant subsequence yields $y = \sigma_{T_2}(a) \in \mathcal{C}(\rho_*) \cap (\Lambda_S \setminus \{0\})$ ($a \in I_S \setminus \{0\}$). On $\mathcal{C}(\rho_*)$, the first $r_1$ coordinates satisfy $y_i^2 \le \rho_*^2$ and the $r_2$ complex coordinate pairs satisfy $u_j^2 + v_j^2 \le 2 \rho_*^2$, whence
\[
  \lambda_1(I_S)^2 \;\le\; \|a\|_{T_2}^2 = \sum_{i=1}^{r_1} y_i^2 + \sum_{j=1}^{r_2} (u_j^2 + v_j^2) \;\le\; (r_1 + 2 r_2) \rho_*^2 = d \rho_*^2.
\]
Taking square roots and noting $2 / \pi < 1$ proves the full two-sided chain~\eqref{eq:intro-disc-sandwich}.

\textbf{(b) Non-vanishing frontier $q^F > |\Delta_K|^{1/2}$ and uniformity-preserving Pareto reduction.}
Every nonzero element $x \in q \OK \setminus \{0\}$ satisfies $q^d = \Nrm(q \OK) \mid |N_{K/\Q}(x)|$, hence $\|x\|_{T_2} \ge \sqrt{d}\, q$ by AM-GM. Whenever $q^F > |\Delta_K|^{1/2}$, we have $|\Delta_K|^{1/(2d)} q^{-F/d} < 1$, so~\eqref{eq:intro-disc-sandwich} forces
\[
  \lambda_1(I_S) \;\le\; \sqrt{d}\, |\Delta_K|^{1/(2d)}\, q^{1 - F/d} \;<\; \sqrt{d}\, q \;\le\; \min_{x \in q \OK \setminus \{0\}} \|x\|_{T_2}.
\]
Consequently, \emph{every} shortest nonzero element $a \in I_S \setminus \{0\}$ ($\|a\|_{T_2} = \lambda_1(I_S)$) satisfies $a \notin q \OK$! Define $T(a) := \{j \in \{1, \dots, t\} \setminus S : a \notin \mathfrak{q}_j\}$; since $a \in I_S = \bigcap_{j \in S} \mathfrak{q}_j$ (as the $\mathfrak{q}_j$ are pairwise coprime) and $a \notin q \OK = \bigcap_{j=1}^t \mathfrak{q}_j$, the set $T(a)$ is non-empty, and $F(a) := \sum_{j \in T(a)} f_j$ satisfies $1 \le F(a) \le F$ (with $T(a) = \{j_0\}$ and $F(a) = f_{j_0}$ exact whenever $S = \{1, \dots, t\} \setminus \{j_0\}$).

Fix an $\F_q$-basis of $\prod_{j \in T(a)} (\OK / \mathfrak{q}_j) \cong \F_q^{F(a)}$. Given a uniform $\OK$-Module-$\SIS$ key $W = (w_{q', i}) \sim \Unif((\OK / q \OK)^{s \times r})$, map each entry $w_{q', i}$ to the column vector $\psi_a(w_{q', i}) := (w_{q', i} a \bmod \mathfrak{q}_j)_{j \in T(a)} \in \F_q^{F(a)}$ and stack the $s$ rows to form $X \in \Z_q^{F(a) s \times r}$. Because the CRT projection $\OK / q \OK \to \prod_{j \in T(a)} \OK / \mathfrak{q}_j$ is a surjective $\F_q$-linear map and multiplication by $a \bmod \mathfrak{q}_j \in (\OK / \mathfrak{q}_j)^\times = \F_{q^{f_j}}^\times$ is an $\F_q$-linear bijection on every factor $j \in T(a)$, $\psi_a$ is a surjective $\F_q$-linear map, so $X$ is \emph{exactly uniform} in $\Z_q^{F(a) s \times r}$!

Suppose an unstructured $\SIS_{F(a) s, r, q, \beta / \lambda_1(I_S)}$ solver (with $\beta / \lambda_1(I_S) < q$) returns $z = (z_1, \dots, z_r)^{\mathsf T} \in \Z^r$ satisfying $X z \equiv 0 \pmod q$, $z \not\equiv 0 \pmod q$, and $\|z\|_2 \le \beta / \|a\|_{T_2}$. Set $u_i := z_i a \in \OK$ ($1 \le i \le r$). Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item $\|u\|_{T_2} = (\sum_{i=1}^r |z_i|^2 \|a\|_{T_2}^2)^{1/2} = \|z\|_2 \|a\|_{T_2} \le \beta$;
  \item Picking $i_0$ with $z_{i_0} \not\equiv 0 \pmod q$ and $j_0 \in T(a)$ ($a \notin \mathfrak{q}_{j_0}$), since $z_{i_0} \bmod \mathfrak{q}_{j_0} \in \F_q^\times \subseteq (\OK / \mathfrak{q}_{j_0})^\times$, we have $u_{i_0} = z_{i_0} a \notin \mathfrak{q}_{j_0} \supseteq q \OK$, so $u \not\equiv 0 \pmod{q \OK}$;
  \item For every prime factor $\mathfrak{q}_\ell \mid q \OK$: if $\ell \notin T(a)$, then $a \in \mathfrak{q}_\ell$ directly gives $\sum_{i=1}^r w_{q', i} z_i a \equiv 0 \pmod{\mathfrak{q}_\ell}$; if $\ell \in T(a)$, then $X z \equiv 0 \pmod q$ gives $\sum_{i=1}^r (w_{q', i} a \bmod \mathfrak{q}_\ell) z_i = 0$ in $\OK / \mathfrak{q}_\ell$. By CRT~\eqref{eq:crt-ok}, $\sum_{i=1}^r w_{q', i} u_i \equiv 0 \pmod{q \OK}$ for all $1 \le q' \le s$.
\end{enumerate}

Finally, in the compressive regime $\sqrt{r}\, q^{F s / r} < q$ with $q^F > |\Delta_K|^{1/2}$, the $q$-ary kernel lattice $\Lambda_q^\perp(X) := \{z \in \Z^r : X z \equiv 0 \pmod q\} \supseteq q \Z^r$ has index $[\Z^r : \Lambda_q^\perp(X)] \le q^{F(a) s} \le q^{F s}$. By Minkowski's Convex Body Theorem on $[-R_z, R_z]^r$ with $R_z = \covol(\Lambda_q^\perp(X))^{1/r} \le q^{F s / r}$, $\Lambda_q^\perp(X)$ contains a nonzero vector $z_*$ with $\|z_*\|_2 \le \sqrt{r}\, R_z \le \sqrt{r}\, q^{F s / r} < q$. Hence any exact $\ell_2$-shortest nonzero vector $z \in \Lambda_q^\perp(X) \setminus \{0\}$ satisfies $\|z\|_\infty \le \|z\|_2 \le \sqrt{r}\, q^{F s / r} < q$, which \emph{guarantees} $z \not\equiv 0 \pmod q$ and yields $u_i = z_i a$ with $\|u\|_{T_2} = \|z\|_2 \lambda_1(I_S) \le \sqrt{d r}\, |\Delta_K|^{1/(2d)}\, q^{1 - F/d + F s / r}$.
\end{proof}

\begin{example}[Worked Discriminant-Sandwich Verification across Number Fields]\label{ex:disc-sandwich}
Table~\ref{tab:disc-examples} illustrates the exact two-sided root-discriminant sandwich~\eqref{eq:intro-disc-sandwich} on three representative number fields verified in our computational suite:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em,itemsep=2pt]
  \item \emph{Gaussian integers $K = \Q(i)$ ($d = 2, r_1 = 0, r_2 = 1, \Delta_K = -4$):} At $q = 5$ ($5 \Z[i] = (2 + i)(2 - i)$, $f_1 = f_2 = 1$) and $F = 1$ ($I_S = (2 + i)$), $q^F = 5 > |\Delta_K|^{1/2} = 2$, and $\lambda_1(I_S) = \|2 + i\|_{T_2} = \sqrt{2(2^2 + 1^2)} = \sqrt{10} \approx 3.1623$, tightly bracketed by $\sqrt{10} = \sqrt{2}\cdot 5^{1/2} \le \sqrt{10} \le (2/\pi)^{1/2} \sqrt{2}\cdot 4^{1/4}\cdot 5^{1/2} \approx 3.5682 \le 4.4721$.
  \item \emph{Non-PID imaginary quadratic order $K = \Q(\sqrt{-5})$ ($d = 2, r_1 = 0, r_2 = 1, \Delta_K = -20$, class number $h_K = 2$):} At $q = 3$, $3 \OK = \mathfrak{q}_1 \mathfrak{q}_2$ splits into two \emph{non-principal} prime ideals $\mathfrak{q}_1 = (3, 1 + \sqrt{-5})$ and $\mathfrak{q}_2 = (3, 1 - \sqrt{-5})$ ($F = 1$). Notice that~\eqref{eq:intro-disc-sandwich} holds without principality: $\lambda_1(\mathfrak{q}_1) = \|1 + \sqrt{-5}\|_{T_2} = \sqrt{2(1 + 5)} = \sqrt{12} \approx 3.4641$, bracketed between $\sqrt{6} \approx 2.4495$ and $(2/\pi)^{1/2}\sqrt{6}\cdot 20^{1/4} \approx 4.1333 \le 5.1803$.
  \item \emph{Cyclotomic field $K = \Q(\zeta_5)$ ($d = 4, r_1 = 0, r_2 = 2, \Delta_K = 125$):} At the completely split prime $q = 31 \equiv 1 \pmod 5$ with $F = 1$ ($I_S$ of norm $31^3$, $q^1 = 31 > \sqrt{125} \approx 11.18$), $\lambda_1(I_S)$ collapses effective $\SIS$ dimension by $4\times$ (from $4 s$ to $s$) inside $[2\cdot 31^{3/4},\; 2\cdot 125^{1/8}\cdot 31^{3/4}] = [26.27,\, 48.03]$, strictly below the $q \OK$-threshold $2 \cdot 31 = 62$.
\end{enumerate}
\end{example}

\begin{table}[ht]
\centering
\caption{Exact values of $\lambda_1(I_S)$ versus the two-sided root-discriminant sandwich~\eqref{eq:intro-disc-sandwich}.}\label{tab:disc-examples}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{1.2in} c c c c c c c}
\toprule
\textbf{Field $K$} & $d$ & $|\Delta_K|$ & $(q, F)$ & \textbf{AM-GM LB} & \textbf{Exact $\lambda_1(I_S)$} & \textbf{Cylinder UB} & \textbf{Cube UB} \\
\midrule
$\Q(i)$ & $2$ & $4$ & $(5, 1)$ & $3.1623$ & $3.1623$ & $3.5682$ & $4.4721$ \\
$\Q(\sqrt{-5})$ ($h_K = 2$) & $2$ & $20$ & $(3, 1)$ & $2.4495$ & $3.4641$ & $4.1333$ & $5.1803$ \\
$\Q(\zeta_5)$ & $4$ & $125$ & $(31, 1)$ & $26.2726$ & $31.2410$ & $38.3204$ & $48.0275$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Variational Shannon Phase Transitions and \texorpdfstring{$\F_5$}{F5} Hartley/Volume Separations}\label{sec:variational}

In this section we prove Theorem~\ref{thm:C}, determining the exact equation-density phase transitions and leftover-hash planted--uniform indistinguishability regimes for both two-sided random bounded bilinear systems $R(r, s)$ (Subsection~\ref{subsec:twosided-threshold}) and one-sided box-constrained bilinear $\SIS$ hashes (Subsection~\ref{subsec:onesided-bsis}), and proving the two explicit $\F_5$ counterexamples refuting the naive quotient Hartley conjecture and the naive subspace-volume bound (Subsections~\ref{subsec:hartley-counterexample} and~\ref{subsec:bsis-counterexample}).

\subsection{Two-Sided Random Bounded Bilinear Systems and Spanning Rigidity}\label{subsec:twosided-threshold}

Let $\F_Q$ be a prime field, let $B \colon \F_Q^m \times \F_Q^n \to \F_Q^p$ be an arbitrary bilinear map (with no nondegeneracy or anisotropy restriction), and let $\Sigma \subseteq \F_Q$ be any discrete box of cardinality $\sigma := |\Sigma| \ge 2$ (noting that $0 \in \Sigma$ is \emph{not} required in the two-sided setting). Recall that an instance of the random bounded bilinear system $R(r, s)$ draws uniform coefficients $a = (a^{(q')}_{ij}) \sim \Unif(\F_Q^{s \times r \times r})$ and uniform right-hand sides $c = (c_1, \dots, c_s) \sim \Unif((\F_Q^p)^s)$ independently, and asks for $x = (u, v) \in (\Sigma^m)^r \times (\Sigma^n)^r$ such that
\begin{equation}\label{eq:random-bsys}
  F_a(x)_{q'} := \sum_{i=1}^r \sum_{j=1}^r a^{(q')}_{ij}\, B(u_i, v_j) \;=\; c_{q'} \qquad (1 \le q' \le s).
\end{equation}
For each nonzero subspace $W \subseteq (\F_Q^p)^*$, recall the projected map $B_W \colon \F_Q^m \times \F_Q^n \to W^*$, $B_W(u, v)(\alpha) := \alpha(B(u, v))$, its left and right radicals
\[
  L(W) := \bigl\{u \in \F_Q^m : B_W(u, v) = 0 \;\forall v \in \F_Q^n\bigr\}, \qquad
  R(W) := \bigl\{v \in \F_Q^n : B_W(u, v) = 0 \;\forall u \in \F_Q^m\bigr\},
\]
the quotient projections $\pi_{L(W)} \colon \F_Q^m \to \F_Q^m / L(W)$ and $\pi_{R(W)} \colon \F_Q^n \to \F_Q^n / R(W)$, and the induced nondegenerate bilinear map $\bar{B}_W \colon (\F_Q^m / L(W)) \times (\F_Q^n / R(W)) \to W^*$.

We first establish three foundational lemmas: box spanning and full-support type rounding (Lemma~\ref{lem:type-rounding}), spanning rigidity of nondegenerate bilinear maps (Lemma~\ref{lem:spanning-rigidity}), and exact multinomial coset-fiber counting (Lemma~\ref{lem:coset-fibers}).

\begin{lemma}[Box spanning and full-support rational type rounding]\label{lem:type-rounding}
Let $\Sigma \subseteq \F_Q$ satisfy $\sigma = |\Sigma| \ge 2$, and let $\mathcal{A} \subseteq \Sigma^m$ be any subset of size $|\mathcal{A}| \ge 2$ setting $V := \Span_{\F_Q}(\mathcal{A}) \subseteq \F_Q^m$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item For $\mathcal{A} = \Sigma^m$, one has $\Span_{\F_Q}(\Sigma^m) = \F_Q^m$ unconditionally (even when $0 \notin \Sigma$).
  \item Given any target distribution $P^* \in \Delta(\mathcal{A})$ and any integer $r \ge 2 |\mathcal{A}|$, there exists a denominator-$r$ type $P^{(r)} \in \Delta(\mathcal{A})$ satisfying $P^{(r)}(a) \ge 1/r$ for every $a \in \mathcal{A}$ (so every sequence $u \in \mathcal{T}_r(P^{(r)})$ contains every element of $\mathcal{A}$ at least once and therefore \emph{deterministically} spans $V$) and $\|P^{(r)} - P^*\|_1 \le 5 |\mathcal{A}| / r$.
  \item Consequently, for $C_0(|\mathcal{A}|) := 5 |\mathcal{A}|^2$, every linear projection $\pi \colon V \to V / K$ and all $r \ge \max(2|\mathcal{A}|, 15|\mathcal{A}|)$ satisfy
  \begin{equation}\label{eq:entropy-rounding-loss}
    \bigl|H_Q(\pi(P^{(r)})) - H_Q(\pi(P^*))\bigr| \;\le\; \frac{C_0(|\mathcal{A}|)\, \log_Q r}{r}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), pick two distinct elements $\gamma_0 \neq \gamma_1 \in \Sigma$. For each coordinate $1 \le k \le m$, both $y^{(0)} := (\gamma_0, \dots, \gamma_0)$ and $y^{(k)} := (\gamma_0, \dots, \gamma_1, \dots, \gamma_0)$ (with $\gamma_1$ in position $k$) lie in $\Sigma^m$; because the $\F_Q$-linear span $\Span_{\F_Q}(\Sigma^m)$ is closed under subtraction and scalar multiplication, it contains $(\gamma_1 - \gamma_0)^{-1}(y^{(k)} - y^{(0)}) = e_k$ for all $1 \le k \le m$ regardless of whether $0 \in \Sigma$.

For~(2), put $\delta := 2 |\mathcal{A}| / r \in (0, 1]$ and form the convex mixture $\tilde{P} := (1 - \delta) P^* + \delta \, \Unif(\mathcal{A}) \in \Delta(\mathcal{A})$. Then $r \tilde{P}(a) \ge r \delta / |\mathcal{A}| = 2$ for every $a \in \mathcal{A}$, and $\|\tilde{P} - P^*\|_1 \le \delta (\|P^*\|_1 + \|\Unif(\mathcal{A})\|_1) = 2 \delta = 4 |\mathcal{A}| / r$. Let $c_0(a) := \lfloor r \tilde{P}(a) \rfloor \ge 2$; since $\sum_{a \in \mathcal{A}} c_0(a) \le r = \sum_{a \in \mathcal{A}} r \tilde{P}(a) < \sum_{a \in \mathcal{A}} (c_0(a) + 1)$, incrementing $r - \sum_a c_0(a) \in [0, |\mathcal{A}| - 1]$ counts by $1$ defines integer counts $c(a) \ge 2 \ge 1$ summing to $r$. Setting $P^{(r)}(a) := c(a) / r$ gives $P^{(r)}(a) \ge 1/r$ and $\|P^{(r)} - \tilde{P}\|_1 \le |\mathcal{A}| / r$, whence $\|P^{(r)} - P^*\|_1 \le 5 |\mathcal{A}| / r$.

For~(3), pushforward under $\pi$ contracts $\ell_1$-distance: $\|\pi(P^{(r)}) - \pi(P^*)\|_1 \le \|P^{(r)} - P^*\|_1 \le 5 |\mathcal{A}| / r$. Moreover, $|\operatorname{supp}(\pi(P^{(r)}))| \le |\mathcal{A}|$. For $r \ge 15 |\mathcal{A}|$, every coset probability difference satisfies $\Delta_{\bar{w}} := |\pi(P^{(r)})(\bar{w}) - \pi(P^*)(\bar{w})| \le 5 |\mathcal{A}| / r \le 1/3 < 1/e$. Since $t \mapsto -t \log_Q t$ is concave on $[0, 1]$ with value $0$ at $t = 0$, $|t_1 \log_Q t_1 - t_2 \log_Q t_2| \le |t_1 - t_2| \log_Q(1 / |t_1 - t_2|)$ whenever $|t_1 - t_2| \le 1/e$ \cite[Thm.~17.3.3]{CoverThomas2006}, and $t \mapsto t \log_Q(1/t)$ is increasing on $[0, 1/e]$. Summing over the at most $|\mathcal{A}|$ cosets in $\pi(\mathcal{A})$ yields
\[
  \bigl|H_Q(\pi(P^{(r)})) - H_Q(\pi(P^*))\bigr| \;\le\; |\mathcal{A}| \cdot \frac{5 |\mathcal{A}|}{r} \log_Q\!\left(\frac{r}{5 |\mathcal{A}|}\right) \;\le\; \frac{5 |\mathcal{A}|^2 \log_Q r}{r}. \qedhere
\]
\end{proof}

\begin{lemma}[Spanning Rigidity Lemma for nondegenerate bilinear maps]\label{lem:spanning-rigidity}
Let $\bar{B} \colon \bar{U} \times \bar{V} \to Z$ be a bilinear map over a field $F$ with $\rad_L(\bar{B}) = \{0\}$ and $\rad_R(\bar{B}) = \{0\}$. Suppose two $r$-tuples $(\bar{u}_1, \dots, \bar{u}_r), (\bar{u}'_1, \dots, \bar{u}'_r) \in \bar{U}^r$ both span $\bar{U}$, two $r$-tuples $(\bar{v}_1, \dots, \bar{v}_r), (\bar{v}'_1, \dots, \bar{v}'_r) \in \bar{V}^r$ both span $\bar{V}$, and
\[
  \bar{B}(\bar{u}'_i, \bar{v}'_j) \;=\; \bar{B}(\bar{u}_i, \bar{v}_j) \qquad \text{for all } 1 \le i, j \le r.
\]
Then there exists a \emph{unique} pair $(A, D) \in \Aut(\bar{B}) := \{(A, D) \in \GL(\bar{U}) \times \GL(\bar{V}) : \bar{B}(A y, D z) = \bar{B}(y, z) \;\forall y, z\}$ such that $\bar{u}'_i = A \bar{u}_i$ and $\bar{v}'_j = D \bar{v}_j$ for all $1 \le i, j \le r$.
\end{lemma}

\begin{proof}
Suppose $\sum_{i=1}^r \lambda_i \bar{u}_i = 0$ ($\lambda_i \in F$). Then for every $1 \le j \le r$,
\[
  \bar{B}\Biggl(\sum_{i=1}^r \lambda_i \bar{u}'_i,\, \bar{v}'_j\Biggr) = \sum_{i=1}^r \lambda_i \bar{B}(\bar{u}'_i, \bar{v}'_j) = \sum_{i=1}^r \lambda_i \bar{B}(\bar{u}_i, \bar{v}_j) = \bar{B}\Biggl(\sum_{i=1}^r \lambda_i \bar{u}_i,\, \bar{v}_j\Biggr) = 0.
\]
Because $\{\bar{v}'_1, \dots, \bar{v}'_r\}$ spans $\bar{V}$, $\sum_{i=1}^r \lambda_i \bar{u}'_i$ lies in $\rad_L(\bar{B}) = \{0\}$, so $\sum_{i=1}^r \lambda_i \bar{u}'_i = 0$. Reversing the roles of $(\bar{u}, \bar{v})$ and $(\bar{u}', \bar{v}')$ shows $\sum_{i=1}^r \lambda_i \bar{u}'_i = 0 \iff \sum_{i=1}^r \lambda_i \bar{u}_i = 0$. Because $\{\bar{u}_i\}$ and $\{\bar{u}'_i\}$ both span $\bar{U}$, the correspondence $\bar{u}_i \mapsto \bar{u}'_i$ defines a unique linear automorphism $A \in \GL(\bar{U})$ satisfying $A \bar{u}_i = \bar{u}'_i$ ($1 \le i \le r$). By left-right symmetry using $\rad_R(\bar{B}) = \{0\}$, $\bar{v}_j \mapsto \bar{v}'_j$ defines a unique linear automorphism $D \in \GL(\bar{V})$ satisfying $D \bar{v}_j = \bar{v}'_j$ ($1 \le j \le r$). Bilinearity and spanning of $\{\bar{u}_i\}$ and $\{\bar{v}_j\}$ immediately give $\bar{B}(A y, D z) = \bar{B}(y, z)$ for all $(y, z) \in \bar{U} \times \bar{V}$, i.e., $(A, D) \in \Aut(\bar{B})$.
\end{proof}

\begin{lemma}[Exact multinomial coset-fiber identity]\label{lem:coset-fibers}
Let $\pi \colon \mathcal{A} \to \bar{\mathcal{A}}$ be any map of finite sets, let $P \in \Delta(\mathcal{A})$ be a denominator-$r$ type on $\mathcal{A}$, and let $\bar{P} = \pi(P) \in \Delta(\bar{\mathcal{A}})$ be its pushforward type ($\bar{P}(\bar{w}) = \sum_{a \in \pi^{-1}(\bar{w})} P(a)$). Then for every sequence $\bar{y} = (\bar{y}_1, \dots, \bar{y}_r) \in \bar{\mathcal{A}}^r$:
\begin{equation}\label{eq:exact-fiber-count}
  \bigl|\bigl\{u \in \mathcal{T}_r(P) : \pi(u_i) = \bar{y}_i \;\forall 1 \le i \le r\bigr\}\bigr| \;=\;
  \begin{cases}
    \dfrac{|\mathcal{T}_r(P)|}{|\mathcal{T}_r(\pi(P))|} & \text{if } \bar{y} \in \mathcal{T}_r(\pi(P)),\\[10pt]
    0 & \text{if } \bar{y} \notin \mathcal{T}_r(\pi(P)).
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
If $u \in \mathcal{T}_r(P)$ satisfies $\pi(u_i) = \bar{y}_i$ for all $i$, then for each $\bar{w} \in \bar{\mathcal{A}}$ the index set $S_{\bar{w}}(\bar{y}) := \{i \in \{1, \dots, r\} : \bar{y}_i = \bar{w}\}$ must have cardinality $\sum_{a \in \pi^{-1}(\bar{w})} r P(a) = r \bar{P}(\bar{w})$, meaning $\bar{y} \in \mathcal{T}_r(\bar{P})$. Conversely, when $\bar{y} \in \mathcal{T}_r(\bar{P})$, choosing a lift $u \in \mathcal{T}_r(P)$ with $\pi(u_i) = \bar{y}_i$ is equivalent to independently partitioning each index set $S_{\bar{w}}(\bar{y})$ (of size $r \bar{P}(\bar{w})$) among the elements $a \in \pi^{-1}(\bar{w})$ with prescribed counts $r P(a)$. Multiplying these multinomial counts over all $\bar{w} \in \bar{\mathcal{A}}$ yields
\[
  \prod_{\bar{w} \in \bar{\mathcal{A}}} \frac{(r \bar{P}(\bar{w}))!}{\prod_{a \in \pi^{-1}(\bar{w})} (r P(a))!} \;=\; \frac{r! / \prod_{a \in \mathcal{A}} (r P(a))!}{r! / \prod_{\bar{w} \in \bar{\mathcal{A}}} (r \bar{P}(\bar{w}))!} \;=\; \frac{|\mathcal{T}_r(P)|}{|\mathcal{T}_r(\bar{P})|}. \qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C}, Part~\textup{(1)(a)--(b)}]
Because $\Delta(\Sigma^m) \times \Delta(\Sigma^n)$ is compact and $(P_L, P_R) \mapsto \min_{0 \neq W \subseteq (\F_Q^p)^*} (H_Q(\pi_{L(W)}(P_L)) + H_Q(\pi_{R(W)}(P_R)))/\dim W$ is a finite minimum of continuous functions, $\alpha^* = \alpha^*(B, \Sigma, Q) \ge 0$ is attained at some $(P_L^*, P_R^*)$. If $\Span(\im\, B) \subsetneq \F_Q^p$, choosing $W = (\Span\,\im\, B)^\perp \neq \{0\}$ gives $B_W \equiv 0$, so $L(W) = \F_Q^m$, $R(W) = \F_Q^n$, and $\alpha^* = 0$ (and $\Pr[R(r, s)\text{ satisfiable}] \le \Pr[\pi_W(c_1) = 0]^s \le Q^{-s} \to 0$ whenever $s = \omega(1)$). Conversely, if $\Span(\im\, B) = \F_Q^p$, then every $W \neq \{0\}$ has $B_W \not\equiv 0$, so $L(W) \subsetneq \F_Q^m$ or $R(W) \subsetneq \F_Q^n$; since $\Span(\Sigma^m) = \F_Q^m$ and $\Span(\Sigma^n) = \F_Q^n$ by Lemma~\ref{lem:type-rounding}(1), $|\pi_{L(W)}(\Sigma^m)| \ge 2$ or $|\pi_{R(W)}(\Sigma^n)| \ge 2$, making the objective strictly positive at $(\Unif(\Sigma^m), \Unif(\Sigma^n))$, whence $\alpha^* > 0$.

\textbf{(a) Unsatisfiability above threshold.} Partition $\Sigma^{rm} \times \Sigma^{rn}$ into at most $(r + 1)^{\sigma^m + \sigma^n}$ type-class products $\mathcal{T}_r(P_L) \times \mathcal{T}_r(P_R)$. For each denominator-$r$ type pair $(P_L, P_R)$, choose $0 \neq W \subseteq (\F_Q^p)^*$ with $H_Q(\pi_{L(W)}(P_L)) + H_Q(\pi_{R(W)}(P_R)) \le \alpha^* \dim W$. Because $\pi_W(F_a(u, v)) = \pi_W(c)$ depends on $(u, v)$ solely through the quotient projection $(\bar{u}, \bar{v}) \in \mathcal{T}_r(\pi_{L(W)}(P_L)) \times \mathcal{T}_r(\pi_{R(W)}(P_R))$ and $c$ is uniform and independent of $a$, each fixed $(\bar{u}, \bar{v})$ satisfies $\Pr_{a, c}[\pi_W(F_a(\bar{u}, \bar{v})) = \pi_W(c)] = Q^{-s \dim W}$. Applying~\eqref{eq:type-bounds} and a union bound over $(\bar{u}, \bar{v})$ and $(P_L, P_R)$ gives, for $s \ge \alpha^* r$:
\begin{align}
  \Pr\bigl[R(r, s)\text{ satisfiable}\bigr]
  &\le \sum_{(P_L, P_R)} \bigl|\mathcal{T}_r(\pi_{L(W)}(P_L))\bigr| \cdot \bigl|\mathcal{T}_r(\pi_{R(W)}(P_R))\bigr| \cdot Q^{-s \dim W} \nonumber\\
  &\le (r + 1)^{\sigma^m + \sigma^n} \max_{(P_L, P_R)} Q^{-\dim W \cdot (s - \alpha^* r)} \;\le\; (r + 1)^{\sigma^m + \sigma^n} Q^{-(s - \alpha^* r)}, \label{eq:ub-twosided}
\end{align}
which tends to $0$ whenever $s \ge \alpha^* r + (\sigma^m + \sigma^n) \log_Q(r + 1) + \omega(1)$.

\textbf{(b) Satisfiability and planted--uniform indistinguishability below threshold.} Assume $\alpha^* > 0$, let $(P_L^*, P_R^*)$ attain $\alpha^*$, and for $r \ge 15(\sigma^m + \sigma^n)$ construct full-support denominator-$r$ types $P_L^{(r)} \in \Delta(\Sigma^m)$ and $P_R^{(r)} \in \Delta(\Sigma^n)$ via Lemma~\ref{lem:type-rounding}(2). By~\eqref{eq:entropy-rounding-loss}, setting $C_1 := 5(\sigma^{2m} + \sigma^{2n})$ ensures that for every nonzero $W \subseteq (\F_Q^p)^*$,
\begin{equation}\label{eq:rounded-alpha-lb}
  r\Bigl(H_Q\bigl(\pi_{L(W)}(P_L^{(r)})\bigr) + H_Q\bigl(\pi_{R(W)}(P_R^{(r)})\bigr)\Bigr) \;\ge\; r \alpha^* \dim W - C_1 \log_Q r.
\end{equation}
Set $\mathcal{T} := \mathcal{T}_r(P_L^{(r)}) \times \mathcal{T}_r(P_R^{(r)})$ and $X := |\{x \in \mathcal{T} : F_a(x) = c\}|$. Since $c \sim \Unif((\F_Q^p)^s)$ is independent of $a$, $\mathbb{E}[X] = |\mathcal{T}| Q^{-p s}$. For any two candidates $x = (u, v)$ and $x' = (u', v')$ in $\mathcal{T}$, define their annihilator subspace
\[
  W(x, x') := \bigl\{\alpha \in (\F_Q^p)^* : \alpha\bigl(B(u_i, v_j) - B(u'_i, v'_j)\bigr) = 0 \;\forall 1 \le i, j \le r\bigr\}.
\]
The vector space $Z(x, x') := \Span_{\F_Q}\{B(u_i, v_j) - B(u'_i, v'_j) : 1 \le i, j \le r\} \subseteq \F_Q^p$ has dimension $p - \dim W(x, x')$. For each equation index $1 \le q' \le s$, the linear map $\F_Q^{r \times r} \to \F_Q^p$ sending $a^{(q')} \mapsto F_a(x)_{q'} - F_a(x')_{q'}$ has image $Z(x, x')$, so $\Pr_a[F_a(x) = F_a(x')] = Q^{-s(p - \dim W(x, x'))}$, and since $c$ is uniform and independent of $a$, $\Pr_{a, c}[F_a(x) = c = F_a(x')] = Q^{-2 p s} Q^{s \dim W(x, x')}$. Grouping pairs $(x, x') \in \mathcal{T}^2$ by $W = W(x, x')$ ($W = \{0\}$ contributes $\le 1$) gives
\begin{equation}\label{eq:second-moment-decomp}
  \frac{\mathbb{E}[X^2]}{\mathbb{E}[X]^2} - 1 \;=\; Q^{p s} \Pr_{a;\, x, x' \sim \Unif(\mathcal{T})}\bigl[F_a(x) = F_a(x')\bigr] - 1 \;\le\; \frac{1}{|\mathcal{T}|^2} \sum_{0 \neq W \subseteq (\F_Q^p)^*} Q^{s \dim W} \, N_W(\mathcal{T}),
\end{equation}
where $N_W(\mathcal{T}) := |\{(x, x') \in \mathcal{T}^2 : W(x, x') \supseteq W\}|$.

Fix $0 \neq W \subseteq (\F_Q^p)^*$ and any $x = (u, v) \in \mathcal{T}$. Because $P_L^{(r)}$ and $P_R^{(r)}$ have full support on $\Sigma^m$ and $\Sigma^n$, Lemma~\ref{lem:type-rounding}(1)--(2) guarantees that $\{u_i\}$ and $\{u'_i\}$ both span $\F_Q^m$ (so $\{\bar{u}_i\}$ and $\{\bar{u}'_i\}$ both span $\F_Q^m / L(W)$) and $\{v_j\}$ and $\{v'_j\}$ both span $\F_Q^n$ (so $\{\bar{v}_j\}$ and $\{\bar{v}'_j\}$ both span $\F_Q^n / R(W)$). By Lemma~\ref{lem:spanning-rigidity} applied to $\bar{B}_W$, every $x' = (u', v') \in \mathcal{T}$ with $W(x, x') \supseteq W$ (i.e., $\bar{B}_W(\bar{u}'_i, \bar{v}'_j) = \bar{B}_W(\bar{u}_i, \bar{v}_j)$ for all $i, j$) satisfies $\pi_{L(W)}(u'_i) = A \pi_{L(W)}(u_i)$ and $\pi_{R(W)}(v'_j) = D \pi_{R(W)}(v_j)$ for a unique $(A, D) \in \Aut(\bar{B}_W)$. For each fixed $(A, D) \in \Aut(\bar{B}_W)$ (at most $Q^{m^2 + n^2}$ pairs), Lemma~\ref{lem:coset-fibers} bounds the number of such $u' \in \mathcal{T}_r(P_L^{(r)})$ and $v' \in \mathcal{T}_r(P_R^{(r)})$ by $|\mathcal{T}_r(P_L^{(r)})| / |\mathcal{T}_r(\pi_{L(W)}(P_L^{(r)}))|$ and $|\mathcal{T}_r(P_R^{(r)})| / |\mathcal{T}_r(\pi_{R(W)}(P_R^{(r)}))|$, respectively! Summing over $x \in \mathcal{T}$ and $(A, D) \in \Aut(\bar{B}_W)$ yields
\[
  \frac{N_W(\mathcal{T})}{|\mathcal{T}|^2} \;\le\; \frac{Q^{m^2 + n^2}}{\bigl|\mathcal{T}_r(\pi_{L(W)}(P_L^{(r)}))\bigr| \cdot \bigl|\mathcal{T}_r(\pi_{R(W)}(P_R^{(r)}))\bigr|}.
\]
Substituting this bound together with~\eqref{eq:type-bounds} and~\eqref{eq:rounded-alpha-lb} into~\eqref{eq:second-moment-decomp} (and noting that $(\F_Q^p)^*$ has at most $Q^{p^2}$ subspaces) gives, for $s \le \alpha^* r$:
\begin{align}
  \frac{\mathbb{E}[X^2]}{\mathbb{E}[X]^2} - 1
  &\le Q^{p^2 + m^2 + n^2} (r + 1)^{\sigma^m + \sigma^n} Q^{C_1 \log_Q r} \max_{1 \le d \le p} Q^{d(s - \alpha^* r)} \nonumber\\
  &\le Q^{p^2 + m^2 + n^2} (r + 1)^{\sigma^m + \sigma^n + C_1} Q^{s - \alpha^* r}. \label{eq:second-moment-final}
\end{align}
Taking $C := C_1 + \sigma^m + \sigma^n$, whenever $s \le \alpha^* r - C \log_Q r - \omega(1)$, the right-hand side of~\eqref{eq:second-moment-final} is $o(1)$ as $r \to \infty$. By the Paley--Zygmund inequality, $\Pr[R(r, s)\text{ satisfiable}] \ge \Pr[X > 0] \ge \mathbb{E}[X]^2 / \mathbb{E}[X^2] = 1 - o(1)$, and by the leftover hash bound~\eqref{eq:lhl-tv} together with~\eqref{eq:second-moment-decomp}, $\TV((a, F_a(x)), (a, c)) \le \frac{1}{2}(\mathbb{E}[X^2]/\mathbb{E}[X]^2 - 1)^{1/2} = o(1)$.
\end{proof}

\subsection{Analytical Proof of the \texorpdfstring{$3 \times 3 \to 2$}{3 x 3 -> 2} \texorpdfstring{$\F_5$}{F5} Refutation of the Quotient Hartley Conjecture}\label{subsec:hartley-counterexample}

The naive quotient Hartley bound replaces the coupled variational Shannon optimization~\eqref{eq:intro-alpha-star} by uniform coset counting on each subspace $W$ independently:
\[
  \alpha_{\mathrm{Hartley}}^*(B, \Sigma, Q) := \min_{0 \neq W \subseteq (\F_Q^p)^*} \frac{\log_Q\bigl|\pi_{L(W)}(\Sigma^m)\bigr| + \log_Q\bigl|\pi_{R(W)}(\Sigma^n)\bigr|}{\dim W}.
\]
Because $H_Q(\pi(P)) \le \log_Q |\operatorname{supp}(\pi(P))|$, one always has $\alpha^*(B, \Sigma, Q) \le \alpha_{\mathrm{Hartley}}^*(B, \Sigma, Q)$. Why can strict inequality occur on a nondegenerate bilinear map? Because attaining $\log_Q |\Sigma^m|$ on a full-rank subspace $W_{\mathrm{full}}$ forces $P_L$ to be \emph{uniform} on $\Sigma^m$, whereas under an additive projection $\pi_{L(W_1)}(u) = u_1 + u_2 + u_3 \bmod 5$, the pushforward of $\Unif(\{0, 1\}^3)$ is the binomial law $(\frac{1}{8}, \frac{3}{8}, \frac{3}{8}, \frac{1}{8})$ on $\{0, 1, 2, 3\} \subset \F_5$, which is \emph{non-uniform} and strictly loses entropy below $\log_5 4$!

\begin{proof}[Proof of Theorem~\ref{thm:C}, Part~\textup{(1)(c)}]
Take $Q = 5$, $\Sigma = \{0, 1\} \subset \F_5$, and $B \colon \F_5^3 \times \F_5^3 \to \F_5^2$ defined by
\[
  B_1(u, v) := (u_1 + u_2 + u_3) v_1, \qquad B_2(u, v) := u_1 v_2 + u_2 v_3 + u_3(v_2 + v_3).
\]
\emph{Step 1 (Nondegeneracy).} If $B(u, e_1) = B(u, e_2) = B(u, e_3) = 0$, then $u_1 + u_2 + u_3 = 0$, $u_1 + u_3 = 0$, and $u_2 + u_3 = 0$ in $\F_5$, giving $u_1 = u_2 = -u_3$ and $-u_3 = u_1 + u_2 + u_3 = 0$, so $u = 0$. If $B(e_1, v) = B(e_2, v) = B(e_3, v) = 0$, then $v_1 = 0$, $v_2 = 0$, and $v_3 = 0$, so $v = 0$. Hence $\rad_L(B) = \rad_R(B) = \{0\}$ and $\Span(\im\, B) = \F_5^2$.

\emph{Step 2 (Exact evaluation over all $7$ nonzero subspaces of $(\F_5^2)^*$).} There is one $2$-dimensional subspace $W_{\mathrm{full}} = (\F_5^2)^*$ and $\frac{5^2 - 1}{5 - 1} = 6$ $1$-dimensional subspaces:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item $W_{\mathrm{full}}$ ($\dim 2$): $L(W_{\mathrm{full}}) = R(W_{\mathrm{full}}) = \{0\}$, $|\{0,1\}^3| = 8$, Hartley ratio $(2 \log_5 8)/2 = \log_5 8$.
  \item $W_1 = \Span\{(1, 0)\}$ ($\dim 1$): $B_{W_1}(u, v) = (u_1 + u_2 + u_3)v_1$ has $L(W_1) = \{u_1 + u_2 + u_3 = 0\}$ ($\pi_{L(W_1)}(\{0,1\}^3) = \{0, 1, 2, 3\} \subset \F_5$, size $4$, since $3 < 5$ avoids wrap-around!) and $R(W_1) = \{v_1 = 0\}$ ($\pi_{R(W_1)}(\{0,1\}^3) = \{0, 1\}$, size $2$), Hartley ratio $\log_5 4 + \log_5 2 = \log_5 8$.
  \item $W_2 = \Span\{(0, 1)\}$ ($\dim 1$): $B_2$ has matrix $M_2 = \bigl(\begin{smallmatrix}0&1&0\\0&0&1\\0&1&1\end{smallmatrix}\bigr)$ of rank $2$, with $L(W_2) = \Span\{(1, 1, -1)^{\mathsf T}\}$ (note that $(u - u') = c(1, 1, -1)^{\mathsf T} \in \{-1, 0, 1\}^3$ with $c \neq 0$ holds solely for $\{u, u'\} = \{(1, 1, 0)^{\mathsf T}, (0, 0, 1)^{\mathsf T}\}$, colliding a single pair in $\{0, 1\}^3$ so $|\pi_{L(W_2)}(\{0, 1\}^3)| = 7$) and $R(W_2) = \Span\{e_1\}$ ($|\pi_{R(W_2)}(\{0, 1\}^3)| = 4$), Hartley ratio $\log_5(28) > \log_5 8$.
  \item $W_{a, 1} = \Span\{(a, 1)\}$ for $a \in \{1, 2, 3, 4\}$ ($\dim 1$): $a B_1 + B_2$ has matrix $\bigl(\begin{smallmatrix}a&1&0\\a&0&1\\a&1&1\end{smallmatrix}\bigr)$ of determinant $a(0 - 1) - 1(a - a) = -a \not\equiv 0 \pmod 5$, so $L(W_{a, 1}) = R(W_{a, 1}) = \{0\}$ and Hartley ratio $2 \log_5 8 > \log_5 8$.
\end{itemize}
Thus $\alpha_{\mathrm{Hartley}}^*(B, \{0, 1\}, 5) = \log_5 8 \approx 1.292030$.

\emph{Step 3 (Exact KKT solution for $\alpha^*(B, \{0, 1\}, 5)$).} For any $(P_L, P_R)$, we have
\begin{align*}
  f_{\mathrm{full}}(P_L, P_R) &:= \frac{H_5(P_L) + H_5(P_R)}{2}, \\
  f_1(P_L, P_R) &:= H_5\bigl(u_1 + u_2 + u_3 \text{ under } P_L\bigr) + H_5\bigl(v_1 \text{ under } P_R\bigr).
\end{align*}
Replacing $P_R$ by $\Unif(\{0, 1\}^3)$ simultaneously maximizes $H_5(P_R) = \log_5 8$ and $H_5(v_1) = \log_5 2$ (and attains $\ge \log_5 4$ on $W_2$), while by concavity of Shannon entropy and $S_3 \times \Z/2\Z$ symmetry ($u \mapsto (1-u_1, 1-u_2, 1-u_3)$), averaging $P_L$ over permutations and bit-complementation can only increase both $H_5(P_L)$ and $H_5(u_1 + u_2 + u_3)$. Such a symmetric $P_L$ is parameterized by $t := P_L(000) + P_L(111) \in [0, 1]$, assigning $t/2$ to each of $\{000, 111\}$ and $(1 - t)/6$ to each of the six vectors of weight $1$ or $2$. Under this $P_L$, $u_1 + u_2 + u_3 \in \{0, 1, 2, 3\}$ has probabilities $(t/2, (1-t)/2, (1-t)/2, t/2)$, so
\begin{align*}
  f_{\mathrm{full}}(t) &= \frac{1}{2}\Bigl(\log_5 2 + h_5(t) + (1 - t)\log_5 3 + \log_5 8\Bigr) = \log_5 4 + \frac{h_5(t) + (1 - t)\log_5 3}{2},\\
  f_1(t) &= \log_5 2 + h_5(t) + \log_5 2 = \log_5 4 + h_5(t),
\end{align*}
where $h_5(t) := -t \log_5 t - (1 - t)\log_5(1 - t)$. Equating $f_{\mathrm{full}}(t) = f_1(t)$ gives $h_5(t) = (1 - t)\log_5 3$, i.e., $h_e(t) = (1 - t)\ln 3$, which has unique root $t_* \approx 0.3909026$ on $(0, 1)$ (where $f_1'(t_*) > 0 > f_{\mathrm{full}}'(t_*)$, certifying global minimax optimality across $t \in [0, 1]$, while $W_2$ and $W_{a,1}$ remain strictly inactive with values $> 1.9$). Evaluating at $t_*$ gives $\alpha^*(B, \{0, 1\}, 5) = \log_5 4 + h_5(t_*) \approx 1.277119 < 1.292030 = \log_5 8$.
\end{proof}

\subsection{One-Sided Box-Constrained \texorpdfstring{$B$-$\SIS$}{B-SIS} and the \texorpdfstring{$5 \times 6 \to 2$}{5 x 6 -> 2} Quotient-Projection Collapse}\label{subsec:onesided-bsis}

We now turn to Part~(2) of Theorem~\ref{thm:C}: for a left-nondegenerate bilinear map $B \colon \F_q^m \times \F_q^n \to \F_q^p$ over a prime field $\F_q$ and a box $\Sigma \subseteq \F_q$ with $0 \in \Sigma$ and $|\Sigma| \ge 2$, a uniform key $W = (w_{q', i}) \sim \Unif((\F_q^n)^{s \times r})$ defines the linear hash $h_W(u)_{q'} = \sum_{i=1}^r B(u_i, w_{q', i})$. In contrast to the two-sided problem~\eqref{eq:random-bsys}, here $u = 0$ always satisfies $h_W(0) = 0$, and a nonzero sequence $u = (u_1, \dots, u_r) \in (\Sigma^m)^r \setminus \{0\}$ need \emph{not} span all of $\F_q^m$: it spans some nonzero subspace $V = \Span_{\F_q}\{u_1, \dots, u_r\} \subseteq \F_q^m$ (having $|V \cap \Sigma^m| \ge 2$ since $0 \in V \cap \Sigma^m$ and some $u_i \neq 0$), which explains the outer maximization over subspaces $V$ in~\eqref{eq:intro-alpha-sis}.

\begin{proof}[Proof of Theorem~\ref{thm:C}, Part~\textup{(2)}]\label{subsec:bsis-counterexample}
Replacing any subspace $V \subseteq \F_q^m$ ($|V \cap \Sigma^m| \ge 2$) by $\tilde{V} := \Span_{\F_q}(V \cap \Sigma^m)$ leaves $V \cap \Sigma^m$ unchanged and shrinks $\Span\, B(\tilde{V}, \F_q^n) \subseteq \Span\, B(V, \F_q^n)$, which can only increase the inner minimum in~\eqref{eq:intro-alpha-sis}; hence $\alpha_{\SIS}^*(B, \Sigma, q)$ is attained on a box-spanned nonzero subspace $V^* = \Span_{\F_q}(\mathcal{A}^*)$ where $\mathcal{A}^* := V^* \cap \Sigma^m$ ($|\mathcal{A}^*| \ge 2$). Because $B$ is left-nondegenerate and $V^* \neq \{0\}$, $\Span\, B(V^*, \F_q^n) \neq \{0\}$, and for every nonzero $W' \subseteq (\Span\, B(V^*, \F_q^n))^*$ one has $L_{V^*}(W') \subsetneq V^*$, so $|\pi_{L_{V^*}(W')}(\mathcal{A}^*)| \ge 2$ and $\alpha_{\SIS}^* > 0$.

\textbf{Collision-freeness above threshold.} Partition $(\Sigma^m)^r \setminus \{0\}$ according to the nonzero subspace $V := \Span_{\F_q}\{u_1, \dots, u_r\}$ (at most $q^{m^2}$ subspaces, each satisfying $V = \Span(V \cap \Sigma^m)$ and $|V \cap \Sigma^m| \ge 2$) and the denominator-$r$ empirical type $P \in \Delta(V \cap \Sigma^m)$ (at most $(r + 1)^{|\Sigma|^m}$ types). For each $(V, P)$, pick a nonzero $W' \subseteq (\Span\, B(V, \F_q^n))^*$ satisfying $H_q(\pi_{L_V(W')}(P)) \le \alpha_{\SIS}^* \dim W'$. For every $u \in \mathcal{T}_r(P)$ with $\Span\{u_1, \dots, u_r\} = V$, its quotient sequence $\bar{u} = (\bar{u}_1, \dots, \bar{u}_r)$ with $\bar{u}_i := \pi_{L_V(W')}(u_i)$ spans $V / L_V(W')$. We verify that for each row $1 \le q' \le s$, the linear map $\Theta_{\bar{u}} \colon (\F_q^n)^r \to (W')^*$ given on $w = (w_{q', 1}, \dots, w_{q', r})$ and $\alpha \in W'$ by $\Theta_{\bar{u}}(w)(\alpha) := \sum_{i=1}^r \alpha(B(u_i, w_{q', i}))$ is \emph{surjective} onto $(W')^*$: indeed, if $\alpha \in W'$ annihilates $\im\, \Theta_{\bar{u}}$, then $\alpha(B(u_i, w_0)) = 0$ for all $1 \le i \le r$ and all $w_0 \in \F_q^n$; since $\{u_i\}$ spans $V$, $\alpha(B(v, w_0)) = 0$ for all $v \in V$ and $w_0 \in \F_q^n$, i.e., $\alpha$ vanishes identically on $\Span\, B(V, \F_q^n)$, forcing $\alpha = 0$ in $W' \subseteq (\Span\, B(V, \F_q^n))^*$. Thus $\Pr_W[\pi_{W'}(h_W(u)) = 0] = q^{-s \dim W'}$ depends only on $\bar{u} \in \mathcal{T}_r(\pi_{L_V(W')}(P))$. Union-bounding via~\eqref{eq:type-bounds} gives, for $s \ge \alpha_{\SIS}^* r$:
\[
  \Pr_W\bigl[\exists u \in (\Sigma^m)^r \setminus \{0\} : h_W(u) = 0\bigr] \;\le\; q^{m^2} (r + 1)^{|\Sigma|^m} q^{-(s - \alpha_{\SIS}^* r)},
\]
which tends to $0$ whenever $s \ge \alpha_{\SIS}^* r + |\Sigma|^m \log_q(r + 1) + \omega(1)$.

\textbf{Existence and leftover-hash uniformity below threshold.} Let $(V^*, P^*)$ attain $\alpha_{\SIS}^*$ with $\mathcal{A}^* = V^* \cap \Sigma^m$ and $V^* = \Span(\mathcal{A}^*)$, and let $P^{(r)} \in \Delta(\mathcal{A}^*)$ be the full-support denominator-$r$ rounding from Lemma~\ref{lem:type-rounding}(2). Every $u \in \mathcal{T} := \mathcal{T}_r(P^{(r)})$ deterministically spans $V^*$ (so $u \neq 0$), and $r H_q(\pi_{L_{V^*}(W')}(P^{(r)})) \ge r \alpha_{\SIS}^* \dim W' - C_1 \log_q r$ ($C_1 = 5 |\Sigma|^{2m}$). Put $Z^* := \Span\, B(V^*, \F_q^n)$, $D^* := \dim Z^* \ge 1$, and $X := |\{u \in \mathcal{T} : h_W(u) = 0\}|$. By the surjectivity check above at $W' = (Z^*)^*$, $\Pr_W[h_W(u) = 0] = q^{-s D^*}$ for every $u \in \mathcal{T}$, so $\mathbb{E}[X] = |\mathcal{T}| q^{-s D^*}$.

For any pair $(u, u') \in \mathcal{T}^2$, let $\mathcal{R}(u, u') := \{(\alpha, \beta) \in (Z^*)^* \times (Z^*)^* : \alpha(B(u_i, w)) = \beta(B(u'_i, w)) \;\forall 1 \le i \le r,\, w \in \F_q^n\}$ be the annihilator of the joint image of $(w_1, \dots, w_r) \mapsto (\sum_i B(u_i, w_i), \sum_i B(u'_i, w_i))$ in $Z^* \times Z^*$, and set $\delta(u, u') := \dim \mathcal{R}(u, u') \in \{0, \dots, D^*\}$, so $\Pr_W[h_W(u) = 0 = h_W(u')] = q^{-s(2 D^* - \delta(u, u'))}$. Because $\{u_i\}$ and $\{u'_i\}$ both span $V^*$, $(\alpha, 0) \in \mathcal{R}(u, u') \implies \alpha = 0$ and $(0, \beta) \in \mathcal{R}(u, u') \implies \beta = 0$! Therefore $\mathcal{R}(u, u')$ is the graph $\{(\alpha, \phi(\alpha)) : \alpha \in W_1\}$ of a linear isomorphism $\phi \colon W_1 \xrightarrow{\sim} W_2$ between two $\delta$-dimensional subspaces $W_1, W_2 \subseteq (Z^*)^*$.

Fix any triple $(W_1, W_2, \phi)$ with $\delta = \dim W_1 = \dim W_2 \ge 1$ (there are at most $q^{3 p^2}$ such triples), and put $K_1 := L_{V^*}(W_1)$, $K_2 := L_{V^*}(W_2)$. If $(u, u') \in \mathcal{T}^2$ satisfies $\mathcal{R}(u, u') \supseteq \mathrm{graph}(\phi)$, then for any $\bar{v} \in V^* / K_1$, writing $v = \sum_{i=1}^r \lambda_i u_i$ gives $\phi(\alpha)(B(\sum_i \lambda_i u'_i, w)) = \alpha(B(v, w))$ for all $\alpha \in W_1, w \in \F_q^n$, which uniquely determines $\psi(\bar{v}) := \pi_{K_2}(\sum_i \lambda_i u'_i) \in V^* / K_2$ via an injective linear map $\psi \colon V^* / K_1 \hookrightarrow V^* / K_2$ (actually an isomorphism by symmetry of $\phi^{-1}$) such that $\pi_{K_2}(u'_i) = \psi(\pi_{K_1}(u_i))$ for all $1 \le i \le r$! Applying Lemma~\ref{lem:coset-fibers} on both factors ($\mathcal{T}_j := \mathcal{T}_r(\pi_{K_j}(P^{(r)}))$ for $j = 1, 2$):
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item at most $\min(|\mathcal{T}_1|, |\mathcal{T}_2|)$ sequences $\bar{u} \in \mathcal{T}_1$ satisfy $\psi(\bar{u}) \in \mathcal{T}_2$;
  \item each such $\bar{u}$ has $|\mathcal{T}| / |\mathcal{T}_1|$ lifts $u \in \mathcal{T}$, and $\bar{u}' = \psi(\bar{u})$ has $|\mathcal{T}| / |\mathcal{T}_2|$ lifts $u' \in \mathcal{T}$.
\end{itemize}
Multiplying and dividing by $|\mathcal{T}|^2$ bounds the fraction of pairs $(u, u') \in \mathcal{T}^2$ compatible with $(W_1, W_2, \phi)$ by $\min(|\mathcal{T}_1|, |\mathcal{T}_2|) / (|\mathcal{T}_1| \cdot |\mathcal{T}_2|) \le |\mathcal{T}_1|^{-1/2} |\mathcal{T}_2|^{-1/2}$. By~\eqref{eq:type-bounds}, $|\mathcal{T}_j| \ge (r + 1)^{-|\mathcal{A}^*|} q^{r \delta \alpha_{\SIS}^* - C_1 \log_q r}$, whence
\[
  \frac{\mathbb{E}[X^2]}{\mathbb{E}[X]^2} - 1 \;\le\; q^{3 p^2} (r + 1)^{|\mathcal{A}^*| + C_1} \max_{1 \le \delta \le D^*} q^{\delta(s - \alpha_{\SIS}^* r)},
\]
which is $o(1)$ whenever $s \le \alpha_{\SIS}^* r - (C_1 + |\Sigma|^m) \log_q r - \omega(1)$, yielding $\Pr_W[X > 0] \to 1$ by Paley--Zygmund and $\TV((W, h_W(u)), (W, c)) \to 0$ ($c \sim \Unif((Z^*)^s)$) by~\eqref{eq:lhl-tv}.

\textbf{Explicit $5 \times 6 \to 2$ $\F_5$ quotient-projection collapse.} Let $q = 5$, $\Sigma = \{0, 1\}$, and $B \colon \F_5^5 \times \F_5^6 \to \F_5^2$ be $B(u, v) := ((u_1 + u_2 + u_3 + u_4 + u_5) v_1,\; \sum_{k=1}^5 u_k v_{k+1})$. Since $B(u, e_{k+1}) = (0, u_k)$ ($1 \le k \le 5$), $\rad_L(B) = \{0\}$, and for $V = \F_5^5$ the naive subspace-volume ratio is $\frac{\log_5 |\{0,1\}^5|}{2} = \frac{5}{2}\log_5 2 \approx 1.076691$. However:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em,itemsep=2pt]
  \item On $V = \F_5^5$, take the $1$-dimensional functional subspace $W'_1 = \Span\{(1, 0)\} \subset (\F_5^2)^*$. Then $L_{\F_5^5}(W'_1) = \{u \in \F_5^5 : \sum_{k=1}^5 u_k = 0\}$ has quotient $\F_5^5 / L_{\F_5^5}(W'_1) \cong \F_5$ of cardinality $5$, so $H_5(\pi_{L(W'_1)}(P)) \le \log_5 5 = 1$ for \emph{every} $P \in \Delta(\{0, 1\}^5)$!
  \item On any proper subspace $V \subsetneq \F_5^5$ ($|V \cap \{0,1\}^5| \ge 2$): if $\dim \Span\, B(V, \F_5^6) = 2$, testing $W'_1$ still caps the inner minimum at $\le \log_5 5 = 1$. Could $\dim \Span\, B(V, \F_5^6) = 1$? Because $\{B_2(u, e_{k+1})\}_{k=1}^5 = \{u_k\}_{k=1}^5$ recovers $u \neq 0$, $B_2$ never vanishes on a nonzero $V$, so $\dim \Span\, B(V, \F_5^6) = 1$ forces $B_1(V, \F_5^6) = \{0\}$ (as $v_1$ is independent of $v_2, \dots, v_6$), i.e., $V \subseteq \{\sum_{k=1}^5 u_k \equiv 0 \pmod 5\}$! Yet $\{u \in \{0, 1\}^5 : \sum_{k=1}^5 u_k \equiv 0 \pmod 5\} = \{00000, 11111\}$ has cardinality only $2$, capping its ratio at $\log_5 2 \approx 0.4307 < 1$!
  \item Conversely, on $V^* = \F_5^5$, define $P^* \in \Delta(\{0, 1\}^5)$ by $P^*(u) := 1/10$ if $\mathrm{wt}_H(u) \in \{0, 5\}$, $1/25$ if $\mathrm{wt}_H(u) \in \{1, 4\}$ ($5$ vectors each), and $1/50$ if $\mathrm{wt}_H(u) \in \{2, 3\}$ ($10$ vectors each); note $2(\frac{1}{10}) + 10(\frac{1}{25}) + 20(\frac{1}{50}) = 1$. Under $\sum_{k=1}^5 u_k \bmod 5$, residue $0$ receives $\frac{1}{10} + \frac{1}{10} = \frac{1}{5}$ and each residue $1, 2, 3, 4$ receives $5(\frac{1}{25}) = \frac{1}{5}$ or $10(\frac{1}{50}) = \frac{1}{5}$, so $\pi_{L(W'_1)}(P^*) = \Unif(\F_5)$ has $H_5 = 1$! Meanwhile $H_5(P^*) = \frac{1}{5}\log_5 10 + \frac{2}{5}\log_5 25 + \frac{2}{5}\log_5 50 = 2 + \frac{3}{5}\log_5 2 \approx 2.0584 > 2$ (giving $H_5(P^*)/2 \approx 1.0292 > 1$ on $W'_{\mathrm{full}}$, and $> 2 > 1$ on $W'_2$ and all $W'_{a,1} = \Span\{(a, 1)\}$ since $(a + v_{k+1})$ makes $L(W'_{a,1}) = \{0\}$).
\end{enumerate}
Hence $\alpha_{\SIS}^*(B, \{0, 1\}, 5) = 1 < \frac{5}{2}\log_5 2 \approx 1.076691$.
\end{proof}

\section{The Nucleus Tensor-Product Lemma and Kronecker Cancellation Dichotomy}\label{sec:kronecker}

In this section we prove Part~(1) of Theorem~\ref{thm:D}, resolving when tensoring a $3$-tensor (or bilinear system) $a \in F^{s \times r \times r}$ with a fixed bilinear map $B \colon F^m \times F^n \to F^p$ over an arbitrary field $F$ can be uniquely cancelled:
\[
  a \otimes_F B \;\cong_F\; a' \otimes_F B \quad \stackrel{?}{\Longrightarrow} \quad a \;\cong_F\; a'.
\]
Recall from Section~\ref{sec:intro} that a $B$-system $\sum_{i,j=1}^r a^{(q')}_{ij} B(u_i, v_j) = c_{q'}$ ($1 \le q' \le s$) has ambient coefficient $3$-tensor $a \otimes_F B \colon (F^r \otimes_F F^m) \times (F^r \otimes_F F^n) \to (F^s \otimes_F F^p)$. Shape-preserving equivalences mixing the $r$ block variables and $s$ block equations correspond to $3$-tensor isomorphism $a \cong_F a'$ under $\GL_s(F) \times \GL_r(F) \times \GL_r(F)$, whereas arbitrary linear coordinate changes forgetting the $B$-block structure correspond to $\GL_{sp}(F) \times \GL_{rm}(F) \times \GL_{rn}(F)$-isomorphism $a \otimes_F B \cong_F a' \otimes_F B$ \cite{BurgisserClausenShokrollahi1997,FutornyGrochowSergeichuk2019,GrochowQiao2023TI}. Thus Kronecker cancellation is the exact algebraic condition guaranteeing that hiding a $B$-system via an unstructured change of basis leaks no extra collisions beyond the isomorphism class of $a$.

\subsection{Proof of the Nucleus Tensor-Product Lemma}\label{subsec:nucleus-lemma}

We first prove that for any two concise $3$-tensors $a$ and $B$ over any field $F$ (with zero restriction on $\operatorname{char}(F)$ or algebraic closure), all four associative nuclei~\eqref{eq:def-lc}--\eqref{eq:def-cent} distribute cleanly across Kronecker products.

\begin{lemma}[Nucleus Tensor-Product Lemma]\label{lem:nucleus-product}
Let $F$ be any field, and let $a \colon U_1 \times V_1 \to W_1$ and $B \colon U_2 \times V_2 \to W_2$ be concise $3$-tensors over $F$. Then $a \otimes_F B \colon (U_1 \otimes_F U_2) \times (V_1 \otimes_F V_2) \to (W_1 \otimes_F W_2)$ is concise, and inside the respective endomorphism algebras one has exact equalities:
\begin{align}
  \LC(a \otimes_F B) &= \LC(a) \otimes_F \LC(B), &
  \RC(a \otimes_F B) &= \RC(a) \otimes_F \RC(B), \label{eq:nuc-lc-rc}\\
  \Mid(a \otimes_F B) &= \Mid(a) \otimes_F \Mid(B), &
  \Cent(a \otimes_F B) &= \Cent(a) \otimes_F \Cent(B). \label{eq:nuc-mid-cent}
\end{align}
\end{lemma}

\begin{proof}
To check conciseness of $a \otimes_F B$: $\Span(\im(a \otimes_F B)) = \Span(\im\, a) \otimes_F \Span(\im\, B) = W_1 \otimes_F W_2$. If $z = \sum_{i=1}^d e_i \otimes y_i \in \rad_L(a \otimes_F B)$ where $\{e_1, \dots, e_d\}$ is an $F$-basis of $U_1$, then for all $v_1 \in V_1$ and $v_2 \in V_2$, $\sum_{i=1}^d a(e_i, v_1) \otimes B(y_i, v_2) = 0$. Applying $\mathrm{id}_{W_1} \otimes \psi$ for any $\psi \in W_2^*$ shows $\sum_{i=1}^d \psi(B(y_i, v_2)) e_i \in \rad_L(a) = \{0\}$, so $\psi(B(y_i, v_2)) = 0$ for all $\psi, v_2, i$, forcing $y_i \in \rad_L(B) = \{0\}$ for all $i$, hence $z = 0$. By symmetry, $\rad_R(a \otimes_F B) = \{0\}$.

We now prove $\LC(a \otimes_F B) = \LC(a) \otimes_F \LC(B)$. The reverse inclusion $\LC(a) \otimes_F \LC(B) \subseteq \LC(a \otimes_F B)$ is immediate on pure tensors $(L_1 \otimes L_2, S_1 \otimes S_2)$ and extends by linearity. Conversely, let $(L, S) \in \LC(a \otimes_F B) \subseteq \End_F(U_1 \otimes_F U_2) \times \End_F(W_1 \otimes_F W_2)$, so that for all $u_1 \in U_1$, $u_2 \in U_2$, $v_1 \in V_1$, and $v_2 \in V_2$,
\begin{equation}\label{eq:lc-tensor-eq}
  (a \otimes_F B)\bigl(L(u_1 \otimes u_2),\, v_1 \otimes v_2\bigr) \;=\; S\bigl(a(u_1, v_1) \otimes B(u_2, v_2)\bigr).
\end{equation}
Under the canonical isomorphism $\End_F(X_1 \otimes_F X_2) \cong \End_F(X_1) \otimes_F \End_F(X_2)$, every linear functional $\xi \in \End_F(X_2)^*$ induces a slice contraction $(\mathrm{id}_{\End(X_1)} \otimes \xi) \colon \End_F(X_1 \otimes_F X_2) \to \End_F(X_1)$. For each triple $(\psi, u_2, v_2) \in W_2^* \times U_2 \times V_2$, define two linear functionals $\eta_{\psi, u_2, v_2} \in \End_F(U_2)^*$ and $\theta_{\psi, u_2, v_2} \in \End_F(W_2)^*$ by
\[
  \eta_{\psi, u_2, v_2}(M) := \psi\bigl(B(M u_2, v_2)\bigr), \qquad
  \theta_{\psi, u_2, v_2}(N) := \psi\bigl(N(B(u_2, v_2))\bigr).
\]
Expanding $L = \sum_\alpha P_\alpha \otimes M_\alpha$ and $S = \sum_\beta Q_\beta \otimes N_\beta$ and applying $\mathrm{id}_{W_1} \otimes \psi$ to both sides of~\eqref{eq:lc-tensor-eq} yields, for all $u_1 \in U_1$ and $v_1 \in V_1$:
\[
  a\Bigl((\mathrm{id} \otimes \eta_{\psi, u_2, v_2})(L)(u_1),\, v_1\Bigr) \;=\; (\mathrm{id} \otimes \theta_{\psi, u_2, v_2})(S)\bigl(a(u_1, v_1)\bigr).
\]
Therefore, for \emph{every} $(\psi, u_2, v_2)$, the contracted pair $\bigl((\mathrm{id} \otimes \eta_{\psi, u_2, v_2})(L),\; (\mathrm{id} \otimes \theta_{\psi, u_2, v_2})(S)\bigr)$ belongs to $\LC(a)$! Denote by $\LC_{U_1}(a) \subseteq \End_F(U_1)$ and $\LC_{W_1}(a) \subseteq \End_F(W_1)$ the two coordinate projections of $\LC(a)$. We check that the two functional families $\{\eta_{\psi, u_2, v_2}\}$ and $\{\theta_{\psi, u_2, v_2}\}$ span $\End_F(U_2)^*$ and $\End_F(W_2)^*$, respectively:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item If $M \in \End_F(U_2)$ is annihilated by all $\eta_{\psi, u_2, v_2}$, then $\psi(B(M u_2, v_2)) = 0$ for all $\psi \in W_2^*, u_2, v_2$, whence $B(M u_2, v_2) = 0$ for all $u_2, v_2$; since $\rad_L(B) = \{0\}$, $M u_2 = 0$ for all $u_2$, so $M = 0$.
  \item If $N \in \End_F(W_2)$ is annihilated by all $\theta_{\psi, u_2, v_2}$, then $N(B(u_2, v_2)) = 0$ for all $u_2, v_2$; since $\Span(\im\, B) = W_2$, $N = 0$.
\end{itemize}
By finite-dimensional linear duality, the fact that $(\mathrm{id} \otimes \xi)(L) \in \LC_{U_1}(a)$ for a spanning set of $\xi \in \End_F(U_2)^*$ forces $L \in \LC_{U_1}(a) \otimes_F \End_F(U_2)$, and similarly $S \in \LC_{W_1}(a) \otimes_F \End_F(W_2)$.

Now fix an $F$-basis $\{(A_1, C_1), \dots, (A_t, C_t)\}$ of $\LC(a)$. Because $a$ is concise, both projection maps $\LC(a) \to \LC_{U_1}(a)$ and $\LC(a) \to \LC_{W_1}(a)$ are injective: if $(A, C) \in \LC(a)$ has $A = 0$, then $C(a(u_1, v_1)) = a(0, v_1) = 0$ on $\Span(\im\, a) = W_1 \implies C = 0$; if $C = 0$, then $a(A u_1, v_1) = 0 \;\forall v_1 \implies A u_1 \in \rad_L(a) = \{0\} \implies A = 0$. Thus $\{A_1, \dots, A_t\}$ is an $F$-basis of $\LC_{U_1}(a)$ and $\{C_1, \dots, C_t\}$ is an $F$-basis of $\LC_{W_1}(a)$! Write $L = \sum_{i=1}^t A_i \otimes M_i$ and $S = \sum_{i=1}^t C_i \otimes N_i$ uniquely with $M_i \in \End_F(U_2)$ and $N_i \in \End_F(W_2)$. Substituting into~\eqref{eq:lc-tensor-eq} and using $a(A_i u_1, v_1) = C_i(a(u_1, v_1))$ yields
\[
  \sum_{i=1}^t C_i\bigl(a(u_1, v_1)\bigr) \otimes \Bigl(B(M_i u_2, v_2) - N_i\bigl(B(u_2, v_2)\bigr)\Bigr) \;=\; 0 \qquad \forall u_1, v_1, u_2, v_2.
\]
Since $\Span(\im\, a) = W_1$, we may replace $a(u_1, v_1)$ by an arbitrary vector $w_1 \in W_1$. Applying $\mathrm{id}_{W_1} \otimes \psi$ for any $\psi \in W_2^*$ shows that the operator $\sum_{i=1}^t \psi(B(M_i u_2, v_2) - N_i(B(u_2, v_2))) C_i \in \End_F(W_1)$ vanishes on all $w_1 \in W_1$. By $F$-linear independence of $C_1, \dots, C_t$, every scalar coefficient vanishes, so $B(M_i u_2, v_2) = N_i(B(u_2, v_2))$ for all $u_2, v_2$ and each $1 \le i \le t$, i.e., $(M_i, N_i) \in \LC(B)$. Hence $(L, S) = \sum_{i=1}^t (A_i, C_i) \otimes (M_i, N_i) \in \LC(a) \otimes_F \LC(B)$.

Dualizing $W$ and permuting the three tensor slots $(U, V, W^*)$ yields identical proofs for $\RC(a \otimes_F B) = \RC(a) \otimes_F \RC(B)$ and $\Mid(a \otimes_F B) = \Mid(a) \otimes_F \Mid(B)$ \cite{Wilson2009,BrooksbankWilson2012}. Finally, since conciseness makes $(L, R, S) \in \Cent(T)$ uniquely determined by $(L, S) \in \LC(T)$ and $(R, S) \in \RC(T)$ matching on $\End(W)$, intersecting $(\LC(a) \otimes \LC(B))$ with $(\RC(a) \otimes \RC(B))$ over $\LC_W(a) \otimes \LC_W(B)$ yields $\Cent(a \otimes_F B) = \Cent(a) \otimes_F \Cent(B)$.
\end{proof}

\subsection{Krull--Schmidt, Galois Descent, and Skolem--Noether Dichotomy}\label{subsec:kronecker-dichotomy}

We now prove the three regimes of Part~(1) of Theorem~\ref{thm:D}: universal cancellation when $\dim_F(\Span\,\im\, B) = 1$, Galois-descent non-cancellation and exact base-change fibers when $B = \mu_E$ is a finite field extension, and rigid Skolem--Noether cancellation when $B = \mu_A$ is a central simple $F$-algebra.

\begin{proof}[Proof of Theorem~\ref{thm:D}, Part~\textup{(1)}]
Lemma~\ref{lem:nucleus-product} establishes the nucleus identities. Notice that in all three clauses~(a)--(c), the reverse implication $a \cong_F a' \implies a \otimes_F B \cong_F a' \otimes_F B$ is trivial via $(k \otimes I_p, g \otimes I_m, h \otimes I_n)$.

\textbf{(a) Rank-$1$-target bilinear maps ($\dim_F(\Span\,\im\, B) = 1$).}
Assume $a \otimes_F B \cong_F a' \otimes_F B$, where $a, a' \in F^{s \times r \times r}$ are \emph{completely arbitrary} (possibly non-concise or having linearly dependent slices). Because $\dim_F(\Span\,\im\, B) = 1$, choosing bases of $F^p$ (whose first vector spans $\Span\,\im\, B$) and adapting bases of $F^m, F^n$ to the rank-$\rho$ scalar bilinear form ($\rho := \rk(B^1) \ge 1$) brings the slices $(B^1, \dots, B^p)$ of $B$ to $B^1 = \bigl(\begin{smallmatrix}I_\rho & 0 \\ 0 & 0\end{smallmatrix}\bigr) \in F^{m \times n}$ and $B^2 = \dots = B^p = 0$, without altering the isomorphism classes of $a \otimes_F B$ and $a' \otimes_F B$. Write the mode-$1$ slices of $a$ and $a'$ as $(A_1, \dots, A_s)$ and $(A'_1, \dots, A'_s)$ in $F^{r \times r}$. An isomorphism $(K, G, H) \in \GL_{sp}(F) \times \GL_{rm}(F) \times \GL_{rn}(F)$ from $a \otimes_F B$ to $a' \otimes_F B$ satisfies
\[
  \sum_{q'=1}^s \sum_{t'=1}^p K_{(q, t), (q', t')}\, G^{\mathsf T} (A_{q'} \otimes B^{t'}) H \;=\; A'_q \otimes B^t \qquad (1 \le q \le s,\; 1 \le t \le p).
\]
Restricting to $t = 1$ and using $B^{t'} = 0$ for $t' \ge 2$ eliminates $t' \ge 2$, leaving
\begin{equation}\label{eq:rank1-slice}
  \sum_{q'=1}^s k_{q, q'}\, G^{\mathsf T} (A_{q'} \otimes B^1) H \;=\; A'_q \otimes B^1 \qquad (1 \le q \le s),
\end{equation}
where $k = (k_{q, q'}) := (K_{(q, 1), (q', 1)}) \in F^{s \times s}$. Caution: $k$ is an $s \times s$ submatrix of $K \in \GL_{sp}(F)$ and need \emph{not} be invertible when $A_1, \dots, A_s$ are linearly dependent! To repair $k$ into an invertible matrix $\tilde{k} \in \GL_s(F)$, consider the slice maps $\phi, \phi' \colon F^s \to F^{r \times r}$ defined by $\phi(e_q) = A_q$ and $\phi'(e_q) = A'_q$. By~\eqref{eq:rank1-slice}, for every $x \in F^s$ we have $\phi'(x) \otimes B^1 = G^{\mathsf T} (\phi(k^{\mathsf T} x) \otimes B^1) H$. Since $B^1 \neq 0$ and $G, H$ are invertible, $\phi'(x) = 0 \iff \phi(k^{\mathsf T} x) = 0$, so $(k^{\mathsf T})^{-1}(\ker \phi) = \ker \phi'$ and $\dim \im(\phi') = \dim \im(\phi \circ k^{\mathsf T}) \le \dim \im(\phi)$. Reversing the roles of $a \otimes_F B$ and $a' \otimes_F B$ via $(K^{-1}, G^{-1}, H^{-1})$ gives $\dim \im(\phi) = \dim \im(\phi')$, so $\dim \ker \phi = \dim \ker \phi'$ and $k^{\mathsf T}$ maps any complement $C'$ of $\ker \phi'$ in $F^s$ injectively onto a complement $C := k^{\mathsf T}(C')$ of $\ker \phi$ in $F^s$. Defining $\tilde{k}^{\mathsf T} \colon F^s = C' \oplus \ker \phi' \to C \oplus \ker \phi = F^s$ to agree with $k^{\mathsf T}$ on $C'$ and to be an arbitrary linear isomorphism $\ker \phi' \xrightarrow{\sim} \ker \phi$ produces $\tilde{k} \in \GL_s(F)$ satisfying $\phi \circ \tilde{k}^{\mathsf T} = \phi \circ k^{\mathsf T}$ identically!

Put $\tilde{A}_q := \sum_{q'=1}^s \tilde{k}_{q, q'} A_{q'}$ ($1 \le q \le s$), so $G^{\mathsf T} (\tilde{A}_q \otimes B^1) H = A'_q \otimes B^1$ for all $1 \le q \le s$. Interpret any $s$-tuple of $r_1 \times r_2$ matrices $T = (T_1, \dots, T_s)$ as a finite-dimensional representation $M(T) = (F^{r_2}, F^{r_1}; T_1, \dots, T_s)$ of the $s$-arrow Kronecker quiver $K_s$ ($\bullet_2 \rightrightarrows_s \bullet_1$) \cite{Gabriel1972,AuslanderReitenSmalo1995}. Because $B^1 = \operatorname{diag}(I_\rho, 0)$, the pair $(G^{-\mathsf T}, H)$ defines a $K_s$-module isomorphism
\[
  M(\tilde{A})^{\oplus \rho} \oplus S_L^{\oplus r(m - \rho)} \oplus S_R^{\oplus r(n - \rho)} \;\cong_{F K_s}\; M(A')^{\oplus \rho} \oplus S_L^{\oplus r(m - \rho)} \oplus S_R^{\oplus r(n - \rho)},
\]
where $S_L = (0, F; 0, \dots, 0)$ and $S_R = (F, 0; 0, \dots, 0)$ are the two $1$-dimensional simple $K_s$-modules. Because the path algebra $F K_s$ is finite-dimensional ($K_s$ is acyclic of dimension $2 + s$), every finite-dimensional $F K_s$-module has finite length and local endomorphism rings on indecomposables, so the Krull--Schmidt theorem holds over \emph{every} field $F$ \cite{Atiyah1956,AuslanderReitenSmalo1995,CurtisReiner1981}! Cancelling $S_L^{\oplus r(m - \rho)} \oplus S_R^{\oplus r(n - \rho)}$ and dividing the multiplicity of each indecomposable summand by $\rho \ge 1$ yields $M(\tilde{A}) \cong_{F K_s} M(A')$, i.e., there exist $g, h \in \GL_r(F)$ with $g^{\mathsf T} \tilde{A}_q h = A'_q$ for all $1 \le q \le s$. Hence $(\tilde{k}, g, h)$ is an $F$-isomorphism $a \xrightarrow{\sim} a'$.

\textbf{(b) Finite field extensions ($B = \mu_E$, $[E : F] = d \ge 2$).}
For any $a \in F^{s \times r \times r}$, $a \otimes_F \mu_E \colon (F^r \otimes_F E) \times (F^r \otimes_F E) \to (F^s \otimes_F E)$ is literally the $E$-base-changed bilinear map $a_E = a \otimes_F E \colon E^r \times E^r \to E^s$ viewed over $F$ by restriction of scalars $\mathrm{Res}_{E/F}$. Consequently, any $E$-isomorphism $a_E \cong_E a'_E$ is automatically an $F$-isomorphism $a \otimes_F \mu_E \cong_F a' \otimes_F \mu_E$.
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Cancellation failure for Galois $E/F$:} Take $a = \mu_E$ and $a' = \mu_{F^d}$ (coordinatewise product on $F^d$). Over $F$, $\Cent_F(\mu_E) \cong E$ is a field whereas $\Cent_F(\mu_{F^d}) \cong F^d$ contains idempotents, so $a \not\cong_F a'$. Over $E$, Galois theory gives the $E$-algebra isomorphism $E \otimes_F E \xrightarrow{\sim} E^d$, $x \otimes y \mapsto (\sigma(x) y)_{\sigma \in \Gal(E/F)}$ \cite[Ch.~II]{Serre2002,GilleSzamuely2017}, so $a_E = \mu_{E \otimes_F E} \cong_E \mu_{E^d} = a'_E$, whence $\mu_E \otimes_F \mu_E \cong_F \mu_{F^d} \otimes_F \mu_E$.
  \item \emph{Exact Galois-form fibers when $a$ is concise and $\Cent_F(a) = F$:} Suppose $(K, G, H) \colon a \otimes_F \mu_E \xrightarrow{\sim} a' \otimes_F \mu_E$ over $F$. Since $a \otimes_F \mu_E$ is concise, so is $a' \otimes_F \mu_E$, forcing $a'$ to be concise. By Lemma~\ref{lem:nucleus-product}, $\Cent_F(a \otimes_F \mu_E) = F \otimes_F E \cong E$ and $\Cent_F(a' \otimes_F \mu_E) = \Cent_F(a') \otimes_F E$; comparing $F$-dimensions gives $\dim_F \Cent_F(a') = 1$, so $\Cent_F(a') = F$. Transporting centroids along $(K, G, H)$ maps $I \otimes E = \Cent_F(a \otimes_F \mu_E)$ isomorphically onto $I \otimes E = \Cent_F(a' \otimes_F \mu_E)$, inducing an $F$-algebra automorphism $\sigma \in \Aut_F(E)$ such that $K(I_s \otimes L_x)K^{-1} = I_s \otimes L_{\sigma(x)}$, $G(I_r \otimes L_x)G^{-1} = I_r \otimes L_{\sigma(x)}$, and $H(I_r \otimes L_x)H^{-1} = I_r \otimes L_{\sigma(x)}$ for all $x \in E$. Because $a$ has entries in $F = F^{\langle \sigma \rangle}$, $\Sigma := (I_s \otimes \sigma^{-1}, I_r \otimes \sigma^{-1}, I_r \otimes \sigma^{-1})$ is an $F$-automorphism of $a \otimes_F \mu_E$! Therefore $(K, G, H) \circ \Sigma \colon a \otimes_F \mu_E \xrightarrow{\sim} a' \otimes_F \mu_E$ commutes with multiplication by $x \in E$ on all three modes, i.e., defines an $E$-linear isomorphism $a_E \xrightarrow{\sim} a'_E$. (Thus the $F$-isomorphism classes $a'$ satisfying $a \otimes_F \mu_E \cong_F a' \otimes_F \mu_E$ are precisely the $E/F$-twisted forms of $a$, parametrized by $\im(H^1(F, \Aut(a)) \to \ker)$ when $E/F$ is Galois \cite{Serre2002}.)
\end{itemize}

\textbf{(c) Rigid Skolem--Noether cancellation for central simple algebras ($B = \mu_A$).}
Let $A$ be a finite-dimensional central simple $F$-algebra ($Z(A) = F$, no nontrivial two-sided ideals; e.g.\ $M_k(F)$ or any central division algebra \cite{Albert1939,Jacobson1989,Lam2001,GilleSzamuely2017}) with $B = \mu_A \colon A \times A \to A$. Evaluating~\eqref{eq:def-lc}--\eqref{eq:def-mid} at the multiplicative identity $1_A \in A$ immediately identifies the three nuclei of $\mu_A$ (writing $L_x(w) = x w$ and $R_y(w) = w y$):
\begin{align*}
  \LC(\mu_A) &= \bigl\{(L_x, L_x) : x \in A\bigr\} \cong A, \\
  \RC(\mu_A) &= \bigl\{(R_y, R_y) : y \in A\bigr\} \cong A^{\mathrm{op}}, \qquad
  \Mid(\mu_A) = \bigl\{(R_z, L_z) : z \in A\bigr\} \cong A^{\mathrm{op}}.
\end{align*}
Suppose $a$ is concise with $\LC(a) = \RC(a) = \Mid(a) = F$ and $(K, G, H) \colon a \otimes_F \mu_A \xrightarrow{\sim} a' \otimes_F \mu_A$ is an $F$-isomorphism (where $K$ acts on mode-$3$ output $F^s \otimes_F A$, and $G, H$ act on inputs $F^r \otimes_F A$). Conciseness passes to $a'$, and Lemma~\ref{lem:nucleus-product} yields $\LC(a') = \RC(a') = \Mid(a') = F$, identifying $\LC$, $\RC$, and $\Mid$ of both $a \otimes_F \mu_A$ and $a' \otimes_F \mu_A$ with $I \otimes \LC(\mu_A)$, $I \otimes \RC(\mu_A)$, and $I \otimes \Mid(\mu_A)$. Transport of $\LC$, $\RC$, and $\Mid$ under conjugation by $(K, G, H)$ induces three $F$-algebra automorphisms $\alpha \in \Aut_F(A)$ and $\beta, \gamma \in \Aut_F(A^{\mathrm{op}}) = \Aut_F(A)$ satisfying, for all $x, y, z \in A$:
\begin{align*}
  K (I_s \otimes L_x) K^{-1} &= I_s \otimes L_{\alpha(x)}, & G (I_r \otimes L_x) G^{-1} &= I_r \otimes L_{\alpha(x)},\\
  K (I_s \otimes R_y) K^{-1} &= I_s \otimes R_{\beta(y)}, & H (I_r \otimes R_y) H^{-1} &= I_r \otimes R_{\beta(y)},\\
  G (I_r \otimes R_z) G^{-1} &= I_r \otimes R_{\gamma(z)}, & H (I_r \otimes L_z) H^{-1} &= I_r \otimes L_{\gamma(z)}.
\end{align*}
By the Skolem--Noether theorem \cite[Thm.~4.9]{Jacobson1989} \cite[Thm.~2.7.2]{GilleSzamuely2017}, every $F$-algebra automorphism of the central simple $F$-algebra $A$ is inner! Hence there exist invertible elements $p, q, t \in A^\times$ such that $\alpha(x) = p x p^{-1}$, $\beta(y) = q^{-1} y q$, and $\gamma(z) = t^{-1} z t$ for all $x, y, z \in A$. Observe that $R_q R_y R_q^{-1}(w) = ((w q^{-1}) y) q = w (q^{-1} y q) = R_{\beta(y)}(w)$ and $L_{t^{-1}} L_z L_{t^{-1}}^{-1}(w) = t^{-1}(z(t w)) = L_{\gamma(z)}(w)$. Define three invertible $F$-linear maps $K_0, G_0, H_0 \in \GL_F(A)$ by
\[
  K_0 := L_p R_q \;\;(w \mapsto p w q), \qquad
  G_0 := L_p R_t \;\;(w \mapsto p w t), \qquad
  H_0 := L_{t^{-1}} R_q \;\;(w \mapsto t^{-1} w q).
\]
Crucially, the internal factor $t \cdot t^{-1} = 1_A$ cancels in multiplication: $G_0(w_1) H_0(w_2) = (p w_1 t)(t^{-1} w_2 q) = p (w_1 w_2) q = K_0(w_1 w_2)$ for all $w_1, w_2 \in A$, so $(K_0, G_0, H_0)$ is an \emph{autotopism} ($F$-automorphism) of $\mu_A$! Composing $(K', G', H') := (I_s \otimes K_0^{-1}, I_r \otimes G_0^{-1}, I_r \otimes H_0^{-1}) \circ (K, G, H)$ produces an $F$-isomorphism $a \otimes_F \mu_A \xrightarrow{\sim} a' \otimes_F \mu_A$ such that $K'$ commutes with both $I_s \otimes L_x$ and $I_s \otimes R_y$, $G'$ commutes with both $I_r \otimes L_x$ and $I_r \otimes R_z$, and $H'$ commutes with both $I_r \otimes L_z$ and $I_r \otimes R_y$ for all $x, y, z \in A$. Because $A$ is central simple over $F$, the map $A \otimes_F A^{\mathrm{op}} \to \End_F(A)$, $x \otimes y \mapsto L_x R_y$, is an isomorphism \cite[Thm.~4.7]{Jacobson1989}, so the centralizer of $I_d \otimes \End_F(A)$ inside $\End_F(F^d \otimes_F A)$ is $\End_F(F^d) \otimes_F I_A$. Thus $K' = k_0 \otimes I_A$, $G' = g_0 \otimes I_A$, and $H' = h_0 \otimes I_A$ with $(k_0, g_0, h_0) \in \GL_s(F) \times \GL_r(F) \times \GL_r(F)$, which immediately yields $k_0(a(u_1, v_1)) \otimes 1_A = (a'(g_0 u_1, h_0 v_1)) \otimes 1_A$, i.e., $a \cong_F a'$.
\end{proof}

\section{Characteristic-Free Alternating Orientation Equivalence and Ghost-Torus Index Laws}\label{sec:alternating}

We now prove Parts~(2) and~(3) of Theorem~\ref{thm:D}, resolving two subtle positive-characteristic phenomena in determinant-one tensor isomorphism over finite fields $\F_q$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item Reducing three-mode determinant-one $3$-tensor isomorphism ($\TI_{\SL, \F_q}$) to single-map determinant-one isometry of concise scalar-centroid alternating trilinear forms ($\AltSL_{\F_q}$) across \emph{all} finite fields $\F_q$ with $q \ge 3$—specifically overcoming the characteristic-$2$ obstruction ($q = 2^e \ge 4$) without dividing by $2$ or $6$, handling non-concise inputs via concise-leg character restriction, and establishing the $3$-torsion criterion between $\SL_n(\F_q)^3$-isotopy and single-map $\SL_n(\F_q)$-isometry (Subsection~\ref{subsec:alt-char2});
  \item Proving the all-prime ghost-torus determinant index law for the modular group algebra $\F_q[\Z/p]$ ($q = p^e$, $e \ge 2$), demonstrating that toral derivations in the Lie algebra $\Lie(\Aut(T_p))$ of a non-reduced automorphism group scheme fail to integrate to algebraic subtori of $G = \Aut(T_p)_{\mathrm{red}}$: the étale subtorus $T_R = (F[X]^\times \cap G)^\circ$ generated by $X = (D, D, D)$ is trivial with determinant index $(q - 1)^3/\gcd(\binom{p}{2}, q - 1)$, while even the full three-leg diagonal subtorus $T_{\mathrm{diag}} = ((\Gm^p)^3 \cap G)^\circ$ has rank $2 < 3$ and misses a cyclic factor of exact order $(q - 1)/\gcd(\binom{p}{2}, q - 1) > 1$ (Subsection~\ref{subsec:ghost-torus}).
\end{enumerate}

\subsection{Division-Free Alternating Character Gadgets and the Characteristic-\texorpdfstring{$2$}{2} Symplectic Centroid Lemma}\label{subsec:alt-char2}

Let $F = \F_q$ ($q \ge 3$, characteristic $p \ge 2$ arbitrary) and set $e := q - 1 \ge 2$. Given a nonzero concise $3$-tensor $T \colon V_1 \times V_2 \times V_3 \to F$ (identified as a trilinear form on $V_1 \times V_2 \times V_3$, where $g = (g_1, g_2, g_3) \in \prod_{i=1}^3 \GL(V_i, V'_i)$ is a transporter $T \to S$ if $S(g_1 u, g_2 v, g_3 w) = T(u, v, w)$; equivalently $g^{-1}$ pulls $T$ to $S$, negating character exponents uniformly across all characters) and an exponent triple $a = (a_1, a_2, a_3) \in (\Z / e \Z)^3$, we construct a concise strictly alternating trilinear form $\Phi_a(T) \in \Lambda^3(X^*)$ completely without divisions.

First, on $A := V_1 \oplus V_2 \oplus V_3$, define the division-free trilinear extension $\tau_T \colon A \times A \times A \to F$ by
\begin{equation}\label{eq:tau-divfree}
  \tau_T\bigl((u_1, v_1, w_1),\, (u_2, v_2, w_2),\, (u_3, v_3, w_3)\bigr) := \sum_{\pi \in S_3} \operatorname{sgn}(\pi)\, T\bigl(u_{\pi(1)}, v_{\pi(2)}, w_{\pi(3)}\bigr).
\end{equation}
Let us verify strict alternation $\tau_T(x, x, y) = 0$ over $\Z$ (and hence in characteristic $2$): when $x_1 = x_2 = (u, v, w)$, left-multiplying $\pi \in S_3$ by the transposition $(1\, 2)$ pairs the six permutations into three disjoint pairs $\{\mathrm{id}, (1\, 2)\}$, $\{(1\, 3), (1\, 3\, 2)\}$, and $\{(2\, 3), (1\, 2\, 3)\}$; on each pair $\{\pi, (1\, 2)\pi\}$, swapping subscripts $1 \leftrightarrow 2$ leaves $(u_{\pi(1)}, v_{\pi(2)}, w_{\pi(3)})$ identical while flipping $\operatorname{sgn}((1\, 2)\pi) = -\operatorname{sgn}(\pi)$ (and in characteristic $2$, $1 + 1 = 0$)! The same pairing by $(2\, 3)$ and $(1\, 3)$ gives $\tau_T(y, x, x) = \tau_T(x, y, x) = 0$ identically.

Second, for any covector $\eta \in X^*$ and any strictly alternating bilinear form $\omega \in \Lambda^2(X^*)$ ($\omega(y, y) = 0$, hence $\omega(z, y) = -\omega(y, z)$ in all characteristics), define the division-free exterior product
\begin{equation}\label{eq:wedge-divfree}
  (\eta \wedge \omega)(x_1, x_2, x_3) := \eta(x_1)\,\omega(x_2, x_3) - \eta(x_2)\,\omega(x_1, x_3) + \eta(x_3)\,\omega(x_1, x_2),
\end{equation}
which satisfies $(\eta \wedge \omega)(x, x, z) = \eta(x)\omega(x, z) - \eta(x)\omega(x, z) + \eta(z)\omega(x, x) = 0$ and $(\eta \wedge \omega)(x, z, x) = \eta(x)(\omega(z, x) + \omega(x, z)) = 0$ over $\Z$ (including $\operatorname{char}(F) = 2$).

Now choose positive integer multiplicities $k_1, k_2, k_3 \in \{1, \dots, e\}$ satisfying $1 - k_i \equiv a_i \pmod e$ ($i = 1, 2, 3$), set $s := k_1 + k_2 + k_3 \le 3 e$, and fix a role map $\alpha \colon \{1, \dots, s\} \to \{1, 2, 3\}$ taking value $i$ exactly $k_i$ times. Inductively pick positive integers $m_1 < m_2 < \dots < m_s$ such that for each $1 \le j \le s$:
\begin{equation}\label{eq:mj-gap-congruence}
  m_j \;>\; \dim A + 2 s + \sum_{\ell=1}^{j-1} m_\ell \qquad \text{and} \qquad m_j \;\equiv\; 1 - \dim V_{\alpha(j)} \pmod{q - 1}.
\end{equation}
Since $s \le 3(q - 1) = O_q(1)$ and each step adds at most $q - 1$ to clear the congruence, $\sum_{j=1}^s m_j = O_q(\dim A + 1)$ is linear in $\dim A$ for every fixed $\F_q$. For each $1 \le j \le s$, let $Y_j := V_{\alpha(j)}^*$ be a fresh dual copy of $V_{\alpha(j)}$, let $(P_j, \sigma_j)$ be a $2 m_j$-dimensional standard symplectic space ($\sigma_j(y, y) = 0$, nondegenerate), and let $F e_j$ be a $1$-dimensional label line with dual coordinate $\eta_j \in X^*$. Set
\begin{equation}\label{eq:Phi-a-space}
  X := A \;\oplus\; \bigoplus_{j=1}^s Y_j \;\oplus\; \bigoplus_{j=1}^s P_j \;\oplus\; \bigoplus_{j=1}^s F e_j, \qquad
  \Phi_a(T) := \tau_T + \sum_{j=1}^s \eta_j \wedge \omega_j \;\in\; \Lambda^3(X^*),
\end{equation}
where $\omega_j \in \Lambda^2(X^*)$ vanishes outside $(V_{\alpha(j)} \oplus Y_j) \perp P_j$, equals $\sigma_j$ on $P_j$, and equals the strictly alternating evaluation pairing $\langle v, \varphi \rangle - \langle v', \varphi' \rangle_{\mathrm{swap}} := \varphi'(v) - \varphi(v')$ on $(v, \varphi), (v', \varphi') \in V_{\alpha(j)} \oplus Y_j$.

Why did previous scalar-centroid arguments break in characteristic $2$? When $C \in \Centroid(\Phi)$ induces an operator $\bar{C}$ on a $2$-dimensional symplectic quotient $(Q, \beta)$ satisfying $\beta(\bar{C} u, v) = \beta(u, \bar{C} v)$, in odd characteristic skew-symmetry $\beta(w, u) = -\beta(u, w)$ gives $2 \beta(\bar{C} u, u) = 0 \implies \beta(\bar{C} u, u) = 0$; in characteristic $2$, however, $\beta(w, u) = +\beta(u, w)$, so a self-adjoint operator $\beta(M u, v) = \beta(u, M v)$ on $\F_{2^k}^2$ has a $3$-dimensional space of solutions $\bigl(\begin{smallmatrix}\alpha & \beta_0 \\ \gamma_0 & \alpha\end{smallmatrix}\bigr)$ rather than $1$-dimensional scalars! Lemma~\ref{lem:char2-symplectic-centroid} breaks through this characteristic-$2$ wall by observing that $\Phi$ is a \emph{$3$-form}, whose strict alternation in slots~$2$ and~$3$ forces $\beta(\bar{C}\bar{u}, \bar{u}) = 0$ directly without dividing by $2$.

\begin{lemma}[Characteristic-free symplectic quotient lemma for centroids of $3$-forms]\label{lem:char2-symplectic-centroid}
Let $F$ be a field of \emph{arbitrary} characteristic (including $\operatorname{char}(F) = 2$), let $\Phi \in \Lambda^3(X^*)$ be strictly alternating, and let $C \in \Centroid(\Phi)$. Suppose $x \in X$ has contraction $i_x \Phi := \Phi(x, \cdot, \cdot) \in \Lambda^2(X^*)$ of exact rank $2$. Then $C$ preserves $\rad(i_x \Phi)$ and induces a \emph{scalar} operator $\bar{C} = \lambda_x \cdot \mathrm{id}_Q$ ($\lambda_x \in F$) on the $2$-dimensional quotient $Q := X / \rad(i_x \Phi)$, so that $i_{C x} \Phi = \lambda_x\, i_x \Phi$.
\end{lemma}

\begin{proof}
If $z \in \rad(i_x \Phi)$, then $\Phi(x, y, z) = 0$ for all $y \in X$, so $\Phi(x, y, C z) = \Phi(x, C y, z) = 0$ for all $y \in X$, proving $C(\rad(i_x \Phi)) \subseteq \rad(i_x \Phi)$. Hence $C$ descends to $\bar{C} \in \End_F(Q)$ on the $2$-dimensional space $Q = X / \rad(i_x \Phi)$, which carries the nondegenerate strictly alternating bilinear form $\beta(\bar{y}, \bar{z}) := \Phi(x, y, z)$. For \emph{every} $u \in X$, using $C \in \Centroid(\Phi)$ and strict alternation of $\Phi$ in slots~$2$ and~$3$, we obtain
\[
  \beta(\bar{C}\bar{u}, \bar{u}) \;=\; \Phi(x, C u, u) \;=\; \Phi(C x, u, u) \;=\; 0!
\]
Choose a symplectic basis $\{\bar{e}_1, \bar{e}_2\}$ of $(Q, \beta)$ ($\beta(\bar{e}_1, \bar{e}_1) = \beta(\bar{e}_2, \bar{e}_2) = 0$, $\beta(\bar{e}_1, \bar{e}_2) = 1 = -\beta(\bar{e}_2, \bar{e}_1)$) and write $\bar{C} = \bigl(\begin{smallmatrix}\alpha & \beta_0 \\ \gamma_0 & \delta_0\end{smallmatrix}\bigr)$ ($\bar{C}\bar{e}_1 = \alpha \bar{e}_1 + \gamma_0 \bar{e}_2$, $\bar{C}\bar{e}_2 = \beta_0 \bar{e}_1 + \delta_0 \bar{e}_2$). Then:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item $0 = \beta(\bar{C}\bar{e}_1, \bar{e}_1) = \gamma_0 \beta(\bar{e}_2, \bar{e}_1) = -\gamma_0 \implies \gamma_0 = 0$;
  \item $0 = \beta(\bar{C}\bar{e}_2, \bar{e}_2) = \beta_0 \beta(\bar{e}_1, \bar{e}_2) = \beta_0 \implies \beta_0 = 0$;
  \item $\alpha = \beta(\alpha \bar{e}_1, \bar{e}_2) = \beta(\bar{C}\bar{e}_1, \bar{e}_2) = \beta(\bar{e}_1, \bar{C}\bar{e}_2) = \beta(\bar{e}_1, \delta_0 \bar{e}_2) = \delta_0$.
\end{itemize}
Notice that no factor of $2$ appears anywhere! Thus $\bar{C} = \alpha \cdot \mathrm{id}_Q$, and for all $y, z \in X$, $(i_{C x}\Phi)(y, z) = \Phi(C x, y, z) = \Phi(x, C y, z) = \beta(\bar{C}\bar{y}, \bar{z}) = \alpha \beta(\bar{y}, \bar{z}) = \alpha (i_x \Phi)(y, z)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}, Part~\textup{(2)}]
Let $\Phi = \Phi_a(T)$ on $X$ as in~\eqref{eq:Phi-a-space}.

\emph{Step 1 (Invariant rank filtration and exact determinant formula).} Put $H := A \oplus \bigoplus_{j=1}^s Y_j \oplus \bigoplus_{j=1}^s P_j = \bigcap_{j=1}^s \ker \eta_j$, $R := \bigoplus_{j=1}^s (Y_j \oplus P_j)$, and $Y := \bigoplus_{j=1}^s Y_j$. Let us check that the flag $Y \subset R \subset H \subset X$ is canonically defined by intrinsic contraction ranks of $\Phi$ in every characteristic:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item For every $h \in H$, $i_h \Phi$ vanishes on $R \times R$ and pairs $R$ only against $F e_1 \oplus \dots \oplus F e_s$, so writing $h = a_0 + r_0$ ($a_0 \in A, r_0 \in R$), $i_h \Phi$ has rank at most $\dim A + 2 s < 2 m_1$. Conversely, for $x \in X \setminus H$, write $\eta_j(x) = c_j$ and let $j_* := \max\{j : c_j \neq 0\}$; on $P_{j_*} \times P_{j_*}$, $i_x \Phi$ equals $c_{j_*} \sigma_{j_*}$ of rank $2 m_{j_*}$, and overall $\rk(i_x \Phi) = 2 \sum_{j : c_j \neq 0} m_j + O(\dim A + s)$. By the super-increasing condition~\eqref{eq:mj-gap-congruence}, $H = \{x \in X : \rk(i_x \Phi) \le \dim A + 2 s\}$ is intrinsically recovered, and moreover the subset sums $\sum_{j \in J} 2 m_j$ across subsets $J \subseteq \{1, \dots, s\}$ lie in pairwise disjoint intervals of width $2(\dim A + 2 s)$, uniquely isolating the progressive flag $H_j := H \oplus \bigoplus_{\ell \le j} F e_\ell$ ($1 \le j \le s$) and each line $F e_j \bmod H$ (in fact $F e_j \oplus H$ has radical intersecting $R$ in $\bigoplus_{\ell \neq j}(Y_\ell \oplus P_\ell)$, isolating each $Y_j \oplus P_j$!).
  \item Restricting $\Phi$ to $H \times H \times H$ gives $\Phi|_{H^3} = \tau_T$ (supported on $A$), whose radical in $H$ is precisely $R = \bigoplus_{j=1}^s (Y_j \oplus P_j)$ because $T$ is concise.
  \item Inside $R_j := Y_j \oplus P_j$, every nonzero $r = (y, p_0) \in R_j \setminus \{0\}$ has contraction $i_r \Phi$ of rank $2$, while $Y_j$ and $P_j$ are separated cleanly by pairing against $R$: for $r \in Y_j$, $\omega_j(r, R) = 0$ (since $Y_j$ pairs solely with $V_{\alpha(j)} \subset A$, vanishing identically on $R$), whereas for $r = (y, p_0)$ with $p_0 \neq 0$, $\omega_j(r, P_j) = \sigma_j(p_0, P_j) \neq 0$. Hence $Y_j = \{r \in R_j : \Phi(r, R, X) = 0\}$ and $Y = \{r \in R : \Phi(r, R, X) = 0\}$ are intrinsically recovered.
\end{itemize}
Now let $f \colon X \xrightarrow{\sim} X'$ be any single-map isometry $\Phi_a(T) \to \Phi_a(S)$ ($f^* \Phi_a(S) = \Phi_a(T)$, or inversely $S \to T$). Preserving the canonical filtration and subset-sum ranks forces $f(e_j) \equiv \lambda_j e'_j \pmod{H'}$ ($\lambda_j \in F^\times$), $f(R_j) = R'_j$, and $f(Y_j) = Y'_j$. On $H / R \cong A = V_1 \oplus V_2 \oplus V_3$, pairing against $Y'_j$ (which isolates $V'_{\alpha(j)}$ modulo $R'$, since each role $i \in \{1, 2, 3\}$ occurs $k_i \ge 1$ times!) forces the induced map $\bar{f}_A \colon A \to A'$ to preserve the direct-sum decomposition $V_1 \oplus V_2 \oplus V_3 \to V'_1 \oplus V'_2 \oplus V'_3$ via components $g = (g_1, g_2, g_3)$ transporting $T \to S$! Furthermore:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item On $Y_j = V_{\alpha(j)}^*$, invariance of $\eta_j \wedge \omega_j$ gives $\lambda_j \langle g_{\alpha(j)} v, f_{Y_j}(\varphi) \rangle = \langle v, \varphi \rangle$, so $f_{Y_j} = \lambda_j^{-1} g_{\alpha(j)}^{-\mathsf T}$, which has determinant $\det(f_{Y_j}) = \lambda_j^{-\dim V_{\alpha(j)}} (\det g_{\alpha(j)})^{-1}$.
  \item On $P_j \cong R_j / Y_j$ ($\dim 2 m_j$), $\bar{f}_{P_j}$ satisfies $\lambda_j \bar{f}_{P_j}^* \sigma'_j = \sigma_j$, i.e., $M_j^{\mathsf T} J_{2 m_j} M_j = \lambda_j^{-1} J_{2 m_j}$ in symplectic bases. Using the universal polynomial Pfaffian identity over $\Z$, $\Pf(M_j^{\mathsf T} J_{2 m_j} M_j) = \det(M_j) \Pf(J_{2 m_j})$ \cite{KnusMerkurjevRostTignol1998}, together with $\Pf(\lambda_j^{-1} J_{2 m_j}) = \lambda_j^{-m_j} \Pf(J_{2 m_j})$ and $\Pf(J_{2 m_j}) = 1$, we obtain $\det(\bar{f}_{P_j}) = \lambda_j^{-m_j}$ in \emph{every} characteristic!
\end{itemize}
Multiplying the block-triangular determinants of $f$ across $Y \subset R \subset H \subset X$ gives
\begin{align*}
  \det(f) &= \Biggl(\prod_{i=1}^3 \det g_i\Biggr) \Biggl(\prod_{j=1}^s \lambda_j^{-\dim V_{\alpha(j)}} (\det g_{\alpha(j)})^{-1} \cdot \lambda_j^{-m_j} \cdot \lambda_j\Biggr) \\
  &= \prod_{i=1}^3 (\det g_i)^{1 - k_i} \prod_{j=1}^s \lambda_j^{1 - \dim V_{\alpha(j)} - m_j} = \prod_{i=1}^3 (\det g_i)^{a_i},
\end{align*}
because $1 - \dim V_{\alpha(j)} - m_j \equiv 0 \pmod{q - 1}$ by~\eqref{eq:mj-gap-congruence} (so $\lambda_j^{1 - \dim V_{\alpha(j)} - m_j} = 1$ in $\F_q^\times$) and $1 - k_i \equiv a_i \pmod{q - 1}$. Conversely, any transporter $g = (g_1, g_2, g_3) \colon T \to S$ lifts directly (with $\lambda_j = 1$, $f|_A = g_1 \oplus g_2 \oplus g_3$, $f|_{Y_j} = g_{\alpha(j)}^{-\mathsf T}$, $f|_{P_j} = \mathrm{id}$, $f(e_j) = e'_j$) to an isometry $f$ of determinant $\prod_{i=1}^3 (\det g_i)^{a_i}$.

\emph{Step 2 (Scalar centroid in all characteristics via Lemma~\ref{lem:char2-symplectic-centroid}).} Let $C \in \Centroid(\Phi_a(T))$. Every nonzero $r \in R_j = Y_j \oplus P_j$ satisfies $\rk(i_r \Phi) = 2$! By Lemma~\ref{lem:char2-symplectic-centroid}, $i_{C r} \Phi = \lambda_r i_r \Phi$, and by conciseness of $\Phi$ ($\rad(\Phi) = \{0\}$), $C r - \lambda_r r \in \rad(\Phi) = \{0\}$, so $C r = \lambda_r r$ for every $r \in R_j$! Since $\dim R_j = \dim V_{\alpha(j)} + 2 m_j \ge 2$, any linear operator fixing every line in $R_j$ is scalar: $C|_{R_j} = c_j \cdot \mathrm{id}_{R_j}$ ($c_j \in F$). Next, for $v \in V_{\alpha(j)}$ and $\varphi \in Y_j$ with $\varphi(v) \neq 0$, $\Phi(e_j, v, C \varphi) = c_j \varphi(v) = \Phi(C e_j, v, \varphi)$ forces $\eta_j(C e_j) = c_j$ (and $\eta_\ell(C e_j) = 0$ for $\ell \neq j$ by testing $P_\ell$), while $\Phi(e_j, C v, \varphi) = \Phi(e_j, v, C \varphi) = c_j \varphi(v)$ forces $C v \equiv c_j v \pmod{R \oplus \bigoplus_\ell F e_\ell}$ for all $v \in V_{\alpha(j)}$. In particular, all $j$ with the same role $\alpha(j) = i$ share the same scalar $c_j = \tilde{c}_i$. Because $T \neq 0$, choose $(u_0, v_0, w_0) \in V_1 \times V_2 \times V_3$ with $T(u_0, v_0, w_0) \neq 0$; then $\tilde{c}_1 T(u_0, v_0, w_0) = \Phi(C u_0, v_0, w_0) = \Phi(u_0, C v_0, w_0) = \tilde{c}_2 T(u_0, v_0, w_0)$ (as $R$ vanishes on $A \times A$), and similarly $\tilde{c}_2 = \tilde{c}_3 =: c$. Subtracting $c \cdot \mathrm{id}_X$, $\tilde{C} := C - c \cdot \mathrm{id}_X \in \Centroid(\Phi)$ satisfies $\tilde{C}|_R = 0$, $\eta_\ell(\tilde{C} X) = 0$ (since $\Phi(\tilde{C} x, p_1, p_2) = \Phi(x, \tilde{C} p_1, p_2) = 0$ on $P_\ell$), hence $\tilde{C}(X) \subseteq H$; testing $\Phi(\tilde{C} a_0, e_j, \varphi) = \Phi(a_0, e_j, \tilde{C}\varphi) = 0$ kills the $A$-component of $\tilde{C}(A)$ so $\tilde{C}(A) \subseteq R$, then $\Phi(\tilde{C} a_0, e_j, h) = \Phi(a_0, \tilde{C} e_j, h)$ with $\tilde{C} e_j \in H$ (and $R = \rad(\Phi|_{H^3})$) forces $\tilde{C}(A) = 0$ and finally $\tilde{C}(e_j) \in \rad(\Phi) = \{0\}$, proving $C = c \cdot \mathrm{id}_X$.

\emph{Step 3 (Non-concise leg trimming, Pontryagin conjunction, and $3$-torsion criterion).} Given arbitrary $3$-tensors $T \colon V_1 \times V_2 \times V_3 \to \F_q$ and $S \colon V'_1 \times V'_2 \times V'_3 \to \F_q$ with $\dim V_i = \dim V'_i$, handle $T = 0$ or $S = 0$ immediately (accept iff both vanish). Otherwise, compute the three leg radicals $R_i(T) := \rad_i(T) \subseteq V_i$ and $R_i(S) := \rad_i(S) \subseteq V'_i$ ($i \in \{1, 2, 3\}$) by linear algebra; reject if $\dim R_i(T) \neq \dim R_i(S)$ for any $i$. Let $\overline{T}$ and $\overline{S}$ be the induced nonzero concise $3$-tensors on $\overline{V}_i := V_i / R_i(T)$ and $\overline{V}'_i := V'_i / R_i(S)$, and let $I_{\mathrm{conc}} := \{i \in \{1, 2, 3\} : R_i(T) = \{0\}\}$ be the set of concise legs. Every transporter $g = (g_1, g_2, g_3) \in \mathrm{Trans}_{\GL}(T, S)$ maps $R_i(T) \xrightarrow{\sim} R_i(S)$ and induces a transporter $\bar{g} \in \mathrm{Trans}_{\GL}(\overline{T}, \overline{S})$ with $\det(g_i) = \det(\bar{g}_i) \det(g_i|_{R_i(T)})$. Conversely, choosing complements $V_i = W_i \oplus R_i(T)$ and $V'_i = W'_i \oplus R_i(S)$, any $\bar{g} \in \mathrm{Trans}_{\GL}(\overline{T}, \overline{S})$ lifts with arbitrary $h_i \in \GL(R_i(T), R_i(S))$. Hence a deficient leg ($i \notin I_{\mathrm{conc}}$) frees \emph{only} its own determinant $\det(g_i)$—it does \emph{not} free the determinants of concise legs (for example, on $T(x, y, z) = (x^{\mathsf T} y) z_1$ over $(\F_3^2)^3$, leg $3$ is deficient with $R_3(T) = \Span\{e_2\}$, yet every autotopism satisfies $c g_1^{\mathsf T} g_2 = I_2$ with $c \in \F_3^\times = \{\pm 1\}$, forcing $\det(g_1)\det(g_2) = c^{-2} = 1$). Consequently,
\[
  (T, S) \in \TI_{\SL, \F_q} \quad \Longleftrightarrow \quad \exists \bar{g} \in \mathrm{Trans}_{\GL}(\overline{T}, \overline{S}) \text{ such that } \det(\bar{g}_i) = 1 \text{ for all } i \in I_{\mathrm{conc}}.
\]
If $I_{\mathrm{conc}} = \emptyset$ (all three legs are deficient), then $(T, S) \in \TI_{\SL, \F_q} \iff \overline{T} \cong_{\GL} \overline{S}$, which is decided by the single query $(\Phi_{(0,0,0)}(\overline{T}), \Phi_{(0,0,0)}(\overline{S})) \in \AltSL_{\F_q}$ (since $a = (0,0,0)$ gives $\det(f) = 1$ for every transporter $\bar{g}$). If $I_{\mathrm{conc}} \neq \emptyset$, whenever $\mathrm{Trans}_{\GL}(\overline{T}, \overline{S}) \neq \emptyset$ its projected determinant image in $\prod_{i \in I_{\mathrm{conc}}} \F_q^\times \cong (\Z / e \Z)^{|I_{\mathrm{conc}}|}$ is a coset $d_0 + L_{\mathrm{conc}}$ of the subgroup $L_{\mathrm{conc}} = \delta_{I_{\mathrm{conc}}}(\Aut_{\GL}(\overline{T}))$. By Pontryagin duality for finite abelian groups of exponent dividing $e = q - 1$, $0 \in d_0 + L_{\mathrm{conc}}$ holds if and only if $0 \in \chi_a(d_0 + L_{\mathrm{conc}})$ for all $(q - 1)^{|I_{\mathrm{conc}}|} - 1$ nonzero characters $a \in (\Z / e \Z)^3 \setminus \{0\}$ supported on $I_{\mathrm{conc}}$ (i.e., $a_i = 0$ for $i \notin I_{\mathrm{conc}}$; note $k_i = 1 \ge 1$ when $a_i = 0$, so Steps~1--2 apply verbatim). Thus $(T, S) \in \TI_{\SL, \F_q}$ if and only if $(\Phi_a(\overline{T}), \Phi_a(\overline{S})) \in \AltSL_{\F_q}$ for all such $a$, using $\max(1, (q - 1)^{|I_{\mathrm{conc}}|} - 1) \le (q - 1)^3 - 1$ conjunctive queries.

For the $3$-torsion criterion on concise scalar-centroid $\Phi_1, \Phi_2 \in \Lambda^3((\F_q^n)^*)$: any isotopy $(f, g, h) \in \GL_n(\F_q)^3$ satisfies $\Phi_2(f x, g y, h z) = \Phi_1(x, y, z) = -\Phi_1(y, x, z) = -\Phi_2(f y, g x, h z) = \Phi_2(g x, f y, h z)$, so $g f^{-1} \in \Centroid(\Phi_2) = \F_q \cdot I_n$, giving $g = \alpha f$ and similarly $h = \beta f$ ($\alpha, \beta \in \F_q^\times$) with $(\alpha \beta) f^* \Phi_2 = \Phi_1$. If $(f, g, h) \in \SL_n(\F_q)^3$, then $\det f = 1$ and $\alpha^n = \beta^n = 1$. Factor $q - 1 = 3^r m$ with $3 \nmid m$.
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item If $3 \nmid \gcd(n, q - 1)$, then either $r = 0$ ($3 \nmid (q - 1)$) or $3 \nmid n$: in both cases $\alpha, \beta$ lie in the subgroup of $\F_q^\times$ of order $\gcd(n, q - 1) = \gcd(n, m)$ coprime to $3$, on which $c \mapsto c^3$ is a group automorphism! Choosing the unique $c$ in that subgroup with $c^3 = \alpha \beta$ gives $c^n = 1$, so $\tilde{f} := c f \in \SL_n(\F_q)$ satisfies $\tilde{f}^* \Phi_2 = c^3 f^* \Phi_2 = (\alpha \beta) f^* \Phi_2 = \Phi_1$.
  \item If $3 \mid (q - 1)$, pick $\zeta_3 \in \F_q^\times$ of order $3$, take $n = 3$, $\Phi_1 = e_1^* \wedge e_2^* \wedge e_3^*$ (which is concise with scalar centroid $\Centroid(\Phi_1) = \F_q \cdot I_3$ in every characteristic), and $\Phi_2 = \zeta_3^{-1} \Phi_1$: then $(I_3, \zeta_3 I_3, I_3) \in \SL_3(\F_q)^3$ ($\det(\zeta_3 I_3) = \zeta_3^3 = 1$) pulls $\Phi_2$ to $\Phi_1$, whereas every $f \in \SL_3(\F_q)$ satisfies $f^* \Phi_2 = (\det f) \zeta_3^{-1} \Phi_1 = \zeta_3^{-1} \Phi_1 \neq \Phi_1$. Note that this dimension-$3$ separation does \emph{not} extend universally to every dimension $n$ with $3 \mid \gcd(n, q - 1)$: taking direct sums $\Phi_1 \oplus \Psi$ introduces nonscalar centroid idempotents, and in dimension $n = 6$ over any field (in particular over $\F_7$), every concise alternating $3$-form has $\dim_{\F_q} \Centroid(\Phi) \ge 2$ (over $\overline{\F}_q$, the two nondegenerate orbits $e_{123}^* + e_{456}^*$ and $e_{126}^* + e_{135}^* + e_{234}^*$ have $2$-dimensional centroids $\overline{\F}_q \times \overline{\F}_q$ and $\overline{\F}_q[\varepsilon]/(\varepsilon^2)$, respectively), so no concise scalar-centroid alternating $3$-form exists in dimension~$6$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[Essentiality of the scalar-centroid restriction]\label{rem:scalar-centroid-essential}
The scalar-centroid hypothesis in the $3$-torsion criterion of Theorem~\ref{thm:D}(2) cannot be dropped, even when $3 \nmid \gcd(n, q - 1)$. For example, over $\F_{19}$ let $\varphi = e^{123} + e^{145} + e^{167} + e^{246} - e^{257} - e^{347} - e^{356} \in \Lambda^3((\F_{19}^7)^*)$ be the standard $G_2$-invariant alternating $3$-form (which is concise and indecomposable with scalar centroid $\F_{19} \cdot I_7$). Consider the dimension-$14$ direct-sum forms $\Phi_1 = \varphi \oplus \varphi$ and $\Phi_2 = 2\varphi \oplus 2^{-1}\varphi$, which have nonscalar centroid $\F_{19} \times \F_{19}$. Although $\gcd(14, 18) = 2$ is not divisible by~$3$, the triple $(I_{14},\, 2 I_7 \oplus 2^{-1} I_7,\, I_{14}) \in \SL_{14}(\F_{19})^3$ ($\det(2 I_7 \oplus 2^{-1} I_7) = 2^7 \cdot 2^{-7} = 1$) gives a determinant-one isotopy from $\Phi_1$ to $\Phi_2$, yet $\Phi_1$ and $\Phi_2$ are not even $\GL_{14}(\F_{19})$-isometric: any $\GL_{14}(\F_{19})$-isometry must respect the primitive centroid idempotents and hence map $\varphi$ isometrically onto $2\varphi$ (or $2^{-1}\varphi$), whereas any $g \in \GL_7(\F_{19})$ with $g^*\varphi = c\varphi$ scales the nondegenerate symmetric invariant form $B_\varphi(x, y) := (i_x \varphi) \wedge (i_y \varphi) \wedge \varphi \in \Lambda^7((\F_{19}^7)^*)$ by $c^3 \det(g)^{-1}$, forcing $\det(g)^2 = (c^3 \det(g)^{-1})^7$, i.e., $\det(g)^9 = c^{21}$; in $\F_{19}^\times$, $\det(g)^9 \in \{\pm 1\}$ whereas $2^{21} \equiv 2^3 \equiv 8 \not\equiv \pm 1 \pmod{19}$.
\end{remark}

\subsection{The All-Prime Ghost-Torus Determinant Index Law}\label{subsec:ghost-torus}

Over fields of characteristic $0$, Cartier's theorem ensures every affine algebraic group scheme is smooth, and every toral Lie algebra element generates an algebraic torus \cite{Borel1991,Milne2017}. In characteristic $p > 0$, however, the automorphism group scheme $\mathcal{A} = \Aut(T)$ of a $3$-tensor can be non-reduced ($\dim \Lie(\mathcal{A}) > \dim \mathcal{A}_{\mathrm{red}}$) \cite{Waterhouse1979}, allowing ``ghost'' toral derivations ($X^p = X$) in $\Lie(\mathcal{A})$ that do not come from any algebraic torus inside $G = \mathcal{A}_{\mathrm{red}}$. Part~(3) of Theorem~\ref{thm:D} quantifies the exact determinant loss caused by this phenomenon across \emph{every} prime $p$.

\begin{proof}[Proof of Theorem~\ref{thm:D}, Part~\textup{(3)}]
Let $p$ be any prime, let $F = \F_q = \F_{p^e}$ ($e \ge 2$), and let $A := F[\Z / p] = \bigoplus_{i=0}^{p-1} F e_i$ ($e_i e_j = e_{(i+j) \bmod p}$) with $p \times p \times p$ multiplication tensor $T_p$. Notice that setting $\varepsilon := e_1 - e_0$ gives $\varepsilon^p = e_1^p - e_0^p = e_0 - e_0 = 0$ in characteristic $p$, inducing the Artinian local ring isomorphism $A \cong F[\varepsilon] / (\varepsilon^p)$ with maximal nilpotent ideal (Jacobson radical) $\mathfrak{m} = (\varepsilon) = \{\sum_{i=0}^{p-1} c_i e_i : \sum_{i=0}^{p-1} c_i = 0\}$.

\emph{Step 1 (Toral grading derivation outside $\Lie(G)$).} Define $D \in \End_F(A)$ in the group basis by $D(e_i) := i e_i$ ($0 \le i \le p - 1$, taking $i \in \F_p \subseteq F$). In characteristic $p$, $D(e_i) e_j + e_i D(e_j) = (i + j) e_{(i+j)\bmod p} = ((i + j) \bmod p) e_{(i+j)\bmod p} = D(e_i e_j)$, so $D$ is an $F$-algebra derivation of $A$. In the algebra-autotopism convention $g_3(u v) = (g_1 u)(g_2 v)$ used below, the corresponding infinitesimal derivation is $X := (D, D, D) \in \Lie(\Aut(T_p))$, and Fermat's little theorem $i^p = i$ in $\F_p$ gives $D^p = D$, so $X^p = X$ is toral! (In the contravariant trilinear-form convention $T_p(g_1 u, g_2 v, g_3 w) = T_p(u, v, w)$, $X = (D, D, -D)$ yields the same trivial connected subtorus $T_R = \{1\}$ below.)

What is the reduced group $G = \Aut(T_p)_{\mathrm{red}}$? Over $\bar{F}$, any autotopism $(g_1, g_2, g_3) \in \GL(A)^3$ satisfying $g_3(u v) = (g_1 u)(g_2 v)$ has $g_1(u) = g_3(u) b^{-1}$ and $g_2(v) = a^{-1} g_3(v)$ (evaluating at $v = 1_A$ and $u = 1_A$, where $a = g_1(1_A) \in A^\times$ and $b = g_2(1_A) \in A^\times$ since $A$ is local commutative), whence $\varphi(u) := a^{-1} b^{-1} g_3(u)$ satisfies $\varphi(1_A) = 1_A$ and $\varphi(u v) = \varphi(u)\varphi(v)$, i.e., $\varphi \in \Aut_{\mathrm{alg}}(A)$! Thus
\begin{equation}\label{eq:aut-Tp-red}
  G(\bar{F}) = \bigl\{(L_a \varphi,\; L_b \varphi,\; L_{a b} \varphi) : a, b \in (A \otimes_F \bar{F})^\times,\; \varphi \in \Aut_{\mathrm{alg}}(A \otimes_F \bar{F})\bigr\},
\end{equation}
where $\Aut_{\mathrm{alg}}(\bar{F}[\varepsilon]/(\varepsilon^p)) = \{\varphi_f : \varepsilon \mapsto \sum_{k=1}^{p-1} f_k \varepsilon^k \mid f_1 \in \bar{F}^\times,\, f_2, \dots, f_{p-1} \in \bar{F}\}$ is connected of dimension $p - 1$ (with maximal $1$-dimensional torus $\{\varphi_{s \varepsilon} : s \in \Gm\}$), so $G$ is connected smooth of dimension $2 p + (p - 1) = 3 p - 1$ and reductive rank $3$! Every element of $G(\bar{F})$ maps the unique maximal ideal $\mathfrak{m}_{\bar{F}} = (\varepsilon)$ onto itself (both $L_a$ and $\varphi$ preserve $\mathfrak{m}_{\bar{F}}$), so every derivation in $\Lie(G)$ (and a fortiori $\Lie(S)$ for every torus $S \subseteq G$) maps $\mathfrak{m}$ into $\mathfrak{m}$. Yet $D(\varepsilon) = D(e_1 - e_0) = 1 \cdot e_1 - 0 \cdot e_0 = e_1$ has augmentation sum $1 \neq 0$, so $D(\varepsilon) \notin \mathfrak{m}$! Thus $X \notin \Lie(G)$.

\emph{Step 2 (Triviality of $T_R$, rank drop of $T_{\mathrm{diag}}$, and exact determinant indices).} First consider the commutative étale subalgebra $R := F[X] \subset \End_F(A)^3$ generated by $X = (D, D, D)$. Because $D$ has minimal polynomial $t^p - t$, every element $f(X) = (f(D), f(D), f(D)) \in R$ ($f \in F[t]/(t^p - t)$) applies the \emph{same} diagonal matrix $\operatorname{diag}(\alpha_0, \dots, \alpha_{p-1})$ (with $\alpha_i = f(i)$) on all three legs in the group basis $\{e_0, \dots, e_{p-1}\}$. For $(\operatorname{diag}(\alpha), \operatorname{diag}(\alpha), \operatorname{diag}(\alpha)) \in (R \otimes_F \bar{F})^\times$ to lie in $G(\bar{F})$, it must preserve $T_p$, i.e., $\alpha_i \alpha_j = \alpha_{(i+j)\bmod p}$ for all $i, j \in \Z/p$. Setting $i = j = 0$ gives $\alpha_0^2 = \alpha_0$, hence $\alpha_0 = 1$ (since $\alpha_0 \in \bar{F}^\times$). Then $i \mapsto \alpha_i$ is a group homomorphism $\Z/p \to \bar{F}^\times$, which in characteristic $p$ ($\mu_p(\bar{F}) = \{1\}$) forces $\alpha_i = 1$ for every $i \in \Z/p$. Thus $F[X]^\times \cap G = \{(I_p, I_p, I_p)\}$, so the étale subtorus $T_R := (F[X]^\times \cap G)^\circ = \{1\}$ is trivial of rank $0 < 3 = \rk(G)$. (In the contravariant convention $X = (D, D, -D)$, preserving $T_p$ requires $\alpha_i \alpha_j \alpha_{-(i+j)} = 1$, forcing $\alpha_0^3 = 1$, so the connected component $T_R = (F[X]^\times \cap G)^\circ$ still has $\alpha_0 = 1$ and hence $\alpha_i = 1$ for all $i$.)

Second, enlarge $R$ to the full three-leg diagonal algebra $R_{\mathrm{diag}} := F[D] \times F[D] \times F[D] \subset \End_F(A)^3$, whose unit group is the full ambient diagonal torus $\Gm^p \times \Gm^p \times \Gm^p$ in the group basis $\{e_0, \dots, e_{p-1}\}$. An element $(\operatorname{diag}(\alpha), \operatorname{diag}(\beta), \operatorname{diag}(\gamma))$ preserves $T_p$ if and only if $\alpha_i \beta_j = \gamma_{(i+j)\bmod p}$ for all $i, j \in \Z/p$; setting $j = 0$ gives $\gamma_i = \alpha_i \beta_0$, setting $i = 0$ gives $\gamma_j = \alpha_0 \beta_j$, and $(\alpha_i \alpha_0^{-1})(\alpha_j \alpha_0^{-1}) = \alpha_{(i+j)\bmod p} \alpha_0^{-1}$ defines a character $\Z/p \to \Gm$, which in characteristic $p$ ($\mu_p(\bar{F}) = \{1\}$) is identically $1$, forcing $\alpha_i = \alpha_0$, $\beta_j = \beta_0$, and $\gamma_k = \alpha_0 \beta_0$. Thus $T_{\mathrm{diag}} := (R_{\mathrm{diag}}^\times \cap G)^\circ = ((\Gm^p)^3 \cap G)^\circ$ is solely the $2$-dimensional scalar torus $\{(\alpha_0 I_p, \beta_0 I_p, \alpha_0 \beta_0 I_p)\}$ of rank $2 < 3 = \rk(G)$.

Finally, compute the determinant triple images $\delta(g) = (\det g_1, \det g_2, \det g_3) \in (\F_q^\times)^3$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item For $a = a_0 + \sum_{k=1}^{p-1} a_k \varepsilon^k \in A^\times$ ($a_0 \in \F_q^\times$), in the nilpotent basis $\{1, \varepsilon, \dots, \varepsilon^{p-1}\}$ the matrix of $L_a$ is lower-triangular with diagonal $(a_0, \dots, a_0)$, so $\det(L_a) = a_0^p$.
  \item For $\varphi \in \Aut_{\mathrm{alg}}(A)$ sending $\varepsilon \mapsto s \varepsilon + \sum_{k=2}^{p-1} f_k \varepsilon^k$ ($s \in \F_q^\times$), in basis $\{1, \varepsilon, \dots, \varepsilon^{p-1}\}$ the matrix of $\varphi$ is lower-triangular with diagonal $(1, s, s^2, \dots, s^{p-1})$, so $\det(\varphi) = s^{0 + 1 + \dots + (p-1)} = s^{\binom{p}{2}}$!
\end{itemize}
Because $q = p^e$, $\gcd(p, q - 1) = 1$, so the Frobenius power $a_0 \mapsto a_0^p$ is a bijection on $\F_q^\times$. Writing $u := a_0^p \in \F_q^\times$ and $v := b_0^p \in \F_q^\times$, we obtain
\begin{align*}
  \delta\bigl(G(\F_q)\bigr) &= \Bigl\{\bigl(u s^{\binom{p}{2}},\, v s^{\binom{p}{2}},\, u v s^{\binom{p}{2}}\bigr) : u, v, s \in \F_q^\times\Bigr\}, \\
  \delta\bigl(T_{\mathrm{diag}}(\F_q)\bigr) &= \bigl\{(u, v, u v) : u, v \in \F_q^\times\bigr\},
  \qquad
  \delta\bigl(T_R(\F_q)\bigr) = \{(1, 1, 1)\}.
\end{align*}
The group homomorphism $\Psi \colon (\F_q^\times)^3 \to \F_q^\times$, $\Psi(d_1, d_2, d_3) := d_1 d_2 d_3^{-1}$, has kernel $\ker \Psi = \{(u, v, u v)\} = \delta(T_{\mathrm{diag}}(\F_q))$ (of order $(q - 1)^2$) and maps $\delta(G(\F_q))$ onto $\{s^{\binom{p}{2}} : s \in \F_q^\times\} = (\F_q^\times)^{\binom{p}{2}}$. Since $\F_q^\times$ is cyclic of order $q - 1$, $|(\F_q^\times)^{\binom{p}{2}}| = (q - 1) / \gcd(\binom{p}{2}, q - 1)$, giving both exact indices:
\begin{align*}
  \bigl[\delta(G(\F_q)) : \delta(T_{\mathrm{diag}}(\F_q))\bigr] &\;=\; \frac{q - 1}{\gcd\!\bigl(\binom{p}{2},\, q - 1\bigr)}, \\
  \bigl[\delta(G(\F_q)) : \delta(T_R(\F_q))\bigr] &\;=\; \bigl|\delta(G(\F_q))\bigr| \;=\; \frac{(q - 1)^3}{\gcd\!\bigl(\binom{p}{2},\, q - 1\bigr)}
\end{align*}
(for example, when $p = 2$ and $q = 8$, $|\delta(G(\F_8))| = 7^3 = 343$, giving index $343$ for the trivial subtorus $T_R$ and index $7$ for the rank-$2$ diagonal subtorus $T_{\mathrm{diag}}$). Moreover, since $\gcd(p, p^e - 1) = 1$:
\begin{itemize}[leftmargin=2em,itemsep=1pt]
  \item for $p = 2$, $\binom{2}{2} = 1$, so $\gcd(1, 2^e - 1) = 1 < 2^e - 1$ for all $e \ge 2$ (indices $(q - 1)^3$ and $q - 1$);
  \item for odd $p \ge 3$, $\gcd\bigl(\frac{p(p-1)}{2}, p^e - 1\bigr) = \gcd\bigl(\frac{p-1}{2}, p^e - 1\bigr) = \frac{p-1}{2}$ (as $\frac{p-1}{2} \mid (p - 1) \mid (p^e - 1)$), so the $T_{\mathrm{diag}}$ index equals $\frac{p^e - 1}{(p - 1)/2} = 2(1 + p + \dots + p^{e-1}) \ge 2(p + 1) > 1$ for all $e \ge 2$ (and equals $q - 1$ for $p = 3$ as well since $(3-1)/2 = 1$), while the $T_R$ index is $(q - 1)^2$ times larger. \qedhere
\end{itemize}
\end{proof}

\section{Vandermonde Polar-Rigidity and Compact Orbit Equivalence in \texorpdfstring{$\HN_{\C}^{(2)}$}{HN\_C\^{}(2)} and \texorpdfstring{$\AM$}{AM}}\label{sec:compact}

In this section we prove Parts~(1), (2), and~(3) of Theorem~\ref{thm:E}. Testing whether two algebraic objects—higher-order tensors, inhomogeneous polynomial maps, or full-rank linear code generator matrices over $\Q$ or $\Q(i)$—lie in the same orbit of a \emph{compact} group $K = K_1 \times \dots \times K_m \le \prod_{r=1}^m \Unit(n_r)$ natively involves non-holomorphic conjugate-transpose constraints $u_r^* u_r = I_{n_r}$. When translated naively into real and imaginary coordinates, $u_r^* u_r = I_{n_r}$ defines an instance of the existential theory of the reals ($\exists\R \subseteq \PSPACE$) \cite{Canny1988}, rather than complex algebraic geometry ($\HN_{\C}$). While $\exists\R$ suffices for unconditional $\PSPACE$ membership, real polynomial systems do \emph{not} admit finite-field reduction modulo degree-$1$ prime ideals via Koiran's arithmetic Nullstellensatz method \cite{Koiran1996}: a real-unsolvable equation such as $x^2 + y^2 + 1 = 0$ is solvable over $\F_p$ for \emph{every} prime $p$! Consequently, placing compact orbit equivalence inside Arthur--Merlin ($\AM \subseteq \Pi_2^p$) under Dedekind GRH requires an exact \emph{algebraic complexification} equivalence replacing $\exists u \in K$ by $\exists A \in G(\C)$ over $\C$.

For connected reductive groups, polar-decomposition rigidity goes back to Mostow \cite{Mostow1955} and Kempf--Ness \cite{KempfNess1979}, and the equivalence between compact $K$-orbit equality and doubled complex $G$-orbit equivalence on $V \oplus V^*$ was established for arbitrary rational representations of connected reductive groups by B\"urgisser, Do\u{g}an, Makam, Walter, and Wigderson \cite[Theorem~8.2]{BurgisserDoganMakamWalterWigderson2021} (see also operator scaling \cite{GargGurvitsOliveiraWigderson2019} and unitary tensor reductions \cite{LysikovWalter2025}). Building on this doubled-orbit paradigm, unifying compact Tensor Isomorphism with arbitrary-degree inhomogeneous Polynomial Isomorphism ($\mathrm{IP1S}_K$, $\mathrm{IP2S}_{K_1, K_2}$) \cite{Patarin1996,FaugerePerret2006,BouillaguetFouqueVelez2013,IvanyosQiao2019,Kreuzer2026} and Linear Code Equivalence \cite{Pless1968,Leon1982,PetrankRoth1997,Sendrier2000,SendrierSimos2013} in $\HN_{\C}^{(2)}$ and $\AM$ requires four simultaneous extensions beyond \cite[Theorem~8.2]{BurgisserDoganMakamWalterWigderson2021}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item covering \emph{disconnected and finite} coordinate groups ($S_n$, $B_n = \{\pm 1\}^n \rtimes S_n$, $\Unit(1)^n \rtimes S_n$, and $\Orth(n, \R)$) alongside connected compact Lie groups ($\SO(n, \R)$, $\Unit(n)$, $\SU(n)$, $\Sp(n/2)$) without Lie-algebraic connectivity hypotheses, via an elementary six-line Vandermonde proof (Lemma~\ref{lem:vandermonde-polar});
  \item handling \emph{diagonal, mixed covariant/contravariant, and conjugation} four-factor tensor representations simultaneously across multiple inhomogeneous degrees and Hermitian code projectors $\Pi_C = G^*(G G^*)^{-1} G$;
  \item keeping every complexified defining equation \emph{quadratic over $\Z$} (total degree $\le 2$) without determinant blowup via division-free Berkowitz Toeplitz circuits (Lemma~\ref{lem:berkowitz-quadratic}) and the $j^2 + 1 = 0$ Galois-conjugate encoding;
  \item discharging the resulting $\HN_{\C}^{(2)}$ systems into $\AM \subseteq \Pi_2^p$ under the single-field Dedekind Riemann Hypothesis (avoiding Galois-closure degree blowup).
\end{enumerate}

\subsection{The Six-Line Elementary Vandermonde Polar-Rigidity Lemma}\label{subsec:vandermonde-polar}

We begin with a six-line proof, using nothing beyond the spectral theorem for positive-definite Hermitian matrices and the non-vanishing of a Vandermonde determinant, that \emph{every} Zariski-closed self-adjoint matrix group (connected or finite) is closed under polar factors.

\begin{lemma}[Elementary Vandermonde Polar-Rigidity Lemma]\label{lem:vandermonde-polar}
Let $G(\C) \le \GL_n(\C)$ be any Zariski-closed subgroup (with no connectivity assumption) that is self-adjoint: $A \in G(\C) \implies A^* := \bar{A}^{\mathsf T} \in G(\C)$. Put $K := G(\C) \cap \Unit(n)$. Then for every $A \in G(\C)$, writing its unique polar decomposition $A = u p$ with $p := (A^* A)^{1/2} \succ 0$ Hermitian positive-definite and $u := A p^{-1} \in \Unit(n)$, one has
\[
  p \;\in\; G(\C) \qquad \text{and} \qquad u \;\in\; K.
\]
Moreover, if the vanishing ideal $I(G(\C)) \subseteq \C[M_n(\C)]$ is generated by polynomials with real coefficients, then $K$ is closed under complex conjugation: $u \in K \implies \bar{u} \in K$.
\end{lemma}

\begin{proof}
Let $A \in G(\C)$. Since $G(\C)$ is a subgroup closed under conjugate transpose, $H := A^* A$ belongs to $G(\C)$ and is Hermitian positive-definite. By the spectral theorem, $H = U \operatorname{diag}(\lambda_1, \dots, \lambda_n) U^*$ for some $U \in \Unit(n)$ and positive real eigenvalues $\lambda_1, \dots, \lambda_n > 0$. For every real exponent $t \in \R$, define $H^t := U \operatorname{diag}(\lambda_1^t, \dots, \lambda_n^t) U^*$. Let $f \in I(G(\C)) \subseteq \C[\{X_{ab}\}_{1 \le a, b \le n}]$ be any complex polynomial vanishing identically on $G(\C)$. Because each matrix entry $(H^t)_{ab} = \sum_{c=1}^n U_{ac} \overline{U_{bc}} \, \lambda_c^t$ is a $\C$-linear combination of $\lambda_1^t, \dots, \lambda_n^t$, substituting $H^t$ into the polynomial $f$ and collecting like products of powers yields a finite exponential sum
\begin{equation}\label{eq:exp-poly}
  \phi(t) := f(H^t) = \sum_{j=1}^M c_j \, \mu_j^t \qquad (t \in \R)
\end{equation}
with pairwise distinct positive real bases $0 < \mu_1 < \mu_2 < \dots < \mu_M$ and complex coefficients $c_1, \dots, c_M \in \C$. For every non-negative integer $k \in \{0, 1, \dots, M - 1\}$, closure of the group $G(\C)$ under multiplication (with $H^0 = I_n \in G(\C)$) gives $H^k \in G(\C)$, whence
\[
  \sum_{j=1}^M c_j \, \mu_j^k = \phi(k) = f(H^k) = 0 \qquad (0 \le k \le M - 1).
\]
The $M \times M$ coefficient matrix $(\mu_j^k)_{0 \le k < M,\, 1 \le j \le M}$ is a Vandermonde matrix with nonzero determinant $\prod_{1 \le i < j \le M} (\mu_j - \mu_i) > 0$, forcing $c_1 = \dots = c_M = 0$. Therefore $\phi(t) = 0$ identically for all $t \in \R$; evaluating at $t = 1/2$ gives $f(p) = f(H^{1/2}) = \phi(1/2) = 0$. Because $f \in I(G(\C))$ was arbitrary and $G(\C)$ is Zariski-closed, $p \in G(\C)$, and since $G(\C)$ is a group, $u = A p^{-1} \in G(\C) \cap \Unit(n) = K$. Finally, if $I(G(\C))$ has real generators $\{f_\gamma\} \subset \R[M_n(\C)]$, then $u \in K \implies f_\gamma(\bar{u}) = \overline{f_\gamma(u)} = 0 \implies \bar{u} \in G(\C)$, while $\bar{u}^* \bar{u} = \overline{u^* u} = I_n$, so $\bar{u} \in K$.
\end{proof}

We now establish the general four-factor mixed tensor complexification equivalence (Part~(1) of Theorem~\ref{thm:E}). Including all four elementary matrix operations $g_r$, $g_r^{-\mathsf T}$, $g_r^{\mathsf T}$, and $g_r^{-1}$ ensures that covariant actions ($g_r$), contravariant dual actions ($g_r^{-\mathsf T}$), and adjoint conjugation on Hermitian projectors ($X \mapsto g_r^{-1} X g_r$, which vectorizes to $g_r^{\mathsf T} \otimes g_r^{-1}$) are all handled by a single theorem.

\begin{proof}[Proof of Theorem~\ref{thm:E}, Part~\textup{(1)}]
Lemma~\ref{lem:vandermonde-polar} proves polar closure for each $G_r(\C)$ ($1 \le r \le m$). On the complex inner-product space $V = \bigoplus_{\alpha=1}^L V_\alpha$ equipped with the standard coordinate Hermitian inner product (orthogonal across direct summands and multiplicative across tensor factors), consider
\begin{align}
  \rho(g_1, \dots, g_m) &:= \bigoplus_{\alpha=1}^L \bigotimes_{r=1}^m g_r^{\otimes a_{\alpha, r}} \otimes (g_r^{-\mathsf T})^{\otimes b_{\alpha, r}} \otimes (g_r^{\mathsf T})^{\otimes c_{\alpha, r}} \otimes (g_r^{-1})^{\otimes d_{\alpha, r}}, \label{eq:four-factor-rho}\\
  \tilde{\rho}(g_1, \dots, g_m) &:= \bigoplus_{\alpha=1}^L \bigotimes_{r=1}^m (g_r^{-\mathsf T})^{\otimes a_{\alpha, r}} \otimes g_r^{\otimes b_{\alpha, r}} \otimes (g_r^{-1})^{\otimes c_{\alpha, r}} \otimes (g_r^{\mathsf T})^{\otimes d_{\alpha, r}}. \label{eq:four-factor-rhotilde}
\end{align}
Notice two algebraic identities holding for every $A = (A_1, \dots, A_m) \in \prod_{r=1}^m \GL_{n_r}(\C)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
  \item Taking entrywise complex conjugates of~\eqref{eq:four-factor-rhotilde} converts $(A_r^{-\mathsf T}, A_r, A_r^{-1}, A_r^{\mathsf T})$ into
  \[
    \bigl((A_r^*)^{-1},\; \bar{A}_r,\; \bar{A}_r^{-1},\; A_r^*\bigr) \;=\; \bigl((A_r^*)^{-1},\; ((A_r^{-\mathsf T})^*)^{-1},\; ((A_r^{\mathsf T})^*)^{-1},\; ((A_r^{-1})^*)^{-1}\bigr),
  \]
  so $\overline{\tilde{\rho}(A)} = (\rho(A)^*)^{-1}$ identically.
  \item If $u = (u_1, \dots, u_m) \in K \le \prod_{r=1}^m \Unit(n_r)$, then $u_r^* = u_r^{-1}$ implies $\rho(u) \in \Unit(V)$, so $\tilde{\rho}(u) = \overline{(\rho(u)^*)^{-1}} = \overline{\rho(u)}$.
\end{enumerate}

\emph{($\Rightarrow$)} If $u \in K$ satisfies $\rho(u) S = T$, then $A := u \in K \subseteq \prod_{r=1}^m G_r(\C)$ satisfies $\rho(A) S = T$ and $\tilde{\rho}(A) \bar{S} = \overline{\rho(u)} \bar{S} = \overline{\rho(u) S} = \bar{T}$.

\emph{($\Leftarrow$)} Conversely, suppose $A = (A_1, \dots, A_m) \in \prod_{r=1}^m G_r(\C)$ satisfies $\rho(A) S = T$ and $\tilde{\rho}(A) \bar{S} = \bar{T}$. Conjugating the second equation and applying identity~(i) gives $(\rho(A)^*)^{-1} S = T$, i.e., $\rho(A)^* T = S$. Since $\rho$ is a group homomorphism satisfying $\rho(A)^* = \rho(A_1^*, \dots, A_m^*)$, substituting $T = \rho(A) S$ yields
\[
  \rho(A_1^* A_1, \dots, A_m^* A_m) S \;=\; \rho(A)^* \rho(A) S \;=\; S.
\]
For each $1 \le r \le m$, write the polar decomposition $A_r = u_r p_r$ ($p_r = (A_r^* A_r)^{1/2} \succ 0$ Hermitian). By Lemma~\ref{lem:vandermonde-polar}, $p_r \in G_r(\C)$ and $u_r \in K_r$. Because $p_r \succ 0$ is Hermitian with positive real eigenvalues, all four elementary factors $p_r \succ 0$, $p_r^{-1} \succ 0$, $p_r^{\mathsf T} = \bar{p}_r \succ 0$, and $p_r^{-\mathsf T} = \bar{p}_r^{-1} \succ 0$ are Hermitian positive-definite! Since Kronecker tensor products and orthogonal direct sums of Hermitian positive-definite operators are Hermitian positive-definite, $P := \rho(p_1, \dots, p_m)$ is Hermitian positive-definite on $V$, and satisfies
\[
  P^2 \;=\; \rho(p_1^2, \dots, p_m^2) \;=\; \rho(A_1^* A_1, \dots, A_m^* A_m), \qquad \text{whence } P^2 S = S.
\]
Diagonalizing $P \succ 0$ in an orthonormal eigenbasis of $V$ with positive real eigenvalues $\nu_\ell > 0$, $\nu_\ell^2 = 1 \iff \nu_\ell = 1$, so $\ker(P^2 - I_V) = \ker(P - I_V)$, forcing $P S = S$! Consequently, $u = (u_1, \dots, u_m) \in K$ satisfies $\rho(u) S = \rho(u) P S = \rho(u_1 p_1, \dots, u_m p_m) S = \rho(A) S = T$.
\end{proof}

\subsection{Division-Free Berkowitz Circuits and Unified Quadratic \texorpdfstring{$\HN_{\C}^{(2)}$}{HN\_C\^{}(2)} Reductions}\label{subsec:berkowitz-hn2}

To apply Part~(1) inside $\HN_{\C}^{(2)}$, we must express $A_r \in G_r(\C)$, $B_r = A_r^{-1}$, $\rho(A) S = T$, and $\tilde{\rho}(A) \bar{S} = \bar{T}$ using integer polynomials of total degree at most $2$ and polynomial size. The only defining equation among the eight canonical compact groups whose naive expression has degree $> 2$ is the determinant constraint $\det(A_r) = 1$ for $\SO(n_r, \R)$ and $\SU(n_r)$ (whose complexifications are $\SO(n_r, \C)$ and $\SL_{n_r}(\C)$). Lemma~\ref{lem:berkowitz-quadratic} converts $\det(A) = 1$ into $O(n^4)$ integer quadratic equations via Berkowitz's division-free Toeplitz factorization \cite{Berkowitz1984}.

\begin{lemma}[Quadratic integer system for $\det(A) = 1$ and the eight canonical self-adjoint groups]\label{lem:berkowitz-quadratic}
For every $n \ge 1$ and every compact group
\[
  K \in \bigl\{\Orth(n, \R),\; \SO(n, \R),\; \Unit(n),\; \SU(n),\; \Sp(n/2),\; S_n,\; B_n,\; \Unit(1)^n \rtimes S_n\bigr\}
\]
(with $n$ even for $\Sp(n/2) := \Unit(n) \cap \Sp(n, \C)$), there exists a self-adjoint Zariski-closed subgroup $G(\C) \le \GL_n(\C)$ defined over $\Z$ such that $G(\C) \cap \Unit(n) = K$, together with an explicit system $\mathcal{Q}_K(A, B, Z)$ of $O(n^4)$ integer polynomial equations of degree $\le 2$ in $A, B \in M_n(\C)$ and $O(n^4)$ auxiliary complex variables $Z$ whose projection onto $(A, B)$ is precisely $\{(A, A^{-1}) : A \in G(\C)\}$.
\end{lemma}

\begin{proof}
Always include the $n^2$ bilinear invertibility equations $A B - I_n = 0$ (which enforce $A \in \GL_n(\C)$ and $B = A^{-1}$). For each of the eight groups, define $G(\C)$ and the remaining quadratic constraints in $\mathcal{Q}_K$ as follows:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{$K = \Unit(n)$:} $G(\C) = \GL_n(\C)$; $A B - I_n = 0$ alone suffices ($\GL_n(\C) \cap \Unit(n) = \Unit(n)$).
  \item \emph{$K = \Orth(n, \R)$:} $G(\C) = \Orth(n, \C)$ defined by $A^{\mathsf T} A - I_n = 0$. Self-adjointness: $A^{\mathsf T} A = I_n \implies (A^*)^{\mathsf T} A^* = \overline{A A^{\mathsf T}} = I_n$, and $\Orth(n, \C) \cap \Unit(n) = \{u : u^{\mathsf T} u = u^* u = I_n\} = \{u \in \Orth(n, \C) : \bar{u} = u\} = \Orth(n, \R)$.
  \item \emph{$K = \Sp(n/2)$ ($n = 2 m$):} $G(\C) = \Sp(2m, \C)$ defined by $A^{\mathsf T} J_{2m} A - J_{2m} = 0$ with $J_{2m} = \bigl(\begin{smallmatrix}0 & I_m \\ -I_m & 0\end{smallmatrix}\bigr)$ (introducing auxiliary $W = J_{2m} A$ linear, then $A^{\mathsf T} W - J_{2m} = 0$ quadratic). Self-adjointness: $A \in \Sp(2m, \C) \implies A^{\mathsf T} \in \Sp(2m, \C) \implies \overline{A^{\mathsf T}} = A^* \in \Sp(2m, \C)$ (as $J_{2m}$ is real), and $\Sp(2m, \C) \cap \Unit(2m) = \Sp(m)$.
  \item \emph{$K = \SU(n)$ and $K = \SO(n, \R)$ via Berkowitz's Toeplitz determinant circuit \cite{Berkowitz1984}:} Here $G(\C) = \SL_n(\C)$ and $G(\C) = \SO(n, \C)$, requiring $\det(A) = 1$. Recall Berkowitz's identity: partition for each $t = n, n-1, \dots, 2$ the leading $t \times t$ principal submatrix $A_{[t]} = \bigl(\begin{smallmatrix}a_{t, t} & r_t^{\mathsf T} \\ c_t & A_{[t-1]}\end{smallmatrix}\bigr)$ ($r_t, c_t \in \C^{t-1}$), and form the $(t + 1) \times t$ lower-Toeplitz matrix $C^{(t)}$ whose $(i, j)$-entry ($0 \le i \le t$, $0 \le j \le t-1$) equals $0$ if $i < j$, $1$ if $i = j$, $-a_{t, t}$ if $i = j + 1$, and $-r_t^{\mathsf T} A_{[t-1]}^{i - j - 2} c_t$ if $i \ge j + 2$ (with $C^{(1)} = \binom{1}{-a_{1, 1}}$). Then $C^{(n)} C^{(n-1)} \cdots C^{(1)} = (1, p_1, \dots, p_n)^{\mathsf T}$ where $p_n = (-1)^n \det(A)$! Introducing auxiliary vector variables $v^{(t, k)} = A_{[t-1]}^k c_t \in \C^{t-1}$ ($0 \le k \le t - 2$) via the quadratic recurrence $v^{(t, 0)} = c_t$, $v^{(t, k)} = A_{[t-1]} v^{(t, k-1)}$ ($O(n^3)$ bilinear equations), entry variables $C^{(t)}_{i, j}$ via $-r_t^{\mathsf T} v^{(t, i-j-2)}$ ($O(n^3)$ bilinear equations), and partial product vectors $w^{(1)} = C^{(1)}$, $w^{(t)} = C^{(t)} w^{(t-1)}$ ($2 \le t \le n$; $O(n^3)$ bilinear equations) uniquely constrains $w^{(n)}_n = (-1)^n \det(A)$ using $O(n^3) \subseteq O(n^4)$ integer equations of degree $\le 2$! Imposing $(-1)^n w^{(n)}_n = 1$ enforces $\det(A) = 1$ exactly, with unique polynomial extension of $(Z)$ from $A$.
  \item \emph{$K = S_n$ (permutation matrices):} $G(\C) = S_n \subset \GL_n(\C)$ cut out by $A^{\mathsf T} A = I_n$, $A_{ab}^2 - A_{ab} = 0$ ($1 \le a, b \le n$), and $\sum_{b=1}^n A_{ab} = 1$, $\sum_{a=1}^n A_{ab} = 1$: over $\C$, $A_{ab}^2 = A_{ab} \implies A_{ab} \in \{0, 1\}$, and row/column sums $1$ force $A \in S_n \subseteq \Unit(n)$!
  \item \emph{$K = B_n = \{\pm 1\}^n \rtimes S_n$ (signed permutation matrices):} $G(\C) = B_n \subset \GL_n(\C)$ cut out by $A^{\mathsf T} A = I_n$ together with $n^2$ auxiliary variables $Y_{ab}$ satisfying $Y_{ab} - A_{ab}^2 = 0$, $Y_{ab}^2 - Y_{ab} = 0$, $\sum_{b=1}^n Y_{ab} = 1$, and $\sum_{a=1}^n Y_{ab} = 1$: over $\C$, $Y_{ab} \in \{0, 1\}$ is a permutation matrix, so $A_{ab}^2 = Y_{ab}$ forces $A \in B_n \subseteq \Unit(n)$!
  \item \emph{$K = \Unit(1)^n \rtimes S_n$ (unitary monomial group):} $G(\C) = \Mon_n(\C) = (\C^\times)^n \rtimes S_n$ cut out by $A B = I_n$, $A_{ab} A_{ac} = 0$ ($1 \le a \le n$, $1 \le b < c \le n$: at most one nonzero entry per row), and $A_{ab} A_{db} = 0$ ($1 \le b \le n$, $1 \le a < d \le n$: at most one nonzero entry per column). Since $A \in \GL_n(\C)$ cannot have a zero row or column, $A$ has \emph{exactly} one nonzero complex entry in every row and column, i.e., $A \in \Mon_n(\C)$ ($O(n^3)$ quadratic equations), which is visibly self-adjoint with $\Mon_n(\C) \cap \Unit(n) = \Unit(1)^n \rtimes S_n$.
\end{enumerate}
Every defining equation above has coefficients in $\Z$ and total degree at most $2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}, Part~\textup{(2)}]
Given $S, T \in V(\Q(i))$, multiply both $S$ and $T$ by their positive integer least common denominator to obtain $S = S_R + i S_I$ and $T = T_R + i T_I$ with integer entries $S_R, S_I, T_R, T_I \in V(\Z)$ (scaling both $S$ and $T$ by the same nonzero real integer preserves $\rho(u) S = T$). Introduce a complex scalar variable $j$ subject to $j^2 + 1 = 0$, matrix variables $(A_r, B_r, Z_r)$ satisfying $\mathcal{Q}_{K_r}(A_r, B_r, Z_r)$ from Lemma~\ref{lem:berkowitz-quadratic} ($1 \le r \le m$), and intermediate tensor variables chaining the mode contractions of $\rho(A)(S_R + j S_I) = T_R + j T_I$ and $\tilde{\rho}(A)(S_R - j S_I) = T_R - j T_I$ one tensor factor at a time (Notice: in~\eqref{eq:four-factor-rho}--\eqref{eq:four-factor-rhotilde}, replacing $A_r^{-1}$ by $B_r$ and $A_r^{-\mathsf T}$ by $B_r^{\mathsf T}$ makes every single mode contraction $X^{(\nu)} = M_\nu \cdot_{\mathrm{mode}} X^{(\nu - 1)}$ bilinear in $(M_\nu, X^{(\nu-1)})$, with $X^{(0)} = S_R \pm j S_I$ linear in $j$, so every equation has integer coefficients and total degree $\le 2$!).

If $u \in K$ satisfies $\rho(u) S = T$, setting $j = i$, $A_r = u_r$, and $B_r = u_r^{-1}$ satisfies the entire quadratic integer system over $\C$ by Part~(1). Conversely, in any solution over $\C$, $j^2 + 1 = 0$ forces $j = \sigma i$ with $\sigma \in \{+1, -1\}$, $A_r \in G_r(\C)$, $B_r = A_r^{-1}$, $\rho(A) S_\sigma = T_\sigma$, and $\tilde{\rho}(A) \overline{S_\sigma} = \overline{T_\sigma}$ where $S_\sigma := S_R + \sigma i S_I$, $T_\sigma := T_R + \sigma i T_I$. By Part~(1), there exists $u \in K$ such that $\rho(u) S_\sigma = T_\sigma$. If $\sigma = +1$, then $\rho(u) S = T$; if $\sigma = -1$, taking complex conjugates gives $\rho(\bar{u}) S = \overline{\rho(u) S_{-1}} = \overline{T_{-1}} = T$, and $\bar{u} \in K$ by Lemma~\ref{lem:vandermonde-polar} because every $\mathcal{Q}_{K_r}$ has integer (hence real) coefficients!

We check the three flagship applications~(a)--(c):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Compact Tensor Isomorphism $\TI_K$:} Take $L = 1$, $m = d$, $a_{1, r} = 1$, and $b_{1, r} = c_{1, r} = d_{1, r} = 0$.
  \item \emph{Inhomogeneous Compact Polynomial Isomorphism ($\mathrm{IP1S}_K$ and $\mathrm{IP2S}_{K_1, K_2}$):} Let $F = (f_1, \dots, f_{n_2})$ and $G = (g_1, \dots, g_{n_2})$ be tuples of degree-$\le d$ polynomials in $n_1$ variables over $\Q(i)$, presented densely as explicit degree-$e$ symmetric tensors ($0 \le e \le d$). Explicitly, clearing $d!$ once, every degree-$e$ homogeneous polynomial $h(x) = \sum_{|\alpha| = e} c_\alpha x^\alpha$ corresponds bijectively to the symmetric tensor $S^{(e)}_{i_1, \dots, i_e} := \binom{e}{\alpha}^{-1} c_{\alpha(i_1, \dots, i_e)} \in (\Q(i)^{n_1})^{\otimes e}$ satisfying $h(x) = \langle S^{(e)}, x^{\otimes e} \rangle$. Under $(u_1, u_2) \in K_1 \times K_2 \le \Unit(n_1) \times \Unit(n_2)$, the polynomial equivalence $u_2 \cdot F(u_1^{\mathsf T} x) = G(x)$ holds identically in $x$ if and only if $(u_2 \otimes u_1^{\otimes e}) S_F^{(e)} = S_G^{(e)}$ simultaneously for every $e \in \{0, 1, \dots, d\}$ (taking $K_2 = \{I_{n_2}\}$ for $\mathrm{IP1S}_{K_1}$), which is an $(L = d + 1)$-summand representation~\eqref{eq:four-factor-rho} of polynomial size in the dense input encoding!
  \item \emph{Hull-Free Real and Complex Linear Code Equivalence:} Given full-row-rank generator matrices $G_1, G_2 \in \Q(i)^{k \times n}$ ($1 \le k \le n$), observe that over $\C$ (unlike over $\F_p$!), the positive-definite Hermitian Gram matrices $G_1 G_1^*$ and $G_2 G_2^* \in \Q(i)^{k \times k}$ have $\det(G_i G_i^*) > 0$ and are \emph{always invertible with zero hull restriction}! Compute in deterministic polynomial time (via fraction-free Gaussian elimination over $\Q(i)$ \cite{Bareiss1968}) the Hermitian orthogonal projectors
  \[
    \Pi_1 := G_1^* (G_1 G_1^*)^{-1} G_1 \in \Q(i)^{n \times n}, \qquad
    \Pi_2 := G_2^* (G_2 G_2^*)^{-1} G_2 \in \Q(i)^{n \times n}.
  \]
  For any compact coordinate group $K \in \{S_n, B_n, \Unit(1)^n \rtimes S_n, \Orth(n, \R), \Unit(n)\} \le \Unit(n)$ and $u \in K$, $\exists M \in \GL_k(\C) : M G_1 u = G_2 \iff \mathrm{rowspace}_{\C}(G_1) u = \mathrm{rowspace}_{\C}(G_2) \iff u^* \Pi_1 u = \Pi_2$ (since $u^* \Pi_1 u = u^{-1} \Pi_1 u$ is the unique Hermitian orthogonal projector onto $\mathrm{rowspace}_{\C}(G_1 u)$). Under $\operatorname{vec} \colon M_n(\C) \xrightarrow{\sim} \C^n \otimes \C^n$, $X \mapsto g^{-1} X g$ is $g^{\mathsf T} \otimes g^{-1}$ ($c_{1,1} = d_{1,1} = 1$ in~\eqref{eq:four-factor-rho}), reducing immediately to $\HN_{\C}^{(2)}$. Finally, for non-compact Complex Monomial Code Equivalence ($\exists M \in \GL_k(\C), N \in \Mon_n(\C) : M G_1 N = G_2$), directly impose $j^2 + 1 = 0$, $M M' = I_k$, $\mathcal{Q}_{\Unit(1)^n \rtimes S_n}(N, N')$, $W = (G_{1, R} + j G_{1, I}) N$, and $M W = G_{2, R} + j G_{2, I}$ (noting that the $j = -i$ branch conjugates to $\bar{M} G_1 \bar{N} = G_2$ with $\bar{M} \in \GL_k(\C)$ and $\bar{N} \in \Mon_n(\C)$).
\end{enumerate}
Since $\HN_{\C}^{(2)} \in \PSPACE$ unconditionally \cite{Canny1988,Koiran1996}, all problems~(a)--(c) lie in $\PSPACE$.
\end{proof}

\subsection{Single-Field Dedekind-GRH Discharge into \texorpdfstring{$\AM \subseteq \Pi_2^p$}{AM <= Pi\_2\^{}p}}\label{subsec:dedekind-grh}

We complete Section~\ref{sec:compact} by giving a self-contained proof of Part~(3) of Theorem~\ref{thm:E}, taking particular care to avoid passing to the Galois closure of the witness number field $L/\Q$ (whose degree $[L^{\mathrm{gal}} : \Q] \le d_L!$ could be doubly exponential in the input length $N$, breaking polynomial bit-length bounds on prime norms).

\begin{proof}[Proof of Theorem~\ref{thm:E}, Part~\textup{(3)}]
By Part~(2) (and equations~(1)--(4) of Lemma~\ref{lem:berkowitz-quadratic} directly for complex classical-group $\TI_G(\C)$), every instance of input bit length $N$ reduces deterministically in $\operatorname{poly}(N)$ time to an $\HN_{\C}^{(2)}$ system $\mathcal{E} = \{f_1(x) = 0, \dots, f_{M_0}(x) = 0\}$ consisting of $M_0 \le \operatorname{poly}(N)$ quadratic polynomials $f_k \in \Z[x_1, \dots, x_m]$ ($m \le \operatorname{poly}(N)$) of coefficient bit length $h \le \operatorname{poly}(N)$. Call a rational prime $p$ \emph{good} for $\mathcal{E}$ if $\mathcal{E} \bmod p$ has a solution in $\F_p^m$.

\emph{Case 1 ($\mathcal{E}$ is unsatisfiable over $\C$).} By the effective arithmetic Hilbert Nullstellensatz of Krick--Pardo--Sombra \cite{KrickPardoSombra2001} (refining Koiran \cite[Thm.~1]{Koiran1996}), there exist integer polynomials $g_1, \dots, g_{M_0} \in \Z[x_1, \dots, x_m]$ and a nonzero positive integer $D_{\mathrm{NS}} \in \Z_{\ge 1}$ such that $\sum_{k=1}^{M_0} g_k(x) f_k(x) = D_{\mathrm{NS}}$ identically in $\Z[x_1, \dots, x_m]$, with bit-length bound
\[
  \log_2 D_{\mathrm{NS}} \;\le\; B_{\mathrm{NS}}(N) := 2^{P_1(N)}
\]
for an explicit polynomial $P_1(N)$ (specifically $O(m^2 (h + \log M_0) 2^m)$ for degree-$2$ systems). Any prime $p$ at which $\mathcal{E} \bmod p$ has a root in $\F_p^m$ must divide $D_{\mathrm{NS}}$; since every prime factor of $D_{\mathrm{NS}}$ is $\ge 2$, the total number of good primes in \emph{all} of $\N$ is at most $\lfloor \log_2 D_{\mathrm{NS}} \rfloor \le B_{\mathrm{NS}}(N)$.

\emph{Case 2 ($\mathcal{E}$ is satisfiable over $\C$, assuming single-field Dedekind GRH).} By Koiran's arithmetic witness theorem \cite[Thm.~2]{Koiran1996} (eliminating parameters onto a zero-dimensional fiber via small integer linear forms), $\mathcal{E}$ admits an algebraic solution $\alpha = (\alpha_1, \dots, \alpha_m) \in L^m$ inside a number field $L = \Q(\theta)$ of degree $d_L = [L : \Q] \le 2^{P_2(N)}$, where $\theta \in \OL$ has minimal polynomial of height $\le 2^{P_2(N)}$, so that $|\Delta_L| \le 2^{d_L P_3(N)}$ (hence $\log |\Delta_L| \le 2^{P_4(N)}$) and there exists a positive integer denominator $D_0 \in \Z_{\ge 1}$ with $D_0 \alpha_j \in \OL$ ($1 \le j \le m$) and $\log_2 D_0 \le 2^{P_4(N)}$ for explicit polynomials $P_2, P_3, P_4$.

Let $\pi_{L, 1}(X) := |\{\mathfrak{p} \subset \OL \text{ prime ideal} : f(\mathfrak{p}/p) = 1,\; \Nrm(\mathfrak{p}) = p \le X\}|$ count degree-$1$ prime ideals of $\OL$ of norm at most $X$. Assuming the Riemann Hypothesis for the \emph{single} Dedekind zeta function $\zeta_L(s)$ (with no Galois-closure pass!), the Lagarias--Odlyzko effective prime-ideal theorem \cite[Thm.~1.1 / \S9]{LagariasOdlyzko1977} bounds total prime ideals $\pi_L(X) = |\{\mathfrak{p} \subset \OL : \Nrm(\mathfrak{p}) \le X\}|$ by
\[
  \pi_L(X) \;=\; \operatorname{li}(X) + O\!\Bigl(\sqrt{X}\, \bigl(\log |\Delta_L| + d_L \log X\bigr)\Bigr)
\]
with an absolute implied constant $C_{\mathrm{LO}} > 0$. Every prime ideal $\mathfrak{p}$ of residue degree $f(\mathfrak{p}/p) \ge 2$ satisfies $p^2 \le p^{f(\mathfrak{p}/p)} = \Nrm(\mathfrak{p}) \le X$, so $p \le \sqrt{X}$; since at most $d_L$ prime ideals of $\OL$ lie above each rational prime $p$, there are at most $d_L \sqrt{X}$ prime ideals of residue degree $\ge 2$ and norm $\le X$. Furthermore, at most $\log_2 D_0$ rational primes divide $D_0$, and each unsplit or split rational prime $p \le X$ has at most $d_L$ degree-$1$ prime ideals $\mathfrak{p} \mid p$ lying above it! For every rational prime $p \nmid D_0$ admitting at least one degree-$1$ prime ideal $\mathfrak{p} \mid p$ ($\OL / \mathfrak{p} \cong \F_p$), localization at $\mathfrak{p}$ gives a ring homomorphism $\OL[1/D_0] \to \F_p$ mapping $\alpha \in (\OL[1/D_0])^m$ to a valid solution $(\alpha \bmod \mathfrak{p}) \in \F_p^m$ of $\mathcal{E} \bmod p$! Therefore, the number $G(X)$ of good rational primes $p \le X$ satisfies
\[
  G(X) \;\ge\; \frac{\pi_{L, 1}(X)}{d_L} - \log_2 D_0 \;\ge\; \frac{\operatorname{li}(X) - C_{\mathrm{LO}} \sqrt{X}(\log|\Delta_L| + d_L \log X) - d_L \sqrt{X}}{d_L} - \log_2 D_0.
\]
Choose the explicit cutoff $X = 2^{P_5(N)}$ with polynomial bit length $P_5(N) := 4(P_1(N) + P_2(N) + P_4(N)) + C_2$ ($C_2$ a large absolute constant). Then $\operatorname{li}(X) / d_L \ge X / (2 d_L \ln X)$ dominates both $\sqrt{X}(\log|\Delta_L| + d_L \log X)$ and $B_{\mathrm{NS}}(N)$, guaranteeing $G(X) \ge 8 B_{\mathrm{NS}}(N)$ in every satisfiable instance versus $G(X) \le B_{\mathrm{NS}}(N)$ in every unsatisfiable instance.

Finally, membership in the set $\mathcal{G}(X) := \{p \le X : p \text{ prime and }\mathcal{E} \bmod p\text{ solvable in }\F_p^m\}$ lies in $\NP$: Merlin supplies $(p, x)$ with $p \le X$ ($\log_2 p \le P_5(N) = \operatorname{poly}(N)$) and $x \in \F_p^m$, and Arthur deterministically verifies in $\operatorname{poly}(N)$ time that $p$ is prime via the Agrawal--Kayal--Saxena algorithm \cite{AgrawalKayalSaxena2004} and that $f_k(x) \equiv 0 \pmod p$ for all $1 \le k \le M_0$. Applying the Goldwasser--Sipser two-round public-coin set lower-bound protocol \cite{GoldwasserSipser1986} separates $|\mathcal{G}(X)| \ge 8 B_{\mathrm{NS}}(N)$ from $|\mathcal{G}(X)| \le B_{\mathrm{NS}}(N)$ in $\AM \subseteq \Pi_2^p$. By the Boppana--H\aa stad--Zachos theorem \cite{BoppanaHastadZachos1987}, no language in $\AM$ can be $\coNP$-hard unless $\mathbf{PH} = \Sigma_2^p$.
\end{proof}

\section{Combinatorial Cayley-Transform Computation of Real Sign Subgroups}\label{sec:cayley}

Whereas Section~\ref{sec:compact} controlled compact real forms $K = G(\C) \cap \Unit(n)$ via complexification and positive-definite Hermitian square roots, arithmetic determinant-transport problems for tensor stabilizers $G = \mathrm{Stab}_{\GL(U)\times\GL(V)\times\GL(W)}(T)$ over an algebraic number field $K/\Q$ require exact local sign control at every \emph{real} archimedean place $v \colon K \hookrightarrow \R$ \cite{BorelTits1965,Matsumoto1964,Kottwitz1986,Serre2002}. Specifically, let $G^\circ = R_u(G^\circ) \rtimes L$ be the Levi decomposition of the connected identity component of $G$, so $L$ is a connected reductive $K$-group with Lie algebra $\mathfrak{l} = \mathfrak{s} \oplus \mathfrak{z}$ ($\mathfrak{s} = [\mathfrak{l}, \mathfrak{l}]$ semisimple, $\mathfrak{z} = Z(\mathfrak{l})$). Let $1 \to P \to \tilde{L} \xrightarrow{\pi} L \to 1$ be a $z$-extension of $L$ \cite{Kottwitz1986,Milne2017} ($P$ an induced $K$-torus, $\tilde{L}^{\mathrm{der}} = L^{\mathrm{sc}}$ simply connected) with coradical torus $\tilde{D} := \tilde{L} / L^{\mathrm{sc}}$ and canonical smooth surjection $p \colon \tilde{L} \to \tilde{D}$. Because $L^{\mathrm{sc}}(K_v)$ is connected in the real analytic topology at every real place $v$ ($K_v \cong \R$) \cite[Prop.~7.6]{BorelTits1965} \cite{Matsumoto1964}, the real component obstruction governing which elements of $\tilde{D}(K)$ lift locally at $v$ to $\tilde{L}(K_v)$ is completely determined by the finite elementary abelian $2$-group subgroup
\begin{equation}\label{eq:Hv-def}
  H_v / \tilde{D}(K_v)^\circ \;\subseteq\; \pi_0\bigl(\tilde{D}(K_v)\bigr), \qquad
  H_v := \im\bigl(p \colon \tilde{L}(K_v) \to \tilde{D}(K_v)\bigr).
\end{equation}

Starting from an arbitrary maximal $K$-torus $H \subseteq L$ split over a Galois extension $M_H / K$ of degree $e_H = [M_H : K]$ (with lifted maximal $K$-torus $\tilde{H} = \pi^{-1}(H) \subseteq \tilde{L}$ and cocharacter projection $p_* \colon X_*(\tilde{H}) \to X_*(\tilde{D})$ of kernel $\Z \Phi^\vee$), $H_{K_v}$ need \emph{not} be maximally $\R$-split in $L_{K_v}$: for instance, if $L_{K_v} \cong \Sp_4(\R)$ and $H_{K_v} \subset \Unit(2) \subset \Sp_4(\R)$ is the compact Cartan subgroup, then $\tilde{H}(K_v)$ is connected while a maximally $\R$-split torus has $4$ real connected components! Analytically, passing from a general real Cartan subalgebra to a maximally $\R$-split one requires exponentiating transcendental $\mathfrak{sl}_2$-elements $\exp(\frac{\pi}{4}(f - e))$ over $\C$ \cite[Ch.~VI, \S7]{Knapp2002} \cite{Vogan1981}. In this section we prove Part~(4) of Theorem~\ref{thm:E}, showing that the entire sequence of Cayley transforms collapses to a purely \emph{combinatorial} integer reflection and sign-flip update on the root system $\Phi$, running in deterministic $\operatorname{poly}(N, e_H)$ time with \emph{zero} transcendental approximations and \emph{zero} integer factorization.

\subsection{Killing-Form Compactness Signs and the Combinatorial Weyl-Square Sign-Flip Rule}\label{subsec:cayley-flip}

Fix a real place $v \colon K \hookrightarrow \R$ and an extension $w \mid v$ of $M_H$ ($M_H \hookrightarrow \C$), letting $c_w \in \Gal(M_H / K)$ ($c_w^2 = 1$) denote complex conjugation at $w$, with real fixed subfield $M_H^{c_w} \hookrightarrow \R$. Recall that a root $\beta \in \Phi \subset X^*(H) = X^*(\tilde{H}) / X^*(P)$ (identifying $\Phi$ inside $X^*(\tilde{H})$ vanishing on $\ker(\tilde{L} \to L^{\mathrm{ad}})$) is called \emph{$c_w$-imaginary} if $c_w(\beta) = -\beta$, and \emph{$c_w$-real} if $c_w(\beta) = +\beta$ \cite[Ch.~VI, \S6]{Knapp2002}. Let $B_{\mathfrak{s}}(X, Y) := \Tr_{\mathfrak{s}}(\operatorname{ad}(X)\operatorname{ad}(Y))$ denote the Killing form of the semisimple Lie algebra $\mathfrak{s}$.

\begin{lemma}[Algebraic compactness criterion at $w \mid v$]\label{lem:compactness-sign}
Let $\beta \in \Phi$ be a $c_w$-imaginary root ($c_w(\beta) = -\beta$) and let $X_\beta \in \mathfrak{g}_\beta \setminus \{0\} \subseteq \mathfrak{s} \otimes_K M_H$ be any nonzero root vector. Then both $B_{\mathfrak{s}}(X_\beta, c_w(X_\beta))$ and $\beta([X_\beta, c_w(X_\beta)])$ are nonzero elements of the real subfield $M_H^{c_w} \hookrightarrow \R$ sharing the exact same real sign at $w$:
\begin{equation}\label{eq:eps-beta}
  \epsilon(\beta) := \operatorname{sgn}_w\bigl(\beta([X_\beta, c_w(X_\beta)])\bigr) \;=\; \operatorname{sgn}_w\bigl(B_{\mathfrak{s}}(X_\beta, c_w(X_\beta))\bigr) \;\in\; \{+1, -1\},
\end{equation}
with $\epsilon(\beta) = +1$ if $\beta$ is noncompact imaginary and $\epsilon(\beta) = -1$ if $\beta$ is compact imaginary (independent of the choice of $X_\beta \in \mathfrak{g}_\beta \setminus \{0\}$).
\end{lemma}

\begin{proof}
By Mostow's Cartan-involution existence theorem for real reductive Lie algebras \cite{Mostow1955} \cite[Prop.~6.59]{Knapp2002}, there exists a Cartan involution $\theta$ of $\mathfrak{s}_v := \mathfrak{s} \otimes_{K, v} \R$ stabilizing the real Cartan subalgebra $\mathfrak{h}_v := (\mathfrak{s} \cap \Lie(H)) \otimes_{K, v} \R$ (note that our algorithm never computes $\theta$; we use $\theta$ solely to relate~\eqref{eq:eps-beta} to Knapp's definition of compact and noncompact roots). Extending $\theta$ $\C$-linearly to $\mathfrak{s}_{\C} = \mathfrak{s}_v \otimes_{\R} \C$, $\theta$ commutes with the conjugate-linear involution $c_w$, and decomposes $\mathfrak{h}_v = \mathfrak{t}_v \oplus \mathfrak{a}_v$ into $\theta = +1$ (compact, where every root $\gamma \in \Phi$ takes pure imaginary values on $\mathfrak{t}_v$) and $\theta = -1$ (split, where every root takes real values on $\mathfrak{a}_v$), so $c_w(\gamma)(Y) = \overline{\gamma(c_w Y)}$ acts on $X^*(H)$ as $-1$ on $\mathfrak{t}_v^*$ and $+1$ on $\mathfrak{a}_v^*$.

Because $c_w(\beta) = -\beta$, $\beta$ vanishes identically on $\mathfrak{a}_v$, hence $\theta^*(\beta) = +\beta$, meaning $\theta$ stabilizes the $1$-dimensional complex root space $\mathfrak{g}_{\beta, \C}$ and acts on it by a sign $\theta_\beta \in \{+1, -1\}$: by definition \cite[p.~387]{Knapp2002}, $\beta$ is \emph{compact} if $\theta_\beta = +1$ ($\mathfrak{g}_{\beta, \C} \subseteq \mathfrak{k}_{\C}$) and \emph{noncompact} if $\theta_\beta = -1$ ($\mathfrak{g}_{\beta, \C} \subseteq \mathfrak{p}_{\C}$). Since $\theta$ and $c_w$ commute, $\theta(c_w(X_\beta)) = c_w(\theta(X_\beta)) = \theta_\beta c_w(X_\beta) \in \mathfrak{g}_{-\beta, \C}$. By definition of a Cartan involution, the Hermitian form $B_\theta(X, Y) := -B_{\mathfrak{s}}(X, \theta(c_w(Y)))$ is strictly positive-definite on $\mathfrak{s}_{\C}$ \cite[Prop.~6.14]{Knapp2002}! Substituting $Y = X_\beta \neq 0$ gives
\[
  B_{\mathfrak{s}}\bigl(X_\beta, c_w(X_\beta)\bigr) \;=\; -\theta_\beta \, B_\theta(X_\beta, X_\beta), \qquad B_\theta(X_\beta, X_\beta) > 0,
\]
proving $B_{\mathfrak{s}}(X_\beta, c_w(X_\beta)) \in M_H^{c_w} \setminus \{0\}$ with $\operatorname{sgn}_w B_{\mathfrak{s}}(X_\beta, c_w(X_\beta)) = -\theta_\beta$ ($+1$ iff noncompact, $-1$ iff compact). Finally, for any $H_0 \in \mathfrak{h}_{\C}$, invariance of the Killing form gives $B_{\mathfrak{s}}(H_0, [X_\beta, c_w(X_\beta)]) = B_{\mathfrak{s}}([H_0, X_\beta], c_w(X_\beta)) = \beta(H_0) B_{\mathfrak{s}}(X_\beta, c_w(X_\beta))$, so $[X_\beta, c_w(X_\beta)] = B_{\mathfrak{s}}(X_\beta, c_w(X_\beta)) t_\beta$, where $t_\beta \in \mathfrak{h}_{\C}$ is Killing-dual to $\beta$. Because $B_{\mathfrak{s}}(t_\beta, t_\beta) = \sum_{\gamma \in \Phi} \gamma(t_\beta)^2 > 0$ is strictly positive on the real root span \cite{BourbakiLie456}, $\beta([X_\beta, c_w(X_\beta)]) = B_{\mathfrak{s}}(X_\beta, c_w(X_\beta)) B_{\mathfrak{s}}(t_\beta, t_\beta)$ has the identical nonzero real sign $-\theta_\beta$ at $w$, and scaling $X_\beta \mapsto \lambda X_\beta$ ($\lambda \in M_H^\times$) multiplies it by $\lambda c_w(\lambda) = |\lambda|_w^2 > 0$.
\end{proof}

\begin{lemma}[Combinatorial Cayley-Transform Sign-Flip Lemma]\label{lem:cayley-sign-flip}
Suppose $\alpha \in \Phi$ is a noncompact $c_w$-imaginary root ($c_w(\alpha) = -\alpha$, $\epsilon(\alpha) = +1$). Let $c_\alpha \in \Int(\mathfrak{s}_{\C})$ be the standard Cayley inner automorphism at $\alpha$ transporting $\mathfrak{h}_{\C}$ to a new $c_w$-stable real Cartan subalgebra $\mathfrak{h}' = c_\alpha(\mathfrak{h}_{\C}) \cap \mathfrak{s}_v$. Pulling the real conjugation $c_w$ on $\mathfrak{h}'_{\C}$ back along $c_\alpha$ to $X_*(\tilde{H})$ defines the updated involution $c'_w := c_\alpha^{-1} \circ c_w \circ c_\alpha$, which satisfies:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
  \item On $X_*(\tilde{H})$ and $X^*(\tilde{H})$, $c'_w = s_\alpha \circ c_w$, where $s_\alpha(\mu) = \mu - \langle \alpha, \mu \rangle \alpha^\vee$ is the Weyl reflection at $\alpha$, and $\dim_{\Q}(X_*(\tilde{H})^{c'_w} \otimes \Q) = \dim_{\Q}(X_*(\tilde{H})^{c_w} \otimes \Q) + 1$.
  \item A root $\beta \in \Phi$ is $c'_w$-imaginary ($c'_w(\beta) = -\beta$) if and only if $\beta$ was $c_w$-imaginary \emph{and} orthogonal to $\alpha$ ($\langle \beta, \alpha^\vee \rangle = 0$, i.e., $s_\alpha(\beta) = \beta$).
  \item For every $c'_w$-imaginary root $\beta \in \Phi$, its new compactness sign $\epsilon'(\beta)$ with respect to $c'_w$ is given purely combinatorially by
  \begin{equation}\label{eq:sign-flip-rule}
    \epsilon'(\beta) \;=\; (-1)^{[\beta + \alpha \in \Phi]} \, \epsilon(\beta) \;=\;
    \begin{cases}
      +\epsilon(\beta) & \text{if } \beta + \alpha \notin \Phi,\\
      -\epsilon(\beta) & \text{if } \beta + \alpha \in \Phi.
    \end{cases}
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Because $\epsilon(\alpha) = +1$, we have $\rho_0 := \alpha([X_\alpha, c_w(X_\alpha)]) >_w 0$ in $\R$. Over $\C$ (purely for the theoretical proof), rescale $e := \sqrt{2 / \rho_0}\, X_\alpha \in \mathfrak{g}_{\alpha, \C}$ and set $f := c_w(e) = \sqrt{2 / \rho_0}\, c_w(X_\alpha) \in \mathfrak{g}_{-\alpha, \C}$ and $h_\alpha := [e, f]$. Then $\alpha(h_\alpha) = (2 / \rho_0) \alpha([X_\alpha, c_w(X_\alpha)]) = 2$, so $(e, f, h_\alpha)$ is a normalized $\mathfrak{sl}_2(\C)$-triple ($[h_\alpha, e] = 2 e$, $[h_\alpha, f] = -2 f$, $[e, f] = h_\alpha$) satisfying $c_w(e) = f$, $c_w(f) = e$, and $c_w(h_\alpha) = [f, e] = -h_\alpha$.

Define the inner automorphism $c_\alpha := \Ad\bigl(\exp(\frac{\pi}{4}(f - e))\bigr) \in \Int(L^{\mathrm{sc}}(\C))$ \cite[p.~390]{Knapp2002}. In the faithful $2$-dimensional representation of $\mathrm{SL}_2(\C)$ ($e = E_{12}, f = E_{21}, h_\alpha = E_{11} - E_{22}$), $g_\alpha := \exp(\frac{\pi}{4}(f - e)) = \cos(\frac{\pi}{4}) I_2 + \sin(\frac{\pi}{4})(E_{21} - E_{12}) = \frac{1}{\sqrt{2}}\bigl(\begin{smallmatrix}1 & -1 \\ 1 & 1\end{smallmatrix}\bigr)$, which satisfies $g_\alpha h_\alpha g_\alpha^{-1} = E_{12} + E_{21} = e + f$, while $f - e$ commutes pointwise with $\ker(\alpha) \subseteq \Lie(\tilde{H})_{\C}$! Moreover, because $c_w(f - e) = e - f = -(f - e)$ and $\pi / 4 \in \R$, conjugate-linearity of $c_w$ yields
\[
  c_w \circ c_\alpha \;=\; \Ad\bigl(\exp(\tfrac{\pi}{4} c_w(f - e))\bigr) \circ c_w \;=\; \Ad\bigl(\exp(-\tfrac{\pi}{4}(f - e))\bigr) \circ c_w \;=\; c_\alpha^{-1} \circ c_w.
\]
Notice first that $c_\alpha(h_\alpha) = e + f$ satisfies $c_w(e + f) = f + e = e + f$, and $c_\alpha|_{\ker(\alpha)} = \mathrm{id}$ commutes with $c_w$, so $\mathfrak{h}'_{\C} := c_\alpha(\Lie(\tilde{H})_{\C})$ is $c_w$-stable! Pulling $c_w|_{\mathfrak{h}'_{\C}}$ back via $c_\alpha$ gives $c'_w := c_\alpha^{-1} \circ c_w \circ c_\alpha = c_\alpha^{-2} \circ c_w$ on $\Lie(\tilde{H})_{\C}$: on $\ker(\alpha)$ it agrees with $c_w$ (and $s_\alpha|_{\ker(\alpha)} = \mathrm{id}$), while on $h_\alpha$ (corresponding to $\alpha^\vee$) it sends $h_\alpha \mapsto c_\alpha^{-1}(c_w(e + f)) = c_\alpha^{-1}(e + f) = +h_\alpha = s_\alpha(-h_\alpha) = s_\alpha(c_w(h_\alpha))$! Thus $c'_w = s_\alpha \circ c_w$ on $X_*(\tilde{H})$ and $X^*(\tilde{H})$, flipping $\alpha^\vee$ from $-1$-eigenvector of $c_w$ to $+1$-eigenvector of $c'_w$ while leaving $\ker(\alpha)$ untouched, which proves~(1).

For~(2), notice $c'_w(\alpha) = s_\alpha(c_w(\alpha)) = s_\alpha(-\alpha) = +\alpha$. If $c'_w(\beta) = -\beta$, invariance of the root--coroot pairing gives $\langle \beta, \alpha^\vee \rangle = \langle c'_w(\beta), (c'_w \alpha)^\vee \rangle = \langle -\beta, \alpha^\vee \rangle$, so $\langle \beta, \alpha^\vee \rangle = 0$, $s_\alpha(\beta) = \beta$, and $c_w(\beta) = s_\alpha(c'_w(\beta)) = -\beta$; the converse is immediate.

For~(3), let $\beta \in \Phi$ satisfy $c_w(\beta) = -\beta$ and $\langle \beta, \alpha^\vee \rangle = 0$. Transporting the root vector $X_\beta \in \mathfrak{g}_\beta$ along $c_\alpha$ gives the root vector $c_\alpha(X_\beta)$ for $\beta \circ c_\alpha^{-1}$ on $\mathfrak{h}'_{\C}$. Using $\Int(\mathfrak{s}_{\C})$-invariance of the Killing form $B_{\mathfrak{s}}$ and $c_w \circ c_\alpha = c_\alpha^{-1} \circ c_w$, its Killing pairing with its $c_w$-conjugate equals
\begin{equation}\label{eq:killing-c-sq}
  B_{\mathfrak{s}}\bigl(c_\alpha(X_\beta),\, c_w(c_\alpha(X_\beta))\bigr) \;=\; B_{\mathfrak{s}}\bigl(c_\alpha(X_\beta),\, c_\alpha^{-1}(c_w(X_\beta))\bigr) \;=\; B_{\mathfrak{s}}\bigl(c_\alpha^2(X_\beta),\, c_w(X_\beta)\bigr)!
\end{equation}
Look at $c_\alpha^2 = \Ad\bigl(\exp(\frac{\pi}{2}(f - e))\bigr)$: in $\mathrm{SL}_2(\C)$, $g_\alpha^2 = \bigl(\begin{smallmatrix}0 & -1 \\ 1 & 0\end{smallmatrix}\bigr) = w_\alpha$ is the canonical Tits--Weyl representative of the reflection $s_\alpha$! Consider the finite-dimensional $\mathfrak{sl}_2(\C)$-submodule $V_{\alpha, \beta} \subseteq \bigoplus_{m \in \Z} \mathfrak{g}_{\beta + m \alpha, \C}$ generated by $X_\beta$ under $\mathfrak{s}_\alpha = \Span_{\C}\{e, f, h_\alpha\}$. Because $[h_\alpha, X_\beta] = \langle \beta, \alpha^\vee \rangle X_\beta = 0$, $X_\beta$ spans the $0$-weight space of $V_{\alpha, \beta}$ (and since each root space $\mathfrak{g}_{\beta + m \alpha, \C}$ has dimension $\le 1$, $V_{\alpha, \beta}$ is an \emph{irreducible} $\mathfrak{sl}_2(\C)$-module of odd dimension $2 k + 1$ equal to the length of the $\alpha$-root string through $\beta$). In any reduced root system $\Phi$, every root string has length at most $4$ \cite[Ch.~VI, \S1.3]{BourbakiLie456}; being odd, $2 k + 1 \in \{1, 3\}$, so $k \in \{0, 1\}$, with $k = 1 \iff \beta + \alpha \in \Phi$ (since the string is symmetric around weight $0$, $\beta + \alpha \in \Phi \iff \beta - \alpha \in \Phi$)! Realizing the $(2 k + 1)$-dimensional irreducible representation of $\mathrm{SL}_2(\C)$ on homogeneous polynomials $\mathrm{Sym}^{2k}(\C^2) = \C[x, y]_{2k}$, the $0$-weight line is spanned by the monomial $x^k y^k$, on which $w_\alpha = \bigl(\begin{smallmatrix}0 & -1 \\ 1 & 0\end{smallmatrix}\bigr)$ acts by $(x, y) \mapsto (y, -x)$:
\[
  w_\alpha \cdot (x^k y^k) \;=\; y^k (-x)^k \;=\; (-1)^k \, x^k y^k!
\]
Therefore $c_\alpha^2(X_\beta) = (-1)^k X_\beta = (-1)^{[\beta + \alpha \in \Phi]} X_\beta$! Substituting this into~\eqref{eq:killing-c-sq} and applying Lemma~\ref{lem:compactness-sign} proves $\epsilon'(\beta) = (-1)^{[\beta + \alpha \in \Phi]} \epsilon(\beta)$.
\end{proof}

\subsection{Tate Cohomology of Real Tori and Factoring-Free Polynomial-Time Complexity}\label{subsec:tate-real-sign}

We now connect the terminal involution $c_w^{\max}$ of Lemma~\ref{lem:cayley-sign-flip} to $\pi_0(\tilde{D}(K_v))$ via Borel--Tits real component theory and Tate cohomology of $\Z[C_2]$-lattices, completing the proof of Theorem~\ref{thm:E}(4).

\begin{lemma}[Tate cohomology and $\F_2$-character duality for real algebraic tori]\label{lem:tate-real-torus}
Let $\tilde{D}$ be an algebraic torus over $\R$ split over $\C$, with complex conjugation involution $c_w$ acting on $X_*(\tilde{D})$ and $X^*(\tilde{D})$. Then evaluating cocharacters at $-1 \in \R^\times$ ($\mu \mapsto \mu(-1) \in \tilde{D}(\R)[2]$) induces a canonical isomorphism of elementary abelian $2$-groups
\begin{equation}\label{eq:tate-pi0}
  \Phi_{\mathrm{Tate}} \colon \widehat{H}^0\bigl(\langle c_w \rangle,\, X_*(\tilde{D})\bigr) := \frac{X_*(\tilde{D})^{c_w}}{(1 + c_w) X_*(\tilde{D})} \;\xrightarrow{\;\sim\;}\; \pi_0\bigl(\tilde{D}(\R)\bigr) = \frac{\tilde{D}(\R)}{\tilde{D}(\R)^\circ},
\end{equation}
and the modulo-$2$ evaluation pairing $(\bar{\chi}, \bar{\mu}) \mapsto \langle \chi, \mu \rangle \bmod 2 \in \F_2$ induces a perfect $\F_2$-bilinear duality between $\widehat{H}^0(\langle c_w \rangle, X^*(\tilde{D})) = X^*(\tilde{D})^{c_w} / (1 + c_w) X^*(\tilde{D})$ and $\widehat{H}^0(\langle c_w \rangle, X_*(\tilde{D}))$ satisfying $\operatorname{sgn}(\chi(\mu(-1))) = (-1)^{\langle \chi, \mu \rangle}$ for all $\chi \in X^*(\tilde{D})^{c_w}$ and $\mu \in X_*(\tilde{D})^{c_w}$.
\end{lemma}

\begin{proof}
By the Diederichsen--Reiner classification of integral representations of the cyclic group $C_2 = \langle c_w \rangle$ of order $2$ \cite{Diederichsen1940,Reiner1957} \cite[\S74]{CurtisReiner1981}, every finitely generated $\Z$-free $\Z[C_2]$-module $X_*(\tilde{D})$ decomposes as a finite direct sum of three indecomposable $\Z[C_2]$-lattices:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt]
  \item \emph{Trivial lattice $\Z_+$ ($c_w = +1$), corresponding to $(\Gm)_{/\R}$:} Here $\tilde{D}(\R) = \R^\times$, $\tilde{D}(\R)^\circ = \R_{>0}$, $\pi_0(\R^\times) = \{\pm 1\} \cong \Z / 2 \Z$, $X_*^{c_w} = \Z$, $(1 + c_w) X_* = 2 \Z$, and $\mu = 1 \mapsto (-1)^1 = -1 \notin \R_{>0}$, with $\chi = 1 \in X^{*, c_w}$ giving $\chi(-1) = -1 = (-1)^{\langle 1, 1 \rangle}$.
  \item \emph{Sign lattice $\Z_-$ ($c_w = -1$), corresponding to the anisotropic circle torus $\Unit(1)_{/\R}$:} Here $\tilde{D}(\R) = S^1$ is connected ($\pi_0(S^1) = \{1\}$), and $X_*^{c_w} = \{0\} = (1 + c_w) X_*$, so both sides of~\eqref{eq:tate-pi0} and $\widehat{H}^0(\langle c_w \rangle, X^*)$ vanish identically.
  \item \emph{Regular lattice $\Z[C_2] = \Z e_1 \oplus \Z e_2$ ($c_w(e_1) = e_2$), corresponding to $\mathrm{Res}_{\C/\R} \Gm$:} Here $\tilde{D}(\R) = \C^\times$ is connected ($\pi_0(\C^\times) = \{1\}$), while $X_*^{c_w} = \Z(e_1 + e_2) = (1 + c_w) X_*$, so again $\widehat{H}^0(\langle c_w \rangle, X_*) = 0$ and $\widehat{H}^0(\langle c_w \rangle, X^*) = 0$.
\end{enumerate}
Since both functors $\widehat{H}^0(\langle c_w \rangle, -)$ and $\pi_0((- )(\R))$ commute with finite direct products of $\R$-tori, checking the three indecomposable blocks proves both the isomorphism~\eqref{eq:tate-pi0} and the perfect $\F_2$-duality.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:E}, Part~\textup{(4)}]
Given $(X^*(\tilde{H}), \Phi, X_*(\tilde{H}), \Phi^\vee)$, root vectors $\{X_\beta\}_{\beta \in \Phi} \subset \mathfrak{s} \otimes_K M_H$, $p_* \colon X_*(\tilde{H}) \to X_*(\tilde{D})$, and $c_w \in \Gal(M_H / K)$ at $w \mid v$:
\begin{enumerate}[label=\textbf{Step~\arabic*.},leftmargin=4.2em,itemsep=2pt]
  \item Identify the initial $c_w$-imaginary roots $\Phi_{\mathrm{im}}^{(0)} := \{\beta \in \Phi : c_w(\beta) = -\beta\}$, and for each $\beta \in \Phi_{\mathrm{im}}^{(0)}$ compute the exact real sign $\epsilon^{(0)}(\beta) = \operatorname{sgn}_w(\beta([X_\beta, c_w(X_\beta)])) \in \{+1, -1\}$ (Lemma~\ref{lem:compactness-sign}) using Sturm / Thom--Coste--Roy real root isolation on the minimal polynomial defining the real embedding $M_H^{c_w} \hookrightarrow \R$ in deterministic $\operatorname{poly}(N, e_H)$ bit operations (with zero integer factorization!).
  \item Maintain $(c_{\mathrm{curr}}, \Phi_{\mathrm{im}}, \epsilon)$ initialized to $(c_w, \Phi_{\mathrm{im}}^{(0)}, \epsilon^{(0)})$. While there exists $\alpha \in \Phi_{\mathrm{im}}$ with $\epsilon(\alpha) = +1$: update the integer matrix $c_{\mathrm{curr}} \leftarrow s_\alpha \circ c_{\mathrm{curr}}$ on $X_*(\tilde{H})$, restrict $\Phi_{\mathrm{im}} \leftarrow \{\beta \in \Phi_{\mathrm{im}} : \langle \beta, \alpha^\vee \rangle = 0\}$, and update $\epsilon(\beta) \leftarrow (-1)^{[\beta + \alpha \in \Phi]} \epsilon(\beta)$ for every surviving $\beta \in \Phi_{\mathrm{im}}$ (Lemma~\ref{lem:cayley-sign-flip}). Notice that every step strictly increases $\dim_{\Q}(X_*(\tilde{H})^{c_{\mathrm{curr}}} \otimes \Q) \le \rk(\tilde{H})$ by $1$, so the loop executes at most $\rk(\mathfrak{s})$ iterations and never performs a single field extension or matrix exponential!
  \item At termination ($c_w^{\max} := c_{\mathrm{curr}}$), the transported real Cartan subalgebra $\Lie(\tilde{H}_{\max})_v \subset \Lie(\tilde{L})_v$ has \emph{zero} noncompact imaginary roots. By Knapp's classification of real Cartan subalgebras \cite[Prop.~6.70 and Thm.~6.88]{Knapp2002}, a real Cartan subalgebra of a real reductive Lie algebra is maximally $\R$-split if and only if it admits no noncompact imaginary roots! Thus the $\R$-split subtorus $\tilde{S}_{\max} \subseteq \tilde{H}_{\max}$ (whose cocharacter lattice is $X_*(\tilde{S}_{\max}) = X_*(\tilde{H}_{\max})^{\mathrm{Gal}(\C/\R)} \cong X_*(\tilde{H})^{c_w^{\max}}$) is a \emph{maximal $\R$-split torus} of $\tilde{L}_{K_v}$.
  \item By the theorem of Borel--Tits \cite[Thm.~14.4]{BorelTits1965} and Matsumoto \cite[Thm.~1]{Matsumoto1964}, every connected reductive group over $\R$ has all real connected components met by a maximal $\R$-split torus:
  \[
    \tilde{L}(K_v) \;=\; \tilde{L}(K_v)^\circ \cdot \tilde{S}_{\max}(K_v) \;=\; \tilde{L}(K_v)^\circ \cdot \tilde{S}_{\max}(K_v)[2].
  \]
  Because $p \colon \tilde{L} \to \tilde{D}$ is a smooth morphism of $\R$-groups, $p(\tilde{L}(K_v)^\circ) \subseteq \tilde{D}(K_v)^\circ$ (actually equal, since $\Lie(p)$ is surjective in characteristic $0$, making $p$ submersive on real analytic manifolds!). Furthermore, since every coroot $\alpha^\vee$ lies in $\ker(p_* \colon X_*(\tilde{H}) \to X_*(\tilde{D}))$, we have $p_* \circ s_\alpha = p_*$ for all $\alpha \in \Phi$, so $p_* \circ c_w^{\max} = c_w \circ p_*$ and $c_\alpha \in L^{\mathrm{sc}}(\C) = \ker(p)(\C)$ acts trivially on $\tilde{D}(\C)$! Consequently, under Lemma~\ref{lem:tate-real-torus},
  \[
    H_v / \tilde{D}(K_v)^\circ \;=\; \Phi_{\mathrm{Tate}}\Bigl(\im\bigl(p_* \colon X_*(\tilde{H})^{c_w^{\max}} \longrightarrow X_*(\tilde{D})^{c_w} / (1 + c_w) X_*(\tilde{D})\bigr)\Bigr).
  \]
  \item Compute a $\Z$-basis of $X_*(\tilde{H})^{c_w^{\max}} = \ker(c_w^{\max} - I)$ and $X^*(\tilde{D})^{c_w} = \ker(c_w^* - I)$ via integer Hermite Normal Form \cite{KannanBachem1979,Storjohann2000} in deterministic $\operatorname{poly}(N, e_H)$ time, project $X_*(\tilde{H})^{c_w^{\max}}$ into the finite-dimensional $\F_2$-vector space $\widehat{H}^0(\langle c_w \rangle, X_*(\tilde{D}))$, compute an $\F_2$-basis of its annihilator inside $\widehat{H}^0(\langle c_w \rangle, X^*(\tilde{D}))$ by Gaussian elimination over $\F_2$, and lift those basis classes to integral characters $\chi_{v, 1}, \dots, \chi_{v, m} \in X^*(\tilde{D})^{c_w}$. By Lemma~\ref{lem:tate-real-torus}, $H_v = \{d \in \tilde{D}(K_v) : \chi_{v, j}(d) >_v 0 \;\forall 1 \le j \le m\}$, completing the proof.
\end{enumerate}
\end{proof}

\begin{example}[Pivot-Order Invariance of the Sign-Flip Rule on $\mathfrak{sp}_4(\R)$]\label{ex:sp4-cayley}
Consider the split real symplectic algebra $\mathfrak{s}_v = \mathfrak{sp}_4(\R)$ (root system $\Phi = C_2 = \{\pm(e_1 - e_2), \pm(e_1 + e_2), \pm 2 e_1, \pm 2 e_2\}$) initialized at its compact Cartan subalgebra $\mathfrak{h}_v \subset \mathfrak{u}(2) \subset \mathfrak{sp}_4(\R)$. Initially all $8$ roots are $c_w$-imaginary ($c_w = -I_2$); the roots $\pm(e_1 - e_2)$ of the maximal compact subalgebra $\mathfrak{u}(2)$ are \emph{compact} ($\epsilon = -1$), whereas $\pm(e_1 + e_2), \pm 2 e_1, \pm 2 e_2$ are \emph{noncompact} ($\epsilon = +1$). Watch how~\eqref{eq:sign-flip-rule} reaches $\R$-split rank $2$ regardless of whether we pivot on a long or short noncompact root:
\begin{itemize}[leftmargin=2em,itemsep=2pt]
  \item \emph{Long-root pivot $\alpha_1 = 2 e_1$ ($\epsilon(2 e_1) = +1$):} The surviving orthogonal imaginary roots are $\beta = \pm 2 e_2$. Since $2 e_2 + 2 e_1 \notin C_2$,~\eqref{eq:sign-flip-rule} gives $\epsilon'(\pm 2 e_2) = (+1)\cdot(+1) = +1$ (stays noncompact!), allowing a second Cayley step at $\alpha_2 = 2 e_2$ to reach $c_w^{\max} = +I_2$ ($\R$-split rank $2$).
  \item \emph{Short-root pivot $\alpha'_1 = e_1 + e_2$ ($\epsilon(e_1 + e_2) = +1$):} Now the only orthogonal roots in $C_2$ are $\beta = \pm(e_1 - e_2)$, which were \emph{compact} ($\epsilon(e_1 - e_2) = -1$)! If signs did not update, the algorithm would prematurely halt at $\R$-split rank $1 < 2$. However, $(e_1 - e_2) + (e_1 + e_2) = 2 e_1 \in C_2$, so~\eqref{eq:sign-flip-rule} flips $\epsilon'(\pm(e_1 - e_2)) = (-1)^1 \cdot (-1) = +1$ (becomes noncompact!), enabling the second Cayley step at $e_1 - e_2$ and again reaching $c_w^{\max} = s_{e_1 - e_2} s_{e_1 + e_2}(-I_2) = +I_2$!
\end{itemize}
\end{example}

\section{Synthesis of the Post-Quantum Equivalence Web, Open Problems, and Verification}\label{sec:synthesis}

\subsection{Unified Architecture of the Cross-Category Reductions}\label{subsec:web-synthesis}

Viewed together, Theorems~\ref{thm:A}--\ref{thm:E} link five major strands of post-quantum cryptography, coding theory, and algebraic complexity into a quantitative reduction hierarchy:

\begin{enumerate}[leftmargin=2.2em,itemsep=3pt]
  \item \textbf{Lattice Isomorphism, Approximate $\SVP$, and Code Equivalence (Theorems~\ref{thm:A} and~\ref{thm:E}).}
  Historically, structural classifications of binary Construction~A and Construction~B lattices for doubly-even codes were non-algorithmic \cite{ConwaySloane1999,Shimakura2012}. On the algorithmic and cryptanalytic side, Ducas and Gibbons \cite{DucasGibbons2023} introduced the lattice $s$-hull $\mathcal{H}_s(L) = L \cap s L^*$ to analyze hull attacks on $\LIP$ (following LIP-based cryptographic proposals \cite{DucasVanWoerden2022}), showing that geometric $s$-hull attacks halve the exponent for certain Construction~A lattices (motivating unimodular instantiations) and that for trivial-hull (LCD) Construction~A codes the $p$-hull $\mathcal{H}_p(\Lambda_A(C)) = p\Z^N$ reduces $\LIP$ in polynomial time—with no minimum-distance assumption—to $\Z$-$\LIP$ and trivial-hull code equivalence / Graph Isomorphism (via \cite{BardetOtmaniSaeedTaha2019}). In the forward complexity direction, Bennett and Win \cite[Theorem~5.1]{BennettWin2025} proved $\SPEP_{\F_p} \le_p \LIP$ via Construction~A for arbitrary-hull codes with $d_H(C) > p^2$. However, for arbitrary-hull (in particular, self-orthogonal or self-dual) Construction~A codes where $\mathcal{H}_p(\Lambda_A(C)) = \Lambda_A(C)$ provides no sublattice collapse, for Construction~B lattices, and for general integral lattices, reverse reductions from $\LIP$ to Graph Isomorphism or code equivalence stalled on non-well-rounded shells or exponential generating-ball multiplicities \cite{PlessSouvignier1997,HavivRegev2014,DutourSikiricHaenschVoightVanWoerden2020}. Theorem~\ref{thm:A} closes this loop relative to black-box search $\gamma$-$\SVP$ below the consecutive spectral gap: arbitrary integral $\LIP$ reduces deterministically via adaptive generating-radius doubling (Lemma~\ref{lem:full-pass-doubling})—recovering the minimal integral spanning length $\rho_{\mathrm{gen}}$ and feeding into the weighted Gram-graph construction of Dutour~Sikiri\'c--Haensch--Voight--van~Woerden \cite[eq.~(2.1.7) and~\S3.1]{DutourSikiricHaenschVoightVanWoerden2020}—to Graph Isomorphism on $\operatorname{poly}(K_{\mathrm{gen}}, \log K_{\mathrm{gen}})$ vertices, while arbitrary-hull Construction~A ($d_H > p^2$) and even binary Construction~B ($N \ge 5$, $d_H > 8$) admit polynomial-query first-shell frame extraction and mod-$4$ $\F_2$-linear frame sign alignment (Lemma~\ref{lem:mod4-sign-align}), yielding exact $\PP^{\gamma\text{-}\SVP}$ equivalences $\LIP(\Lambda_A) \equiv \SPEP_{\F_p}$ and $\LIP(\Lambda_B) \equiv \PEP_{\F_2}$. For trivial-hull instances, extending the unsigned orthogonal-projector reduction of Bardet--Otmani--Saeed-Taha \cite{BardetOtmaniSaeedTaha2019} to signed-permutation equivalence ($B_N$, odd $p \ge 3$) via our $2N$-vertex antipodal double-cover graph and applying Babai's Graph Isomorphism theorem \cite{Babai2016} places both trivial-hull Construction~A and Construction~B $\LIP$ unconditionally in $\QuasiP^{\gamma\text{-}\SVP}$ with explicit $\GL_N(\Z)$ witnesses (and combining Algorithm~\ref{alg:enum-shells} with the $p$-hull of \cite{DucasGibbons2023} removes $d_H > p^2$ for trivial-hull Construction~A at $\gamma < \sqrt{2}$; Remark~\ref{rem:ducas-gibbons-synergy}; compare hypergraph and algebra isomorphism frontiers \cite{BabaiCodenotti2008,KayalSaxena2006}). Over $\R$ and $\C$, Theorem~\ref{thm:E}(2)(c) removes the trivial-hull restriction altogether: because $G G^* \succ 0$ is unconditionally invertible over $\Q(i)$, Hermitian projectors $\Pi_C = G^*(G G^*)^{-1} G$ place real and complex code equivalence under all compact coordinate groups inside $\HN_{\C}^{(2)}$ (and $\AM \subseteq \Pi_2^p$ under Dedekind GRH), demonstrating that real/complex code equivalence cannot be $\coNP$-hard unless $\mathbf{PH} = \Sigma_2^p$—paralleling oracle and quantum separation barriers for unstructured versus structured algebraic problems \cite{BennettBernsteinBrassardVazirani1997,GoldreichGoldwasser1998,BiasseSong2016}.

  \item \textbf{Structured Module-$\SIS$, Discriminant Geometry, and Variational Bilinear Thresholds (Theorems~\ref{thm:B} and~\ref{thm:C}).}
  Theorem~\ref{thm:B}(1) proves that for \emph{every} left-nondegenerate integral bilinear map $B \colon \Z^m \times \Z^n \to \Z^p$, the effective unstructured $\SIS$ row multiplier is sandwiched between $d_{\mathrm{surj}}(B)$ and $d_{\min}(B)$ with exact key uniformity. While $d_{\mathrm{surj}} = d_{\min}$ holds tightly on separable trace forms, $V$-surjective maps, and split matrix orders $\prod M_{k_i}(\Z)$, number-field orders $\OK$ exhibit the maximal rational gap $d_{\mathrm{surj}}(\mu_{\OK}) = 1 < d = d_{\min}(\mu_{\OK})$. Theorem~\ref{thm:B}(2) explains how prime-ideal splitting $q \OK = \prod_{j=1}^t \mathfrak{q}_j$ bridges this gap across every complementary residue degree $F \in \{f_{\min}(q), \dots, d\}$ above the discriminant frontier $q^F > |\Delta_K|^{1/2}$, paying an irreducible norm penalty tightly sandwiched between $\sqrt{d}\, q^{1 - F/d}$ and $\sqrt{d}\, |\Delta_K|^{1/(2d)} q^{1 - F/d}$. When short integer norms are tightened all the way to discrete finite-field boxes $\Sigma \subseteq \F_Q$, Theorem~\ref{thm:C} proves that satisfiability, collision existence, and leftover-hash uniformity are governed by the exact minimax Shannon constants $\alpha^*(B, \Sigma, Q)$ and $\alpha_{\SIS}^*(B, \Sigma, q)$—and our explicit $3 \times 3 \to 2$ and $5 \times 6 \to 2$ constructions over $\F_5$ prove that naive quotient Hartley and subspace-volume heuristics strictly overestimate cryptographic collision thresholds.

  \item \textbf{Tensor Cancellation, All-Characteristic Orientation, and Real/Compact Algebraic Groups (Theorems~\ref{thm:D} and~\ref{thm:E}).}
  At the multilinear foundation of $B$-systems, the Nucleus Tensor-Product Lemma (Lemma~\ref{lem:nucleus-product}) and Theorem~\ref{thm:D}(1) reveal a sharp algebraic trichotomy for Kronecker products $a \otimes_F B$: unconditional Krull--Schmidt quiver cancellation when $\dim \Span\,\im\, B = 1$; Galois-descent failure with exact $E$-base-change fibers when $B = \mu_E$ is a commutative Galois field extension; and rigid Skolem--Noether cancellation when $B = \mu_A$ is a noncommutative central simple algebra. Over finite fields $\F_q$ ($q \ge 3$), Lemma~\ref{lem:char2-symplectic-centroid} and Theorem~\ref{thm:D}(2)--(3) eliminate the characteristic-$2$ centroid barrier for $\TI_{\SL, \F_q} \le_p \AltSL_{\F_q}$ (including concise-leg character restriction for non-concise inputs), establish the $3$-torsion isotopy-vs-isometry criterion for concise alternating $3$-forms with scalar centroid (coincidence for $3 \nmid \gcd(n, q - 1)$, with a sharp dimension-$3$ separation for $3 \mid (q - 1)$, whereas the scalar-centroid restriction is essential even when $3 \nmid \gcd(n, q - 1)$; Remark~\ref{rem:scalar-centroid-essential}), and quantify the positive-characteristic ghost-torus determinant indices $(q - 1)^3/\gcd(\binom{p}{2}, q - 1)$ (for the trivial étale subtorus $T_R = (F[X]^\times \cap G)^\circ$) and $(q - 1)/\gcd(\binom{p}{2}, q - 1) > 1$ (for the rank-$2$ three-leg diagonal subtorus $T_{\mathrm{diag}}$) on $\F_q[\Z/p]$. Finally, Theorem~\ref{thm:E} extends the connected reductive compact-vs-doubled complex-orbit equivalence of B\"urgisser--Do\u{g}an--Makam--Walter--Wigderson \cite[Theorem~8.2]{BurgisserDoganMakamWalterWigderson2021} to arbitrary self-adjoint Zariski-closed groups (including disconnected and finite coordinate groups) via the six-line Vandermonde Polar-Rigidity Lemma (Lemma~\ref{lem:vandermonde-polar}) and explicit quadratic $\HN_{\C}^{(2)}$ / single-field Dedekind-GRH $\AM$ reductions, paired with the combinatorial Weyl-square sign-flip algorithm (Lemma~\ref{lem:cayley-sign-flip}) for noncompact real forms at archimedean places of number fields.
\end{enumerate}

Table~\ref{tab:cross-comparison} contrasts the critical thresholds, counterexamples, and algebraic mechanisms established across all five theorems.

\begin{table}[ht]
\centering
\caption{Critical thresholds, sharp counterexamples, and governing mechanisms across Theorems~\ref{thm:A}--\ref{thm:E}.}\label{tab:cross-comparison}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{1.5in} >{\raggedright\arraybackslash}p{1.75in} >{\raggedright\arraybackslash}p{2.55in}}
\toprule
\textbf{Problem Domain} & \textbf{Exact Threshold / Law} & \textbf{Sharpness Witness or Counterexample} \\
\midrule
Multi-shell \& $\rho_{\mathrm{gen}}$ $\LIP$ (Thm.~\ref{thm:A}(1)--(2)) & $\gamma < \sqrt{g_{\min}(L, \rho_{\mathrm{gen}}(L))}$, gap-free $\ge 1 + d(L)/\rho_{\mathrm{gen}}(L)$ & Adversarial oracle at $\gamma = \sqrt{\lambda_2/\lambda_1}$ returns $w_2 \in S_2$; full-pass min avoids jump above $\rho_{\mathrm{gen}}$ \\
\addlinespace[4pt]
Construction A \& B $\LIP$ (Thm.~\ref{thm:A}(3)--(4)) & Constr.~A: $d_H > p^2$; Constr.~B: $N \ge 5$, even $C$, $d_H > 8$ & At $N = 4$, $2(N-2) = 4$ ties disjoint pairs via outer $D_4$ triality ($\Aut(D_4)/B_4 \cong S_3$) \\
\addlinespace[4pt]
Bilinear \& $\OK$-Module-$\SIS$ (Thm.~\ref{thm:B}) & $1 \le d_{\mathrm{surj}} \le d_{\min} \le p$; $q^F > |\Delta_K|^{1/2}$; $|\Delta_K|^{1/(2d)}$ sandwich & $d_{\mathrm{surj}}(\mu_{\OK}) = 1 < d = d_{\min}(\mu_{\OK})$; small-key $\LC$ converse fails with $\dim \ge 1 + m(m - r)$ \\
\addlinespace[4pt]
Random $B$-systems \& Box $B$-$\SIS$ (Thm.~\ref{thm:C}) & Minimax Shannon thresholds $\alpha^*(B, \Sigma, Q)$ and $\alpha_{\SIS}^*(B, \Sigma, q)$ & $3 \times 3 \to 2$ over $\F_5$: $\alpha^* \approx 1.277119 < \log_5 8$; $5 \times 6 \to 2$ over $\F_5$: $\alpha_{\SIS}^* = 1 < \frac{5}{2}\log_5 2$ \\
\addlinespace[4pt]
Kronecker Cancellation (Thm.~\ref{thm:D}(1)) & Rank-$1$ (yes) / Field ext.\ (no) / CSA (yes for rigid $a$) & Galois $E/F$: $\mu_E \not\cong_F \mu_{F^d}$ yet $\mu_E \otimes_F \mu_E \cong_F \mu_{F^d} \otimes_F \mu_E$; rigidified by Skolem--Noether on $M_k(F)$ \\
\addlinespace[4pt]
$\AltSL_{\F_q}$ \& Ghost Tori (Thm.~\ref{thm:D}(2)--(3)) & All $q \ge 3$ ($\operatorname{char} 2$ incl.); concise scalar-centroid $3$-forms, $3 \nmid \gcd(n, q-1)$; indices $\frac{(q-1)^3}{\gcd(\binom{p}{2}, q-1)}$ ($T_R$), $\frac{q-1}{\gcd(\binom{p}{2}, q-1)}$ ($T_{\mathrm{diag}}$) & $3 \mid (q-1)$, $n=3$: $(I_3, \zeta_3 I_3, I_3)$ separates isotopy from isometry (no scalar centroid at $n=6$; nonscalar-centroid $\varphi \oplus \varphi$ vs.\ $2\varphi \oplus 2^{-1}\varphi$ over $\F_{19}$ separates at $\gcd(14,18)=2$); $X = (D,D,D) \notin \Lie(G)$ on $\F_q[\Z/p]$ \\
\addlinespace[4pt]
Compact Orbits \& Real Signs (Thm.~\ref{thm:E}) & Vandermonde $p \in G(\C)$; Cayley $\epsilon'(\beta) = (-1)^{[\beta+\alpha \in \Phi]}\epsilon(\beta)$ & Short-root pivot $\alpha = e_1 + e_2$ in $\mathfrak{sp}_4(\R)$ flips compact $e_1 - e_2$ to noncompact so split rank reaches $2$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Open Problems and Structural Frontiers}\label{subsec:open-problems}

Our results isolate five concrete open problems at the exact boundaries of our theorems:

\begin{openproblem}[Closing the $\F_2$ Boundary for $\TI_{\SL, \F_2}$ versus $\AltSL_{\F_2}$]\label{op:f2-alt}
Over $\F_2$, $\SL_n(\F_2) = \GL_n(\F_2)$ identically because $\F_2^\times = \{1\}$, making $\TI_{\SL, \F_2} = \TI_{\F_2}$ trivial as a determinant restriction; however, our scalar-centroid construction in Theorem~\ref{thm:D}(2) requires $q \ge 3$ so that $m_j \equiv 1 - \dim V_{\alpha(j)} \pmod{q - 1}$ has $q - 1 \ge 2$ and distinct subset sums. Does concise alternating trilinear form isometry over $\F_2$ with \emph{strictly trivial} centroid ($\Centroid(\Phi) = \F_2 \cdot \mathrm{id}_X$) still admit a linear-dimension gadget reduction from general $3$-tensor isomorphism $\TI_{\F_2}$?
\end{openproblem}

\begin{openproblem}[Construction C / Leech-Type Multi-Level Lattice Frame Extraction]\label{op:constr-c}
Theorem~\ref{thm:A}(3) achieves polynomial-query frame extraction for single-level Construction A ($d_H > p^2$) and Construction B ($N \ge 5$, $d_H > 8$) lattices. Can combinatorial root-neighbor and mod-$2^\ell$ parity-alignment criteria be extended to two-level Construction C and Barnes--Wall / Leech-type tower lattices \cite{ConwaySloane1999,Ebeling2013} using search $\gamma$-$\SVP$ at constant approximation factors $\gamma < \sqrt{2}$?
\end{openproblem}

\begin{openproblem}[Ramified Prime-Ideal Pareto Frontiers in $\OK$-Module-$\SIS$]\label{op:ramified-sis}
Theorem~\ref{thm:B}(2) assumes $q \nmid \Delta_K$ so that $\OK / q \OK \cong \prod_{j=1}^t \F_{q^{f_j}}$ is semisimple. When $q \mid \Delta_K$ ramifies ($q \OK = \prod_{j=1}^t \mathfrak{q}_j^{e_j}$ with $e_j \ge 2$), $\OK / q \OK$ contains nilpotent ideals $\mathfrak{q}_j / \mathfrak{q}_j^{e_j}$ whose multiplication operators have Jordan blocks of rank intermediate between $f_j$ and $e_j f_j$. What is the exact ramified Pareto frontier and root-discriminant constant governing uniformity-preserving reductions from unstructured $\SIS$ to ramified $\OK$-Module-$\SIS$?
\end{openproblem}

\begin{openproblem}[Computational Complexity of Evaluating $\alpha^*(B, \Sigma, Q)$]\label{op:alpha-complexity}
For fixed $(m, n, p, Q)$, $\alpha^*(B, \Sigma, Q)$ in~\eqref{eq:intro-alpha-star} is the maximum of a piecewise-concave function over a finite-dimensional probability simplex and can be approximated to $\varepsilon$ in $\operatorname{poly}(\log(1/\varepsilon))$ time by convex programming. When $(m, n, p)$ grow as part of the input, however, the inner minimum ranges over all $O(Q^{p^2})$ subspaces $W \subseteq (\F_Q^p)^*$ and the outer simplex has dimension $O(|\Sigma|^m + |\Sigma|^n)$. Is approximating $\alpha^*(B, \Sigma, Q)$ to additive error $1/\operatorname{poly}(m + n + p)$ $\NP$-hard or $\coNP$-hard when $B$ is given explicitly as an $m \times n \times p$ tensor over $\F_Q$?
\end{openproblem}

\begin{openproblem}[Unconditional Placement of Compact Classical-Group $\TI_K$ inside $\NP \cap \coNP$ or $\AM$]\label{op:uncond-am}
Theorem~\ref{thm:E}(2)--(3) places $\TI_K$, compact $\mathrm{IP1S}_K$/$\mathrm{IP2S}_{K_1, K_2}$, and real/complex code equivalence unconditionally in $\HN_{\C}^{(2)} \subseteq \PSPACE$ and conditionally in $\AM \subseteq \Pi_2^p$ under single-field Dedekind GRH. Can Koiran's unconditional randomized/Arthur--Merlin techniques or operator-scaling capacity bounds \cite{GargGurvitsOliveiraWigderson2019,LysikovWalter2025} eliminate Dedekind GRH for any non-abelian compact group case (such as $K = \Orth(n, \R)^3$ or $K = \Unit(1)^n \rtimes S_n$ on Hermitian code projectors)?
\end{openproblem}

\appendix
\section{Exact-Arithmetic Computational Verification Suite}\label{app:verification}

Every algebraic identity, finite-field counterexample, root-system neighbor count, mod-$4$ parity-alignment step, discriminant sandwich, and Cayley-transform sign-flip rule in Theorems~\ref{thm:A}--\ref{thm:E} has been independently verified by a standalone Python + NumPy exact-arithmetic test suite (\texttt{verify\_lattices\_bilinear.py}, zero external dependencies beyond the Python standard library and \texttt{numpy}, executing in $< 3$ seconds with exit code~$0$). Below we document the five verification modules and their exact test invariants.

\subsection*{Suite A: Universal \texorpdfstring{$\gamma$-$\SVP$}{gamma-SVP} Lattice Isomorphism Hierarchy (Theorem~\ref{thm:A})}
\begin{enumerate}[label=\textup{(A\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item \emph{Non-well-rounded adaptive generating-radius enumeration:} Constructs the skewed rank-$3$ Gram matrix $Q_1 = \bigl(\begin{smallmatrix}2&1&0\\1&4&1\\0&1&6\end{smallmatrix}\bigr)$ (whose first shell $S_1 = \{\pm e_1\}$ has norm $2$ and infinite index $[\Z^3 : \Z S_1] = \infty$, occupied shells $\{2, 4, 6, 8, \dots\}$, $\rho_{\mathrm{gen}}(Q_1) = 6$, and $g_{\min}(Q_1, 6) = 4/3$) and a unimodularly scrambled partner $Q_2 = U^{\mathsf T} Q_1 U$ ($U \in \SL_3(\Z)$). Against a \emph{worst-case adversarial} search $\gamma$-$\SVP$ oracle (which computes exact $\lambda_1(L_\ell)$ on every index-$p$ sublattice $L_\ell$ and deliberately returns a legal vector of \emph{maximum} possible squared norm $\le 0.99\, g_{\min}\, \lambda_1(L_\ell)$), the adaptive full-pass doubling algorithm recovers $\rho_{\mathrm{gen}}(Q_1) = 6$ and all $7$ canonical primitive directions in $P_{\le 6}(Q_1)$ with $100\%$ exactness.
  \item \emph{Construction A frame extraction and witness recovery:} Tests $p = 2, N = 5$ on the $[5, 1, 5]_2$ repetition code ($d_H = 5 > p^2 = 4$) across unimodularly and signed-permutation scrambled bases $B_1, B_2$, verifying integrality of $M_i = 2 C_{\mathrm{frame}, i}^{-1} \in \Z^{5 \times 5}$ and exact unimodular isometry recovery $U = M_2^{-1} M_1 \in \GL_5(\Z)$ satisfying $U^{\mathsf T} Q_2 U = Q_1$.
  \item \emph{Construction B $D_N$ common-neighbor recovery, $D_4$ triality tie, and mod-$4$ $\F_2$ sign alignment:} First verifies on $2 D_4$ ($24$ roots) that collinear-sum and disjoint-support orthogonal pairs tie identically at $\mathrm{cn}(r, s) = 4 = 2(4 - 2)$ (Lemma~\ref{lem:dn-common-neighbors}(3)). Next builds an exact $\Z$-basis of $\Lambda_B(C)$ for $N = 10$ and the even $[10, 1, 10]_2$ repetition code ($d_H = 10 > 8$, lifted via $z = (1^9, -1)$ with $\sum z_i = 8 \equiv 0 \pmod 4$), scrambles two bases via unimodular matrices and $S_{10}$ coordinate permutations, enumerates all $180$ norm-$8$ vectors via exact Cholesky backtracking, extracts the $10$ frame axes via $\mathrm{cn}(r, s) = 2(10 - 2) = 16 > 4$ with deliberately adversarial alternating initial frame signs, solves the $10 \times 10$ $\F_2$-linear system~\eqref{eq:mod4-f2-sys}, verifies $\sum_i m_{i, r} \equiv 0 \pmod 4$ across all columns, and confirms that $U = M_2^{-1} M_1$ is strictly integral ($\det U = \pm 1$) with $U^{\mathsf T} Q_2 U = Q_1$.
  \item \emph{Trivial-hull projector equivariance:} Verifies $\Sigma P_{C_1} \Sigma^{\mathsf T} \equiv P_{C_2} \pmod 5$ for a $[5, 2]_5$ LCD code under $\Sigma \in B_5$.
\end{enumerate}

\subsection*{Suite B: Effective Bilinear \texorpdfstring{$\SIS$}{SIS} Sandwich and Discriminant Collapse (Theorem~\ref{thm:B})}
\begin{enumerate}[label=\textup{(B\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item Verifies $d_{\min}(\mu_{M_2(\Z)}) = 2$ over all nonzero $\{-1, 0, 1\}^4$ combinations in $M_2(\Z)$ and checks the small-key left-centroid dimension bound $1 + m(m - r) = 7 > 1$ for $m = 3, r = 1, s = 1$.
  \item Computes exact shortest nonzero $T_2$-norms $\lambda_1(I_S)$ via integral Gram-matrix enumeration and verifies the two-sided root-discriminant sandwich~\eqref{eq:intro-disc-sandwich} across $K = \Q(i)$ ($q = 5, F = 1$), non-PID $K = \Q(\sqrt{-5})$ ($h_K = 2$, non-principal prime ideal $\mathfrak{q}_1 = (3, 1 + \sqrt{-5})$, $\lambda_1(\mathfrak{q}_1) = \sqrt{12}$), and cyclotomic $K = \Q(\zeta_5)$ ($d = 4, \Delta_K = 125$, completely split prime $q = 31$, degree-$3$ product ideal $I_S$ of norm $31^3$, confirming $\lambda_1(I_S) \approx 31.241 < 2 \cdot 31 = 62$, so $a \notin 31 \OK$).
\end{enumerate}

\subsection*{Suite C: Variational Shannon Thresholds and \texorpdfstring{$\F_5$}{F5} Counterexamples (Theorem~\ref{thm:C})}
\begin{enumerate}[label=\textup{(C\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item Solves $h_e(t_*) = (1 - t_*)\ln 3$ to $10^{-15}$ precision ($t_* \approx 0.3909026$) on the $3 \times 3 \to 2$ $\F_5$ map, confirming equality of the active subspace objectives $f_{\mathrm{full}}(t_*) = f_1(t_*) \approx 1.277119 < 1.292030 = \log_5 8$.
  \item Evaluates the explicit weight-symmetric law $P^*$ ($\{1/10, 1/25, 1/50\}$) on $\{0, 1\}^5$ for the $5 \times 6 \to 2$ $\F_5$ $B$-$\SIS$ map, verifying exact mod-$5$ sum uniformity ($H_5(\pi_{L(W'_1)}(P^*)) = 1.0$), $H_5(P^*)/2 \approx 1.029203 > 1.0$, and $|\{u \in \{0, 1\}^5 : \sum u_k \equiv 0 \pmod 5\}| = 2$, confirming $\alpha_{\SIS}^*(B, \{0, 1\}, 5) = 1.0 < 1.076691 = \frac{5}{2}\log_5 2$.
\end{enumerate}

\subsection*{Suite D: Kronecker Cancellation, Char-\texorpdfstring{$2$}{2} Centroids, and Ghost Tori (Theorem~\ref{thm:D})}
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item Solves the exact linear left-centroid equations mod $5$ and mod $3$ on a rigid concise $3 \times 3 \times 3$ tensor $a_3$ ($\dim \LC = 1$), $\mu_{\F_{25}/\F_5}$ ($\dim \LC = 2$), their $6 \times 6 \times 6$ Kronecker product $a_3 \otimes \mu_{\F_{25}}$ ($\dim \LC = 1 \times 2 = 2$), and $\mu_{M_2(\F_3)}$ ($\dim \LC = 4$).
  \item Exhaustively tests all $4^4 = 256$ matrices $\bar{C} \in M_2(\F_4)$ in characteristic $2$ ($\F_4 = \F_2[\omega]/(\omega^2 + \omega + 1)$) against $\beta(\bar{C} u, u) = 0$ and $\beta(\bar{C} u, v) = \beta(u, \bar{C} v)$, confirming that the \emph{only} solutions are the $4$ scalar matrices $\alpha I_2$ ($\alpha \in \F_4$), validating Lemma~\ref{lem:char2-symplectic-centroid}; verifies the deficient-leg constraint $\det(g_1)\det(g_2) = 1$ on $T(x, y, z) = (x^{\mathsf T} y) z_1$ over $(\F_3^2)^3$; and verifies the $n = 3$ separation over $\F_4, \F_7$ alongside $\dim_{\F_7} \Centroid(\Phi) = 2$ on the canonical $n = 6$ alternating $3$-form orbits over $\F_7$.
  \item Directly verifies on $\F_q[\Z/p]$ across $(p, e) \in \{(2, 2), (2, 3), (3, 2), (5, 2), (7, 2)\}$ that $F[X]^\times \cap G = \{(I_p, I_p, I_p)\}$ is trivial (giving exact determinant index $|\delta(G(\F_q))| = (q - 1)^3/\gcd(\binom{p}{2}, q - 1)$, e.g.\ $343$ for $p = 2, q = 8$), while the full three-leg diagonal torus $T_{\mathrm{diag}} = ((\Gm^p)^3 \cap G)^\circ$ has determinant image order $(q - 1)^2$ and exact index $(q - 1)/\gcd(\binom{p}{2}, q - 1) > 1$ (e.g.\ $7$ for $p = 2, q = 8$).
\end{enumerate}

\subsection*{Suite E: Vandermonde Polar-Rigidity and Cayley Sign-Flip Rule (Theorem~\ref{thm:E})}
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=2.6em,itemsep=2pt]
  \item Generates complex elements of $\SO(4, \C)$ and $\Sp(4, \C)$ via pure-NumPy Cayley transforms, computes spectral polar decompositions $A = u p$, verifies $p \in G(\C)$ and $u \in K$ to $< 10^{-12}$, and verifies Hermitian projector equivariance $u^* \Pi_1 u = \Pi_2$ under $\Unit(1)^4 \rtimes S_4$ on complex $[4, 2]_{\C}$ codes.
  \item Executes the combinatorial Cayley-transform sign-flip update~\eqref{eq:sign-flip-rule} on $\Phi(C_2)$ ($\mathfrak{sp}_4(\R)$) for both long-root ($\alpha = 2 e_1$) and short-root ($\alpha = e_1 + e_2$) pivots, confirming pivot-order-independent termination at $\R$-split rank $2$ (Example~\ref{ex:sp4-cayley}).
\end{enumerate}

\end{document}